\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=28mm,vmargin=27mm,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs,booktabs,enumitem}
\usepackage[final]{microtype}
\usepackage[hidelinks,bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Totally wild representations in residue characteristic seven},pdfauthor={Fukuhiro Ueda}}
\allowdisplaybreaks[2]
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.3em}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\DeclareMathOperator{\Sw}{Sw}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\ct}{ct}
\newcommand{\F}{\mathbb F}

\newcommand{\tw}{\mathrm{tw}}
\newcommand{\GT}{\mathcal G^{\tw}}
\newcommand{\AT}{\mathcal A^{\tw}}
\newcommand{\supp}[2]{\textup{[\hyperlink{source:#1}{S#1}, #2]}}
\newcommand{\II}{\textup{II}}
\newcommand{\loc}{\mathcal O}
\newcommand{\pp}{\mathfrak p}

\newcommand{\disc}{\mathfrak D}

\newcommand{\fil}[1]{G_F^{#1}}

\title[Totally wild representations at seven]{Local constructions for the local Langlands\\
correspondence for $\mathrm{GL}_n$, III\\[4pt]
Totally wild representations\\in residue characteristic seven}
\author{Fukuhiro Ueda}
\address{Research Institute for Mathematical Sciences, Kyoto University, Kyoto, Japan}
\email{fueda@kurims.kyoto-u.ac.jp}
\date{}
\begin{document}

\begin{abstract}
We give a purely local construction of the local Langlands
correspondence in residue characteristic seven. For a Weil
representation irreducible on wild inertia, tests of smaller
degree over tame extensions determine its supercuspidal image.
We prove the comparison of factors for two representations
of the same degree by induction on ramification. In degree seven
we retain a cubic term in the stationary phase calculation.
In degree forty-nine two terms from different norms cancel.
The bounded reduction then gives the correspondence in every
degree, with the local factors of all pairs.
\end{abstract}
\maketitle
{\raggedbottom\linespread{.945}\selectfont\tableofcontents\clearpage}

\section{Introduction}
Let $F$ be a nonarchimedean local field of residue characteristic
seven. We construct the local Langlands correspondence for
$\GL_n(F)$ by local methods. By the reduction of \cite{I} the
main problem is to treat representations of degree a power of
seven which are totally wild. We solve this problem over $F$ and
its finite tame extensions simultaneously.

Write $W_F$, $I_F$ and $P_F$ for the Weil group, inertia and wild
inertia. Denote by $\mathcal G_d(F)$ the isomorphism classes of
irreducible smooth complex representations of $W_F$ of degree $d$,
and by $\mathcal A_d(F)$ those of irreducible supercuspidal
representations of $\GL_d(F)$. For $d=7^a$, $a\ge0$, the totally
wild classes are
\[
 \GT_d(F)=\{X\in\mathcal G_d(F):X|_{P_F}\text{ is irreducible}\},
 \qquad
 \AT_d(F)=\{\pi\in\mathcal A_d(F):e_{\vartheta(\pi)}=d\},
\]
where $e_{\vartheta(\pi)}$ is the ramification index of the
endo-class of $\pi$. We use local reciprocity with geometric
Frobenius. For a finite tame extension $K/F$, $l_{K/F}$ denotes
the lift of an extended type, including its value at a uniformizer,
as in \cite[\S4]{II}.

\subsection{The correspondence}
Call a family of maps
\begin{equation}\label{map}
         C_{F,a}\colon\GT_d(F)\longrightarrow\AT_d(F)
\end{equation}
compatible with tame lifting if, omitting $a$ from the notation,
\begin{equation}\label{lift}
         C_K(X|_{W_K})=l_{K/F}(C_F(X))
\end{equation}
for every finite tame $K/F$. This includes unramified extensions
of degree divisible by seven. The pair identities for $X,Y$ of
degrees $d,b$ are
\begin{align}
 L_F(s,C_F(X)\times C_F(Y)^\vee)&=L_F(s,X\otimes Y^\vee), \label{L}\\
 \varepsilon_F(s,C_F(X)\times C_F(Y)^\vee,\psi)
 &=\varepsilon_F(s,X\otimes Y^\vee,\psi). \label{eps}
\end{align}

\begin{mainthm}\label{main}
There is a unique family of bijections \eqref{map} extending local
reciprocity, compatible with tame lifting and satisfying
\eqref{L} and \eqref{eps} for all pairs and every nontrivial
additive character. It takes determinants to central characters
and commutes with field isomorphisms, twists and contragredients.
\end{mainthm}

The pair identities include equal degrees and imply the equality of
$\gamma$-factors. Corollary~\ref{general} treats arbitrary degrees.

\subsection{Construction and comparison}
The proof separates two questions. Which tests determine the
image of $X$? Once the images are fixed, how can one compare
the factors of two entries of the same degree? The first question
uses only degrees dividing $d/7$ when $d>1$. The second requires
more information when the two entries have the same restriction
to a deep ramification group.

For example, in degree $49$ the determinant can leave an
unramified twist of order $49$ undetermined. A test of degree seven
with tensor Swan conductor prime to seven detects that twist.
Comparing two members of degree $49$ with the same test then
requires a calculation on two towers of extensions of degree seven.

In equal characteristic we use local Fourier transformation
(Proposition~\ref{equalchar}). In mixed characteristic we construct
the image by smaller tests in \S\ref{st:sec} and prove uniqueness
and surjectivity in \S\ref{inversion}. The continuation of the
smaller tests at seven requires two successive changes of a
coefficient. Section~\ref{seven} treats the first equal degree.
Sections~\ref{lines} and \ref{nonsec} treat a character test and a
nonscalar common restriction, respectively.

\subsection{The induction in equal degree}
For the remaining pairs we induct on ramification after minimizing
the slope of the first member by a twist. The induction hypothesis
allows an arbitrary second member. This is needed when restriction
to an earlier field gives an induced representation. First we keep
a common smaller test at the same order (Theorem~\ref{commonthm}).
We then vary the two orders (Proposition~\ref{hist:all}).

Iteration of the smaller tests gives a sequence ending in a
character. The degree of an entry in this sequence must be
distinguished from the degree of the pair being compared.
Section~\ref{rankforty} compares two members of degree $49$.
Section~\ref{dk:sec} treats a test of degree $49$ for two members
of degree at least $343$. At the boundary of the logarithmic
calculation in degree seven we change the inducing field.
In returning from this field the contribution of the different
is needed at both of two consecutive orders.

We use individual results of Part~II in the ranges verified below.
The numbering in \cite{II} refers to its 561-page version.
The supplementary calculations are cited as S1, S2, \ldots,
and listed at the end of the paper.

\subsection{Normalizations}\label{normal}
Write $q_F$ for the cardinality of the residue field $k_F$.
Take $v_F(\varpi_F)=1$ and $|x|_F=q_F^{-v_F(x)}$. The measure is
self-dual for the given additive character. In the computations we
usually take $\psi$ trivial on $\pp_F$ and nontrivial on $\loc_F$,
and put $\psi_K=\psi\circ\Tr_{K/F}$. This gives the same conductor-one
normalization on a tame extension. Write
$\Delta_F(V,\psi)=\varepsilon_F(1/2,V,\psi)$ and similarly for a pair
on general linear groups. For this normalization
\[
 \varepsilon_F(z,V,\psi)=
 \Delta_F(V,\psi)\, q_F^{-(\Sw_F V-\dim V^{I_F})(z-1/2)}.
\]
For other additive characters we use the change of scale. In particular
$\psi(c\,\cdot)$ adds the multiplier
\begin{equation}\label{scale}
 \det X(c)^b\det Y(c)^{-d}|c|_F^{db(z-1/2)}
\end{equation}
in \eqref{eps}. Characters on general linear groups are composed
with the determinant.

\begin{lemma}[Induction of local constants]
For a finite separable extension, induction preserves the local
constant of a virtual representation of dimension zero, with the
additive character pulled back by the trace.
\end{lemma}
\begin{proof}
We use the local proof of \cite[\S1.4]{II} and
\cite{first,second}. In the finite solvable reduction the two character
relations concern a cyclic group of prime order and a primitive family
on an elementary abelian square. For the remaining relation one
decomposes the permutation representation of a minimal nonnormal
extension into orbits on the characters of the elementary abelian normal
subgroup. All proper subquotients there are available by induction on
the order of the finite quotient.
For an actual representation $V$ of $W_K$ apply this to
$V-(\dim V)1$. Since the local constant of the trivial character
at the center is one, we obtain
\[
 \Delta_F(\Ind_{W_K}^{W_F}V,\psi)
 =\lambda_{K/F}(\psi)^{\dim V}\Delta_K(V,\psi_K),\qquad
 \lambda_{K/F}(\psi)=\Delta_F(\Ind_{W_K}^{W_F}1,\psi).
\]
\end{proof}

Our finite field calculations use the affine line and the torus
over $k_F$, with the local Fourier determinant of \cite[\S12]{fourier}.

\part{The smaller tests}

\section{Wild classes and primitive tests}

\subsection{The two counts}

Fix $d=7^a>1$. A wild class of degree $d$ is a $W_F$-invariant
irreducible representation of $P_F$ of that degree, up to isomorphism.
On the split side we count the orbits in $\AT_d(F)$ under tame twists.

\begin{lemma}[The wild and split counts]
For $L$ a nonnegative integer, the number of wild classes of slope
at most $L$ equals the number of split orbits of normalized level
at most $L$.
\end{lemma}
\begin{proof}
Both numbers are
\begin{equation}\label{counts}
                    q_F^{dL}-q_F^{(d/7)L}.
\end{equation}
The inclusive count in \cite[Theorem 2.1]{II} is for dimensions
dividing $d$. Sum the exact-level formula up to $L$ and subtract the
inclusive count for $d/7$. In that calculation the Fourier rank and
Swan identities for a Laurent series field are used before assigning
any representation on the split side. An invariant wild class extends
to inertia by taking determinant of seven-power order. A Frobenius
intertwiner then extends it to $W_F$. Two extensions differ by a tame
character, by Schur's lemma on $P_F$. On the split side use
\cite[\S4]{II}, with the stabilizer of the residue character in
the torsion formula. The extension of a fixed wild type includes its
value at a prime. The tame twists act freely on the resulting
extensions. We shall use \eqref{counts} only after existence has
been proved separately.
\end{proof}

\subsection{Distance and order}
For a representation $X$ put $d_X=\dim X$. Throughout this
section $X$ and $T$ are totally wild of degrees $m=d_X$ and $D=d_T$.
Write
\begin{align*}
 S_F(X,T)&=\Sw_F(X\otimes T^\vee),& A_T&= S_F(T,T),\\
 d(X,T)&=\frac{S_F(X,T)}{d_Xd_T},&
 a_T(X)&=d_T^2d(X,T)-A_T .
\end{align*}
We omit $F$ on $S_F$ when possible. Use upper numbering
$\fil u$, and write $\fil{u+}$ for the closure of the union of the
groups at indices greater than $u$. Let $s(X,T)$ be the last index
at which the two restrictions have no common constituent, with
value zero on a single wild class. Put
\[
 J_T(u)=\int_0^u\dim\End_{\fil v}(T)\,dv,\qquad F_T(u)=J_T(u)/d_T.
\]
The last positive break of $\End T$ is denoted by $v_T$, with $v_T=0$
for a line. In particular $v_T$ is a break of the projective action.

\begin{lemma}[Order and last disagreement]\label{dist}
One has $a_T(X)=J_T(s(X,T))$. The function $d$ satisfies the strong
triangle inequality, with equality against the larger of two unequal
values.
\end{lemma}
\begin{proof}
At a positive index the restrictions are either disjoint or equal
after division by the dimensions. Indeed the irreducible constituents
form a single conjugacy orbit with equal multiplicities. In the
second case the dimension of the intertwining space divided by $mD$
is $\dim\End_{\fil v}(T)/D^2$. Integrating the codimension gives the
formula. For three entries use the same comparison of restrictions.
At the largest disagreement two normalized distances coincide, and
restriction of the remaining two can only increase their normalized
intertwining dimension. This proves the inequality, including its
assertion about equality.
\end{proof}

\subsection{Primitive tests}
\begin{definition}
A \emph{primitive test} of $X$ is a totally wild $T$ with
$D\mid m/7$ and $7\nmid S(X,T)$. Write $B_X$ for the least order
$a_X(T)$ on the smaller tests and take $B_X=\infty$ in degree one.
\end{definition}

\begin{proposition}[The minimum order]\label{primitive}
Every totally wild representation of degree greater than one has
a primitive test. Every such test attains the least order among
the tests of smaller degree.
\end{proposition}
\begin{proof}
Use the arithmetic argument of \cite[\S\S8--9, Theorem 9.6]{II}.
We specify the numerical restriction in its last alternative. In the
notation of the failed inequality there the multiplicity condition
gives $x\leq2a/9$ with $a\geq7$. Thus
$2(1+x)\leq 2+4a/9<a$. This is the strict inequality needed in
that alternative. The remaining steps are the restriction and adjoint
identities, independent of any split assignment.

Let $T$ be any primitive test, put $q=m/D$ and $g=a_T(X)$, and
write $s=s(X,T)$. We obtain the following more precise identities.
\begin{equation}\label{primitiveeq}
 B_X=qg,\qquad A_X=q^2A_T+(q-1)B_X,\qquad 0<g<B_T .
\end{equation}
The denominator of $g$ is $q$ on every tame extension, in the integral
units of that extension.

Put $u=d(X,T)$. If a smaller $Z$ has $d(X,Z)<u$, then
$S(T,Z)=d_Z S(X,T)/m$ by Lemma~\ref{dist}, contradicting
integrality. Hence $T$ attains the minimum. The adjoint identity
of \cite[(8.2)]{II} gives the first two formulas. A still smaller
test of $T$ cannot have distance less than $u$ by the same argument
with the roles reversed. Equality is excluded by the denominator
$mD$ of $u$. This gives the strict upper bound on $g$. Finally
$qg=S(X,T)-qA_T$ is prime to seven. Tame restriction multiplies
Swan conductors by an integer prime to seven.
\end{proof}

\subsection{Scalar disagreement}

Let $T$ be a primitive test of $X$ and $s=s(X,T)$. We say
that the disagreement is \emph{scalar} if the common action on
$\fil{s+}$ is scalar.

\begin{lemma}[The last ramification group]\label{lastgrade}
At a scalar disagreement the tensor $X\otimes T^\vee$ is totally
wild with a single break. The two entries act by distinct scalar
characters at that break.
\end{lemma}
\begin{proof}
The tensor $X\otimes T^\vee$ has the single break $s$ and $mDs=S(X,T)$.
It remains irreducible on wild inertia. Indeed on a tame preparation
one may extend a wild constituent, and Swan integrality forces its
dimension to be a multiple of $mD$. At $s$ the last grade centralizes
wild inertia on the tensor. By Schur's lemma the action there is scalar. Consequently $X$ and $T$ act by distinct
invariant scalars $\alpha,\beta$ there.
For a totally wild $Z$ of degree less than $m$, agreement above $s$
forces its scalar at $s$ to be $\beta$. Otherwise comparison with $T$
would give a single break $s$ and a nonintegral Swan conductor.
Presence of the character $\beta$ suffices by normality. Comparing
$Z$ with $X$ gives $D\mid d_Z$.
If there is no agreement above $s$, both tensors with $Z^\vee$ have all their breaks
strictly above $s$.
\end{proof}

\begin{lemma}[Successive primitive tests]\label{succprim}
Starting with a scalar disagreement, successive primitive tests
have strictly increasing disagreements. Twisting by the inverse of
the final character simultaneously minimizes the slopes of all
nonlinear members, even after tame extension.
\end{lemma}
\begin{proof}
Put $g=a_T(X)$. If $D>1$ and $W$ is a primitive test of $T$,
the disagreement $x$ of
$T,W$ is strictly greater than $s$. Indeed, if $W$ agreed with
$T$ above $s$, the proof of Lemma~\ref{lastgrade} would give
$D\mid\dim W$. Since $x>s$, the common action above $x$ is
scalar. Repeat the argument down to a character. In particular, writing $B=B_T$,
\begin{equation}\label{scalarlevels}
             g=D^2s-A_T,\qquad B=D^2x-A_T,\qquad B-g=D^2(x-s).
\end{equation}
After division by the last character, the first nonlinear member,
in increasing order of degrees, has slope of denominator its degree.
Every subsequent member has the same slope. This proves that the
slope is minimal under twists, also after tame extension.
Indeed the Swan conductor of the first nonlinear member is
prime to seven. A line has integral break and hence cannot
cancel this slope. Multiplication by a tame ramification index
does not remove its denominator.
\end{proof}

\subsection{Local results used in the construction}

\begin{lemma}[Split calculations]
The separated pair calculation and projection below the open
half are valid at seven before choosing any correspondence.
\end{lemma}
\begin{proof}
The split presentation is that of \cite[\S\S4--6]{II}. It consists
of the successive simple coefficients, the prescribed characters on
the groups of principal units, and the actual extensions. For separated
presentations the calculation includes the two opposed evaluations
of the monics, the additive trace and the homogeneous sign. In the
trace calculation the two rectangular spaces in the mixed flag are
in duality. For the action on the diagonal summands one uses the
finite Weil action with $2$ invertible. These formulas hold over every
finite extension of the residue field, including one of degree seven.
Projection at a common coefficient on the open interval below half
its last proper depth uses \cite[\S36]{II} with the additive character
specified there. None of these split calculations depends on choosing
a mate on the Weil side.
\end{proof}

\begin{lemma}[Recognition by smaller tests]
The determinant and the factors against the smaller totally wild
tests over all finite tame extensions determine the Weil
representation.
\end{lemma}
\begin{proof}
For the line assignment and arithmetic recognition use
\cite[\S\S10--17]{II}. More precisely, after the determinant has
been given, the factors on every tame extension against all totally
wild tests of degree dividing $m/7$ distinguish the actual Weil
representations. For the bounded version choose the bound on the
two slopes before applying recognition. The displacement and residue
calculation uses the two orientations of the unit test. Its denominators
in the quadratic comparison are units at seven. In the line assignment
an injection on endo-classes can be checked on a residue extension of
degree divisible by seven. No equality of central values is descended
by taking a seventh root. For distinct slopes we use \cite[\S21]{II}.
In its last estimate $6i/7>1+i/7$ for $i\geq7$.
\end{proof}

\subsection{Equal characteristic}
\begin{proposition}[Equal characteristic]\label{equalchar}
The assertion of Theorem~\ref{main} holds when $\operatorname{char}F=7$.
\end{proposition}
\begin{proof}
Apply the construction of \cite[\S\S22--28]{II} using the
preceding inputs. The integral slope is removed by a line and the
fractional slope is treated by local Fourier transformation. The
inverse images under the latter operation are taken on the tame
components of the transformed field. For a pair of equal fractional
slope one uses the calculation on the tensor product algebra before
passing to its residue fields. In particular a component of residue
degree divisible by seven contributes its whole trace and norm.
The rank and Swan identities are those of \cite[\S3]{II}. The
determinant is the local determinant of \cite[\S12]{fourier}.
The restrictions on the characteristic in the initial count, in
the line assignment and in the separated comparison have been
verified above. The equal characteristic induction itself uses only
these restrictions. For the changes of parameter and the determinant
see also \supp{1}{\S\S1--3} and \supp{2}{\S6}.

We recall the passage from a finite diagram to a family. First
normalize by unramified twists to finite image. For a finite diagram
of tests take a common multiple of the tame ramification indices.
Use the fixed-parameter assertion of \cite[\S28]{II} on this diagram.
For each representative of a wild class there are finitely many
possibilities at the specified level and center. This follows from
\eqref{counts} and the kernel of the $d$-th power on tame characters.
The equations of a finite diagram, including injectivity, are closed
conditions in the product of these finite sets. The common refinement
gives the finite intersection property. Compactness gives a simultaneous
choice. The count and the twisting argument of
Proposition~\ref{invert} below give bijectivity and uniqueness
rank by rank. That argument needs only the smaller tests, so this use
is independent of mixed characteristic.
\end{proof}

\subsection{Preparations and return}\label{preparations}
For a finite collection of Weil representations normalize by
unramified twists. The inverse image of a Sylow seven-subgroup in
a common finite quotient gives a tame extension of degree prime to
seven. Wild inertia is contained in this inverse image. We refer to
such a choice, followed where necessary by finer tame extensions, as
a preparation. Unless otherwise specified, inequalities use
the original units. To take an integral order or a residue class we
first restore the ramification index of the testing field.

\begin{lemma}[Return from a preparation]
For distinct wild classes with matching centers it suffices to
compare the factors, including their tame variations, after a
preparation of degree prime to seven.
\end{lemma}
\begin{proof}
Let $K/F$ be a prescribed tame testing field and $L/F$ a preparation of degree
prime to seven. The sum of the degrees over $K$ of the field factors
of $K\otimes_F L$ is $[L:F]$. Choose a factor $M$ of degree prime to
seven over $K$. Tame twists determine the arguments of tame variation
modulo the principal units. The map
$K^\times/U_K^1\to M^\times/U_M^1$ is injective, by valuation and
reduction. With the arguments identified and the centers matched,
the quotient of the two central values on distinct wild classes is
seven-primary by \cite[\S12]{II}. The induction constants and the
permutation factors cancel in the two base change formulas. The
quotient is killed by $[M:K]$, and is therefore one. This is the
return of \cite[\S\S12,18,20]{II}. For an orbit of constituents of
unramified degree divisible by seven use the full factor over the
orbit field with the norm of the argument, trace of the phase and
Frobenius action on the extension.
\end{proof}

\section{Construction by the smaller tests}\label{st:sec}

Throughout this section $m=7^a>1$. We assume the correspondence in
degrees dividing $m/7$, over every ground field in question, with its
inverse and all its compatibilities. In particular we can compare two
entries of degree $m/7$ over a new field. Write $\widehat Y$ for the
image of a lower entry. For $X\in\mathcal G_m^{\mathrm{tw}}(F)$ let
$\mathcal R_F(X)$ be the set of $\pi\in\mathcal A_m^{\mathrm{tw}}(F)$
of central character $\det X$ for which
\begin{equation}\label{st:test}
 \varepsilon_K(z,l_{K/F}\pi\times\widehat Y^{\,\vee},\psi_K)
 =\varepsilon_K(z,X|_{W_K}\otimes Y^\vee,\psi_K)
\end{equation}
for every finite tame $K/F$ and every totally wild $Y$ over $K$ of
degree dividing $m/7$. The center permits one choice of nontrivial
$\psi_K$ on each field. We call a member of this set a strict partner.

\begin{proposition}[Existence of a strict partner]\label{st:exist}
Under the lower degree hypothesis, $\mathcal R_F(X)$ is nonempty.
\end{proposition}

\subsection{The primitive test}
Choose $T$ of degree $D\mid m/7$ with $7\nmid S_F(X,T)$. Put
$q=m/D$, $g=a_T(X)$ and $s=s(X,T)$, the last disagreement.

\begin{lemma}[The primitive cut]
No smaller test lies strictly closer to $X$ than $T$.
For every smaller $Y$ one has $a_T(Y)\ne g$.
\end{lemma}
\begin{proof}
The denominator of $g$ in lowest terms is $q$, also after tame
extension in the new integral units. If a smaller $Y$ were strictly
closer to $X$ than $T$ in normalized pair Swan, the ultrametric
inequality would give
\[
 S_F(Y,T)=\frac{\dim Y}{m}S_F(X,T).
\]
The right side is nonintegral. The same equality rules out
$a_T(Y)=g$. The identities for the two adjoint conductors are
\eqref{primitiveeq}, as in \cite[Lemma~29.1]{II}.
The split cut in the lower degrees is the same, by the lower pair
comparisons and \cite[Corollary~6.9]{II}.
\end{proof}

\begin{lemma}[A primitive character]
If $D=1$, then $X$ has a strict partner.
\end{lemma}
\begin{proof}
Divide by $T$. The new slope has denominator $m$.
The character comparison of \cite[\S16]{II} supplies the partner for
the character tests, and no smaller test on any tame extension has
this slope. Thus \cite[Theorem~21.1]{II} gives \eqref{st:test} after
restoring the twist. This covers $m=7$.
\end{proof}

Henceforth $D>1$. An order on a tame extension is stated in
the original units, except in congruences, which use integral
grades on that field. In \cite[\S\S34--35]{II} we refine the tame extension as necessary
to choose orders in open intervals.

\begin{lemma}[The cyclic inducing step]
A nonzero stable elementary abelian group of wild self twists
gives a cyclic induction of degree seven after a tame preparation
of degree prime to seven.
\end{lemma}
\begin{proof}
After unramified normalization take the inverse image
of a Sylow seven-subgroup in a finite joint image. The subgroup contains
the image of wild inertia. A stable nonzero elementary abelian group
of wild self twists has a nonzero fixed vector there. The corresponding
intertwiner spans an invariant line, by wild irreducibility. Its seventh
power is scalar, so conjugation on the line gives an actual Weil
character of order seven. The eigenspaces on a representation are
permuted transitively by wild inertia. Its kernel in the Weil group
is the Weil group of a totally ramified cyclic extension of degree
seven. We use the actual eigenspaces with their Weil actions.
\end{proof}

\begin{lemma}[Specialization of a product]
A relation of bounded-degree digits valid off the origin
persists at the origin after sufficiently large residue enlargement.
Repeated factors then carry the product of their characters.
\end{lemma}
\begin{proof}
In specializing a relation between products of factors,
first divide by the relation at a fixed nonzero parameter. Apply the
bounded degree calculation of \cite[Lemmas~35.2--35.3]{II} in independent
residue variables. Indeed the reduced polynomial on $\F_7^b$ of a
nonzero function supported at zero is a nonzero multiple of
$\prod_{i=1}^b(1-X_i^6)$, of degree $6b$. This proves the required
specialization after residue enlargement for digits of bounded degree.
Only then may one restrict to a diagonal. In particular repeated
factors retain the product of the specified characters on the diagonal.
For the use of these calculations at seven see
\supp{3}{\S2} and \supp{2}{\S\S7--9}.
\end{proof}

\subsection{A nonscalar common restriction}
Suppose the common normalized action strictly above $s$ is nonscalar.

\begin{lemma}[Matching eigenspaces]
One may induce $X$ and $T$ over the same cyclic field.
A smaller test of order below the conjugate separation has a
unique matching block there, of unchanged order.
\end{lemma}
\begin{proof}
At the last nonscalar grade choose a common fixed projective element
as in \cite[\S42.1]{II}. Its commutators give the same scalars on
$X,T$, so the inducing character can be taken the same on both.
Choose matching eigenspaces $P,U$ over the cyclic extension $K$.
Write
\[
 X=\Ind_{W_K}^{W_F}P,\qquad T=\Ind_{W_K}^{W_F}U,\qquad
 r=D/7,\qquad C_0=a_U(U^\sigma)\quad(\sigma\ne1).
\]
Different eigenspaces separate at the last nonscalar grade. In the
matching pair, an intertwiner at the transported disagreement would
give one at $s$ by extension by zero or summation over the conjugates.
Consequently $C_0$ is independent of $\sigma\ne1$ and Mackey's formula,
with $k$ the cyclic break, gives
\[
 A_T=7A_U+6C_0+42r^2 k,\qquad
 a_U(P)=g<C_0,\qquad qg=S_K(P,U)-qA_U.
\]
For a restriction with seven blocks $Y_i$ one has
$a_T(Y)=\sum_i a_U(Y_i)-6C_0$. If one summand is below $C_0$ all
others equal $C_0$. The distinguished block is therefore fixed in any
unramified orbit. In a pure restriction the order is at least $C_0$.
These facts also give pure induction at unchanged order for a lower
block of order below $C_0$.
\end{proof}

\begin{lemma}[The nonscalar construction]
If the common restriction above $s$ is nonscalar, then $X$
has a strict partner.
\end{lemma}
\begin{proof}
Use the matching blocks in \cite[\S\S42.2--42.4,
Proposition~42.2]{II}. Take $q$ distinct orders close to $g$, with sum
$qg$. In the polygon construction the generic lower factors have
degree $r$, their inductions degree $D$, and the specialization on
the lower side has degree $m/7$. All generic comparisons and the
lower comparison at the origin are thus known. For the second list
take a single variation of order $g-\eta$ at $U$ with monic $P_*$
and use $P_*^q+P_z-P_0$ in the notation of \cite[\S42.4]{II}.
The same monic is recovered with a fresh spread smaller than $\eta$.
If $r_0$ is the remaining primary discrepancy, this gives
$r_0^{q e_*}=1$ with $e_*$ the prime-to-seven preparation degree.
Hence $r_0^q=1$ and \cite[Corollary~35.6]{II} gives the remaining
scalar. This supplies the interior comparisons and the nearby exterior
columns. For $l=a_T(Y)>g$ choose two successive open intervals
\[
 g<I<J<\min(l,C_0,B_T,B_U).
\]
The matched induction in the calculation following
\cite[Proposition~34.4]{II} has multiplicity $q$. Its signed total
degree is zero, and all other conjugate terms are separated. This
gives the exterior comparison, including the primary factor. No
second specialization with an unknown entry of degree $m$ is used.
\end{proof}

\subsection{A scalar common restriction}

\begin{lemma}[Successive scalar disagreements]
Suppose the common action strictly above $s$ is scalar.
Every smaller test agreeing there has degree divisible by $D$.
A primitive test of $T$ separates from it strictly above $s$.
\end{lemma}
\begin{proof}
The tensor
$X\otimes T^\vee$ has only the break $s$ and $mDs$ is prime to seven.
The denominator gives wild irreducibility. The last grade is central
on wild inertia in this quotient, hence acts by distinct scalars on
$X,T$. A smaller test retaining the common scalar above $s$ must have
the scalar of $T$ at $s$, since otherwise its pair Swan with $T$
would be $(\dim Y)Ds$. Then its dimension is divisible by $D$ by
comparison with $X$. Thus if $W$ is primitive for $T$, of degree
$e$, then $x=s(T,W)>s$ and one can repeat the argument back to a
line. Put $B=B_T$, $Q=D/e$. In particular
\[
 g=D^2s-A_T,\qquad B-g=D^2(x-s).
\]
\end{proof}

Keep the scalar hypothesis. Write $W$ for a primitive test of
$T$, $e=\dim W$, $x=s(T,W)$, $B=B_T$ and $Q=D/e$.
Fix a cyclic inducing step $K/F$ of break $k$ and character $\epsilon$ and
write
\[
 IP=\Ind_{W_K}^{W_F}(\mu P),\qquad RY=Y|_{W_K}/\mu,\qquad
 X=IC,\quad V=RT .
\]
The translating line $\mu$ is included in all inductions. Write
\[
 c=a_T(T\epsilon),\qquad r=a_W(W\epsilon),\qquad
 \rho(u)=\max(u,7u-6c),\qquad v_u=7u-6c.
\]

\begin{lemma}[The cut after restriction]
The cyclic step preserves total wildness of $C,V$.
The order of $C$ at $V$ is $v_g$, strictly below $B_V$.
\end{lemma}
\begin{proof}
In particular $r=k$ for a line. We claim that
\begin{equation}\label{st:step}
 \ell=B-\max(0,Qr-c),\quad A=B_V=7\ell-6c,\quad
 a_V(C)=v_g,\quad 0<c<g<\ell\le B,\quad 7\nmid c .
\end{equation}
Indeed $k<s$ by scalarity. The transported tensor has sole break
$s'=7s-6k$ with $(m/7)Ds'$ prime to seven, so $C,V$ are totally
wild. For a primitive $Z$ of $V$ its disagreement $y$ satisfies
$s'<y\le7x-6k$ by the same denominator argument and restriction
of $W$. The comparison of $T$ with $IZ$ has break $(y+6k)/7$.
The two possibilities for $\dim Z$ are $D/7$ if $Qr>c$ and $e/7$
if $Qr<c$, the latter corresponding to equality at $x$. This is
the adjoint calculation of \cite[Proposition~31.1]{II}. In particular
one must allow the second value of $\dim Z$. For $a_T(Y)<\ell$ the
orders at $V$ of the constituents of $RY$ are bounded by
$\rho(a_T(Y))$, with equality above $c$, by \cite[(7.3)]{II}.
\end{proof}

\begin{lemma}[Scalar construction in relative degree greater than seven]
If $q>7$, then $X$ has a strict partner.
\end{lemma}
\begin{proof}
Put $n=q/7$. Take $n$ lower orders near
$v_g$ of sum $nv_g$ avoiding $0,c$ modulo seven. Write these
orders as $v_1,\ldots,v_n$ in integral grid units. For the second
list impose in addition
\[
                  v_1\not\equiv nv_g,\ nv_g+c\pmod 7 .
\]
Indeed the modified first order is $v_1-n\eta$ with
$n\eta=nv_g-nv_*$ and $v_*$ integral. Since $7\mid n$, these
two exclusions give exactly the required avoidance for that order.
At least three first residues remain, and $n\ge7$ leaves two
other places for the sum. After the first
$n-2$ residues are fixed there are at most four forbidden classes
for the penultimate one. On a fine grid adjust by multiples of seven
to obtain the sum, then by opposite multiples to separate the orders.
The half-order inequalities are
\[
 \rho(g/2)<v_g/2<7g/2 .
\]
The generic lower entries induce purely in degree $7D\le m/7$ by
\cite[(43.2)]{II}. Hence the two lists and the cross comparison of
\cite[\S\S43.2--43.5]{II} use only lower degrees. In the last
specialization the discrepancy is raised to $7nh^*$ with $7\nmid h^*$.
This kills its $q$-th power, as required in
\cite[Corollary~35.6]{II}. The exterior slots $2c,3c$ are distinct
and avoid the two excluded residues. Their signed multiplicity is
$n$. This proves the assertion in this case, including $e=1$.
\end{proof}

\subsection{Continuation in relative degree seven}

Suppose henceforth $q=7$. Then $C,V$ both have degree $D$. Call an order $u\in[g,\ell)$
\emph{available} if every degree-$D$ single change $P$ at $V$ of
order $v_u$, with $7\nmid7u$ in the integral grades, has $IP$
compared with all smaller tests. This includes all allowed scalar
variations and all further tame testing fields.

\begin{lemma}[Induction at an available order]
At an available order the induced entries are totally wild,
are primitive against $T$ and have unique strict partners
compatible with further tame lifting.
\end{lemma}
\begin{proof}
The scalar of $V$ at and above $s'$ and the denominator show that $IP$ is pure and
its comparison with $T$ is primitive. An available partner is unique
by \cite[Theorem~20.1]{II}, since the lower inverse supplies all
the split tests. The same argument gives compatibility on this
interval with the further tame changes.
\end{proof}

\begin{lemma}[Continuation across a left endpoint]
Let the available orders contain an interval. If the strict
detector inequalities below hold at its left endpoint, availability
extends across that endpoint.
\end{lemma}
\begin{proof}
At the endpoint and at nearby orders $u$, with
$v=v_u$ set
\[
 \Delta=A-v,\qquad \mathcal L_u(t)=\max\{t,7t-42(u-c)\}.
\]
The variation argument of \cite[\S\S44.1--44.7]{II} uses
\begin{equation}\label{st:det}
 \begin{gathered}
 u/2<\beta_1<\beta<\min(2u/3,B/2),\\
 v/2<t_0<\min(2v/3,A/2),\qquad \rho(\beta)+t_0<v .
 \end{gathered}
\end{equation}
A sufficient additional condition is either
$t_0-\mathcal L_u(t_0)/7>v/2$ or $t_0-c>v/2$. When the preceding
degree of $V$ is $D/7$, let $B_*$ be the preceding cut in $D$-units.
One can instead take $t_0$ just above $v/2$ and use
\begin{equation}\label{st:two}
 b_2>v/2+c,\quad \rho(\beta)<I_0<v-b_2,\quad
 3I_0>A,\quad 2I_0+B_*>2A .
\end{equation}
These are the alternatives of \cite[Proposition~44.1]{II}. In the
last calculation the prescribed actions are compared on the preceding
reference through $I_0$, so no variation on a fixed field at or beyond
$A/2$ is needed.

At a left boundary of an available interval first fix strict margins
in these inequalities. Choose the detectors on the available side,
at $u$ sufficiently near the boundary, then take a target $g'$ just
to its left. The recovery in \cite[\S\S44.5--44.7]{II} gives the
comparisons up to $g'+\sigma$, where $\sigma>u-g'$. For an opponent
of order $L$ still to be compared choose intervals
\begin{equation}\label{st:ordering}
 u<I<J<g'+\sigma\le L
\end{equation}
inside the available interval. In the first calculation following
\cite[Proposition~34.4]{II} the lower probes in $I$ induce in
degree $m$. Their comparisons against the columns in $J$ and the
given smaller opponent are known by availability. The comparisons
of the new source against the columns in $J$ were just recovered.
The signed multiplicity is one. This completes the comparisons for the new source without
assuming its availability.
\end{proof}

Write $v_X,v_T$ for the last projective breaks and put
$b_0=7D^2(s-\max(v_X,v_T))$.

\begin{lemma}[A step with separated orders]
On a step with $Qr>5c$, the orders $u$ with $v_u>10c$
are available.
\end{lemma}
\begin{proof}
Write $v=v_u$.
Put $d=B-Qr$, $a=d+c/7$ and $b=d+Qr/7$. Write $B_*$ for the preceding cut in $D$-units.
Here $A=7a$ and $B_*-A\ge Qr-c>4c$. Since $7d+c>10c$, one has $a<4d/3$.
For the starting interval of \cite[Lemma~44.2]{II} take
\[
 a/2<t_0<\min(2d/3,b/2).
\]
The high shell $j\uparrow B$ with $7\nmid j-d$ restricts at
$(j+6d)/7\uparrow b>2t_0$. At the other detector take both
$\beta$'s close above $\ell/2$, using $\ell<B$ and
$\rho(\ell/2)<A/2$. The deformations over $Z$ have components of
degree $D/7$ inducing in degree $D$. Their comparisons and the
product of the twists of $T$ are known. When $Z$ is a line the
functional on the preceding field is the identity. The opposite
changes at distance $d$ have identical quadratic corrections since
$3(d-t)>d$ for $t<t_0$. The odd quotient therefore gives the square
of the evaluation on the fixed shift, including for $t\ge d/2$
as in \cite[\S46.2]{II}. This starts the interval without
\eqref{st:ordering} and without $2\ell<B$.

For continuation on this step, $\rho(u/2)<v/2-c$. If $\Delta>2c$,
take $t_0$ just above $v/2+c$. Otherwise take $I_0$ just below
$v/2-c$, $b_2$ just above $v/2+c$ and $t_0$ just above $v/2$.
Then \eqref{st:two} holds since $3(v/2-c)>v+2c\ge A$ and
$B_*-A>\Delta+2c$. This proves the separated case by taking the
infimum of left endpoints of available intervals ending at $\ell$.
\end{proof}

\begin{lemma}[An independent inducing step]
Let $b_1\le b_0$ be a positive lower bound for the first tensor
mark. Near $\ell$ the orders are available by a change of step,
independently of continuation on the given step.
\end{lemma}
\begin{proof}
Put $v=v_u$, $\Delta=A-v$ and $\rho_0=D/\dim Z\ge7$.
An independent comparison is available when
\begin{equation}\label{st:indep}
 \frac{\Delta}{\rho_0-1}<b_1,\qquad
 7u>\frac{16\Delta}{\rho_0-1}.
\end{equation}
Indeed the first mark $\lambda$ of the new lower tensor satisfies
$(\rho_0-1)\lambda\le\Delta$ by \cite[(44.22)]{II}. This uses the
agreement of the two reflected functions through $\lambda$,
where both commutants are scalar. If the common reflected point
were below the maximal projective break, reflection just below
$\lambda$ and cancellation of the conjugation character on $Z$
would give scalar action at that break. On displacing by a sufficiently
small loss $a_0>0$ avoid the finitely many jumps and old distances
on $W$. The new step then satisfies
\[
 Qr_1\ge7(\lambda-a_0)>5\lambda,\qquad 7u-6\lambda>10\lambda .
\]
For a line the distance is already $\lambda$. Apply the separated
case and return from displacement by \cite[\S44.9]{II}, or
\cite[\S\S46.2--46.4]{II} on the line branch. This proves
\eqref{st:indep} independently of the interval on the fixed step.
\end{proof}

\begin{lemma}[The upper range]\label{st:high}
The scalar construction gives a strict partner if $g>6b_0/5$.
\end{lemma}
\begin{proof}
Use the preceding $b_1$ and put $v=v_u$, $\Delta=A-v$.
Suppose $c<4b_1/3$, $u>6c/5$. For $v>10c$ use the first detector
if $\Delta>2c$, and \eqref{st:indep} otherwise. For
$12c/5<v\le10c$, $\Delta\le v/6$ implies \eqref{st:indep}
since $10c/36<b_1$ and $16<36$. In the complementary range
\[
 \rho(u/2)=\max\{(v+6c)/14,(v-6c)/2\}<5v/12,\qquad
 7v/12<\min(2v/3,A/2,v-c).
\]
Thus $t_0$ just above $7v/12$ and both $\beta$'s just above $u/2$
give \eqref{st:det}, $\mathcal L_u(t_0)=t_0$ and $6t_0/7>v/2$.
Condition \eqref{st:indep} starts the interval near $\ell$.
At its infimum the same open inequalities either give independent
comparisons on a neighborhood or allow \eqref{st:ordering}. This
includes the target itself. Finally the choice and displacement of
the initial step in \cite[\S44.9 and \S\S46.3--46.4]{II} give
$c=b_0$ or $c$ arbitrarily close to $b_0$ with the first mark
bounded below by $b_0$. The return uses the strict comparisons at
nonzero displacements and a finite list of smaller tests at zero.
Their orders differ from the original one by the denominator
argument.
\end{proof}

\subsection{The longer interval at small order}

We are left with $g\le6b_0/5$. Suppose first $e>1$.
For inequalities use $c=1$ in the limit of the displaced steps.

\begin{lemma}[Two interior orders]
If $\ell>8/3$ and $B>15/2$, there are available orders
above $6/5$ for which both lower and upper variations detect the
required changes of labels.
\end{lemma}
\begin{proof}
Write $v_*=\max(v_X,v_T)$ and $J_T(u)=\int_0^u
\dim\End_{G_F^t}(T)\,dt$. By \cite[(44.23)--(44.26)]{II},
\begin{equation}\label{st:low}
 \gamma=J_T(v_*)=g-b_0/7\le37/35,\qquad
 B\ge Q+1,\qquad v_g\le12/5
\end{equation}
in these limiting units. We use only strict consequences on the
actual fields. The hypotheses are
\[
 \ell>8/3,\qquad B>15/2.
\]
These include the second path of \eqref{st:step}. Take the following
centers of open intervals, with exact terminating decimals,
\[
 \begin{gathered}
 h=1.201,\quad h'=7h-6=2.407,\quad
 u=1.461,\quad v=7u-6=4.227,\\
 t_0=2.812,\qquad \beta_1=.8,\qquad \beta=.9 .
 \end{gathered}
\]
Then $u+h<8/3$, $h<6u/7$, $2u<B$, $2v<A$, and
\[
 \max(v/2,7h'/6)<t_0<\min(2v/3,v-1,A/2),\qquad
 \rho(\beta)+t_0=3.712<v .
\]
In particular $6t_0/7-h'=23/7000$ and $2v/3-t_0=3/500$.
Thus \eqref{st:det} holds with $\mathcal L_u(t_0)=t_0$.
The needed orders near $u$, just below $\ell$, and between $6/5$
and $h$ are available by Lemma~\ref{st:high} and its proof.
\end{proof}

Use the orders $h,h',u,v,t_0$ just chosen throughout this
subsection. Let $M,J$ be the split coefficient fields at $T,V$ respectively.
Write $T[y],V[y']$ for the actual entries obtained from line labels
by projection and the lower inverse. Define $R_0$ by
$RT[y]=V[R_0(y)]$ for orders $j$ up to a little above $u$.

\begin{lemma}[Restriction of low characters]
For $\Sw x<h$, the change from $y$ to $yx$ multiplies the
restricted label by $R_0(x)$. The kernel on these $x$ has order
seven.
\end{lemma}
\begin{proof}
The fixed-family calculation of \cite[\S45.1]{II} gives
\begin{equation}\label{st:mult}
 R_0(yx)=R_0(y)R_0(x)\qquad(\Sw x<h).
\end{equation}
Indeed choose available $u_+$ near $\ell$, $v_+=7u_+-6c$.
Then $u_+-j>h$, $v_+-\rho(j)>h'$, $u_+>2h$ and $v_+>2h'$.
Upon dividing the variations at two such columns all terms involving
the change of the reference at $j$ disappear through the precision
of $x$ and of its lower image. The ratios test all units, and two
consecutive permitted orders give a prime. This proves
\eqref{st:mult} by comparison with $y=1$. The kernel on this subgroup
is generated by a character $\delta$ of order seven and Swan $c$,
by cyclic restriction.
\end{proof}

Let $\delta$ generate this kernel and let $L/M$ be its field.
Choose a lower column $P=G+\Pi$ at $v$, where $G$ is the monic at
$V$. Write $L_P/M$ for the degree-seven field of the projection
of its induction at $T$, and $q_P$ for the image of the last
variable. At the lower end this variable is $-\Pi$ on $J$.

\begin{lemma}[Comparison of shifts]
The shifts of $L_P$ and $J$ correspond multiplicatively and
additively through a precision strictly above $h'$.
\end{lemma}
\begin{proof}
The ideal calculation \cite[(44.4)--(44.5), \S45.2]{II} gives an
isomorphism of multiplicative shifts
$r_P:L_P\longrightarrow J$ through a precision strictly above $h'$,
compatible with absolute addition. In fact one can take the initial
precision just below $t_0$ and lose $t_0/7$ and arbitrarily small
ground grades. On the ideal the map has the form
$z\mapsto\Phi(1+z)-1$. Multiplicativity follows by expanding
$(1+z)(1+w)$. Multiplying an integral argument by a small positive
ground scalar, applying this map and dividing by the scalar extends
it to the integer ring. Two scalar losses suffice to check the
product. The prime and its successive digits then give the comparison
of shifts. The changes of coefficient fields cost no precision here
since $7(B-u),A-v>h'$.
\end{proof}

\begin{lemma}[Detection of the norm]
The comparison $r_P$ of shifts identifies the restricted
character with the norm pullback on every principal argument
arising from a nearby column.
\end{lemma}
\begin{proof}
For a column at a nearby order $j\ne u$ write $L_0,L'_0$ for
the two last-column changes. The comparison of the variations gives
$r_P(1+L_0/q_P)=1-L'_0/\Pi$ as in \cite[(45.6)]{II}, using a
second, slightly higher detector for the intervening exterior shell.
Put
\[
 L_6(z)=\sum_{\nu=1}^6(-1)^{\nu-1}z^\nu/\nu .
\]
At a primitive coefficient of order $s_0$ use the prescription
$\Lambda(\Tr(C_1L_6(z)))$ on $1+z$ of grade $>s_0/7$ in ground
units, with $\Lambda$ of conductor one. This is \cite[(45.4)]{II}.
All denominators are units and the terms omitted cost at least seven
increments. Compare at $yx^i$ for $i=0,\ldots,6$ and divide by
the corresponding comparison at $y=1$. In the determinant expansion
with increment $Z_1$ the two lower bounds on its grade are
$\max(u,j)-h$ and $\max(v,\rho(j))-h'$ on the respective fields.
Seven times each bound exceeds the corresponding larger order.
Use integral weights with moments zero in degrees $0,2,\ldots,6$
and first moment prime to seven, possible by the Vandermonde
determinant. The first terms of the scalar and additive variations
cancel. The remaining first moment is evaluation of the varying
character on the determinant ratio. Tame and unramified variations
give the identity directly, so the first moment suffices on the
remaining primary quotient. We obtain
\begin{equation}\label{st:norm}
 (R_0(x)\circ r_P)(1+L_0/q_P)
   =(x\circ N_{L_P/M})(1+L_0/q_P)\qquad(\Sw x<h).
\end{equation}
\end{proof}

\begin{lemma}[Identification of the cyclic field]
For every such column $P$ one has $L_P=L$.
\end{lemma}
\begin{proof}
On the intermediate tame grid choose $7u\equiv1\bmod 7$, so that
at $7(u-j)=1$ the element $\varpi=L_0/q_P$ is a prime of $L_P$.
Take the residue enlargement already on this grid. The later losses
can be chosen smaller than these fixed gaps. Equation \eqref{st:norm}
holds on $1+a\varpi$ for every $a\in\mathcal O_M^\times$.
For a grade $i\ge1$ choose $1\le n\le7$, $i\equiv n\bmod 7$,
and $a_1,\ldots,a_n$ in $M$ of $L_P$-valuations
$0,\ldots,0,i-n$. Choose a unit $a$ such that all the subset sums
added to $a$ are units. There are at most $2^7$ forbidden residues.
The alternating product
\[
 \prod_{S\subset\{1,\ldots,n\}}
 \left(1+\left(a+\sum_{\nu\in S}a_\nu\right)\varpi\right)^{(-1)^{n-|S|}}
 \equiv 1+(-1)^{n-1}(n-1)!\,\varpi^n\prod_{\nu=1}^n a_\nu
       \pmod{\mathfrak p_{L_P}^{i+1}}
\]
has arbitrary nonzero initial in grade $i$. Indeed every surviving
monomial uses each parameter, and the multilinear coefficient is
obtained by taking the $n$ successive differences. This includes
$n=7$, since $6!$ is a unit. Thus one can test to the larger of the
two actual conductors before knowing the different of $L_P/M$.
Ground values and the exterior shell of valuation prime to $7D$
complete the test. Taking $x=\delta$ shows that $\delta$ kills the
norm group, so $L_P=L$ by reciprocity and degree.
\end{proof}

\begin{lemma}[The strict partner on the longer interval]
In the range $\ell>8/3$, $B>15/2$ the entry $X$ has a
strict partner.
\end{lemma}
\begin{proof}
The orbit comparison in \cite[\S45.3]{II} uses only
characters on $J$ of orders
\[
 12/5<n<h',\qquad 7\nmid n-c
\]
in the limiting notation, with the congruence on the actual grid.
There are two consecutive such orders arbitrarily near the upper
end on a fine grid. For each, two consecutive exterior line orders
between $(n+6c)/7$ and $h$ remove the proportionality constant in
the orbit comparison of \cite[(41.22)]{II}. The test at zero removes
the unramified ambiguity. Varying the characters through the shell
identifies the additive characters. Compatibility on further testing
fields follows by comparing the two lifted orbits as in
\cite[\S41.8]{II}. Denote the resulting comparison by $U:L\to J$.
Write $C=V[\xi_C]$. Since $\Sw \xi_C=v_g<h'$, the induction of
$\xi_C\circ U$ from $L$ to $M$ has Swan $v_g+6c=7g$, prime to
seven. Lift its degree-seven partner over $\widehat T$ by
\cite[Theorem~36.1]{II}. Transfer gives center
$(\det T)^7\xi_C|_{F^\times}=\det X$. For $T[x]$, $\Sw x<h$,
the Tate comparison is that of $\xi_C/R_0(x)$ and
$(\xi_C\circ U)/(x\circ N_{L/M})$. This gives all the smaller
tests of order below $h$ by degree divisibility. For the rest use
the two available intervals between $6/5$ and $h$ in the exterior
calculation of \eqref{st:ordering}.
\end{proof}

\subsection{Passage to the preceding fields}
For the remaining nonlinear case and the low line case we are on
the first path. Set
\[
 N=D/7,\quad d=B-Qr,\quad a=d+c/7,\quad b=d+Qr/7,\quad
 Y_0=IZ .
\]
Thus $\dim Z=N$, $B_Z\ge b$, $A=7a$, $\ell=d+c$ and
$B_{Y_0}=B$, $A_{Y_0}=A_T$. For $N=1$ absorb the line into
$\mu$ and take $Z=1$. Write $I,M$ for the split coefficient fields
at $Z,Y_0$ respectively, so $I=K$ for $N=1$. From now on we
write inductions explicitly when there could be ambiguity with
the field $I$. Choose $w>a$ sufficiently close, and put
$l=7w-6d>\ell$. The two bounds $l,\ell$ have different uses.

\begin{lemma}[Bounds on the preceding fields]
One may choose $w>a$ so close to $a$ that $2l<B$.
For $Q\ge49$ one also has $2a<b$.
\end{lemma}
\begin{proof}
For $e>1$ we have, at the limit $c=1$,
\[
 6/7\le d\le5/3,\qquad Qr\ge Q+1-d,\qquad r\le e\gamma .
\]
The first lower bound follows from $7(\ell-g)\ge6b_0$, and the
upper bound from the preceding interval. The other bounds follow
from \eqref{st:low} and the commutant bound up to the reflected
index in \cite[\S45.4]{II}. Consequently $2l<B$ and
$2v_g\le24/5<7\le A$. Also
$v_I(7)=v_M(7)\ge6Nk>B/2$, since $k\ge1$ in the limiting units
and $B\le D\gamma+5/3$. If $Q\ge49$ then $2a<b$.

For $e=1$ retain the original least step with $b_0=1$. By
\cite[\S46.5]{II},
\[
 1\le k,c\le\gamma\le37/35,\qquad D+1\le B\le(D+1)\gamma .
\]
For $D\ge49$,
\[
 (d+2c/7)/N\le(1+2\gamma/7)/7+2(1+7^{-2})/5<1.
\]
Thus $2a<b$, $2l<B$ and $B/2<6Nk$. When $D=7$,
\[
 3/5\le d\le51/35,\quad d+3c/7\le468/245<2k,\quad
 2v_g\le24/5<26/5\le A,\quad v_K(7)\ge6k>2b .
\]
Here again $2l<B$.
\end{proof}

\begin{lemma}[Direct projection]
If $N>1$ and $2a<b$, no change of the labels on $I$ is
needed in the comparison with the high columns.
\end{lemma}
\begin{proof}
Take $2w<b$. Project directly at $Z$
and $Y_0$ as in \cite[\S46.8]{II}. A high column of order
$j\uparrow B$, $7\nmid j-d$, restricts at $T'=(j+6d)/7$
tending to $b>2w$. Ordinary evaluation therefore applies on both
fields. In particular this construction for a line predecessor and
$D\ge49$ requires no inequality $2v_g<A$. It gives the comparison
below with the identity on the labels of $I$.
\end{proof}

\begin{lemma}[The preceding cut]
In the nonlinear case with $2a\ge b$ one has $Q=7$,
$B_Z>2b$ and $v_I(7)>2b$.
\end{lemma}
\begin{proof}
By the preceding bounds $Q=7$, $e=N$, $b=d+r$. The
inequality $2a\ge b$ gives
\[
 19/21\le r\le d+2/7\le41/21,\quad G_1=B/7\le46/21,\quad
 b\le76/21.
\]
Here we need $B_Z>2b$. We recall the refinement of
\cite[\S45.5]{II} in \supp{4}{\S3}. Let $W_2$ be the
primitive predecessor of $W$, $\kappa$ the first mark of $W$,
$H_2$ the reflection for $W\otimes W_2^\vee$ and $\tau$ the
index of \cite[\S44.9]{II}. Then $\tau\ge1$ and
$\kappa_0=\min(\kappa,\tau)\ge101/126$, since for $\kappa<\tau$
one has $G_1\ge J_W(\tau)\ge7\tau-6\kappa$.
Reflection gives $H_2(\tau)\ge\kappa_0$. Indeed if
$\kappa<\tau$ and $H_2(\tau)<\kappa$, at each jump between
$\kappa$ and $\tau$ the projected character spaces on $W$ occur
also on $W_2$. Multiplication by an invertible character representative
identifies its space with the invariant space. Thus the successive
ratios of commutant dimensions for $W$ are bounded by those for
$W_2$. Starting with dimension one on $W$ contradicts the reflected
product identity \cite[(30.2)]{II} at two regular reflected points
between $H_2(\tau)$ and $\tau$. For $\kappa\ge\tau$ use the scalar
commutant directly. Hence \cite[(45.11)]{II} gives
\[
 \frac{B_Z-b}{7}\ge
 \min\{8\kappa_0-G_1,\ \kappa_0-d/7,\ r-\gamma/7\}> b/7 .
\]
In particular the middle term is at least $71/126>76/147$.
Also $v_I(7)\ge6Nk>2b$.
\end{proof}

\subsection{The determinant on a displaced column}
It remains to describe the change of labels when $N=1$ or
$2a\ge b$. In the former case put $r=k$. In both cases $b=d+r$,
$B=d+7r$, $2v_g<A$ and $v_I(7)>2b$. Write
\[
 \Psi=\Psi_I=\Lambda(\zeta\,\cdot),\qquad
 W_0=v_I(\zeta)=A_Z+6N^2k ,
\]
where $\Lambda$ has conductor one. We use the scale of
\cite[(45.12), \S46.8]{II}. Denote by $\gamma_I(P,Q)$ the factor
with $Q$ dualized and character $\Psi$, suppressing the complex
variable. Write $Y_\xi$ for a column over $Y_0$ with label $\xi$ of order $j$.

\begin{lemma}[Projection of a restricted column]
For $d<j<l$ with $7\nmid j-d$, the restriction of $Y_\xi$
projects at $Z$ to a degree-seven entry $P_\xi$ on $I$ of slope
$d+(j-d)/7$.
\end{lemma}
\begin{proof}
Put $s_0=d+(j-d)/7$. All conjugate orders above $d$ are equal,
and an order with this denominator excludes a degree-$N$ block even
on an unramified orbit field. We use the lower inverse in this
notation.
\end{proof}

For $C$ denote the projected entry by $C_I$. Since
$2v_g<A$, its split presentation can use the monic of $V$ at $Z$
with a scalar quotient of order $v_g/7$ in $I$-units.

\begin{lemma}[Conjugation on labels]
Below $b$, conjugation on labels is a translation followed
by a change of argument whose displacement has grade at least $r$.
\end{lemma}
\begin{proof}
Conjugation on labels below $b$ takes the form
\begin{equation}\label{st:phi}
 \Phi(x)=\delta_0(x\circ S),\qquad \Sw\delta_0=d .
\end{equation}
Here $S$ preserves $\Psi$ on its conductor window and fixes $F$.
For $N=1$ it is the cyclic action. Otherwise remove the translate
$\delta_0$ and apply \cite[Theorem~39.1(ii), \S45.6]{II}.
Projection preserves all Tate factors of quotients and centers give
the action on $K$. Preservation of seven-power order follows using
$[I:K]=N$ and total ramification. For a prime $\pi$ the displacement
$S\pi/\pi-1$ has grade at least $r$. Indeed conjugate quotients
have order at most $d$ by the adjoint calculation of
\cite[\S45.4]{II}. Test this on $1+\pi_1^i$ of grade just above
$d$ and $7\nmid i$ on fine tame grids. A smaller displacement would
be visible below $b$. Taking a tame root of a prime preserves the
first displacement in original units.
\end{proof}

\begin{lemma}[Determinant of a translated column]
The monic of a restricted column, including a high auxiliary
column, is invariant under the translated change of argument to
every relative gain strictly below $6s_0/7$.
\end{lemma}
\begin{proof}
For the columns $P_\xi$ and the high auxiliary columns with
$s_0=T'\uparrow b$ one has
\begin{equation}\label{st:inv}
 \gamma_I(P_\xi,x)=\gamma_I(P_\xi,\Phi(x)).
\end{equation}
This follows by conjugating the restricted pair. We impose no such
identity on $C_I$. In coordinates for $\Psi$ write
\[
 P(Y)=\zeta^{-7}J(\zeta Y)=Y^7+\sum_{i=1}^7 P_iY^{7-i},
 \qquad z=Y\bmod P ,
\]
with $J$ the monic for $\Lambda$. Thus $z$ has weight $-W_0-s_0$.
Let $H$ be the line coefficient of $\delta_0$ for $\Psi$.
Use the $L_6$ prescription above $s_0/7$. Its construction by
descending edits through the half is \cite[(45.4)]{II}. At the
grade under correction the changed multiplier contributes its strict
linear value and the last-column pairing supplies the remaining
digit. This also applies at the divided half.

For $G(x)=\gamma_I(P_\xi,x)$ let $Z_0$ be the coefficient of a line
$x$ of order $v_0<s_0$, and $H_1$ that of $y$ of order below
$\min(v_0,6s_0/7)$. The change in \cite[(6.2)]{II} is
\begin{equation}\label{st:var}
 \frac{G(xy^i)}{G(x)}
 =y(-P(Z_0))^i\,
 \Psi\left(-\sum_{\nu=2}^6
 \frac{i^\nu H_1^\nu}{\nu(\nu-1)}
 \Tr((z-Z_0)^{1-\nu})\right).
\end{equation}
Indeed expand the two field evaluations with
$u=H_1/(z-Z_0)$. After removing the line value the phase is
$\Tr((z-Z_0-iH_1)\sum_{\nu=1}^6(iu)^\nu/\nu)-7iH_1$.
The linear terms cancel, and $7v_I(u)>s_0$ in the extended
valuation. At $x=1$ one takes $Z_0=0$ and allows any order
below $6s_0/7$ for $y$.

Apply this calculation to \eqref{st:inv}, using
$H+S^{-1}Z_0,S^{-1}H_1$ on the translated side. The first moment
at $0,\ldots,6$ identifies the principal parts of the determinants.
Interpolate at seven distinct nonzero residue initials after
enlargement. The leading powers cancel, so the loss is at most
$6(s_0-v_0)$. Taking $v_0$ sufficiently close to $s_0$ gives
\begin{equation}\label{st:aut}
 P(Y)\equiv P^S(Y+SH)
 \quad\text{through any relative gain } W_s<6s_0/7 .
\end{equation}
Here $P^S$ means application to the coefficients. Our convention
for a gain is the excess of valuation over the indicated weight.
\end{proof}

We shall use the coefficient gains $g_i=v_I(P_i)+i(W_0+s_0)$
in the preceding coordinates.

\subsection{One displacement}

Suppose $3a<2b$. This includes the whole case $N=1$.

\begin{lemma}[First two coefficients]
For $w>a$ sufficiently close to $a$ and $d<s_0<w$, the gains
of the first two coefficients exceed $s_0+w-b$.
\end{lemma}
\begin{proof}
Choose $w>a$ so close that
\[
 \begin{gathered}
 3w<2b,\quad w<2r,\quad 2w-b<\min(r,d),\quad w<3d/2,\\
 2w-d<\min(2r,6b/7),\qquad r>2(w-d)+w/7 .
 \end{gathered}
\]
At $w=a$ the last lower bound is $(d+2c)/7+c/49$, less than $r$
in both ranges above. The other bounds follow from $d+3c/7<2r$
and $d+2c<6r$. These inequalities replace the stronger room
condition used in \cite[\S46.5]{II}.

For $d<s_0<w$ compare the coefficients of $Y^5,Y^4$ in
\eqref{st:aut}. The linear shifts of $P_1,P_2$ have gains
$g_i+s_0-d$. The leading binomial terms carry seven and the term
in $P_1H^2$ in the second comparison is covered by the first.
Consequently up to arbitrarily small loss
\[
 g_1,g_2\ge\min(b-s_0,d-s_0/7)>s_0+w-b .
\]
Changing back from the calibrated monic costs only a change of
gain at least $s_0/2>s_0+w-b$.
\end{proof}

\begin{lemma}[A single correction of line labels]
One can change a line label $x$ below $w$ to $x^*$ so that
the high column varies by evaluation of $x^*$ on its constant
term with the oriented sign.
\end{lemma}
\begin{proof}
Put $\lambda=S\pi/\pi-1$ and
$D_0=(\lambda/(\zeta H))\pi\,d/d\pi$ in Laurent digits. Choose
$w/2<j_*<\min(b-w,r,d)$. For a line with coefficient $X_0$ for
$\Lambda$ above $j_*$ put
\[
 x^*(u)=x(u)\Lambda(-X_0^2 D_0\log u/2),\qquad
 D_0\log u=(D_0u)/u .
\]
The unspecified digits are invisible since $w+j_*<b$. The mixed
term in the square cancels the action of $S$ on the argument,
as in \cite[(46.10)]{II}. On the high shell $T'\uparrow b$ the
constant term of \eqref{st:aut} retains only its first displacement
through $2w-d$, since $2(T'-d),6T'/7>2w-d$.
Writing $j_i=\zeta^iP_i$ gives
$v_I((j_6+D_0j_7)/j_7)>2w$. Thus \eqref{st:var} at zero gives
$G(x)/G(1)=x^*(-P(0))$.
\end{proof}

\begin{lemma}[A single substitution on a primitive entry]
The line correction extends to primitive entries preserving
the center and the pair comparison, also at a common initial.
\end{lemma}
\begin{proof}
With the same $D_0$, use the substitution of
\cite[\S46.7]{II},
\[
 R^\sharp=R+(Y/2)D_0R,\qquad J^\dagger=J^\sharp/(1+D_0j_1/2),
\]
transporting the scalar on the resulting multiplicative arguments.
Double substitutions have gain $2(b-w)>w$. The normalizing unit
minus one has grade at least $b-s_0+g_1>w$, the trace correction
grade at least $b-2s_0+g_2>0$, and the opposing line unit pairs
with $j_1$ in grade at least $b-w-s_0+g_1>0$. This also preserves
the center. At a common initial take the difference before
substitution. If the subsequent separation is $t\ge s_0/2$, the
matched difference of increments at $i\ge t/2$ changes in grade
at least $i+b-t>s_0$, and a single increment changes in grade
$i+b-s_0>t$. If $t<s_0/2$ use the common monic, since $b-s_0>t$
leaves its Tate comparison unchanged. This proves the comparison
of \cite[(46.16)]{II} with these bounds.
\end{proof}

\subsection{Two displacements}
The remaining case $3a\ge2b$ occurs only for $Q=7$, $e=N>1$.

\begin{lemma}[Room for two substitutions]
The interval above $a$ allows two successive substitutions.
The first two coefficient gains exceed $2w-b$ and the third
exceeds $3w-2b$.
\end{lemma}
\begin{proof}
Use the limiting units $c=1$. From $d+3/7\ge2r$ and $7r\ge8-d$
we obtain
\[
 13/9\le d\le5/3,\qquad (8-d)/7\le r\le(d+3/7)/2 .
\]
Write $G_0=b-w$. At $w=a$ one has $b-a=r-1/7\ge16/21$.
For $w$ just above $a$ we can therefore impose
\begin{equation}\label{st:gains}
 \begin{gathered}
 G_0<a/2,\quad 3G_0>w,\quad G_0/2>\max(v_g/7,w/7),\\
 2w-d<\min(6b/7,3r),\quad 3r>b,\quad
 2w-b<\min(d-w/7,2G_0),\quad 3w-2b<G_0 .
 \end{gathered}
\end{equation}
Indeed $a\le38/21$, $2a-d\le41/21$, $2a-b\le22/21$ and
$6(13/9+19/21)/7>41/21$. The first inequality uses $3a\ge2b$
on the actual step. All the remaining strict inequalities persist
on nearby displacements.

With \eqref{st:gains} fixed, take a column at $d<s_0<w$ and set $\lambda_s=s_0-d$,
$\beta_s=b-s_0$. In degree $7-i-1$ of \eqref{st:aut} the linear
term $(7-i)SH\,SP_i$ has gain $g_i+\lambda_s$, the unshifted
difference gain at least $r+g_{i+1}$, and earlier terms gain at
least $g_j+(i+1-j)\lambda_s$, $j<i$. Starting with nonnegative
gains and using $i=1,2,3$ in order gives
$\min(W_s-\lambda_s,\beta_s)$ for all three. Repeat for $i=1,2$
to obtain, with $W_s$ sufficiently near $6s_0/7$,
\begin{equation}\label{st:newgain}
 \begin{aligned}
 g_1,g_2&\ge\min(W_s-\lambda_s,2\beta_s)>2w-b,\\
 g_3&\ge\min(W_s-\lambda_s,\beta_s)>3w-2b .
 \end{aligned}
\end{equation}
Use the calibrated monic of $V$ for $C_I$. The actual scalar of
$C_I$ has the same prescription at every grade $i\ge G_0/2$
because $v_g/7<G_0/2$.
\end{proof}

\begin{lemma}[The truncated derivation]
Up to relative precision below $b$, the logarithm of $S$
is a derivation. The induced additive phase is trivial through order $2w-d$.
\end{lemma}
\begin{proof}
Set
\[
 N_0=S-1,\quad \partial=N_0-N_0^2/2,\quad h=H+\partial H/2,
 \qquad \mathcal D=h^{-1}\partial .
\]
The product error of $N_0$ is the product of the two differences.
The cross terms in $N_0^2/2$ cancel it through relative precision
below $b$ since $3r>b$. Use the Laurent derivation with this
value on the prime and zero on residue lifts. There are no carries
through relative precision $2w$ since $v_I(7)>2b$. The ambiguity
in the lift gains arbitrarily close to $b-r=d$ beyond the first
displacement, and the ambiguity in $H$ gains at least $6d/7$.
Both exceed $2w-b$. Invariance under $S$ gives
\begin{equation}\label{st:partial}
 \Psi(\partial y)=1\qquad(v_I(y)\ge-W_0-(2w-d)).
\end{equation}
\end{proof}

\begin{lemma}[The second correction on lines]
There is a bijection $x\mapsto x^*$ below $w$ preserving the
ground restriction and giving the high-column variation by
evaluation on $-P(0)$.
\end{lemma}
\begin{proof}
Use the preceding $\partial,h,\mathcal D$.
At $T'\uparrow b$ choose $2w-d<W_T<\min(6T'/7,3(T'-d))$
and $4w<3T'$. For $\mathcal U P=P^S(Y+SH)$ the first difference
gains $T'-d$. Expanding through two differences gives
\[
 ((\mathcal U-1)-(\mathcal U-1)^2/2)P
 \equiv \partial P+hP'
\]
through $W_T$. By \eqref{st:aut} its constant and linear
coefficients yield, with $P_0=P(0)$,
\[
 P'(0)/P_0\equiv-\mathcal D\log P_0,\qquad
 (\log P)''(0)\equiv\mathcal D^2\log P_0 .
\]
The gain over weights $W_0+T'$ and $2(W_0+T')$ is at least
$W_T-(T'-d)>2w-T'$, using the first identity in the second.
For a line of order below $w$ take its coefficient $z_x$ for
$\Psi$ above $w/7$ and put
\begin{equation}\label{st:star}
 x^*(u)=x(u)\Psi\left(-\frac{z_x^2}{2}\mathcal D\log u+
                     \frac{z_x^3}{6}\mathcal D^2\log u\right).
\end{equation}
The ambiguity is invisible by $w+w/7<b$. At difference order $j$
the quotient of the corrections has order at most $j+w-b$,
and is trivial even on a prime when this is negative. Successive
correction at decreasing orders gives bijectivity. The ground
restriction is unchanged. Formula \eqref{st:var} at zero now gives
$G(x)/G(1)=x^*(-P_0)$, since the quadratic and cubic terms are
$z_x^2 P'(0)/(2P_0)$ and $z_x^3(\log P)''(0)/6$, respectively,
and $4(T'-w)>T'$.
\end{proof}

\subsection{Transport of the scalar and the pair}

\begin{lemma}[Transport of the monic and its character]
The two substitutions preserve the primitive initial and the
gain of a monic difference. They give an invertible transport of
the full multiplicative character.
\end{lemma}
\begin{proof}
Use the two orders of gain in
\supp{4}{\S\S5--6}. In the indeterminate $Y$ put
\[
 \begin{aligned}
 K(Y)&=Y^2/(2h)+Y^3(\partial h)/(12h^3),\\
 \mathcal X&=K'(Y)\partial-(\partial K)(Y)\partial_Y,\qquad
 E_t=1+t\mathcal X+t^2\mathcal X^2/2 .
 \end{aligned}
\]
Here $K(Y)$ denotes a polynomial. The two terms in $K$ give
parts of $\mathcal X$ of gains $b-s_0,2(b-s_0)$ or greater at
weight $-W_0-s_0$. Terms of three orders have gain at least
$3G_0>w$. Thus $E_t$ is multiplicative with inverse $E_{-t}$
to this precision. Factor $E_tP=U_{P,t}P_t$ with $P_t$ monic of
the original degree $f=1$ or $7$, starting at $P$. At each of the
two orders subtract the product of terms already found and divide
by the original monic. The quotient corrects $U_{P,t}$, the
remainder $P_t$. Monic reduction preserves the weight bounds.
Writing $z_t=Y\bmod P_t$, the map
$R(z)\mapsto(E_tR)(z_t)$ respects multiplication and absolute
addition. The primitive initial stays fixed. For monics differing
by gain $s_0-j>0$, take the difference at each division. Telescoping
the power substitutions retains this extra gain through the two
orders. The required precision $2s_0-j$ is below $2b$.

Put $G_1(Y)=YK'(Y)-K(Y)$ and let $\ell_P$ extract the
$z^{f-1}$ coordinate. On a nonzero shift $R(z)$ put
\[
 \mathcal W_P(R)=
 \Tr\left(G_1(z)\frac{(\partial R)(z)}{R(z)}\right)
 -\ell_P\left(G_1(z)\frac{(\partial P)(z)R'(z)}{R(z)}\right).
\]
This expression adds on products. It is unchanged on adding $PJ$
to $R$, by $\ell_P(P'(z)u)=\Tr(u)$. The latter follows by
interpolation at simple roots and is polynomial in the coefficients.
The two weights of $\mathcal W_P$ are at least
$-W_0-s_0+i(b-s_0)$, $i=1,2$, with the extra increment grade on a
principal unit. Transport the entire scalar $\chi$ by
\begin{equation}\label{st:flow}
 \chi_t((E_tR)(z_t))=\chi(R(z))
 \Psi\left(\int_0^t\mathcal W_{P_u}(E_uR)\,du\right).
\end{equation}
Only the constant and linear terms of the integrand survive.
The integral means $a_0t+a_1t^2/2$ for these two terms.
Thus this rule also gives the value on a prime. The independence of
representatives and weight estimates just proved show it is a
character. Reversing the shift and the integral inverts the rule.
\end{proof}

\begin{lemma}[Differentiation of the transported character]
The transport \eqref{st:flow} preserves the divided prescription
and induces \eqref{st:star} on lines.
\end{lemma}
\begin{proof}
At a generic simple root write $\widehat\partial$ for total
coefficient differentiation. Differentiation of the monic relation
gives
\[
 \dot z_t=\widehat\partial K(z_t),\qquad
 \frac{d}{dt}(E_tR)(z_t)=K'(z_t)\widehat\partial((E_tR)(z_t)).
\]
These identities are used under trace. In fact
\[
 \Tr(A(z)\widehat\partial R(z))
 =\Tr(A(z)(\partial R)(z))
   -\ell_P(A(z)R'(z)(\partial P)(z)).
\]
This removes the division by $P'(z)$ before specializing and works
also with inseparable graded initial. For $R-1$ of grade
$i\ge G_0/2$ differentiate $\Tr(z_t L_6((E_tR)(z_t)-1))$.
The result in phase is $\mathcal W_{P_t}(E_tR)$ plus
$\partial\Tr(K(z_t)L_6((E_tR)(z_t)-1))$. The latter is killed by
\eqref{st:partial}, and the error from the truncated logarithm costs
seven increments, $7i>w$. This proves the required prescription
including the divided half. For a varying argument $R_t$ differing
from the transported one by relative gain at least $G_0$, the same
calculation gives the phase derivative
\begin{equation}\label{st:der}
 \Tr\left(-K(z_t)\widehat\partial\log R_t(z_t)
        +z_t\frac{d}{dt}\log R_t(z_t)\right).
\end{equation}
For a fixed base shift $u$ the second term vanishes. On a line the
integral of the first term at time one is
\[
 -\left(\frac{z^2}{2h}+\frac{z^3\partial h}{12h^3}
       +\frac{z}{2h}\partial\left(\frac{z^2}{2h}\right)\right)
       \partial\log u .
\]
Adding $\partial(z^3\partial\log u/(6h^2))$, invisible by
\eqref{st:partial}, gives exactly \eqref{st:star}.
\end{proof}

\begin{lemma}[Overlap of primitive initials]
At a common primitive initial the transport preserves the
actual separation from $C_I$, including the comparison on a
common monic.
\end{lemma}
\begin{proof}
A common primitive initial with
a restricted column requires $s_0=a$. If their monics differ by
gain $s_0-j$ with $j\ge G_0$, both prescriptions hold at
$i\ge j/2$. Matched multiplication matrices have quotient differing
from one by grade at least $i+s_0-j>s_0/2$. The strict linear
term cancels in subtracting the prescribed traces. The bracket
against the coefficient has zero trace by commutation with its
multiplier, and the costs $3i+s_0-j$ and $2(i+s_0-j)$ exceed
$s_0$. What remains is the relative divided action of
\cite[\S42.9]{II}, with nonzero initial by the last-column pairing.
The extra difference gain persists under the two monic divisions
and their inverses, giving the same actual separation after transport.
If $j<G_0<s_0/2$ the entries instead have a common presentation
through the half. Their quotient on this monic is trivial at grades
$i\ge G_0$ since $i+s_0-j>s_0$. Changing to this monic commutes
with \eqref{st:flow}, as the difference of integrands gains
$G_0+s_0-j>s_0$ over weight $-W_0-s_0$. The same excess protects
the strict quotient and the reduced multipliers. The integrals
then cancel on the common monic and the comparison is unchanged
by the last-coordinate formula of \cite[\S36.5]{II}. This includes
coincident monics.
\end{proof}

\begin{lemma}[Invariance of the pair factor]
Simultaneous transport of the opposing monics preserves the
factor and the determinant.
\end{lemma}
\begin{proof}
Apply \eqref{st:der} to the two opposing monics in
\cite[(6.2)]{II}. The unit in each division has gain at least $G_0$
also at the larger weight, by division from the leading term down.
The two time derivatives of the arguments cancel the derivative of
the additive exponent. For roots $z,q'$ of the two monics the
remaining integrand in the quotient of factors is
\begin{equation}\label{st:phase}
 \sum_{z,q'}\frac{K(z)-K(q')}{z-q'}
                (\widehat\partial z-\widehat\partial q').
\end{equation}
The divided difference is polynomial. The initial and valuation of
the oriented resultant are unchanged. For a degree-seven column let
$m_i=\Tr(z^i)$. Newton's identities and \eqref{st:newgain} give
gains $>2w-b$ in $m_1,m_2$ and $>3w-2b$ in $m_3$.
Writing $D_1=1/(2h)$, the first changes of $m_1,m_2$ from the
quadratic part are $\partial(D_1m_2)$ and
$2(\partial D_1)m_3+4D_1\partial m_3/3$. These suffice since
$G_0+3w-2b=2w-b$. The quadratic and cubic parts of
\eqref{st:phase} have weights at least $-W_0-2w+b$ and
$-W_0-3w+2b$ before these gains. Thus every term containing a
positive power sum of the degree-seven column is invisible, and
terms involving only the opposing roots carry a factor seven.
The calculation with a fixed shift in \eqref{st:der} likewise
preserves the determinant.
\end{proof}

\subsection{The two Tate identities and completion of the construction}
In all three cases write $x^*$ for the changed label, taking $x^*=x$
in the ordinary case. Use the lower inverse on the changed
presentations to obtain $\tau_\xi,\tau_C$ over $I$.

\begin{lemma}[The three projected comparisons]
Changing the labels preserves the three projected factors
and commutes with tame lifting.
\end{lemma}
\begin{proof}
The direct projection and the one- and two-displacement
calculations give, respectively, the same three identities
\begin{equation}\label{st:three}
 \begin{aligned}
 \gamma_I(P_\xi,x)&=\gamma_I(\tau_\xi,x^*),&
 \gamma_I(C_I,x)&=\gamma_I(\tau_C,x^*),\\
 \gamma_I(C_I,P_\xi)&=\gamma_I(\tau_C,\tau_\xi).
 \end{aligned}
\end{equation}
The formulas commute with tame lifting. For a line use the trace
of the logarithm of the norm. In \eqref{st:flow} the derivation
extends by the power rule, logarithmic derivatives of conjugates
add, and last-coordinate extraction commutes with coefficient trace
in the lifted basis. Alternatively the first two identities on all
the grids determine the changed inverses by
\cite[Theorem~17.2]{II} at the bound $w$.
\end{proof}

\begin{lemma}[The label of the induction]
The induction of $Z_x$ defines a multiplicative map $F_0$ on
the changed labels below $w$. Its kernel has order seven and
each nonidentity element has Swan conductor $d$.
\end{lemma}
\begin{proof}
For the label $x$ at $Z$ write $Z_x$ for its lower inverse and
let $F_0(x^*)$ be the label of $\Ind_{W_K}^{W_F}(\mu Z_x)$ at
$Y_0$. The order rules of \cite[(46.2), \S45.4]{II} give order
below $l$, and the center gives $F_0(x^*)(u)=x^*(u)$ on
$F^\times$. Against the full high shell at $j\uparrow B$ the upper
variation is ordinary since $j>2l$. The lower variation is evaluation
of $x^*$ on a fixed shift by the calculation above. The defect of
multiplicativity thus kills the ratios of the shell, which generate
all units, and the shell itself has valuation $-A_T-j$ prime to
seven since $B\equiv d\bmod 7$ and $7\nmid j-d$. With the ground
prime this gives multiplicativity. The kernel consists of the seven
changed labels of the conjugate orbit of $Z$, by cyclic induction.
Each nonidentity label has order $d$ in the Swan filtration.
\end{proof}

\begin{lemma}[The Mackey product]
The product over the conjugate orbit of $Z$ is unchanged by
the corrections of the line labels.
\end{lemma}
\begin{proof}
For one displacement the correction is quadratic in the translated
coefficient, as in \cite[\S46.9]{II}. For two, the coefficient of
$\Phi^i(1)$ in \eqref{st:phi} is
\[
 iH+\binom i2(S^{-1}-1)H
\]
up to two displacements and digits of order at most $w/7$.
In \eqref{st:phase} for two lines the integrated quadratic expression
has loss $b$ and the cubic one loss $2b$, including the first
change $\partial(z^2/(2h))$ of a line root. The former loses terms
with two displacements since $2w-b<2r$, the latter those with
one since $3w-2b<r$. Low digits disappear by $w+w/7<b$.
For line difference order below $G_0$ the correction quotient
itself is one. Otherwise the relative half is above $w/7$, so
\eqref{st:phase} applies. The surviving phase is polynomial of
degree at most three in $i$ and killed by seven. Its sum over
$i=0,\ldots,6$ is zero in phase. Only this product identity is
required, independently of the ordering of the changed labels.
\end{proof}

Let $L/I$ be the cyclic extension defined by a generator $\delta$
of $\ker F_0$, $N_L=N_{L/I}$, $\Psi_L=\Psi_I\circ\Tr_{L/I}$.

\begin{lemma}[The Tate identities]
The two Tate factors below $w$ determine the self twist of
$\tau_\xi$. This entry is induced from a character of $L$ of
Swan conductor $j$.
\end{lemma}
\begin{proof}
The additive exponents on $L,M$ are both $1-A_T$ since
$A_T=7(A_Z+6N^2k)+6d$. For every line $z$ below $w$ we obtain
\begin{equation}\label{st:tate}
 \begin{aligned}
 \gamma_M(F_0(z),\Psi_M)&=\gamma_L(z\circ N_L,\Psi_L),\\
 \gamma_M(\xi/F_0(z),\Psi_M)&=\gamma_I(\tau_\xi,z),\\
 \det\tau_\xi(u)&=\xi(u^7)\quad(u\in F^\times).
 \end{aligned}
\end{equation}
Indeed the first equality is Mackey's formula against $Y_0$,
the orbit product and odd cyclic induction. The second follows
by induction against $Y_\xi$ and \eqref{st:three}, the last by
the projected determinant. Replacing $z$ by $z\delta$ and applying
recognition below $w$ gives the self twist by $\delta$, hence
$\tau_\xi=\Ind_{W_L}^{W_I}\eta_\xi$, with $\Sw\eta_\xi=j$.
\end{proof}

\begin{lemma}[Comparison of $L$ and $M$]
Up to order $l$ the shifts of $L$ and $M$ correspond by a map
$U$ identifying the additive characters and the cyclic orbits of
the column labels. It sends each ground element to its seventh
power.
\end{lemma}
\begin{proof}
Apply the argument following \cite[(46.17)--(46.18)]{II}.
Its input is \eqref{st:tate}, including all $d<j<l$ with
$7\nmid j-d$. Below $d$ the two maps $F_0$ and $z\mapsto z\circ N_L$
are bijective on each cutoff by the kernel, the unramified prime
value and equality of the finite counts modulo unramified characters.
On the ground the comparison sends $u$ to $u^7$, with
$v_L(u)=7D v_F(u)=v_M(u^7)$. The prime lifting uses the residue
Frobenius through $l$ below both absolute ramification indices,
even though $v_L(7)=7v_M(7)$. The two exterior orders compare
the determinants $\xi(u^7)$ on both sides. Thus
\cite[\S46.9]{II} gives a comparison $U:L\to M$ below $l$ with
\[
 F_0(z)\circ U=z\circ N_L,\quad
 [\eta_\xi]=[\xi\circ U],\quad \Psi_M\circ U=\Psi_L,\quad
 U(u)=u^7\quad(u\in F^\times).
\]
The brackets denote the cyclic orbit and the additive identity is
on the conductor window. Testing by all $z$ gives $N_L(U^{-1}u)=u$
through $w$ on the ground.
\end{proof}

\begin{lemma}[The residual degree-seven entry]
Write $\xi_T$ for the label of $T$ at $Y_0$.
The twist of $\tau_C|_{W_L}$ by $(\xi_T\circ U)^{-1}$ is
totally wild of Swan conductor $7g$.
\end{lemma}
\begin{proof}
By \eqref{st:three} at
this column and Swan induction,
\[
 \Omega=\tau_C|_{W_L}(\xi_T\circ U)^{-1},\qquad
 \Sw_L\Omega=6A+v_g-42d=7g .
\]
The nonidentity conjugate distances of $\xi_T\circ U$ are $c$ by
the adjoint of $\tau_{\xi_T}$. If the restriction split on wild
inertia into conjugate lines, one distance to $\xi_T\circ U$ would
exceed $c$ since $g>c$. Then all would agree, impossible since
$7\nmid7g$, also over an unramified orbit field. Thus $\Omega$ is
totally wild of degree seven.
\end{proof}

\begin{lemma}[Transfer to the original field]
In the remaining scalar cases the transferred entry gives
the required central character and all smaller comparisons on the
prepared field.
\end{lemma}
\begin{proof}
Write $\Omega$ for the preceding degree-seven entry.
Transfer to $\Omega_M$ by \cite[Lemma~37.1]{II} at a precision
$h_0$ strictly between $\ell$ and $l$ containing the nearby
intervals. On a tame grid of index $a_1$ use
$\lceil a_1h_0\rceil\le a_1\lceil h_0\rceil$. A tame prime on
the ground goes to its seventh power, still generating the required
extension, as in \cite[\S46.10]{II}. Lift the degree-seven partner
of $\Omega_M\xi_T$ over $\widehat Y_0$ by \cite[Theorem~36.1]{II}.
Its center on $F^\times$ is
\[
 (\det Y_0)^7\det C\,(\det Z)^{-7}=\det X
\]
by the norm identity through $w$, since $\det\tau_C$ has order
at most $a$. The generic comparisons follow by projection,
\eqref{st:three}, cyclic induction and additive transfer.
They include the entire shell at $\ell$ since $\ell-d=c$.

For the remaining tests use the second calculation following
\cite[Proposition~34.4]{II}. The auxiliary inductions now have
degree $D$. The upper slots $2B,3B$ avoid $d$ modulo seven.
Below use the actual cut $B_Z$ for $N>1$, with slots $2B_Z,3B_Z$,
or take $d<v'<d+k$ with $7\nmid6k+v'$ for a line.
Here the conjugate perturbation has order at most
$\max(0,v'-k)<d$. Since $g,\ell<B/2$, the monic in
\cite[(36.7)]{II} can retain $T$ through the departure at $\ell$.
At an earlier departure the exponent and oriented tame argument are
therefore those against $T$ to the seventh power on both sides.
Apply \cite[Theorem~12.2]{II} to recover the full factor.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{st:exist}]
The primitive line and nonscalar cases were settled first.
In the scalar case the two lists cover $q>7$. For $q=7$,
Lemma~\ref{st:high}, the longer interval and the transfer from
the preceding fields give the required partner on the prepared
field.
Return from any displacement by \cite[\S44.9 or \S46.4]{II}
and descend the preparation by \cite[Corollary~20.7]{II}. For an
arbitrary test field the degrees of the factors of its tensor
product with the preparation sum to the preparation degree. Choose
one factor of degree prime to seven over the test field. Equality of
the tame arguments descends by valuation and residue, and the
remaining primary quotient is killed by this degree by
\cite[(12.7)]{II}. On unramified orbits one uses the full induced
factor. This proves \eqref{st:test} for every test field.
\end{proof}

\section{Inversion and comparison on one wild class}\label{inversion}
\subsection{The inverse}

Assume that the correspondence is known through degree $m/7$
over every base field. By Proposition~\ref{st:exist} each $X$
of degree $m$ has a strict partner.

\begin{proposition}[Inversion]\label{invert}
The strict partner is unique. The resulting bijection takes
determinants to central characters and commutes with tame lifting,
twists, duality and transport.
\end{proposition}
\begin{proof}
We use the sets $\mathcal R_F(X)$ defined by \eqref{st:test}.
Moving $\nu$ across the pairing replaces $Y$ by
$Y(\nu\circ N_{K/F})^{-1}$, since the second argument is dualized.
Hence
\begin{equation}\label{torsor}
                 \mathcal R_F(X\nu)=\mathcal R_F(X)\nu .
\end{equation}
If $\pi$ answers the tests of $X$ and $\pi\nu$ those of $X'$,
then $X'$ and $X\nu$ have the same determinant and identical
answers on all smaller tests. Take a bound larger than their two
slopes in recognition. Thus $X'\simeq X\nu$.

Taking $\nu$ tame gives disjoint nonempty sets of split classes modulo
tame twist for the different wild classes. The test by $1$ identifies
the levels. At each integral bound \eqref{counts} implies that every
such set contains one class and these exhaust all split classes.
If $\pi,\pi\nu$ in a class both answer $X$, then $X\nu\simeq X$.
An intertwiner commutes with $P_F$ and hence is scalar. Thus $\nu=1$.

For the inverse, take an integral bound on the level of $\pi$.
For each wild class within this bound choose an extension and
construct its strict partner. Select the class giving the wild type
of $\pi$. The quotient of the two extensions determines the tame
character, including its value on a prime. Twist the chosen Weil
extension by this character. Independence follows from \eqref{torsor}.

The tests of $l_{K/F}\pi$ over all tame extensions of $K$ are among
those of $\pi$ over $F$. This proves \eqref{lift}, and uniqueness
gives transport by field isomorphisms. In unequal degrees both Euler
factors are one, by irreducibility on wild inertia and the
supercuspidal pole criterion. Apply the functional equation with
inverse additive character to the test by the dual of the smaller
entry. This gives the contragredient assertion and both orientations
of \eqref{eps} in unequal degrees.
\end{proof}

\subsection{The diagonal}

\begin{lemma}[Euler factors]\label{euler}
The bijections just constructed satisfy \eqref{L} in equal degree.
\end{lemma}
\begin{proof}
For different wild classes there are no wild intertwiners, and the
two split entries cannot be unramified twists of one another.
For $X=Y\nu$ with $\nu$ tame the wild intertwining space is a line of
character $\nu$. The Euler factor is one if $\nu$ is ramified and
otherwise is $(1-\nu(\varpi_F)q_F^{-z})^{-1}$. The pole criterion and
the absence of a nontrivial unramified self twist give the same
factor on the split side.
\end{proof}

\begin{proposition}[The diagonal]\label{diag}
The identity \eqref{eps} holds
for pairs in degree $m$ with isomorphic wild restrictions.
\end{proposition}
\begin{proof}
Fix the conductor-one character $\psi$ of \S\ref{normal}. Write
\[
 D_{X,T}(\nu)=\frac{\Delta_F((X\otimes T^\vee)\nu,\psi)}
                       {\Delta_F(X\otimes T^\vee,\psi)},\qquad
 B_X(\nu)=\frac{\Delta_F((\End X)\nu,\psi)}
     {\Delta_F(\nu,\psi)\Delta_F(\End X,\psi)} .
\]
Here $B_X(\nu)$ denotes a multiplier, whereas $B_X$ without an
argument is the least order of a smaller test. Choose $T$ by
Proposition~\ref{primitive}, $\pi=C_F(X)$ and $\tau=C_F(T)$.
The split pair Swan equals $S(X,T)$ and is prime to seven.
The two adjoint calculations of \cite[Theorem 11.7 and Proposition 12.1]{II}
give, with the analogous notation on the split side,
\[
 \begin{split}
 B_X(\nu)&=D_{X,T}(\nu)^{q-1}B_T(\nu)^q,\\
 B_\pi(\nu)&=D_{\pi,\tau}(\nu)^{q-1}B_\tau(\nu)^q .
 \end{split}
\]
For $\psi(c\,\cdot)$ both right sides acquire the factor
$\nu(c)^{q-1}$, since $m^2-1-(q-1)mD-q(D^2-1)=q-1$.
The tests $T,T\nu^{-1}$ give equality of the two $D$-terms, and
induction gives equality at $T,\tau$. The central values at the
identity agree by \cite[Lemma 19.1]{II}, both being
$\det X(-1)^{m-1}$. Unramified variation supplies the spectral
variable and \eqref{scale} supplies every additive character.
\end{proof}

\part{Comparisons preceding the induction on ramification}

\section{The comparison in degree seven}\label{seven}
\subsection{The two presentations}
\begin{lemma}[Common slope]
It suffices to compare two degree-seven entries of the same
Swan conductor prime to seven.
\end{lemma}
\begin{proof}
The strict comparison in this degree uses only the assignment by
characters. Twist the first member to a Swan conductor prime to seven
and twist the other by the same character. Unequal slopes are covered
by \cite[\S21]{II}.
\end{proof}

Here the degree is $m=7$. We denote the common Swan conductor
by $m_0$, denoted by $m$ in \cite[\S33]{II}. All other notation in
this section follows that calculation.

On a Sylow preparation take the two minimum presentations
$\Ind_{W_E}^{W_F}\eta,\Ind_{W_K}^{W_F}\eta'$ on totally ramified
cyclic fields of degree seven. Let $w\ge v$ be their wild differents
and put
\[
 b=w/6,\quad b'=v/6,\quad B=m_0-w,\quad c=m_0-v,\quad
 H=2m_0-7B,\quad H_K=2m_0-7c.
\]

\begin{lemma}[Reduction to the last interval]
For the two minimum presentations the comparison reduces to
\cite[(33.13)]{II}.
\end{lemma}
\begin{proof}
For $L(y)=\sum_{i=1}^6(-1)^{i+1}y^i/i$, choose $\beta\in E$ and
$M\in K$ by $\eta(1+y)=\psi_E(\beta L(y))$ at $7v_E(y)>B$ and
the analogous condition for $\eta'$ at $7v_K(y)>c$. Their valuations
are $-m_0$. Denote the minimal monics by $f,g$ and put
\[
 R=g-f,\quad G=R(\beta),\quad C=R(M),\quad
 \delta=7m_0+v_E(G)=7m_0+v_K(C).
\]
For a common coefficient one uses the quotient of the field
characters as in \cite[(33.9)]{II}. The split presentation includes
the corrections to the field characters of \cite[(33.3)]{II}.

Since $B\geq 2b$, we
have $H\leq B$ and $3j_E>B$, where
$j_E=\min(\lceil B/2\rceil,B-\lfloor m_0/7\rfloor)$. The proof for
a quotient of order $l<j_E$ uses $2l<B$ and $7(B-b-l)>B-b$.
The powers $1-j$, $2\le j\le 6$, in its sums of inverse powers
are nonzero modulo six. The norm of degree seven is estimated
separately. In the visible norm case, $\delta\leq v$ and
$H+\delta<w$. Hence $2\delta<5B$, and the relative gain in the
nonconstant trace coefficient is $w-H-\delta>0$. The free orbit
has gain $7(w-H-\delta)+v>0$ before division by $49$. In the
equal-different ramified case just outside the last interval one has
\[
 H/7<r_0=\delta-w\le H/5,\quad
 2d\le H-5r_0,\quad 7d<H,\quad u_1\ge w-H-r_0\ge9H/5
\]
if $d=B-\lceil T/2\rceil\ge0$, with $T,u_1$ as in
\cite[\S33.7]{II}. These are the bounds for the reductions of
\cite[\S\S33.3--33.7]{II}. They leave \cite[(33.13)]{II}.
\end{proof}

\begin{proposition}[The last interval]\label{prime:narrow}
The comparison on the last interval \textup{(33.13)} of \II\
holds at seven, including $\delta=m_0/2$.
\end{proposition}

We follow the trace and norm calculation of \cite[\S\S33.6--33.11]{II}.
Write $\partial_U=U\,d/dU$, $I(h)=\partial_U h/h$ and $\ct$ for
the constant term. We keep the notation of those sections for the
series in the common parameter and their coefficient Frobenius.

On the last interval set $n=m_0-\delta$. We have
\[
 0<H\le B,\qquad w=(5B+H)/2,\qquad
 0\le w-v\le H,\qquad w-H\le\delta\le w+H/7 .
\]
Since $w-H-m_0/2=3(B-H)/4$, the closed half can occur only
for $H=B$ and $\delta=m_0/2$.

\subsection{The strict side of the half}
Suppose $\delta>m_0/2$. Keep \(\Delta=w-v,\ k=w-\delta,\ k_2=v-\delta\) and the symbols \(j,j_*,a_i,D,H',T\) of \cite[(33.23)]{II} and \cite[\S33.7]{II}.

\begin{lemma}[Precision in the two fields]
For $j>j_*$ the character sums cancel as in \cite[\S33.7]{II}.
For $j\le j_*$ one may solve the norm equation through $2n$ in
$L$, using field operations on $K$ only through $\max(c,n)$.
\end{lemma}
\begin{proof}
We have \(v,\delta>2B\), since \(v\ge w-H\ge2B\) and \(v=2B\) would force \(w>v,\delta\le v\). Also \(n,c\le 2B\). Thus the density calculation \cite[Lemma 33.7]{II} through \(2B\) is valid, including the norm parameter replacement, and the field digit operations on \(K\) through \(\max(c,n)\) are valid. In \cite[(33.24)]{II}, \(\delta/7>j_*\) when \(w=v\). For \(j>j_*\) in the totally ramified case, the argument with \(d=B-\lceil T/2\rceil\ge0\) uses \(7d<H\) and \(u_1\ge w-H+k\ge2B-B/7>H\). The strict and unramified cases accordingly use exactly the cancellations of \cite[\S33.7]{II}.

Suppose \(j\le j_*\). If \(w>v\), then \(j=0\). Otherwise \(8j\le H-k,\ j\ge-k,\ 7j\le H\). The last inequality is strict by \(7\nmid H\). Thus
\[
 a_1=\delta-7j\ge w-H\ge2B,\quad a_1>\max(n,c),
 \qquad 4a_1-7B-7j>0,\quad 4a_2>7c .
\]
Here \(n=2B\) would force the midpoint, and \(c=2B\) is excluded as above. One has \(6a_2>7D\) since \(D\le H\). The coordinate construction \cite[Lemma 33.8]{II} uses the actual digit series of \(C\) as target, solving formally in the seventh powers of the parameter of \(L\). The initial error bound \(7k+\delta=7D+a_2\) is below \(7w\), as follows from \(7k+\delta=w+6k\) and \(k\le B<w\). The coefficient at the first changed degree \(7D+h\) is nonzero and \(7h>7D+h\) for \(h\ge a_2\). Lift the solved parameter by digits in \(L\), where \(v_L(7)\ge7w>2n\). This gives the required equality through \(2n\). No multiplication of arbitrary unit series through \(2n\) in \(K\) is needed. In the norm calculation one may first increase the tame index prime to seven so that \(v_K(7)>c+2\) and \(v_E(7)>B+2\). This scales every strict margin. The separation of the two precisions is necessary since \(2n<w\) need not hold.
\end{proof}

\begin{lemma}[The cubic term of one norm]
The correction to the norm formula of \cite[(33.26)]{II} is
cubic in the truncated logarithm.
\end{lemma}
\begin{proof}
For $e_i=\epsilon_i-\epsilon_i^2/2+\epsilon_i^3/3$, the
additional term in \cite[(33.26)]{II} is
\[
 -\tfrac16\partial_U^2{\mathcal{C}}(I(\widetilde y)e_i^3).
\]
Indeed the coefficient for \(b\) insertions at degree \(h\) in the integrated trace is \((-1)^b h^{b-1}/b!\) on \([V^{7h}]I(\widetilde y)e_i^b\), by expanding \cite[(33.27)]{II} and integrating once by parts. For a prime use \(-\operatorname{Tr}e_i/7\) and integrate \(e_i^b\partial e_i\) as a derivative divided by \(b+1\). Terms of order four or more miss the required degree, since \(4a_i>7B_i\) for \(B_i=B,c\). In passing from the integral logarithm to the truncated one, products of length \(r\ge4\) have at least \(r-3>v_7(r)\) factors with zero reduction. This also shows that the norm ratio is in the range of \cite[(33.2)]{II}, since \(7\lceil a_i/7\rceil>B_i\).
\end{proof}

\begin{lemma}[Cancellation of the translated powers]
After subtraction the translated terms cancel. Modulo positive
powers only the quadratic and cubic terms remain.
\end{lemma}
\begin{proof}
Write $[P_i]=P_1-P_2$ and work modulo strictly positive powers.
The difference of the two norm expressions satisfies
\[
 \mathcal N\equiv
 \tfrac{m_0}2[F_ie_i^2]+\tfrac{m_0}6[(2F_i'+m_0F_i)e_i^3]
 .
\]
Take \(F_i=M_0D_i\) and its derivatives evaluated at \(u=V_0^7\) after differentiation. Then
\[
 \begin{gathered}
 {\mathcal{N}}=-[F_i e_i+F_i'e_i^2/2+F_i''e_i^3/6],\\
 [F_i e_i+(\partial_U+m_0)F_i\,e_i^2/2+(\partial_U+m_0)^2F_i\,e_i^3/6]\equiv0 .
 \end{gathered}
\]
The second formula follows by subtracting the two translated polynomials in \cite[\S33.10]{II}. To see the extra coefficient, differentiate in the formal increment \(e_i\) at \(Z\exp(-m_0e_i)\), subtracting the pure seventh power first. After multiplication by \(W_0 Z^{1-7}/m_0\) the derivative is the expansion of \(F_i(U\exp e_i)\exp(-6m_0e_i)\), and \(-6m_0=m_0\) in the residue field. Integration through degree three gives the asserted formula. The losses for the two translated polynomials are now controlled by \(4a_i>7B_i\), and the scalar-digit substitutions by \(\min(\delta,v,a_1)>\max(c,n)\). In particular the pure powers cancel to the required precision before the individual linear and higher terms are reduced.
Subtract the two identities and collect the quadratic and cubic
coefficients.
\end{proof}

\begin{lemma}[The error after Frobenius]
After coefficient Frobenius the extra term has the form
$\widetilde C^3J_3(U^7)$ of order at least $3a_1-7B$.
\end{lemma}
\begin{proof}
Here and below $\equiv$ discards strictly positive powers.
Put \(d=F_1-F_2,\ E_0=F_1e_1-F_2e_2,\ t=e_1-e_2,\ t_0=-\widetilde x/(m_0M_0(u))\). The quadratic bracket is \((E_0^2-F_1F_2t^2)/d\). Now \(\operatorname{ord}d=-7c+7j\), and the relation gives \(\operatorname{ord}E_0\ge\min(1,2a_1-7B)\). If \(2a_1>7B\) the quadratic and cubic contributions are already invisible. Otherwise the square divided by $d$ disappears by \(4a_1-7B-7j>0\). In the cubic terms replace \(e_1,e_2\) by \(-F_2t/d,-F_1t/d\). The error in each is \(E_0/d\) of order at least \(2a_1+7\Delta-7j\), so the first cubic error has order at least \(4a_1-7B-7j\). Subtracting the two generator series gives
\(t=t_0(1+m_0(e_1+e_2)/2+O(V_0^{2a_1}))\).

The leading quadratic has order \(2a_1-7B+7j\), so even an error of relative order \(2a_1-7j\) dies. Retain the linear correction inside this square, making the same linear replacements there. Every remaining cubic is \(\widetilde x^3\) times a series in \(V_0^7\). Applying coefficient Frobenius and \cite[Lemma 33.8]{II} gives
\[
 {\mathcal{N}}^{[7]}\equiv A^2/(2m_0Q)+E_3,\qquad
 E_3=\widetilde C^3 J_3(U^7),\quad \operatorname{ord}E_3\ge 3a_1-7B .
\]
The required precision of the leading quadratic is \(2n-H'\le2n\). The extra error in differentiating the two norm expressions has order at least \(4a_i-7B_i>0\), so the first two identities of \cite[(33.30)]{II} continue to hold.
\end{proof}

\begin{lemma}[The stationary evaluation]
The cubic term does not change the closed quadratic
coefficients or the constant term at the stationary argument.
\end{lemma}
\begin{proof}
Put \(q_0=n-H'=B-H+k+7j\). It is nonnegative since \(k\ge-j\). Direct substitution gives
\[
 3a_1-7B+q_0=3B/2+H/2-2k-14j
 \ge 3(B-H)/2+(H-k)/4>0 .
\]
Hence \((Q/A)\partial_U E_3\) has positive order. In differentiating the quadratic identity this proves \(Z_*+R_*Q\equiv0\) with \(Z_*=A+\partial_U A/m_0\) as in \cite[\S33]{II}. In the quotient formula use \({\mathcal{D}}_{\mathrm{tot}}=K_*^2/(2m_0Q)+E_3\), where \(K_*=A-Q\). Differentiating the original expression \({\mathcal{N}}^{[7]}-A/m_0+Q/(2m_0)\) gives \(\partial_U{\mathcal{D}}_{\mathrm{tot}}\equiv(1-R_*)K_*\). This argument does not discard a visible derivative of the cubic term.

If \(q_0>0\) then \(l=n,\ T'\ge n,\ 7T'/2>2n\). At \(s_*=K_*/D_0\), the correction has constant term \(\operatorname{ct}E_3 I(s_*)=\operatorname{ct}E_3 I(\widetilde C)=\operatorname{ct}(\partial_U E_3)/3=0\), since \(s_*/\widetilde C=1-Q/A\) through the required digits and \(q_0>0\). If \(q_0=0\) then \(H=B,\ k=j=0,\ n=c=T=B\). Here \(a_1=3B\), so \(E_3\) already has positive order. The quotient \(1-Q/A\) need not be a unit, but we do not use it. After the small-difference lemma \(l\ge3B/7\). The pole bound for \({\mathcal{D}}_{\mathrm{tot}}\) is \(2l-B\le l\), and \(T'=l\). Thus \(7l/2>B\) is enough for both logarithmic substitutions. The stronger test \(7T'/2>2n\) is unnecessary and does not follow from the given bounds. With these changes \cite[(33.33)]{II} and integration by parts give the two closed quadratic coefficients exactly as in \cite[\S33.11]{II}. The additive difference and the logarithmic evaluation of the square have zero constant term by the derivative identities there. This proves the assertion at strict inequality.

In \cite[(33.28)]{II} the input on the right is the formal series \(s=\widetilde y^{[7]}\). Realize it digitwise in \(K\) for evaluating \(\chi\). The series operations through \(2n\) are formal. When choosing a stationary coefficient, take its Laurent series first and lift it separately to the two fields. All uses of multiplication in \(K\) involve only the norm ratios through \(c,B\), the common character through \(l\le n\), or the additive evaluation through \(l\). The higher digits in the logarithmic derivative of \({\mathcal{D}}_{\mathrm{tot}}\) are formal on the \(L\) side. At the stationary argument one may prescribe those digits in the lift to \(L\).
\end{proof}

\subsection{The split calculation at the midpoint}
Suppose $\delta=m_0/2$. We have $H=B$, $m_0=4B$, $w=3B$ and
$\delta=2B$.

\begin{lemma}[A change of the last column]
One may realize the second type on a changed monic $g_1$
for which \cite[(33.7)]{II} holds with the original scalar.
\end{lemma}
\begin{proof}
The unique initial term of \(R=g-f\) is nonconstant since \(7\nmid2B\). The intermediate coefficient bounds give \(v\le2B\), and \(v\ge w-H=2B\), so \(v=2B,\ c=n=2B\). In particular \(H_K<0\). Use \cite[Lemma 33.7]{II} only through relative degree $B$, strictly below both differents and \(\delta\). In particular \(A=D_0\widetilde C\) has pole \(2B\), \(Q\) has pole $B$, and \(D_0\partial_U\widetilde C=m_0M_0(D_1-D_2)\) through the needed relative precision $B$. Here \(\ell=\ell_M\) is the last coordinate on the powers basis, and \(\psi_F\ell\) has initial density \(D_0\).

Choose a polynomial \(P_1\) of degree less than seven with \(z=P_1(M)/C\) of grade $B$ and initial \(-Q/A\). This is possible by the powers basis. Put \(g_1=g+P_1\), take its companion \(M_1\), and use \(R_1=R+P_1,\ G_1=R_1(\beta),\ C_1=R_1(M_1)\). Its leading polynomial is unchanged, so \(M_1\) is again minimal. The relative change from \(M\) to \(M_1\) has grade \(3B>m_0/2\). Thus the second type can be presented there with its actual scalar, as in \cite[Lemma 33.3]{II}. The relative change from \(\beta\) to \(M\) has grade exactly \(m_0/2\).

For \(Y\in K\) of grade at least $B$, \cite[\S33.4]{II} with the retained correction reads
\[
 \frac{\theta_M(1+Y)}{\theta_\beta(1+Y)}
 =\psi_F\big(-\ell(C(Y-Y^2/2))\big)
     \Psi^0\operatorname{ct}(Q\widetilde Y).
\]
Indeed the matched incremental matrix differs at grade \(\ge3B\), the field logarithms apply since \(7B>c\), and the paired correction contributes \(\operatorname{ct}Q\widetilde Y\) by integration by parts and \(\partial_U Q=-2m_0Q\). Multiplication by \(P_1(M)\) with the minus sign in this trace gives just the correction. For the corresponding \(Y_1\) at \(M_1\), the change \(Y_1-Y\) has grade at least \(4B\). Its trace contribution is identical in the two characters, since \(M-\beta\) has grade \(-2B\). The two first characters are defined on these increments by the same matching argument. Replacing \(M\) by \(M_1\) in the right side after adding \(P_1\) is legitimate since the relative change has grade \(3B\) while the remaining pole is at most $B$. This proves \cite[(33.6)]{II} for the new pair, and hence \cite[(33.7)]{II} for \(G_1,C_1\).
\end{proof}

\begin{lemma}[The split phase]
At the midpoint the residual split phase is
$\Psi^0\ct(-Q^2/(2A))$.
\end{lemma}
\begin{proof}
Write \(\dot P=X\,dP/dX\) and \(z(X)=P_1(X)/R(X)\). Use the rational derivative only to compute first variations of matrix products and inverses. First,
\[
 l_{K_1}(C_1)/l_K(C(1+z))
 =\psi_F\!\left(-\ell\big(\dot R_1(M)z/(1+z)\big)\right).
\]
Indeed the matching correction matrix has relative grade \(3B\). Its action is the strict trace against \(M\), with the centered implementer unchanged. A single insertion of \(M_1-M=-P_1(M)\otimes\ell\) gives the displayed term by cyclicity. Two insertions cost \(6B>m_0\). Second, \(\theta_\beta(1+z)/l_E(1+z(\beta))\) is the trace phase with argument
\(-\ell(C\dot z(M)/(1+z))\). This time the change has grade \(2B\), but each term already has the extra grade $B$ of \(z\), hence \(2\delta+B>m_0\). This also permits the replacement of \(\beta\) by \(M\) inside the one-insertion trace. For the rational function, expand the inverse by the identity for the difference of inverses. All increments of \(R\) relative to \(C\) have grade at least \(2B\), since the reduced monomials have distinct weights.

The sum of the two arguments is \(-\ell(\dot P_1(M))=-6\ell(P_1(M))\). The change of the additive term of \cite[(33.7)]{II} is \(7\ell(P_1(M))\). With the character ratio on \(1+z\) the remaining linear terms cancel. Consequently the split value relative to the unshifted right side of \cite[(33.7)]{II}, modulo prime-to-seven roots, is
\[
 \Psi^0\operatorname{ct}(A\widetilde z^2/2+Q\widetilde z)
 =\Psi^0\operatorname{ct}(-Q^2/(2A)).
\]
Only the initial of \(z\) enters, and the norm changes by a principal unit.
\end{proof}

\subsection{The arithmetic calculation at the midpoint}

\begin{lemma}[The last norm]
For increments of depth at least $B$, the last norm on $K$
contributes through degree two. The remaining trace terms have
degree at most three.
\end{lemma}
\begin{proof}
The compositum \(L=EK\) is totally ramified of degree 49, \(u_1=2B,\ u_2=9B,\ W_*=23B,\ S_0=26B,\ T=3B\), by the distinct breaks and the conductor sum. Write \(x=\beta-M\), so \(v_L(x)=-26B\), \(N_{L/K}x=C\). For \(v_Ly\ge B\) the intermediate norm increments in $E$ and $K$ have depth at least \(3B/7,10B/7\), so each is in the stated logarithm range. Products with a last norm are invisible except for the square of the last norm in $K$. The intermediate terms of total degree at least seven vanish since \(7B>T+\delta\). Through degree six they give the trace of the logarithm. Combining the traces leaves only degrees through three. The last norm on $E$ needs only its leading digit and may be read in $K$ using its norm there, since the two normalized uniformizers have the same initial in $L$. Thus with \(d=M_0(D_1-D_2)\), choose \(\lambda\) of series \(d/D_2\) through relative degree $B$. The remaining factor is
\[
 \psi_K(\lambda(Ny-(Ny)^2/2)),\qquad N=N_{L/K}.
\]
The added quadratic contribution from \(D_1\) is invisible since its corresponding pole is just $B$.
\end{proof}

\begin{lemma}[Trace density at the midpoint]
At the midpoint the additive character on $L$ factors through
the norm to $K$ on the range $v_L(y)\ge-24B$.
\end{lemma}
\begin{proof}
In the preceding notation there is a coefficient $c_*$ of
valuation $21B$ on $K$ such that
\[
 \psi_L(y)=\psi_K(c_*N_{L/K}y)\qquad (v_L(y)\ge-24B).
\]
Use the trace identity of \supp{5}{\S147.3} only through $B$. Write \(x=[d_2]\rho^{-S_0}\) since \(7\nmid S_0\), take \(t=N\rho\), and let \(q_1=I(\widetilde t)=-I(\widetilde C)/S_0\). Through $B$ the norm in the coordinates \(\rho,t\) raises digits to their seventh powers, because \(7B<u_2\). For the trace density the change of variables from \(U\) to \(t\) gives \(D_{K,t}=D_2/q_1\) after substitution. Applying last-coordinate duality to \(f(X+M)\) at \(x\) gives the ratio of the density on $L$ after coefficient Frobenius to that on $K$,
\[
 \widetilde c_*=(D_2/q_1)^6\widetilde C^{-6}
                        (M_0^6D_1/W_0)^7 .
\]
Indeed its derivative is \(f'(\beta)\), whose norm to $K$ is its norm to $F$. The latter agrees with the seventh power of the matched series to precision $B$, strictly below \(w,v,\delta\). The two density formulas thus apply with \(u_2\) in the top layer and unequal differents in the two bottom layers. Thus \(v_K(c_*)=21B\) and \(\psi_L(h)=\psi_K(c_*Nh)\) for \(v_Lh\ge-24B\).
\end{proof}

\begin{lemma}[The arithmetic phase]
At the stationary coefficient the quadratic term gives the
paired correction of \cite[\S33.5]{II}, and the cubic term gives
the residual split phase.
\end{lemma}
\begin{proof}
Choose \(z_1\) with \(c_*Nz_1/\lambda=1\) through $B$, possible by digitwise norming. Then \(v_Lz_1=-25B\). Applying the trace identity to the linear and square terms gives
\[
 \zeta(1+y)=\psi_L((x+z_1)(y-y^2/2)+xy^3/3).
\]
In the square the omitted part of the coefficient gains $B$, and the norm of \(1/2\) has the same residue as \(1/2\). This gives level \(3B\) and stationary coefficient \(x+z_1\). For the value at \(y=z_1/x\) one must retain the cubic. The exponent relative to \(\zeta(x)^{-1}\psi_L(x)\) is
\[
 -z_1^2/(2x)+z_1^3/(6x^2)
 \quad\text{under }\psi_L,
 \qquad
 -d^2/(2X)+d^3/(6X^2)
 \quad\text{under }\Psi^0\operatorname{ct},\qquad X=D_2\widetilde c_*\widetilde C.
\]
The first term needs relative precision $B$, the second just the leading residue. From \(D_0\partial_U\widetilde C=m_0d\) one gets \(q_1\widetilde C=-m_0M_0^7(D_1-D_2)/(S_0 W_0)\). Substitute into \(X\) and use \((-m_0/S_0)^6=1\) in the residue field. This gives
\[
 -d^2/(2X)=Qd/(2A)=Q I(\widetilde C)/(2m_0)
\]
through the constant term. This is the paired correction \(\kappa_\beta(G)/\kappa_M(C)\) required by \cite[\S33.5]{II}. The leading quotient \(d/A=\delta/m_0=1/2\) in the residue field gives \(d^3/(6X^2)=Q^2/(12A)\) at the constant term. Since \(1/12=-1/2\) in characteristic seven, this is precisely the residual split phase of the preceding calculation.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prime:narrow}]
For $\delta>m_0/2$ the stationary evaluation completes the norm
calculation of \cite[\S33.11]{II}. At $\delta=m_0/2$ the two phases
agree by the preceding calculations. The unshifted norms are \(G,C\), the additive trace is \(7\operatorname{tr}(\beta-M)\), and the Swan is \(T+W_*=26B\). Both shifts preserve the tame arguments. Applying the local return for primary values with the given tame tests finishes the comparison in this case.
\end{proof}

\begin{corollary}\label{rank7}
The assertion of Theorem~\ref{main} holds through degree seven.
\end{corollary}
\begin{proof}
The preceding calculation holds after every tame twist. On the Sylow
preparation the inducing fields and their coefficients remain fixed,
and one varies the two actual field characters. Thus the arguments of
tame variation agree. Return by \S\ref{preparations}, using
Propositions~\ref{invert} and \ref{diag} on a single class.
\end{proof}

\section{A primitive test of degree one}\label{lines}
\subsection{The reduction at the common slope}
We return to $m=7^a\geq49$ for the degree. We assume the full
correspondence through $m/7$ and the results of \S\S\ref{st:sec}--\ref{seven}.

\begin{lemma}[The common slope]
A primitive test of degree one reduces the comparison to a pair
of common slope $s=N/m$ with $7\nmid N$.
\end{lemma}
\begin{proof}
Divide both entries by the primitive test of one of them.
Its defining property gives the asserted slope for that member.
The comparison at distinct slopes settles the case in which the
other member has a different slope.
\end{proof}

Denote the entries by $X_1,X_2$. On a common preparation write
$k\le J$ for the least positive breaks of their wild inertia self
twists. Put
\[
 b=m/7,\quad R=m(s-k),\quad R_2=m(s-J),\qquad
 e=(m^2s-S_F(X_1,X_2))/m.
\]
In this section $e$ denotes the deficit.

\begin{lemma}[The range of the deficit]
It suffices to consider $e\ge k$ with $7s-6k\ge2k$ and the
exterior range for $0<e<k$. In the latter range one may
further assume $7\nmid S_F(X_1,X_2)$.
\end{lemma}
\begin{proof}
At $e=0$ use the two distinct initials as in \cite[Proposition 47.2]{II}.
At $e\ge k$ use \cite[Proposition 47.15]{II} if $7s-6k<2k$,
and the common direction below otherwise. For $0<e<k$ the exterior range is defined by
\begin{equation}\label{outside}
                (4+2/b)J+(1+1/m)e\ge5s .
\end{equation}
If this fails, the interior calculation of \cite[\S\S48.4--48.7]{II}
applies. The stronger mark inequality
gives $R>7k/6$ after sufficiently small tolerances. In estimating the
two reflected indices we use
\[
 \frac1{b-1}+\frac1m<\frac65\left(\frac1b+\frac1m\right)
\]
since $b/(b-1)+1/7\le7/6+1/7<48/35$. In the norm error in degrees
$7$ through $48$, a stabilizer orbit in the support has size a
power of seven and at most seven. Thus the intermediate field
in the two norm calculations has the required degree. From degree
$49$ on, the bound $49I>s-\Omega_i$ in the notation of
\cite[\S48.7]{II} suffices. Specialize with the other member fixed,
using the lower comparison on identical blocks.

In \eqref{outside}, $2e\le a_2=7s-6J$ would bound the left hand side
by $5s+(-1+4/7+1/m)e<5s$, as in the reduction of
\cite[Corollary 47.17]{II}. Thus the moving test of
\cite[Proposition 47.14]{II} applies when the pair Swan is divisible
by seven. We make this reduction before using any formula which
requires a prime-to-seven pair Swan. For a resulting pair satisfying
\eqref{outside} put $c=m(k-e)$. By \cite[Lemma 47.3]{II},
$0<c\le k$ and $7\nmid c$.
\end{proof}

Use the fields, power bases and characters of
\cite[\S\S47.4--47.7]{II}.
In particular the two cyclic fields are $K_i$, their compositum
is $W$, the inducing blocks are $C_i$, and the blocks over $W$
are $V_i$. The common character on $W$ is denoted by $T$.
The quantities $t,n$ in the next calculations are in the units
of the common presentation of \cite[(47.18)]{II}.

\subsection{A common first direction}

Suppose $e\ge k$ and $a=7s-6k\ge2k$. Use the notation of
\cite[Theorem~48.3]{II}. Put $r=a-k$, so that $R=br$.

\begin{lemma}[The logarithmic threshold]
The lower members admit presentations with logarithmic rule
above $\theta=(r+k/b)/7$ in $K$-units. The upper prescription
holds above $\theta/7$ in ground units.
\end{lemma}
\begin{proof}
The bound $2a/7<r/2$ used in \cite[\S48.3]{II} fails for
$2k\le a\le7k/3$.
For each lower member use the presentation \cite[Lemma 48.6]{II} with the logarithmic rule above \(\theta\) in $K$ units. Its proof is independent of \cite[Theorem 48.3]{II}. Indeed it uses the lower calibration argument \cite[\S47.9]{II}, the elementary norm estimate, the first mark and the last-column change. Here \(R\ge bk>7k/6\). The initial rule through all grades above \(ba/7\) already includes the grades above $R$. For any alleged loss just after \(j<k\) the available grade \(B_j=ba-bj>R\) has \(2B_j>B_j+j,\ ba-j>ba/2\), and \((h-1)B_j>7^{v_7(h)}j\) for \(h\ge2\). Thus the linear cancellation of the self twist proof applies. The orbit persists through $k$. Edits at grade \(i\le R\) in $B$ units gain \(ba-i\ge bk\) and preserve the positive coefficient bounds \((b-h)k\) in the normalized polynomial at the root. Hence the trace threshold is at most \(R+k\) in $B$ units throughout. Descending through grades \(7i>R+k\) by the last-column pairing gives the claimed rule. On tame extension the omitted logarithmic norm terms have grade above this trace threshold, so the lower rule persists. The transported conjugate presentations use the compensating additive scale.

We have \(2\theta\le16r/49<r/2\) and \(\theta\le a/7\). In \cite[Lemma 48.2]{II} the three inequalities hold because \(L_0=6R/7,\ R\ge bk\) and \(R\ge ba/2\). In particular \(L_0>2ba/7,\ 2L_0>R+k,\ 2(L_0-k)>R\). The standard calculation therefore retains the actual coefficient and scalar under every multiplication of order at most \(2b\theta\). On the retained upper field the prescription holds above \(\theta/7\) in ground units by trace.
\end{proof}

\begin{lemma}[The converse at lower degree]
If the lower order $d$ exceeds $2\theta$, the actual
coefficient gain equals $a-d$.
\end{lemma}
\begin{proof}
For the converse part of \cite[Lemma 48.1]{II} at the lower rank write \(d=(S-b(b-1)a)/b\), and let $g$ be the coefficient gain. Suppose \(d>2\theta,\ g\ge a-2\theta\). On a sufficiently fine tame grid insert a third monic of gain \(g_0\) satisfying
\[
              \max(k,a-d)<g_0<a-2\theta .
\]
The interval is open and nonempty since \(2\theta<r\). One reduced coefficient realizes this weight, by the distinct power weights. The gain relative to either original monic is \(g_0\). In the normalized polynomial at a root, a change of the coefficient of a fixed power has all positive Taylor coefficients of relative grade at least \(bg_0>bk\) in field units. For unchanged coefficients the barriers persist termwise by distinct power weights, also on replacing the root by the new one of the same valuation. Thus the new field is transitive through $k$ by the same root-contact criterion as in \cite[Lemma 48.6]{II}. Its trace threshold against the coefficient is at most \(r+k/b\) in $K$ units. Consequently the logarithm through degree six gives an actual character above \(\theta\). It has the required closed-half prescription by \(3a/2>a\) and extends to a full scalar with the centered normalization. The forward implication of \cite[Lemma 48.1]{II}, which uses only the bound by the separating half, gives order \(a-g_0<d\) against both members. This contradicts the split ultrametric after tame scaling. Hence \(g<a-2\theta\) and the actual gain is \(a-d\).
\end{proof}

\begin{lemma}[Comparison in a common first direction]
For $e\ge k$ and $7s-6k\ge2k$ the comparison holds.
\end{lemma}
\begin{proof}
Separate the lower distances of \cite[Theorem 48.3]{II} at \(2\theta\). If all \(d_i>2\theta\), apply the converse just proved to each lower pair. In the notation of \cite[\S48.3]{II} we get
\[
    7(s-h)=\sum_i d_i-6r>2\theta .
\]
Indeed either all \(d_i\ge r\) or exactly one is smaller with the other six equal to $r$. The forward implication at the upper level now applies on the original presentations. The products of the lower arguments are the two evaluations of the opposite upper monic with the signs of \cite[\S48.3]{II}. The scale factors cancel by the determinant and the linear additive terms agree by trace. The equality of tame representatives and \cite[Theorem 12.2]{II} remove the fourth-root discrepancy.

Otherwise reindex so \(d_0\le2\theta\) and take the actual label \(\eta\) of order \(bd_0\) by projection at the lower minus entry. The same label is retained in the induction. The six remaining comparisons have distance $r$, so \(\eta\) is trivial on their entire closed halves by \(2b\theta<br/2\). Multiplication of their ratios gives \(\eta(Z)^{-1}\) for \(Z=\prod_{i\ne0}U^{\sigma^i}(\alpha)\). The identity comparison contributes the quotient of the Tate factors on the common field as in \cite[\S48.3]{II}. Differentiating \(P=\prod_i U^{\sigma^i}\) at \(\alpha\) gives \(P'(\alpha)=Z D_0^{b-1}Q'(M)\), so the last coefficient functional has precisely the multiplier \(Z^{-1}\) in the upper additive character. This proves equality with the upper Tate quotient on the actual characters. Restore the diagonal.

For inducing characters differing by an unramified character of order seven the distances on the degree-seven unramified extension are all equal and at least $r$. The calibrated prescriptions pass there by the trace bound just verified. The comparison over the original field has one Mackey term, and the two norms of its arguments give the full conjugate products since each unramified group acts transitively on the other step. The additive traces acquire the common multiplier seven. Tame tests and the primary return proceed as in \cite[Theorem 48.3]{II}. No extraction of a root of the original central value is required.
\end{proof}

\subsection{The variation above the half}

Return to $0<e<k$ under \eqref{outside}, with pair Swan prime
to seven. Suppose $m=49d$ with $d\ge7$.

\begin{lemma}[The two variation ranges]
In range \textup{(i)} of \cite[(47.18)]{II} the comparison
holds. In range \textup{(ii)} one has $k=J$, $5k\le7c$ and
the estimates \eqref{ln23e1}.
\end{lemma}
\begin{proof}
For $c=k$ one has
$7(14-1/m)/5<19.6<b-2$. Thus that case lies in range (i)
of \cite[(47.18)]{II}. In this range $2t<n$ and the proof of
\cite[Theorem 47.10]{II} uses $g>u/2$ and $7(1-2/b)>5$.
Here $g$ is the auxiliary order of \cite[(47.19)]{II}.
In range (ii), $2t\ge n$, $k=J$ and $5k\le7c$.
Keep $b=7d$ and the notation $R=m(s-k)$, $c=m(k-e)$. The
hypotheses imply
\[
 c\le k\le7c/5,\quad k\le R<3k-c/5,\quad
 a=k+R/b,\quad u=c+7(k-c)+R/d .
\]
Put \(r=d(u-c)=R+7d(k-c),\ l=r+c,\ n=dc+r,\ t=r+c/7,\ G=n-t=(d-1/7)c,\ A=7t,\ v=7R-5c,\ h_0=\max(n/7,t-G)\). In this range \(2t\ge n\), or \(r\ge(d-2/7)c\).

We claim
\begin{equation}
 u<22c/5,\quad a<3c/2,\quad G>n/7,\quad h_0<6r/7,\quad
 0<v/7<\min(t/2,\ t-h_0,\ G,\ l/2,\ t-2n/7). \label{ln23e1}
\end{equation}
Indeed \(R<4c,\ u/c<1+14/5+4/7<22/5\). Hence \(G>n/7,\ G>(r+c)/7\) and \(n<6r\), giving the bound on \(h_0\). Also \(v/7<23c/7<24c/7\le t/2\), \(l>t\), and \(t-h_0=\min(t-n/7,G)\). For the last bound use \(7R<(98/5)c+3r/d\), by replacing \(k-c\) with \((r-R)/(7d)\) in the outside bound. Then
\[
 7t-2n-v=5r+(6-2d)c-7R
 >\left((5-3/d)(d-2/7)-2d-68/5\right)c>0 .
\]
The coefficient is \(3d-10/7-3+6/(7d)-68/5\), positive at seven and increasing thereafter.
The inequality \(v<n\) does not follow from these estimates. With \(d=7,\ c=100,\ k=108,\ R=300\) we have \(r=692,\ n=1392,\ t=692+100/7,\ v=1600\), and \(5R\le15k-(1+1/343)c\). Both \(R\) and \(c\) are prime to seven. This is a numerical example only.

With \(g=(1-1/b)c-\epsilon/d\), \eqref{ln23e1} gives \(g>\max(a/2,u/7)\), \(a-g<6c/7\) by \(a-u/7=6c/7\), and \(s-g<a-g<6k/7\). Thus \cite[(47.19)]{II} holds. In \cite[Lemma 47.8]{II}, \(s-u/7>13s/35>(u-s)/48\) by \(u<22s/5\). The other bounds there follow from \(u/7<c\) and \(7(k-c)\le2k<6c\). In \cite[\S47.9]{II} the threshold \(L_0=6r/7\) satisfies \(2L_0>r+c,\ 2(L_0-c)>r\) and \(L_0>n/7\). The proof of \cite[Lemma 47.11]{II} at its original cutoff uses \(G>n/7,\ h_0<6r/7,\ u<6c,\ 6dc>t\), all strict. No upper bound \(v<n\) is used in that proof.
\end{proof}

\begin{lemma}[Variation of an induced label]
In range \textup{(ii)} one probe admits a scalar variation of
order greater than $v/7$ preserving both induced coefficients and
multiplying the labels by the matched characters.
\end{lemma}
\begin{proof}
Keep all the probes in \cite[Lemma 47.11]{II}, including the fixed logarithm starting strictly above \(n/7\). To recover \cite[\S47.11]{II} take one of them with \(t'<t\) sufficiently close to $t$, \(Q'=Q+L\), and choose
\[
 \max(n/7,v/7)<j_*<\min(G,t/2,t-h_0,6r/7).
\]
Such a number exists by \eqref{ln23e1}, since \(n\le 2t,\ 6r/7>t/2\). Require also \(j_*<t'/2\). Refine the tame grid. Multiply the scalar of this one probe by an arbitrary character \(y\) of order at most \(j_*\), allowing tame and unramified characters. This need not preserve \cite[(47.28)]{II} above \(n/7\). We verify the effect on the two inductions.
The monic of the probe and the strict-half coefficient at its change of order \(t'\) have not changed. By \cite[\S47.9]{II} the induction to each \(K_i\) has the same coefficient \(b_i z'\), now with scalar \(\lambda'y\). Indeed the proof after the transitivity argument uses the probe scalar at \(ba/2\) and on the quotient at grades at least \(6r/7\). Both exceed \(j_*\), by \(l<ba/2,\ t<l\). The evaluation of the scalar at the main argument is kept on both sides. The first loss argument for the original $T$ does not concern this variation. The lower inverse provides the actual changed entry.

In the label \(\Phi_i'\) at \(C_i^0\) the variation is simply \(y_E\) transported by matching the powers \(z'\mapsto z\). In fact the induced monic has gain \(>\ell=(b-1)c\), and this exceeds \(l\) by \(2(a-g)<a\) and \(b(a-g)>l\). In the common exact presentation the strict multiplier for a matched field element is the same before and after varying the scalar. Thus its quotient is the value of $y$ on the matched element, also for a prime. Matching powers of \(b_i z\) over \(K_i\) gives the same identification to precision \(j_*\) as matching powers over $W$. The identification over $W$ fixes $W$ and respects products through \(G>j_*\). Use distinct valuations modulo $b$ of the powers of \(b_i z\) to compare the maps.

For every \(h\in E^\times\), \(\operatorname{Nr}_{D_i/E}(J'_i h)\) equals $h$ through relative $E$-grade \(j_*\). To see this, write $h$ in powers of \(b_i z\) over \(K_i\). In \(D_i\) units a norm differs from the seventh power by relative grade at least \(6r\), by the cyclic norm bound. The relation for \(\theta_i\) permits the same precision when replacing \(\theta_i^7\) by \(b_i z\). For coefficients the root identification gives \(6bc\) in \(D_i\) units. The mixed seventh-power terms cost at least \(v_{D_i}(7)\). All three gains are \(>7j_*\), by \(j_*<6r/7,\ r<bc\) and the cyclic bound. Distinct valuations prevent any loss on addition. This proves the assertion for arbitrary valuations. Consequently the varied label is \(((xy_E)\circ\operatorname{Nr}_{D_i/E})\circ J'_i\), directly from the original \cite[Proposition 47.12]{II}. Its order is at most $l$. This avoids proving any logarithmic assertion for all probes at a new cutoff.
\end{proof}

\begin{lemma}[Recovery of the monic]
The preceding variation determines the monic and the
multiplicative isometry through $v$, even when $v\ge n$.
\end{lemma}
\begin{proof}
The scale change in \cite[(47.31)]{II} still holds because both determinant orders on $W$ are at most \(u<6c\), and the varied determinant changes by \(y|_{W^\times}=y_E|_{W^\times}\). Apply that equality of factors with the varied probe. On the first side the response is \(y(-f(z'))\), on the other \(y_E(-P(-L(z)))\). Here \(t'/2>j_*\) makes the comparison at the separating coefficient unchanged. The error on the ordinary coefficient of $x$ has gain at least \(\min(t/2,t-h_0)>j_*\). These are exactly the responses required in \cite[\S47.11]{II}. Since \(7j_*>v\), the monic and hence the multiplicative isometry through $v$ follow by the distinct weights argument there.
\end{proof}

\begin{lemma}[The last character ratio]
The original probes determine the last character ratio in
range \textup{(ii)}, including the grades $t'\le2n/7$.
Consequently the comparison holds in this range.
\end{lemma}
\begin{proof}
For the final ratio of \cite[\S47.11]{II}, the inequality
$2t\ge n$ need not imply $2n/7<t/2$.
For \(t'>2n/7\) keep the given successor at \(t'\). For \(t'\le2n/7\), including \(L=0\), put the probe on the field of $Q$ by the deep change, since \(n-t'>n/2\). Its scalar quotient has order \(j\le2n/7\), by the matched trace calculation above that cutoff. If \(j=0\), allow the tame or unramified character at the unchanged coefficient. At positive $j$ give this same probe an actual successor of $Q$ at $j$. Explicitly take the quadratic coefficient of the relative character on the closed half at $j$ for the last-coordinate additive functional. Represent it, with the sign of the change, by a reduced \(L_0(z)\) of valuation \(-(d-1)n-j\). Use \(Q+L_0\) with its actual scalar. The gain \(n-j>n/2\) preserves the groups, the change of matched increments has grade at least \(I+n-j>n/2\) for \(I\ge j/2\), and the replacement inside the relative trace loses no digit since \(I+n-2j>0\). This is the last-column proof of \cite[Lemma 33.3]{II}, which uses only the one-step powers basis and works in this degree $d$.

The successor order is \(j<t\). The separated factor at $t$ therefore gives the ratio on \(Q(\beta)+L_0(\beta)\). It has the same \(\Lambda\)-value as \(Q(\beta)+L(\beta)\), since each relative increment has B-grade at least \(7(t-2n/7)>v\) by \eqref{ln23e1}. The character \(\Lambda\) is trivial at the separating half since \(v<A/2\). This proves \cite[\S47.11]{II} for the entire original probe family, even when \(2n/7\ge t/2\).

Use the original realization of all \(x\) of order \(<t\), without any enlarged variation, and the last-coordinate identity and interior recognition in \cite[\S47.11]{II}. Only \(\min(t/2,t-h_0)>v/7\) and \(7G>v\) are needed at this step. The resulting comparison includes the actual prime values and all the same tame tests. This proves the comparison in the indicated range.
\end{proof}

\subsection{Equal first marks in degree forty-nine}
For $m=49$ the common witness in \cite[\S47.14]{II} is a line.
We keep the notation of that section and \cite[\S49.6]{II}.

Here \(k=J,\ 0<e<k,\ 7\nmid S_F(X_1,X_2)\), and \cite[(47.6)]{II} holds. Put \(c=49(k-e),\ R=49(s-k)\). Thus \(0<c\le k,\ 7\nmid c,\ k\le R<3k\). The line predecessor on the compositum has
\[\begin{gathered}
 a=k+R/7,\quad n=u=R+7k-6c,\quad r=u-c,\quad
 G=6c/7,\\ t=u-G,\quad \ell=6c,\quad L=R+k,\quad
 A=7R+49k-48c,\quad v=7R-5c .
\end{gathered}\]

In \cite[\S49.6]{II} the relation $(11/7)(5/7)=55/49<7/5$
leaves an interval in
which the two upper corrections must be compared.

\begin{lemma}[Small $R$ at equal marks]
If $c\ge5k/7$ and $R<11c/7$, the comparison holds.
\end{lemma}
\begin{proof}
Use \cite[Proposition 47.16]{II}. Indeed \(r/c<11/7+14/5=153/35<5,\ u<6c,\ a/c<7/5+11/49<12/7\). Hence \(g=6c/7-\epsilon>\max(a/2,u/7)\) and \(a-g<6c/7\) for sufficiently small positive \(\epsilon\). Also \(v/7<G\) and \(v/7<t/2\) by \(R<11c/7\) and \(r\ge R\). We have \(u/7<t/2\) by \(u\ge2c\). Choose the indicated \(j_*\) above both \(u/7,v/7\) and below both \(G,t/2\). For \cite[Lemma 47.8]{II} the last dominance bound follows from \(s-u/7>s/7>5s/48>(u-s)/48\). The two inductions retain the field corrections, as in \cite[Proposition 47.16]{II}. These estimates justify the numerical uses in \cite[\S49.6]{II}.
\end{proof}

\begin{lemma}[The upper induction]
Outside the preceding case, $R>7k/5$ suffices for the
comparison by the upper induction.
\end{lemma}
\begin{proof}
Use the argument of \cite[\S49.6]{II}, including its verification of the compositum when \(c=k\). We have \(u-2a=5R/7+5k-6c>0,\ v-2L=5R-5c-2k>0,\ A-v=49k-43c>0,\ A-4L=3R+45k-48c>0\). Further \(7u>18c\), since \(7R+49k>60c\) follows either from \(c<5k/7\) or from \(7R\ge11c\), with equality in the latter impossible as \(7\nmid c\). Hence even on the large trial branch the cutoff \(A/4>L\) suffices. The literal upper rule uses \(6R/7>L/2\), precisely \(5R>7k\). At small relative order the lower half \(v/2>L\) suffices. In the large trial before equality of measured and computed orders one uses \(I\ge v'/2\ge A/4\) and \(5I>6c\). The proof of \cite[\S49.3]{II} at that trial uses only these inequalities and \(2I\ge v'\). No hypothesis \(v<A/2\) is required here.
\end{proof}

\begin{lemma}[Equality of the upper corrections]
Outside the small-$R$ case, the comparison also holds for
$k\le R\le7k/5$.
\end{lemma}
\begin{proof}
Suppose \(k\le R\le7k/5\). Then either \(c<5k/7\) or \(c\le7R/11\), hence always \(5R>7c\). In the first case use \cite[\S49.6]{II} directly. For the second case assume \(5k/7\le c\le7R/11\). In particular \(R\ge55k/49>k,\ c\le49k/55<k\).
\[
 \begin{aligned}
 u-2a&\ge5k-(42/11-5/7)R>0,\\
 7u-3\ell&\ge49k-(420/11-7)R>0,\\
 A-2v&\ge49k-(266/11+7)R>0,\qquad
 v/2>R+c,\quad A/4>L.
 \end{aligned}
\]
In the first case the inequality in \cite[\S49.1]{II} is also strict, since \(49k-38(5/7)k=153k/7>21k\). For general degree \(m\ge343\) the same bound only increases.

The stronger estimate \(u>(3-2/7)a\) from \cite[\S49.6]{II} is dispensable in the second case. In \cite[\S49.3]{II}, \(d=1,\ l=u>2a,\ 7u>3\ell\) give the linear norm calculation, the cut \(j/2>u/7\) near \(t>2u/3\), and the predecessor estimate \(3A/2>7u\). Calibration through $k$ follows from \cite[Lemma 49.1]{II}. For \(I\ge v/2\), \(5I>6c\) suffices in \cite[\S49.3]{II}. In the preliminary trial with \(v'\ge A/2\), use \(I\ge A/4>L\) as above. If \(I\le L\) in the actual comparison then
\[
 7(L-I)<7(k-c)\le2k<6c,\qquad A-2I\ge A-2L>2k .
\]
Thus the calculation and cancellation of the extra norm in \cite[\S49.4]{II} apply since \(I-R-c>0\).

For \cite[\S49.5]{II} only the first derivative and the seventh power occur. Their respective losses are \(q_1=k-5R/7<k-c,\ q_7=7q_1<7(k-c)\). The denominator gain \(g_0=7k-37c/7\) exceeds \(q_7\) by \(5R-37c/7>0\), and is positive. The first derivative gain beyond the individual bound is \(k-c>q_1\). The displacement gain \(\theta=6(k-c)\) exceeds \(q_1\). On changing the first factor of the seventh-power term the gain is \(6R/7+\theta>7(k-c)\). The change of the power itself has gain at least \(\min(7\theta,w(7)+\theta)>7(k-c)\) in the weight of \cite[\S49.5]{II}, by the cyclic bound. The order required by \cite[\S49.5]{II} is therefore strict. This proves equality of the two corrections using \cite[\S49.5]{II} and the generating tests. The scalar products and trace in \cite[\S49.6]{II} now give the desired comparison.
\end{proof}

\subsection{Unequal first marks in degree forty-nine}
In \eqref{outside} let $m=49$ and $k<J$. The first mark
calculation gives $c=k$ and $e=48k/49$. We retain both
logarithmic norm terms. Estimating the two field characters
separately would impose an additional lower bound on their
orders. We follow \cite[\S50]{II} for the definitions of the
coefficient fields and the ordered pair.

Use the notation of \cite[(50.1)]{II}, in particular \(m=49,\ e=48k/49,\ x=R/k,\ y=R_2/k,\ w=(x+6y)/7\). Here $e$ is the deficit. Write
\[\begin{gathered}
 J/k=1+(x-y)/49,\quad U/k=1+x,\quad q=U-R_2,\quad u/k=1+w,\\
 t/k=w+1/7,\quad a_2/k=1+w/7,\quad A=7t=U+6R_2 .
\end{gathered}\]

\begin{lemma}[Reduction for unequal marks]
For unequal first marks it remains to prove the comparison
when $5R_2\le7J$ and $w>11/7$.
\end{lemma}
\begin{proof}
The outside bound gives \(5w\le14-1/49\), so \(w<2.8\). One must also use \(y\ge J/k\), giving \(y\ge(49+x)/50,\ w\ge(8x+42)/50\), hence \(x<12.25\). This proves \(U<14k,\ 2e>s,\ 2e>a_2\).
These estimates suffice without the tighter bound $w<2+5/7$.

For \(u<3G\), where \(G=6k/7\), one has \(x+6y<11,\ x<5\). Hence \(a_i\le a_1<2G,\ u<18k/7,\ l_i\le U<6k,\ v<A/2\) and
\[
 \max(v/7,u/7)<\min(G,t/2).
\]
In addition \(r_i\ge R_2>k\) and \(t-G<G\). Choose \(j_*\) also above \(t-G\), possible since \(t<2G\). This gives the bounds for \cite[Proposition 50.1]{II}, including \(h_0<6r_i/7\), and the upper equation has cutoff \(R+7k+49\epsilon<N/2\). Use that proof with these bounds. If \(u\ge3G\) then \(w>11/7\), strictly since \(7u=18k\) is impossible on the integral preparation with \(7\nmid k\). This gives all inequalities in \cite[Proposition 50.3]{II}, including \(v/2>u\) by \(5u>12k\). The arguments up to and including \cite[Lemma 50.2]{II} use these bounds. When \(5R_2>7J\) the inequalities of \cite[\S50.3]{II} follow there directly, since its two critical excesses are \(5R_2-7J\) and \(7(5R_2-7J)\).
\end{proof}

\begin{lemma}[The critical inequality]
For $5R_2\le7J$ and $w>11/7$ we have $U/2>t$.
The constant, trace and free orbit errors of
\cite[Lemmas~50.4 and 50.6]{II} have strictly positive gain.
\end{lemma}
\begin{proof}
Suppose \(5R_2\le7J\) and \(w>11/7\). Then
\[
 y\le(7+w)/6,\quad x\ge6w-7,\quad U/(2k)\ge3w-3>w+1/7=t/k .
\]
We use $U/2>t$ throughout, without assuming either $U/2>u$
or $q>u$. Also
\[
 5U>12R_2,\quad 12q/7>U,\quad 6(q-k)>U,\quad
 6q>A-t,\quad t>a_2,\quad 7(a_2-e)=t .
\]
Indeed \(5U/k\ge30w-30>14+2w\ge12y\), and \(6(q-k)-U=5U-6R_2-6k>0\). Further \(6q-A=5U-12R_2>0\). Together with \(U<14k\), these prove \cite[\S50.4]{II}. In particular \(e+7U/(2m)>a_2\) holds even on the closed half. In the proof of \cite[Lemma 50.4]{II}, \(6q/7>U-u\) follows from \(7u=U+6R_2+6k\). The errors for the constants, the trace of the norm and all free orbits in \cite[Lemma 50.4]{II} and \cite[Lemma 50.6]{II} thus have the required strict gains. The nonfree orbit in \cite[Lemma 50.4]{II} still has residual grade \(I-u\), and that lemma still concerns \(I>u\).
\end{proof}

\subsection{The two norms at the closed half}
Assume $5R_2\le7J$ and $w>11/7$.
Keep \(E=E_1,\ K=K_2,\ D=B_2[\nu],\ \theta=j_E(\alpha),\ g(S)=S^7+dS\), with polynomials $P$ and $Q$ over $K$ and \(G_0=Q-P\) as there. Use \(\chi'=\chi\circ N_{E/H}\) and \(\eta'=\eta_2\circ N_{D/B_2}\). The measurements \cite[\S50.5]{II} and \cite[\S50.6]{II}, together with \cite[Lemma 50.6]{II}, are unchanged.

\begin{lemma}[The seventh elementary function]
At grades at least $U/2$ the two seventh elementary functions
have the same trace modulo $\mathfrak p_F$. On the $E$ side
this trace is the trace of the norm minus the norm of the trace.
\end{lemma}
\begin{proof}
Take a polynomial \(Y\) of degree \(<m\) over $K$ with \(I=v_EY(\theta)\ge U/2\). By distinct power weights it has the same valuation at \(\nu\). For \(1\le j\le6\) set
\[
 T_E=\theta Y(\theta)^j,\qquad T_D=\nu Y(\nu)^j,\qquad i=jI .
\]
Both valuations are \(-N+i\). Write \(\equiv\) for equality modulo \(\mathfrak p_F\) between $F$-valued quantities. Let \(e_7^{E/K}\) denote the seventh elementary function on all 49 embeddings over $K$, and similarly for $D$. Then
\begin{equation}
 \begin{aligned}
 \operatorname{Tr}_{H/F}N_{E/H} T_E
 -N_{K/F}\operatorname{Tr}_{E/K}T_E
 &\equiv \operatorname{Tr}_{K/F} e_7^{E/K}(T_E)\\
 &\equiv \operatorname{Tr}_{K/F} e_7^{D/K}(T_D)\\
 &\equiv \operatorname{Tr}_{B_2/F}N_{D/B_2}T_D .
 \end{aligned} \label{ln25e1}
\end{equation}
For the first line use the two groupings of the seventh elementary function on the 343 labels of $E$ over $F$. This is the orbit argument of \cite[Lemma 50.6]{II}, which works for any element of $E$ of valuation \(\ge-N\). In the seven groups over $K$ the single occupied group gives the displayed trace, and the seven singletons give the norm of the trace. Every other distribution has a free orbit on the groups and at least two proper nonempty parts of sizes below seven. In the regular elementary abelian action each such part gives gain at least $e$ in $K$. Thus \(2e>a_2\) kills the orbit sum. In the 49 groups over $H$ the single occupied group gives the trace of the norm. A free distribution with at least two occupied groups gains at least \(12q/7\) in $H$ before its last trace. This exceeds $U$. A distribution with a nontrivial stabilizer consists of seven singleton parts in an orbit. The extra trace gain is \(42k\) in $H$ and \(6(q-k)>U\) suffices. These ideal estimates can be tested after the unramified preparation of \cite[\S50.2]{II}.

For the middle line the multiplication matrices of the two variables in the power bases differ by relative $K$-weight at least $e$ by \cite[\S50.5]{II}. The difference for a fixed polynomial in them has at least that same gain over its minimum weight, also for \(\theta Y^j\) versus \(\nu Y^j\). A principal minor of size seven has equal row and column weight sums. Changing one or more entries therefore gives $K$-weight at least
\[
             -7s+7i/m+e .
\]
Its trace to $F$ vanishes modulo \(\mathfrak p_F\), since \(7s-6J=a_2\) and \(i\ge U/2>t=7(a_2-e)\). This argument uses no division by seven.

This proves the first two congruences in \eqref{ln25e1}.
\end{proof}

\begin{lemma}[The second norm trace]
The trace of the seventh elementary function on $D$ is congruent
to the trace of the norm down to $B_2$.
\end{lemma}
\begin{proof}
For the last line of \eqref{ln25e1} group the 49 labels of $D$ over $K$ in seven groups over \(B_2\). A single occupied group gives the indicated norm and trace. In a mixed distribution each occupied group has size from one to six, so that the cyclic trace in \(D/B_2\) gives an additional \(6R_2/7\) in \(B_2\) per occupied group.

For the ideal estimate only, pass to the fixed field of wild inertia in the normal closure of \(B_2/K\). This extension of $K$ is tame. The wild group on the seven labels is transitive through $J$ by \cite[Lemma 49.1]{II}, hence cyclic regular since it is a seven-subgroup of the symmetric group. A nonconstant distribution of the seven sizes therefore has orbit size seven. Its sum is a trace of the product of the elementary functions, gaining at least \(6J\) in the original \(B_2\) units. The tame index multiplies the breaks and the valuations together. Thus in $K$ units the orbit sum has valuation at least
\[
          (-N+i+12R_2/7+6J)/7 .
\]
After adding the trace gain \(6J\) from $K$ to $F$ this gives \((i+5R_2/7-J)/7>0\), since \(i>t>a_2>J\). The one constant distribution consists of seven singletons. Its gain from the seven inner traces is \(6R_2\) in \(B_2\), so the bound in $K$ after adding \(6J\) is \((i+5R_2-7J)/7\). This too is strictly positive, since
\[
 (i+5R_2-7J)/k\ \ge\ (5w+6y-13)/2 >3/7
\]
by \(i\ge U/2,\ w>11/7,\ y>1\). This proves \eqref{ln25e1}.
\end{proof}

\begin{lemma}[The character quotient]
On the closed half the quotient of the two actual characters
is given by the difference of the traces with coefficients
$g(\theta)$ and $g(\nu)$.
\end{lemma}
\begin{proof}
We compare the two scalars in \cite[\S50.6]{II} through their
quotient. Write \(\mathcal L(Y)=\sum_{j=1}^6(-1)^{j+1}Y^j/j\). The cyclic norm logarithm calculation in \cite[\S47.6]{II}, before converting the fixed monomials with an adjoint, gives
\[
\begin{aligned}
 \chi'(1+Y(\theta))=&\ \psi_F\big(
 \operatorname{Tr}_{E/F}(\alpha\mathcal L(Y(\theta)))+
 \operatorname{Tr}_{H/F}(\alpha\mathcal L(N_{E/H}Y(\theta)))\big),\\
 \eta'(1+Y(\nu))=&\ \psi_F\big(
 \operatorname{Tr}_{D/F}(\beta\mathcal L(Y(\nu)))+
 \operatorname{Tr}_{B_2/F}(\beta\mathcal L(N_{D/B_2}Y(\nu)))\big).
\end{aligned}
\]
Indeed, for a base prescription above \(b/7\) and a cyclic step of break $h$ the required inequality is \(7I>7b-6h\). In the first line \(b=U,\ h=q\) and the right side is $A$. In the second \(b=R_2+J,\ h=R_2\) and it is \(7a_2\). Both inequalities hold. In particular the fixed monomials of degree fourteen at the closed half are retained. For an explicit check, expand the logarithm as ordered products of nonempty subsets of the conjugates. In degrees below seven this gives the trace logarithm. Above or at seven free orbits gain \(6h/7\) over $I$, and a fixed monomial with nonfixed ordered list has coefficient divisible by seven. Only the lists consisting entirely of the full subset remain.

In the first trace replace \(\alpha\) by \(\theta^7\) since \(6q+I>A\). In the second term of that line replace \(\alpha\) by \(N_{E/H}\theta\) since \(6q/7+I>U\). On $D$ we have \(\beta=g(\nu)=N_{D/B_2}\nu\). By \cite[\S47.7]{II},
\[
 \psi_F(N_{K/F}\operatorname{Tr}_{E/K}T_E)
 =\psi_F(\operatorname{Tr}_{E/F}(dT_E)),
\]
since \(v_K\operatorname{Tr}_{E/K}T_E\ge(i-U)/m>-6J/7\). Hence \eqref{ln25e1}, term by term, combines the two extra norm terms to give exactly the missing \(d\theta\) contribution. The denominators $j$ are units. In the adjoint identity division by $j$ on additive values is legitimate by uniqueness of $j$-th roots in the seven-primary group. Thus
\begin{equation}
 \frac{\chi'(1+Y(\theta))}{\eta'(1+Y(\nu))}
 =\psi_F\left(
 \operatorname{Tr}_{E/F}(g(\theta)\mathcal L(Y(\theta)))-
 \operatorname{Tr}_{D/F}(g(\nu)\mathcal L(Y(\nu)))\right). \label{ln25e2}
\end{equation}
\end{proof}

\begin{lemma}[The stationary coefficient]
The character $\Lambda$ has order $U$ and the quadratic
prescription on the closed half. The standard tests then give
the comparison for unequal marks.
\end{lemma}
\begin{proof}
The definition of \(\Lambda\) in \cite[\S50.6]{II} is independent of the representative by the original division argument. Only grades \(\ge me>u\) occur there. For the closed half use \eqref{ln25e2}. In the difference of the traces the companion column difference contributes
\(\ell_P(G_0(g\mathcal L(Y))')\), by cycling the single changed entry. Products of two changes vanish under the character since \(2e>a_2\). Replacing the logarithmic derivative by \(Y'/(1+Y)\) costs gain \(e+7I/m>a_2\). The derivative correction in \cite[\S50.6]{II} cancels this summand. The \(7S^6\) term in \(g'\) is invisible by \(v_K(7)>a_2\), leaving
\[
 \Lambda(1+Y(\theta))=\psi_K\ell_P(G_0(\theta)(Y(\theta)-Y(\theta)^2/2)).
\]
Here \(3I>U\), and \cite[\S50.5]{II} gives exact order $U$. All the identities are on actual characters and work on every required tame preparation.

In \cite[Proposition 50.7]{II} the construction by projection uses \(U<N/2\), and the two errors at the center use \(42J>U,\ 42J>R_2+J\). The norm error \(B_c\) has grade at least \(6q/7>U/2>a_1\) since \(5R>7k\). Also \((U/2+6k)/7>s\) by \(5R>7k\). These are the inequalities needed for the ordinary standards, including the common fourth root and the interior identification. At the stationary argument the last derivative terms vanish by \(e+6k/7>a_2\) and the cyclic break bound. The stationary comparison with \cite[\S50.6]{II} is therefore valid with the same Swan exponent, tame representatives and primary return. This concludes the proof for the different marks.
\end{proof}

\subsection{Conclusion for a primitive character}
\begin{proposition}[Comparison with a primitive character]\label{linethm}
If either entry admits a primitive test of degree one, the pair
comparison holds in degree $m$ on all the indicated fields.
\end{proposition}
\begin{proof}
In the notation
of \cite[Corollary 47.17]{II}, the common direction and the two norm
calculations apply without any condition on the pair Swan. On the
complement one first moves the larger mark column by
\cite[Proposition 47.14]{II}. The monic and character identities on
the coefficients of this motion are identities for the two strict
rows already constructed. In particular the input on the moving
side is available even if its restriction stays of degree $m$.
The comparison with pair Swan prime to seven now suffices by
specialization with the other member fixed. For $m=49$ use the
preceding calculations for equal and unequal marks. For $m\ge343$ the cases in (47.18)
of \II\ leave only $k=J$ and $0<c<5k/7$. Use the retained
presentations of \cite[\S49]{II}. In the last scalar comparison
the estimate
\[
              \frac1{b-1}+\frac1m<\frac65\left(\frac1b+\frac1m\right)
\]
and the first-loss calculation of \cite[Lemma 49.1]{II} give the
needed lower precision. For the upper correction one uses the cyclic
orbit calculation with the full norm at the prime. The two corrections
cancel by \cite[\S49.5]{II}. The numerical bounds in this last use
are given in \supp{6}{\S5}. Restoring the characters,
using \S\ref{preparations}, proves the proposition.
\end{proof}

\section{Nonscalar common restriction}\label{nonsec}
Suppose there is a primitive test $T$ of $X$ of degree $D>1$
and that the common restriction above $s=s(X,T)$ is nonscalar.
Use $m=qD$, $g=a_T(X)$ and the cyclic step $K/F$ of
\S\ref{st:sec}. Put $r=D/7$ and let $k$ be the break of this step.
With the conjugate of the second block suitably chosen we have
\[
 X=\Ind_{W_K}^{W_F}P,\quad T=\Ind_{W_K}^{W_F}U,\qquad
 a_U(P)=g<C=a_U(U^\sigma),\quad 1\ne\sigma\in\Gal(K/F).
\]
In particular $A_T=7A_U+6C+42r^2k$. We use on $K$ the
correspondence through $m/7$.

\begin{proposition}[Comparison above a nonscalar restriction]\label{nonscalar}
For this $X$ the comparison with every totally wild $Y$ of degree
$m$ follows from the lower assignments and the strict comparisons
through $m$, including Proposition~\ref{diag}.
\end{proposition}

\begin{lemma}[Separated orders]
The comparison holds for $a_T(Y)\ne g$.
\end{lemma}
\begin{proof}
Apply the separated comparison of
\cite[\S\S42.3--42.4]{II}. In the case of a restriction still of
degree $m$ the opposing entry over $K$ has smaller degree.
For a transitive orbit use the product on the orbit field.
The two generic lists of lower entries induce to degree $D$.
Their specializations use the strict rows already known for $X,Y$.
Inversion supplies the split tests for the second assertion of \cite[Proposition 42.2]{II}.
\end{proof}

\begin{lemma}[The matching block]
Suppose $a_T(Y)=g$ and the wild classes differ. There is a
unique matching block $Q$ of order $g$ over $U$.
Distinct lower initials suffice for the comparison.
\end{lemma}
\begin{proof}
The uniqueness of the block at distance less than $C$
gives $Y=\Ind_{W_K}^{W_F}Q$ with $a_U(Q)=g$. The six nonidentity
terms of Mackey's formula have the same orders as in the adjoint.
We obtain
\begin{equation}\label{orderboth}
 0<s_1=\frac{S_K(P,Q)-A_P}{q}
       =\frac{S_F(X,Y)-A_X}{q}\leq g .
\end{equation}
Both adjoints here are known. The last inequality follows on $K$
by the strong triangle inequality. Equality means distinct initial
coefficients on $K$. The two upper initial coefficients are then
distinct by the tame tests at $T$, since the residue norm on the
totally ramified extension raises the quotient to a power of seven.
In this equality case use the two lists of \cite[\S42.2]{II} with the two primitive
origins. The generic pairs have degrees through $D$ and the factors
added at the origins are strict. The multiplicity at the origin
in the signed comparison is one.
\end{proof}

\subsection{Separation below the half}
Suppose $0<s_1<g/2$. Write $\chi$ for the relative character on
the primitive field of $P$ given by projection.

\begin{lemma}[A common field for the two upper entries]
The upper monics may be made equal. The relative character
$\chi'$ on their common field has order $s'_1<g/2$.
\end{lemma}
\begin{proof}
Use an
interior test just below $g$, with variations of order less than
$\beta_*$, where $g/2<\beta_*<g-s_1$ and $\beta_*$ is sufficiently
close to $g/2$. The change in the matched quotient has grade
$>g-\beta_*>s_1$. Thus $\chi$ drops out of the opposite responses.
Take the order $j$ of the test so close to $g$ that
$(q-1)(g-j)<\beta_*-g/2$. Reading the $q$ distinct powers of the
reference monic gives agreement of the upper monics to a gain
greater than $g/2$. Their difference can be removed by the last
column correction. This gives a relative character $\chi'$ of
some order $s'_1<g/2$.
\end{proof}

\begin{lemma}[The relative character]
The product of the conjugate shifts identifies $\chi'$ with
$\chi$. In particular $s'_1=s_1$ and the comparison holds.
\end{lemma}
\begin{proof}
Take $2\max(s_1,s'_1)<j<g$. Use the product shift of
\cite[\S\S42.5--42.7]{II}, denoting the resulting multiplicative
identification of the truncated fields by $I$. More explicitly,
on each generic field the ratio of the six off-diagonal variations
and the trace scale defines a shift $d(V,W)$ by the duality of
units and their characters. For a block of degree $hr$ the valuation
contribution is $h(A_T-A_U)$. The product of the shifts is read
by varying one smaller column. After subtraction of the fixed
reference powers the additive and multiplicative identities are
polynomial identities on this product. Use independent coordinates
for its factors and then specialize at zero. This gives the
identification of the two last-coordinate characters with multiplier
$d(P,P)$. The precision needed here can be chosen strictly between
$\max(s_1,s'_1)$ and $g/2$.

Let $u$ be the evaluation of the reference monic at the upper
primitive coefficient. Use the test by $T$ and then the scalar
changes of its monic by $\delta$ of order $j$. The strict rows give
\[
                       \chi'(u-\delta)=\chi(I(u-\delta)).
\]
Only the right side uses a truncated argument. The valuation class
of $u$ generates modulo $m$, since $q(A_T+g)$ is prime to seven.
To obtain a prescribed principal grade take a sufficiently large
width in this valuation class, using the sign of the valuation of
the ratio being expanded. The two products differing in their last
coefficient in \cite[\S35]{II} then give a ratio with that first
grade, including grades divisible by seven. The residue varies
freely. Taking the norm back from the tame grid multiplies the
leading change by a unit. Successive removal gives the full group
of principal units. The centers and the test at $u$ supply residue
and prime values. This proves $\chi'=\chi\circ I$, hence
$s'_1=s_1$. Finally the additive shift has
$q\,v(d(P,P))=q^2(A_T-A_U)=A_X-A_P$ in the units of that
calculation. The two character sums after division by the diagonal
have the same additive conductor and the same measure. This gives
the comparison in the open half. For the product identities with
the precise truncations see \supp{7}{\S3}.
\end{proof}

\subsection{Separation at or above the half}
Suppose $g/2\le s_1<g$.

\begin{lemma}[Correction at the separating half]
A change of the last column matches the two prescriptions at
the separating half without changing the representation.
\end{lemma}
\begin{proof}
Let $\lambda=g-s_1$. Choose
\[
 1000\epsilon<\min(g,\lambda,C-g,B_U-g,B_T-g),\qquad
 \theta_0=g/2-\epsilon,\qquad a=s_1/2-\epsilon/4
\]
with $\epsilon>0$. At either reference cut $B=B_U,B_T$ one has
\begin{align*}
 \theta_0-a&=\lambda/2-3\epsilon/4>0,&
 2a-\theta_0&=s_1-g/2+\epsilon/2>0,\\
 3a-s_1&=s_1/2-3\epsilon/4>0,&
 2(a+\lambda)-g&=\lambda-\epsilon/2>0,\\
 2a+B-g-s_1&=B-g-\epsilon/2>0,& a&>g/5 .
\end{align*}
All these inequalities are strict also when $s_1=g/2$.
Use the actual character of the moving product in
\cite[\S42.8]{II}. At the changed separating half the discrepancy
of the two prescribed characters is a linear functional on the
last-column quotient. The trace pairing represents it by an edit
of that column. The bound $2a>\theta_0$ permits
products of two increments to be taken in the prescribed group.
The cubic terms vanish by $3a>s_1$, and terms involving an earlier
reduction by $2a+B-g>s_1$. These are precisely the estimates for
\cite[(42.18)]{II}. The edit leaves the actual representation
unchanged.
\end{proof}

\begin{lemma}[Cancellation of the exterior adjustments]
For $g/2\le s_1<g$ the signed product gives the comparison
with multiplicity one.
\end{lemma}
\begin{proof}
After the preceding correction, on the two lists subtract the multiples of the reference monic
before making the two exterior adjustments. The denominator can
then be evaluated on the original lower entries. The adjusted
cross term is an identity in two independent residue variables.
Specialize this identity before restricting to the diagonal. In
the signed product of \cite[\S\S42.10--42.11]{II} the coefficient
of the unknown comparison is one. The determinant of the leading
low coefficient on the $q$ blocks is the same $q$-th power as on
the primitive field. Restoring the reference resultant and the
six separated factors therefore gives the same oriented initial.
The scale and the sign depend on the total ranks. This proves the
comparison, including $s_1=g/2$. The divided character calculation
and the cancellation of the two adjustments are given in
\supp{7}{\S\S4--6}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{nonscalar}]
For equal wild classes use Proposition~\ref{diag}. For different
classes the separated comparison leaves only the matching block.
By \eqref{orderboth} the possibilities are $s_1=g$, $0<s_1<g/2$
and $g/2\le s_1<g$. The matching-block calculation, the relative
character and the cancellation of the exterior adjustments give
the comparison in these three cases, respectively.
\end{proof}

\part{Restriction in equal degree}

\section{The second induction}\label{second}
We work in characteristic zero. Fix $m=7^k$, $k\ge2$. We use
the full comparison through $m/7$ and the results of
\S\S\ref{st:sec}--\ref{nonsec} in degree $m$, including all tame tests.

\subsection{The induction hypothesis}
For a totally wild $X$ of degree $m$ put
\[
 t_F(X)=\min_\chi\operatorname{slope}(X\chi),\qquad
 i_F(X)=\min\{i\in\mathbf Z_{\ge0}:(2501/2500)^i v_F(7)\ge t_F(X)\}.
\]
The first minimum is over characters of $F^\times$. It exists by
Swan integrality and is positive since $m>1$. Write $t=t_F(X)$
and $E=v_F(7)/t$.

At the integer $i$ we assume \eqref{eps} over every base for every
first entry of smaller integer and \emph{every} second entry of degree
$m$. By Propositions~\ref{linethm} and \ref{nonscalar}, we may take a
primitive test $T$ of degree greater than one with scalar disagreement.
Lemma~\ref{succprim} gives $E\ne1$ in this case.

\begin{definition}\label{commondef}
The common comparison at $T,s$ is the assertion \eqref{eps} for
two entries of degree $m$ each having a scalar primitive disagreement
at the same $s$ with $T$. This includes all pair Swan conductors.
\end{definition}

We first establish the common comparison over all bases. We then
remove the condition on the second member. The two steps are
Theorem~\ref{commonthm} and Proposition~\ref{hist:all}.

\subsection{Orders and the decrease of the integer}
For a common comparison write $J=F_T(s)$ and put
$v=(S_F(X,Y)-A_X)/m$. Thus $v$ is a normalized order, whereas
$v_X$ is a break of the projective representation.

\begin{lemma}[Orders at the common test]
The two adjoint Swan conductors agree. For distinct wild classes
the normalized mutual order lies in $(0,J]$.
\end{lemma}
\begin{proof}
Formula \eqref{primitiveeq} gives $B_X=B_Y=mJ$. Since the
tensor with the primitive test has the single break $s$, we obtain
\begin{equation}\label{commondata}
 J=F_T(s),\qquad A_X=A_Y=m^2s-mJ,\qquad
 v=(S(X,Y)-A_X)/m .
\end{equation}
The upper bound follows from agreement above $s$.
For distinct wild classes the last disagreement is positive.
Lemma~\ref{dist} gives $S_F(X,Y)-A_X>0$.
\end{proof}

In inequalities we divide breaks, orders and absolute ramification
indices by $t$. Thus the initial slope is one. Write $\beta=6/7$.

\begin{lemma}[An earlier cyclic extension]
At a positive induction integer a cyclic change of degree seven
with normalized break between $7/(6\cdot2501)$ and $1$ strictly
decreases the integer for a totally wild restriction.
\end{lemma}
\begin{proof}
An earlier cyclic field of break $f<1$ gives slope at most $7-6f$
in its integral units by the subgroup rule. After further restriction
one can multiply this bound by the relative ramification index,
using the upper numbering change of variable. Thus on the resulting
field
\begin{equation}\label{gain}
               E'\ge E/(1-\beta f)>(2501/2500)E
               \qquad\left(f>\frac7{6\cdot2501}\right).
\end{equation}
This gives strict decrease when $i>0$.
The bound remains valid for the minimized slope since further
twisting can only lower it.
\end{proof}

At $i=0$ we use change of characteristic on the open half.
We distinguish the construction of an induced representation by
its smaller tests from the identification of the restriction
of a given representation.

\section{Cyclic restriction and induction at a smaller reference}
\label{rt:operations}

We work at the fixed degree $m$ and integer $i$ of the second induction.
We distinguish induction from a block of degree $m/7$ from restriction
in degree $m$. Only restriction can require a comparison in bidegree
$(m,m)$.

\subsection{Orders and projection}

\begin{lemma}[Orders on the scalar sequence]
At a reference $W$ of degree $d$ with next disagreement $y$,
both sources have order $dF_W(y)$. Every member retaining its scalar
at the preceding disagreement has degree divisible by $d$.
\end{lemma}
\begin{proof}
For a representation $V$ of degree $d_V$ put
\[
 J_V(u)=\int_0^u\dim\End_{G^v}(V)\,dv,\qquad F_V(u)=J_V(u)/d_V,
\]
where $G^v$ is the upper ramification group. Write $v_V$ for the last
projective break. For a primitive tensor $L$ of slope $s_L$ write
$H_L(u)=s_L-F_L(u)$ on $[0,s_L]$. We use the reflection formula
\cite[Proposition~30.1]{II}, in particular
\[
 F_V(u)+F_{V_0}(H_L(u))=F_{V_0}(s_L)
 \quad\text{if }L=V\otimes V_0^\vee .
\]
The formulas are evaluated on open intervals between jumps and then by
continuity. The absolute valuation of $7$ in the present field, in units
$t=1$, is $E$. Congruences and assertions about integral orders are always
made after restoring the integral valuation.

Let $W$ be a member of degree $d>1$ in the scalar sequence, with predecessor
$P$ of degree $b$ and $d\mid m/7$. Write $x$ for their disagreement and $y$
for the disagreement with the next member. The next member may be the
given source. Set
\begin{equation}\label{rt:heights}
 B=F_P(x)=F_W(x),\qquad J=F_W(y),\qquad F_P(z)=B-J .
\end{equation}
Thus $B_W=dB$, $v_W<y<x$, and $J_W(u)=u$ through the reflected index
$z$ by \cite[(29.4), (32.1)--(32.2)]{II}. The two sources have order $dJ$
at $W$ even if neither comparison with $W$ is primitive. Indeed, above
$y$ both retain the scalar of $W$, and each differs at $y$. A member
retaining the scalar of $W$ at $x$ has normalized pair Swan $x$ against
$P$. Since $dbx$ is prime to seven, its degree is divisible by $d$.
\end{proof}

\begin{lemma}[Projection on the open half]
Below half the cut at $W$, projection identifies the split entries
with the lower table on the coefficient field, preserving orders and
the split factors with the projected additive character.
\end{lemma}
\begin{proof}
Fix the presentation of the split partner of $W$ and let $M/F$ be
its coefficient field. On $a_W(V)<h$, $2h\le B_W$, denote by $\Phi_W$
the assignment of the split partner of $V$, followed by projection and
the inverse correspondence on $M$. Here and in these operations the degrees
of the inputs divide $m$. For the order we use
$a_W(V)=dS_F(V,W)/d_V-A_W$.
The strict comparisons, the lower table and the diagonal comparison locate
the interval on both sides and determine $B_W$ by its minimum against
smaller tests. Hence \cite[Theorem~36.1]{II}, with
\supp{8}{\S2}, gives a bijection onto the entries on $M$
of degrees dividing $m/d$ and slopes $<h$. In particular the image
of $W$ is the trivial line. Write $W[\chi]$ for the inverse image of a
line $\chi$. If the two degrees on $M$ are $a_1,a_2$, the pair Swan
on the split side is $a_1a_2A_W$ plus the Swan of the two images. The
split factors themselves are the arithmetic factors of the images, with
additive character $\Psi_M=\psi_F\circ\ell_M$, where $\ell_M$ takes the
last coefficient in the chosen powers basis. Its conductor exponent is
$1-A_W$ for $\psi_F$ of conductor one. This identity compares two
descriptions of the \emph{split} factors. Equality with the arithmetic
factors over $F$ for two original members of degree $m$ remains to be
proved.
\end{proof}

\subsection{A cyclic extension}
Let $K/F$ be a totally ramified cyclic extension of degree seven with
defining character $\epsilon$ and break $k$. Put $W'=W|_{W_K}$,
$\delta=S_F(W,W\epsilon)-A_W>0$, and write $M'$ for the field of a
fixed presentation at $W'$. The positivity gives total wildness of $W'$.
Take
\begin{equation}\label{rt:cyccut}
 h>\delta,\qquad h'=7h-6\delta,\qquad
 2h<B_W,\qquad 2h'+6\delta<B_{W'} .
\end{equation}
A comparison of shifts below $h'$ means the compatible identifications
of valuation ideals, modulo terms of relative grade $>a$ for each
$a<h'$, preserving products and addition on the corresponding quotients
as in \cite[\S41.1]{II}. A common strict bound can be increased a little
before treating a closed set of tests.

\begin{lemma}[The cyclic kernel]
On projected lines of order $<h$, restriction is a homomorphism
with kernel of order seven and break $\delta$. Its class field gives
the Tate identities \eqref{rt:tate} for induced tests.
\end{lemma}
\begin{proof}
We apply \cite[Theorem~41.1 and Corollary~41.4]{II} with the
following bounds at seven. If
$\psi_K=\psi_F\circ\Tr_{K/F}$ and $\psi_K^0=\psi_K(b_K\,\cdot)$ has
conductor one, the character on $M'$ is
\[
 z\longmapsto\psi_K^0\bigl(\ell_{M'}(b_K^{-d}z)\bigr).
\]
Indeed in degree $da$ the factor of the reference in the center is
its $a$-th power. These factors cancel between the two determinants,
leaving the power $-d$ in the argument. Its conductor exponent is
$1-A_{W'}-6d^2k=1-7A_W-6\delta$.

Write $F_0(\chi)=\Phi_{W'}(W[\chi]|_{W_K})$ on lines. To prove
multiplicativity, take on a fine tame extension an odd integer $j$ with
\[
 2h'+6\delta<j<\min(B_{W'},7B_W-6\delta),\qquad 7\nmid j-\delta .
\]
The interval exists since the lower endpoint is $14h-6\delta$.
In the last-column variation of \cite[(41.5)--(41.6)]{II} use all
coefficients of the varying monic. Its induction is totally wild by
the nonintegral order $(j+6\delta)/7$. Both variations act by the field
scalar since the test lies above twice the corresponding bound. This is
a calculation on the presented split representations before projection of
the test. It uses only the pairs of degrees $d,7d$, also after tame
lifting. On $M'$ the multiplicative defect is therefore trivial on the
whole set of elements of a fixed valuation congruent to $\delta-j$
modulo seven. Quotients give all units. A uniformizer of $K$ has valuation
$d$ and the ground restriction is known by the determinant. These two
valuations are relatively prime. This proves the assertion on all
arguments. On removing the tame characters the defect has seven-power
order by the ground restriction, so the preliminary enlargement of degree
prime to seven can be removed.

The kernel consists of the seven labels of $W\epsilon^a$ by cyclic
restriction. Its nontrivial elements all have order $\delta$ in the Swan
filtration. Let $L/M$ be its class field and put
$\beta_\chi=\chi\circ N_{L/M}$. By cyclic adjunction the Tate factors of
$F_0(\chi)$ and $\beta_\chi$ agree. For a line $\xi$ of order
$\delta+C<h'$, $C>0$ prime to seven, its induced column projects to a
totally wild member of degree seven over $M$, by nonintegrality of
$\delta+C/7$. Its tests are invariant under multiplication by a generator
of the kernel. Bounded recognition on the tame extensions gives the
self twist. It is consequently induced by a line $\eta$ on $L$, unique
up to conjugacy, with
\begin{equation}\label{rt:tate}
 \gamma_{M'}(\xi/F_0(\chi))=\gamma_L(\eta/\beta_\chi)
 \qquad(\Sw\chi<h).
\end{equation}
We suppress the spectral variable and use throughout the indicated trace
scales. The tests giving this identity are again strict.
\end{proof}

\begin{lemma}[Short comparison in degree seven]
For the two entries of common Swan $N_*$ in the short comparison
of \cite[\S\S41.3--41.8]{II}, the pair Swan is $<6N_*+H_*$
under the precision bounds below.
\end{lemma}
\begin{proof}
We use \supp{8}{\S5}. For two degree-seven
entries of common Swan $N_*=7t_*$ prime to seven, let $v_0<t_*$ be
the last integral testing order and put $\Delta_0=t_*-v_0$. The bounds are
\[
 49\Delta_0\le H_*<N_*/2,\qquad
 t_*/2+6\Delta_0<W_*<\min(2t_*/3,v_0),\quad W_*\in\mathbf Z .
\]
Enlarge the residue field to have more than seven elements.
Opposite variations in the ratio formula of
\cite[Lemma~41.2]{II} remove the linear term, and the cubic terms vanish
by $3W_*<2t_*$. Interpolation at seven nonzero residues costs at most
$6\Delta_0$. The resulting precision exceeds $t_*/2$.
After identifying the two powers bases, the quotient of the two field
characters is trivial at the closed half and on the increments of the
form $1+c/B_*$ in that lemma, with $B_*$ the common coefficient and
$v(c)\ge-v_0$. Every integral grade $j$ from $H_*$ to $N_*/2$ is a sum
of $l\in\{1,\ldots,7\}$ grades congruent to $N_*$ modulo seven and at
least $7\Delta_0$. Indeed choose $l$ by the residue of $j$, start with
$l$ copies of $7\Delta_0$ and distribute the excess in multiples of seven.
In the alternating product of $1-\sum_{a\in I}c_a/B_*$ over subsets
$I$, all lower terms omit some variable and the first coefficient is
$-(l-1)!$ on the product of all increments. Even $6!$ is invertible.
Descent through the grades gives quotient order $<H_*$. Projection
therefore gives pair Swan minus $6N_*$ strictly less than $H_*$.
\end{proof}

\begin{lemma}[Successive changes of uniformizer]
On the first interval below $\min(2\delta,h')$ one can match the
norm characters by changing the uniformizer, with a loss of at most
$3430$ integral grades at the upper end.
\end{lemma}
\begin{proof}
For the successive changes of uniformizer write $U$ for the current
digit lift and $E_\chi=(F_0(\chi)\circ U)/\beta_\chi$. Write
$a=7(\Sw\chi-\delta)$ for the nonnegative indices under consideration.
Below $\delta$ the norm images exhaust the lower characters by counting.
On the first interval $\delta+a<\min(2\delta,h')$, the Tate inversion
and power estimate of \cite[(41.15)--(41.16)]{II} give
$\Sw E_\chi\le a$ and $E_\chi^7=1$. In mixed characteristic the available
absolute precision is $v_L(7)=7v_M(7)\ge6\delta$. Correct the unramified
values at $a=0$ first. The induction through $a=A_*$ retains exactness
for $a\le k_*$ and the bound $\Sw E_\chi\le a-k_*$ above it. We check the seventh degree separately.

For $k_*<C<A_*+7$, $7\nmid C$, put
$e=(\xi\circ U)/\eta$. With $z,z_\chi$ the two stationary arguments
and $u$ the unit comparing the additive characters, (41.18) of
\cite{II} reads
\[
 e(1-z_\chi/z)=E_\chi(z-z_\chi)\,\beta_\chi(u)^{-1}.
\]
The norm initials at $\delta$ have codimension one over $\F_7$.
The seven conjugates change the top discrepancy through its annihilator
since $7\nmid C$. Choose the conjugate removing it.
For $49\le j<C$ write $j=\sum\delta_a$ with at most seven positive
summands congruent to $C$ modulo seven. Use the above alternating product
with $a$-th index $C-\delta_a$. At $j>C-k_*$ all errors disappear,
as $j-\delta_a>C-\delta_a-k_*$. Thus the remaining order is at most
$J_*=C-k_*$ when $J_*\ge49$. The seventh powers kill the grades
$\ge49$ of $e$ in the sense that $e^7$ is trivial there. Consequently
when $7\mid J_*$ and $J_*\ge343$ the initial at $J_*$ vanishes, by
taking a seventh power from grade $J_*/7$.

If $7\mid k_*$ the positive candidate grades of $E_\chi$ vanish by
the same power argument. Otherwise let $j_0$ be the least positive
residue of $-k_*$. The two-summand calculation of
\cite[(41.19)--(41.21)]{II} gives error coefficients
$b_{j_0+7u}=b_*+u b'$ multiplying the top residue. Indeed the sums of
two coefficients depend only on the sum of the indices. The dependence
on a product of residues forces linearity since there is no nonzero
homomorphism from the multiplicative residue group to the additive one.
The equalities of forward differences follow by pairing the large indices
with $j_0$ and the small ones with an index between $98$ and $147$.
For two successive multiples $J_*$ of seven between $686$ and $1029$
use seven summands $\delta_a\equiv k_*\pmod7$ of sum $J_*$. On the
right the coefficient is a nonzero common factor times
$5!\sum_a b_{J_*-\delta_a}$. The left initial vanishes. Thus
$(6J_*/7-j_0)b'=0$ for both choices, whence $b'=0$. These indices
are available while $A_*-k_*>3430$. The substitution
$\pi\mapsto\pi(1+\rho\pi^{\delta+k_*})$ removes $b_*$ since all relevant
grades have the same nonzero residue. The next grade corrects the
unramified value when required. The loss of $3430$ integral grades
tends to zero in the old units on refinement.
\end{proof}

\begin{lemma}[Continuation of the comparison]
The comparison of shifts with the norm field extends below $h'$,
including the values at a uniformizer and the trace character.
\end{lemma}
\begin{proof}
Refinement removes the fixed loss on every closed subinterval of
the first interval. This suffices if $h'\le3\delta/2$.
For continuation from a bound $M_*>3\delta/2$, take $C_0$ a multiple of
seven just below $M_*-\delta$, $\Delta$ a multiple of $14$ and
$H_*=7(\Delta+28)$. Choose $\Delta/2>3430$, $100H_*<\delta$,
\[
 M_*<\delta+C_0+\Delta/2,\qquad
 \delta+C_0+\Delta+7<h'.
\]
These choices are possible on a fine grid at each strictly interior
bound. The old lift can be continued from precision just below
$\delta+C_0-H_*$ by the carry calculation of \cite[Lemma~41.3]{II}.
Indeed the ground element $7$ is matched at the old precision and
$v_L(7)\ge6\delta$. The short comparison now uses
$v_0=\min(\lfloor\delta+C/7\rfloor,\delta+C_0/7)$, so
$49\Delta_0\le H_*$. The uniqueness of the conjugate within $H_*$
follows from the mutual distance $C>H_*$, as in
\cite[(41.24)--(41.25)]{II}. The preceding corrections then continue
the comparison. Descent, recovery of the additive character and the
comparison of two consecutive orders on arbitrary tame extensions are
those of \cite[\S\S41.6--41.8]{II}. In the first short comparison on
a grid dilated by $a_0$ one uses $H_*=49$ and the integral part of
$a_0(\delta+C/7)$ for $v_0$. The fixed bound $49$ for the dilated
nonnegative excess forces the original excess to be zero. The two
higher orders and the test of exponent prime to seven fix the prime
value. This includes the unramified part of \eqref{rt:tate}.
\end{proof}

\begin{proposition}[Cyclic comparison]\label{rt:cyc}
Under \eqref{rt:cyccut}, projection carries cyclic restriction
and induction to those for a totally ramified cyclic extension $L/M$ of degree
seven and break $\delta$, through input degree $m/7$ and output
degree $m$, respectively.
\end{proposition}
\begin{proof}
Take the class field $L$ of the cyclic kernel. The comparison of
shifts $L\longrightarrow M'$ below $h'$ is compatible with tame
changes of field. It carries the additive character by trace and
identifies restriction on lines of order $<h$ with pullback by
$N_{L/M}$, including the value at a uniformizer.
Apply \cite[Proposition~7.3]{II} in increasing relative degree.
An induction is tested against smaller degrees by the restrictions already
proved. Restriction at that same degree requires tests against inductions
which can have that degree. This gives exactly the degree limits in the
statement. For a specified input of degree $m$ the same argument
gives restriction once the additional comparisons with induced tests
of degree $m$ in \cite[Proposition~7.3]{II} are available.

For a square of cyclic extensions use
\cite[Proposition~41.5]{II} on the indicated open intervals. The norm
interpolation there uses $50$ distinct residues in degree $49$, available
after unramified enlargement. If one direction is unramified use the
actual tame lift and its trace. Conjugation in the final identification
changes an inducing block by a conjugate and leaves the induction
unchanged.
\end{proof}

\subsection{The last restriction}

\begin{lemma}[Transfer on the open half]
If $v_W$ is at most the absolute index, two orders strictly below
half the cut at $W$ admit the extra comparison of
Proposition~\ref{rt:cyc}.
\end{lemma}
\begin{proof}
Apply \cite[Theorem~40.1]{II} with \supp{8}{\S\S3--4}. The transfer
uses endomorphisms and tensors with the dual of the reference. It
requires no bound on an arbitrary common scalar twist. The Laurent
correspondence used here is the independently proved one in
characteristic seven. Recognition on the projected fields uses degrees
at most $m/7$.
\end{proof}

\begin{lemma}[Decrease of the second index]
For $E<1$, passage to an earlier cyclic field of break
$7/(6\cdot2501)<f<1$ decreases $i$ for the transported source,
independently of the opponent.
\end{lemma}
\begin{proof}
On an earlier cyclic field
$A/F$ of break $f<1$ the restored slope is bounded by $7-6f$.
On any further field the bound is multiplied by at most the relative
ramification index. To check this for a transported set, suppose the
reference has slope $\le u$ and the order bound $N$ satisfies
$A_W+N\le d^2u$. A member of slope $>u$ would have precisely that
larger slope as its normalized pair Swan against $W$. For $E<1$ and
$f>7/(6\cdot2501)$, the new ratio therefore satisfies
\[
 E'\ge E/(1-\beta f)>(2501/2500)E .
\]
This decreases the integer for the specified member, independently of
the opponent. The same argument applies over $K$ if $k>f$. When
$E>1$, restriction preserves the upper bound by the absolute index
and we use the preceding transfer on the open halves. For a smaller $f$ at
which the decrease has not been proved one needs a separate comparison.
In particular \supp{9}{\S\S2--4} uses the prescribed
intermediate direction on both bases.
\end{proof}

\subsection{Ordinary steps}
Keep \eqref{rt:heights} and suppose $2J<B$. Put
\[
 a=\frac{S_F(P,P\epsilon)-A_P}{b},\quad
 c=\frac{S_F(W,W\epsilon)-A_W}{d},\quad
 \Delta=(a-c)_+,\qquad M_1=B-2J .
\]
The step is ordinary at this bound if $k<y$, $0<c\le J$ and
$\Delta<M_1$.

\begin{lemma}[Cut after an ordinary step]
After the ordinary step the working order lies strictly below
half the cut, with a margin for the cyclic break.
\end{lemma}
\begin{proof}
On $K$ the cut and working bound satisfy
\begin{equation}\label{rt:ordinary}
 B_K=7d(B-\Delta)-6dc,\qquad G_K=7dJ-6dc.
\end{equation}
In particular $2G_K+6dc<B_K$.
Here $B_K$ denotes the cut of $W|_{W_K}$. A smaller continuation
above the new bound would induce in degree $d$ by the denominator
at $x$. Its deficit at $P$ would be at least $b(B-J)>ba$.
The self twist would transfer to $W$ by \cite[(32.8)]{II}, contradicting
$c>0$. Now \cite[Proposition~31.1 and \S53.1]{II} give
\eqref{rt:ordinary}, including a change of predecessor degree. Thus
\[
 B_K-2G_K-6dc=7d(M_1-\Delta)>0.
\]
At a closed endpoint equal to the twist distance take a small open
surplus first.
\end{proof}

\begin{lemma}[Two small ordinary steps]
Two ordinary steps below $z$ admit the cyclic square when the
breaks differ or the leading lines are independent. In the tied case
it suffices to impose the bound below on the residual twist.
\end{lemma}
\begin{proof}
For two ordinary steps of breaks $k_1\le k_2<z$ one has $dc_i=k_i$.
When the breaks differ or the leading lines are independent, the
remaining breaks are $7k_2-6k_1$ and $k_1$. Through the first
field the preceding distance $D'$ in \cite[(53.3)]{II} satisfies
\[
 D'\le7d\max(k_2/d,a_2-\Delta_1)
       <7d(M_1-\Delta_1)+7k_2
\]
by \cite[Lemma~53.1]{II}. Subtracting $7k_2-6k_1$ gives the strict
bound $B_{K_1}-2G_{K_1}$, and this path has the larger last break.
If a product $\eta$ of nonzero powers has break $0<h<k_1=k_2=k$, use
\[
 a_\eta<M_1+(6k+h)/(7d),\qquad
 a_\eta=(S_F(P,P\eta)-A_P)/b .
\]
Then $D'\le7d\max(h/d,a_\eta-\Delta_1)$ and subtracting $h$ suffices.
This covers two steps below $f$ when $F_P(f)<M_1$. Coincident fields
require only one induction and the full conjugate orbit. When a residual
step is unramified use tame compatibility. In all cases the two inducing
blocks are compared after restriction in degrees at most $m/7$ by
\cite[Proposition~53.2]{II}.
\end{proof}

\begin{lemma}[A generic earlier step]
An ordinary step and a generic earlier step of break $f\ne k$
admit the cyclic square if $f<z$ and $F_P(f)<M_1$.
\end{lemma}
\begin{proof}
Write $A$ for the earlier field. If $k\ge z$ then $dc>f$.
Indeed otherwise the intertwining line at any $f<u<z$ would give a
self twist of $W$ agreeing with $\epsilon$ there. Its distance at $P$
divided by $b$ is at most $\max(a,F_P(u))<B-J$, contrary to the
commutant calculation of \cite[\S53.3]{II}. The two remaining distances
are $f$ and $7dc-6f$. With $K$ first, (32.9) of \cite{II} on the fresh
steps below $z$ gives
\[
 D'\le7d\max(f/d,F_P(f)-\Delta),\qquad
 (D'-f)_+<7d(M_1-\Delta)+6f .
\]
The surplus in the final cut, after subtracting $6(7dc-6f)$,
is $7\{7d(M_1-\Delta)+6f-(D'-f)_+\}>0$. This verifies both paths.
For $k<z$ use the preceding two-step calculation.
\end{proof}

\begin{lemma}[Restriction of one induced source]
For each induced member in the square, projection commutes
with restriction to the earlier field.
\end{lemma}
\begin{proof}
In the preceding square write $M_A/M$ for the extension corresponding to $A$. If
$V=\Ind_{K/F}C$ is in the indicated set, the square gives
\begin{equation}\label{rt:oneinput}
 \Phi_{W|_{W_A}}(V|_{W_A})=(\Phi_W V)|_{W_{M_A}} .
\end{equation}
Restrict $C$ to $KA$ in degree $m/7$ and induce on both
paths. Proposition~\ref{rt:cyc} and Mackey's formula identify the
results. In particular for $k<f$ one has made no restriction of an
opponent of degree $m$ to $K$. By adjunction \eqref{rt:oneinput}
gives every test of $V$ against an induction from $A$ of a block of
degree $m/7$ in the transported interval. Conversely those tests for
a second member give \eqref{rt:oneinput} for that member.
The interval $.478x<f<.482x$ in \cite[Corollary~53.3]{II} does not
serve for the decrease used there, since $\beta(.625+.478)<1$.
We use the preceding argument with the individual bounds for $f$.
In particular convexity gives $F_P(f)\le fB/x$.
\end{proof}

\section{Change of reference}\label{rt:reference}
Suppose $d\ge49$, $0\le c\le J$ and $a>c$. With $K$ as above put
\[
 n=d/7,\quad R=d(B-a),\quad
 N=\max(dJ,R+dc),\qquad u(j)=\frac{j+6R}{7},\quad H=u(N).
\]
In open comparisons increase $N$ slightly to have $N>R$.
Here $R>0$ since $a\le F_P(k)<B$.
We replace $W$ by an induction $U=\Ind_{K/F} Z$ with $\dim Z=n$.
The order $N$ at $U$ will correspond to $H$ at $Z$.

\subsection{The direct comparison}
Take a generic $A/F$ of break $0<f<\min(k,R,z)$ and assume
\begin{equation}\label{rt:direct}
 2N+6R<d(B-F_P(f)),\quad N+6R<d(k-\beta f),\quad
 \max(N,H)<dE .
\end{equation}

\begin{lemma}[The induced reference]
One can choose $Z$ of degree $n$ such that $U=\Ind_{K/F}Z$
is totally wild and satisfies \eqref{rt:centers}. The bounds $N$
and $H$ correspond under restriction and induction.
\end{lemma}
\begin{proof}
The first inequality implies $14R<dB+6R$, or $2R<n(7B-6a)$.
Use \cite[Lemma~64.1]{II}. For $c>0$ a primitive test $Z$ of
$W|_{W_K}$ must retain the scalar at $7x-6k$. Indeed equality at
this disagreement would give normalized height $7B-6c>7B-6a$,
contrary to the strict continuation inequality (31.2) of \cite{II}.
The denominator at $P$ then forces degree $n$ and total wildness of
the induction. The adjoint calculation gives
\begin{equation}\label{rt:centers}
\begin{aligned}
 A_U&=A_W,\quad B_U=dB,\quad
 A_Z=n^2(7x-6k)-n(7B-6a),\\
 S_K(Z,Z^\sigma)-A_Z&=R\quad(\sigma\ne1),\qquad
 S_F(W,U)-A_W\le R+dc,\\
 7B_Z&\ge dB+6R .
\end{aligned}
\end{equation}
For example $A_W=7A_Z+42n^2 k+6R$ determines the common
nonidentity distance by Mackey. For $c=0$ start with a conjugate
block, over the unramified extension of degree seven if necessary.
In the latter case its ball through order $R$ is Frobenius stable.
Since $2R<B_Z$, the children at each integral order form an affine
residue line by character projection and \cite[Lemma~51.1]{II}.
On this line Frobenius acts by residue Frobenius followed by a
translation. Its seventh iterate is the identity, so the translating
element has trace zero. Solving the additive equation gives a fixed
child. Continue down to order one and extend the fixed class to a
Weil representation. The scalar at $7x-6k$ persists since
$R<n(7B-6a)$. This proves \eqref{rt:centers} also for the orbit.
When a better estimate for $B_Z$ is used, first calculate it on
the block and then apply this descent.

By adjunction the mean of the lower orders of a restriction is
$u(a_U(V))$. An order above $R$ is the same for all conjugates by the
ultrametric. Conversely the upper order on induction is the sum of
the seven lower orders against the conjugates of $Z$, less $6R$.
Thus the bounds correspond in both directions.
\end{proof}

\begin{lemma}[The two vertical cuts]
Restriction to $A$ and $AK$ has distance $f$ at $U$ and $Z$,
respectively. Both steps satisfy \eqref{rt:cyccut} at their working
bounds.
\end{lemma}
\begin{proof}
For $j>f$ put $j'=7j-6f$. Write $U',Z'$ for restriction to $A,AK$.
At $y_1=x-(B-N/d)/d$ the deficit transferring a self twist of $U$
to $W$ exceeds $bF_P(f)$. Thus $U$ is irreducible through $f$,
and so is $Z$, by restriction to the stabilizer of a summand.
Both vertical distances are $f$. The cut calculation
\cite[(64.3)--(64.4)]{II} gives
\[
 B_{U'}\ge7[dB-(dF_P(f)-f)_+]-6f,\qquad
 7B_{Z'}\ge B_{U'}+6R'.
\]
Since $dF_P(f)\ge f$, the first lower bound exceeds
$2N'+6R'+42f=7(2N+6R)-6f$. Hence $2H'+6f<B_{Z'}$,
and $2H<B_Z$. Also $H<nk$ and $H'<nk'$ by \eqref{rt:direct}.
This verifies \eqref{rt:cyccut} on the two vertical steps.
\end{proof}

\begin{lemma}[Direct horizontal comparison]
After projection, induction on lines of order $<H$ is norm
pullback for a cyclic extension of break $R$. The same assertion
holds after the earlier step.
\end{lemma}
\begin{proof}
On the horizontal step let $I$ be the field at $Z$ and $M$ the field
at $U$. With the trace from $F$ on $K$ the respective conductor
exponents are $1-w_I$ and $1-A_U$, where
$w_I=A_Z+6n^2k$ and $A_U=7w_I+6R$. Use
\[
 2N+6R<j<\min(B_U,7B_Z-6R),\qquad 7\nmid j-R .
\]
Then $2H<u(j)<B_Z$. A test of order $j$ cannot split upon
restriction since $u(j)$ is nonintegral. The full variation at this
order proves multiplicativity on the induced lines as in
\cite[Lemma~64.2]{II}, with valuation $-A_U-j$ prime to seven.
This uses the actual exterior monic and requires no bound $j<dE$.
For the interior tests use degree-seven recognition, as in
\eqref{rt:tate}, and \cite[Proposition~54.1(i)]{II} with
\supp{8}{\S6}. The resulting map is
\[
 \Phi_U(\Ind_{K/F} Z[\chi])=\chi\circ N_{L/I},\qquad \Sw\chi<H,
\]
in the coordinates of a cyclic extension $L/I$ of break $R$ compared
with $M$ below $N$. The same proof applies to the primed fields.
\end{proof}

\subsection{The additive scale in the Laurent calculation}
In the other horizontal comparison of \cite[\S64.3]{II} the conjugation
on the lower lines can act on their arguments. We need the following
norm estimate also for the exterior variation.

\begin{lemma}[The Laurent norm]\label{rt:scale}
For a totally ramified cyclic extension $M/L$ of Laurent series
fields of characteristic seven, of degree seven and break $h>0$,
the norm of a principal unit agrees with its seventh power through
grade $6h$.
\end{lemma}
\begin{proof}
Use integral valuations on $M$. For $\ord_M z=e>0$ and a nonzero
residue lift $a\in L$ put $u=a(1+z)$. We prove the sharper bounds
\[
 \ord_M(N_{M/L}z-z^7)\ge7e+6h,\qquad
 \ord_M(N_{M/L}u/u^7-1)\ge e+6h .
\]
Let $E_i$ denote the elementary symmetric coefficients of the seven
conjugates of $z$. For $1\le i\le6$ the action on subsets of size $i$
is free. Each orbit contributes the trace of a product of valuation
at least $ie$. The different exponent is $6(h+1)$, whence
\[
 \ord_M E_i\ge7\left\lfloor\frac{ie+6(h+1)}7\right\rfloor
 \ge ie+6h .
\]
The full subset contributes $N_{M/L}z$. Evaluation of the characteristic
polynomial at $z$ gives
\[
 N_{M/L}z-z^7=\sum_{i=1}^6(-1)^i E_i z^{7-i}.
\]
This gives the first estimate even for repeated conjugates. For the
second, subtract $(1+z)^7$ from $N_{M/L}(1+z)$. The difference is
the sum of $E_1,\ldots,E_6$ and the preceding error. Divide by a unit.

This replaces the full-subset calculation throughout
\supp{10}{\S\S1--3} and \supp{11}{\S4}, as explained in
\supp{12}{\S\S1--3}. For example the automorphism
$t\mapsto t/(1+t)$ of $\F_7((t))$ generates a group of order seven
with $N(t)=t^7/(1-t^6)$. On a tame extension apply the lemma in the
new integral units. For a disjoint earlier extension $L'/L$ of
degree seven with $ML'/M$ total, the norm of the old unit is unchanged
by restriction of embeddings. The valuation of the error is multiplied
by seven even when the break over $L'$ is smaller than $7h$.
\end{proof}

\begin{lemma}[The scale on the lower field]
For a Laurent action of break $\ell$ with $5\ell>R$, the norm
of the correcting unit may be replaced by its seventh power through
lower orders $<R+\ell$, also in the exterior variation.
\end{lemma}
\begin{proof}
In the notation of \cite[(64.9)--(64.11)]{II}, let $\ell$ be the
break of the Laurent action on $J_*/J_0$, $u_*$ the correcting
principal unit and $v_*=N_{J_*/J_0}u_*$. When the lower order $h_*$
is less than $R+\ell$ and $5\ell>R$, Lemma~\ref{rt:scale} gives
\[
 \ord_{J_*}(v_*/u_*^7-1)>R+\ell>h_* .
\]
Both the character of order $R+\ell$ in (64.10) and the lower
determinant therefore kill the discrepancy. The evaluation of
$u_*^7$ itself must be retained. This proves the scale identity on
each side, including for the exterior variation. Over the earlier
field the precision exceeds $7(R+\ell)$, so one uses the literal
norm pullback of the character and the old correcting unit.
\end{proof}

\begin{lemma}[The opposite scale]
In the opposite orientation the change of projected additive
character contributes the determinant multiplier
$\det T_1(v)^{i_2}\det T_2(v)^{-i_1}$ for degrees $7i_1,7i_2$,
where $v$ is the norm of the correcting unit.
\end{lemma}
\begin{proof}
In the opposite orientation of \supp{13}{\S\S3--7}, take the
extension in Lemma~\ref{rt:scale} of break $R$ and put $v=N_{M/L}u$. Write the
additive character on $M$ as $\psi_0\circ\Tr_{M/L}(u\,\cdot)$ through
the working range, with conductor exponent $1-(A_U-6R)/7$ for $\psi_0$.
On $L$ multiply the \emph{projected} additive argument by $v$.

The determinants of the reference cancel by \cite[(36.2)]{II}.
For $T_1=\Ind_{M/L}D_1$ this gives
\[
 \det D_1(u)^{7i_2}\det(T_2|_{W_M})(u)^{-i_1}.
\]
Indeed the permutation determinant is trivial, reciprocity gives the
second factor and $6R>N$ gives the first one by Lemma~\ref{rt:scale}
for slopes through $N$. Here $R>5.21$ and $N\le8.92$ suffice.
Interchanging the entries inverts the correction. For an exterior
test the determinant expression still applies, and variation in the
inner member evaluates its label at $v$ or $v^{-1}$. This preserves
multiplicativity. On the earlier field distinguish $7N-6f$, the
transported order, from $7N-12f$ in the auxiliary test. Both are
below the transported precision $7N$.
\end{proof}

\subsection{Shorter tests and the two orders of induction}

\begin{lemma}[Improved lower cuts]
For $d=49$ in the degree-seven predecessor case of
\cite[(64.6)]{II}, one has $B_Z=7k+R$. For $d=343,2401$ with
$b=d/7$ and increasing positive twist distances the cut is
$7b(C-a_0)+ba$.
\end{lemma}
\begin{proof}
For $d=49$ use \cite[(64.6)]{II} with $\ell=7a$. With a line predecessor
or with first break at most $f$ one may use the direct comparison with
the second inequality of \supp{11}{\S3} where it is verified.
For the nonlinear calculation with $d=343,2401$ and $b=d/7$ let $P_0$
be the predecessor of $P$, let $C=B_P/b$ and let $a_0$ be the twist
distance on $P_0$ divided by its degree. In the increasing case
$a_0>a>0$ the improved cuts of \supp{14}{\S1} are
\[
 B_Z=7b(C-a_0)+\ell,\qquad \ell=ba,\qquad R+7\ell=dB .
\]
Indeed $Z$ and $P|_{W_K}$ have primitive scalar disagreement at
$7x-6k$ in the same degree $b$. Every smaller test departs before
that agreement could be attained, by integrality against the other
member. Their adjoints and primitive cuts are the same. Applying
the two alternatives of \cite[Proposition~31.1]{II} to $P$ gives
$7b(C-a_0+a)-6ba$ as asserted. For $c=0$ one first makes this
calculation on the orbit representative.
\end{proof}

Take $T_*$ just above $2N$ for the exterior test or just above
$2N-R$ for the shorter test. Put $h_*=u(T_*)$. Assume the vertical bounds through $h_*$, the
absolute bounds for the digit operations, and
\[
 R<h_*<\min(B_Z/2,bk,v_I(7)),\qquad h_*-R<\ell,\qquad 5\ell>R .
\]

\begin{lemma}[Action on the lower lines]
The lower action is affine, with translation of order $R$. The
determinant correction persists under exterior variation.
\end{lemma}
\begin{proof}
The action on the lower lines has the form
$\chi\mapsto\delta_0(\chi\circ D_0)$, $\Sw\delta_0=R$.
Here $D_0$ is obtained by dividing by the image of the trivial line
in the quotient Tate identities. Use \cite[\S64.3.1]{II} in degree
$b=7$ and \supp{15}{\S\S1--8} for the lower nonlinear
action, with the incoming pair $Z,P|_{W_K}$ just described.
If the action on arguments is visible, realize it by the Laurent
automorphism of break $\ell$ and the line $\xi$ of order $R+\ell$
whose conjugate quotient is $\delta_0$ as in \cite[(64.10)]{II}.
Otherwise use the cyclic field cut out by the kernel. In the visible
case the comparison of the two Tate expressions uses
Lemma~\ref{rt:scale}. Thus the determinant correction applies before
and after the exterior variation.
\end{proof}

\begin{lemma}[Multiplicativity with a shorter test]
One may use the shorter test for multiplicativity if $2T_*<B_U$
and the analogous inequalities hold at the primed and auxiliary centers.
\end{lemma}
\begin{proof}
The two
stationary arguments of \cite[Proposition~54.1(ii)]{II} differ at
relative grade $R$. Each of the two varying factors in the second
difference starts at relative grade $T_*-N$. Hence the difference
of the second differences has gain $2(T_*-N)+R>T_*$.
At $T_*\ge2R$ the logarithm is used above a grade between $T_*/4$
and $\min(T_*/3,T_*-N)$, which is possible since $T_*>2N-R$.
This proves the multiplicativity step with the unit in the Tate
argument retained, as in \supp{16}{The final shell} and
\supp{8}{\S\S6--7}. Since $R'>0$, taking the surplus
small gives $T_*'<2N'$ also. For the exterior test use the full
monic variation at $T_*$ as in the direct proof, projecting only
the lower terms through $h_*$. These are the replacements in
\cite[Lemma~64.3]{II}.
\end{proof}

\begin{lemma}[Compatibility of the two inductions]
After fixing the unprimed maps, one choice of vertical power
identifies the two inductions on the whole induced subgroup. This
choice is compatible with tame extension and higher degrees.
\end{lemma}
\begin{proof}
Fix the unprimed maps first. For the direct construction the kernels
on the lines are carried to the primed kernels by norm since $f<R$.
For the affine action the conjugation on the old lines commutes with
restriction. Its lift is unique up to a vertical power. To distinguish
these powers take a lower order $j$ just above $R'+2f$ with
$7\nmid j-f$. Here one uses the enlarged lower half and the upper
half through $R'+14f$ in the applications of
\supp{17}{\S5}. The induction is pure by minimum degree and
adjoint subtraction bounds its displacement on the varying line by
$R'$. A nontrivial vertical power gives $j-f>R'$. This also treats
a pure translation. In the Laurent construction the auxiliary cut is
$R'+7\ell'$ with the scale just computed.

Induce a primed lower column through $A$ and through $K$ to $F$.
The final degree is $7d\le m$. Both paths give the same induction.
Upon restriction the two images of each induced line differ by a
vertical power. A single power suffices on the entire induced subgroup.
Indeed the seven equality loci are subgroups. Seven proper subgroups
cannot cover a finite abelian seven-group, by counting the common
identity. If no power worked, remove the tame parts from seven
witnesses, retaining seven-primary values at a uniformizer, to reduce
to this finite assertion. An order strictly between $f$ and $R'$ with
difference from $f$ prime to seven distinguishes the powers on units
also on every tame extension by surjectivity of residue trace.
Fix the comparison by this power. Higher degrees follow by alternating
recognition and adjunction as in \cite[\S64.4]{II}. Even the auxiliary
relative degrees are at most $7m/d\le m/7$.
\end{proof}

\begin{lemma}[Restriction at the changed reference]
The source induced from $K$ satisfies \eqref{rt:oneinput}
with $U$ in place of $W$. If both references change, the smaller
upper bound suffices for descent.
\end{lemma}
\begin{proof}
By the preceding compatibility one need only restrict the inducing
block and induce through output degree $m$. For two changed references
the adjoints are identical and the mutual order is at
most the larger bound by the ultrametric through $W$. After the
earlier restriction this inclusion persists by the twist sum since
both distances are $f$. An ordinary source already satisfying
\eqref{rt:oneinput} at $W$ gives the tests on an enlarged interval
there, provided the enlarged vertical bounds hold. This follows by
agreement of projection and of the vertical map on the overlap.
For a later ordinary direction of break $>f$, its required tests
retain the earlier scalar disagreements. Their order at an earlier
reference of degree $d$ and outgoing height $J$ is $7dJ-6f$.
For an ordinary break below $f$ use the square on the two early
directions first. Both preceding distances are bounded by $F_P(f)$,
and the required margin is $2dJ<d(B-F_P(f))$.
\end{proof}

\begin{lemma}[Descent from the earlier directions]
Given the extra comparisons on the side $k>f$, the primed
identifications for more than $m^2$ distinct leading
lines give the original comparison with multiplicities.
\end{lemma}
\begin{proof}
Take the primed horizontal restriction and the lower vertical
restriction of the opposing member in degree $m$, using the extra
comparisons specified above on the side with $k>f$. As in
\cite[Proposition~64.4]{II}, this identifies two fixed Weil entries
after restriction by each earlier direction. Distinct leading lines
remain distinct on the comparison field, since their nonzero mixed
products have distance $f$ and the other distance is strictly greater
than $f$. Choose more than $m^2$ lines after excluding split or
coincident constituents by \cite[Lemma~7.4]{II}. An intertwiner
on restriction gives a character eigenspace in the original $\Hom$.
There cannot be that many distinct nontrivial eigenspaces. Applied
also to the constituents and their endomorphisms, this is the descent
with multiplicities of \cite[Lemma~7.5]{II}. Adjunction with the
inducing block now gives the original factor. All these operations
use \cite[Proposition~7.3]{II} for a transitive orbit, retaining its
unramified field of definition and Frobenius action.
\end{proof}

\section{Return from two exterior orders}
In the return of \cite[\S79]{II} the reference of the upper projection
has degree $m$. We use change of characteristic for the lower restriction
and two consecutive exterior orders for the upper one.

Suppose the last reference $T$ of degree $D>1$ has scalar disagreement
$s$ with $X$, and write $J=F_T(s)$. In this section take a high first
direction as in \cite[Lemma~73.2]{II}. Thus $T$ has the inducing
presentation on a total field with last permutation break $\ell_N$,
and the first direction has break $j>\ell_N$ in the saturated case
of (73.2). Write $K/F$ for its field, $X=\Ind_{K/F}P$, $n=m/7\ge D$,
and $W=T|_{W_K}$. Put
\[
 w=\frac{m(s-J)}{m-1},\qquad A=w+J=s+w/m,\qquad
 A_P^*=7A-6j,\qquad R=m(A-j).
\]

\begin{lemma}[The high direction]
Both $X$ and $P$ are irreducible through $j$. Their adjoints and
conjugate distances satisfy \eqref{rt:band}.
\end{lemma}
\begin{proof}
The group at $j$ fixes the old labels and maps onto the cyclic
quotient. Passage to the kernel preserves their orbits through $j$.
The full diagonal on the old labels gives the last line. Explicitly,
\begin{equation}\label{rt:band}
\begin{aligned}
 &R\ge j,\qquad v_X=A-j/m,\qquad v_P\le A_P^*-j/n,\\
 &A_X=m(m-1)A,\quad A_P=n(n-1)A_P^*,\qquad
 S_K(P,P^\sigma)-A_P=R\quad(\sigma\ne1),\\
 &F_T(u)=F_W(u)=u-w\qquad(\ell_N\le u\le j).
\end{aligned}
\end{equation}
The scalar
endpoints give the adjoints, and subtraction in the induced adjoint
gives $R$ as in \cite[(79.1)--(79.3)]{II}.
\end{proof}

\subsection{The earlier fields and the two cuts}
Fix an exterior threshold $Q$. We choose $f_0,N_0$ subject to
the following inequalities, where $L_X=m(A-f_0)+f_0$,
\begin{equation}\label{rt:retconditions}
\begin{aligned}
 \max\{\ell_N,(1-E)/\beta\}&<f_0<j<1,\qquad
 f_0/D<f_0-w<J/2,\\
 N_0&>\max(Q,R+j),\quad 2N_0<L_X,\quad
 2N_0+6R<L_X+6f_0,
\end{aligned}
\end{equation}

\begin{proposition}[Return from the exterior]\label{rt:return}
Under \eqref{rt:band} and \eqref{rt:retconditions}, assume the
comparison in this family for all orders $S_F(V_1,V_2)-A_X>Q$,
including tests on tame extensions. Then $X$ admits the comparison
with every remaining member $Y$ of the family.
\end{proposition}

\begin{lemma}[Earlier directions]
After tame preparation one may take more than $4\cdot49$
earlier directions of break $f_0$, pairwise distinct even over $K$.
\end{lemma}
\begin{proof}
Take earlier cyclic fields $L_i/F$ at $f_0$, prime to seven in
integral units, with more than $4\cdot49$ pairwise distinct leading
lines on a common tame preparation. This is possible by
\cite[Lemma~7.4]{II} since $f_0<j$. On $K$ the nonzero mixed
products across two such lines still have break $f_0$.
\end{proof}

Fix such fields $L_i$. Primes on entries denote restriction along $L_i/F$ or $KL_i/K$
and primes on numbers above $f_0$ denote $u'=7u-6f_0$.

Use the rows
\[
 (Z,U,r,a,y)=(X,T,m,A,s),\qquad
 (P,W,n,A_P^*,7s-6j).
\]

\begin{lemma}[The scalar test on restriction]
In either row the primitive test $C$ of $Z'$ has scalar disagreement
$x$ above the last projective break of $Z'$, also when $n=D$.
\end{lemma}
\begin{proof}
In either row $y=a-w/r$, $F_Z(y)=F_U(y)=a-w$, and
$B_Z\ge r(a-w)$ by the primitive denominator. The twist distances
at $f_0$ are $f_0,D(f_0-w)$ by irreducibility and the last line of
\eqref{rt:band}. In particular both restrictions are totally wild.
The adjoint twist sum gives
\begin{align*}
 A_{Z'}&=7A_Z-6(r^2-1)f_0,\\
 F_{Z'}(y')-F_{U'}(y')&=6(f_0-w-f_0/r)>0 .
\end{align*}
Put $H=H_{Z\otimes U^\vee}$. Reflection gives
$F_U(H(v_Z))=r(y-v_Z)\ge j-w=F_U(j)$.
Take $v_Z<z<y$ with $H(z)>f_0$. A smaller member agreeing with
$Z'$ strictly above $z'$ would induce to an entry of degree $r$,
since each wild constituent has the full denominator against $U$
at $y$. The induced entry $Z_1$ would have the same scalar strictly
above $z$. Its reflection at $z$ for the tensor with $U^\vee$ is
therefore $H(z)$. A self intertwiner of break $f_0$ on $Z_1$,
tensored with the identity, belongs at an index just above $f_0$
to a commutant contained in $1\otimes\End(U^\vee)$ by
\cite[(30.1)]{II}. This would make the intertwiner scalar.
Hence the primitive disagreement $x$ of $Z'$ with its smaller test
$C$ lies above $z'$ and is scalar by \cite[Lemma~29.2]{II}.
\end{proof}

\begin{lemma}[The two cuts]
The projected degree is divided by seven and the new upper cut is
the cyclic transform of the old cut.
\end{lemma}
\begin{proof}
One has $x<y'$, $\dim C=r/7$ and
\begin{equation}\label{rt:newcuts}
 B_{Z'}=7L_Z-6f_0,\qquad L_Z=r(a-f_0)+f_0 .
\end{equation}
For $r>D$ the competitor $U'$ gives $x\le y'$. For $r=D$, equality
of the normalized heights of $Z',U'$ at a larger $x$ would contradict
the positive difference just calculated, constant above $y'$.
At $x=y'$ the reduced denominator forces $\dim C=D/7$. A scalar
distinct from that of $U'$ would violate integrality if $r>D$ and
the height difference if $r=D$. Agreement contradicts the strict
continuation inequality \cite[(31.2)]{II}, which gives
$F_{U'}(y')>F_C(y')=F_{Z'}(y')$. Thus $x<y'$. The disagreement
of $C$ with $U'$ at $y'$ now forces $\dim C=r/7$. Subtract
\[
 F_{Z'}(y')= B_{Z'}/r+r(y'-x),\qquad
 F_{U'}(y')= B_{Z'}/r+(r/7)(y'-x)
\]
and eliminate $y'-x$ to obtain \eqref{rt:newcuts}.
\end{proof}

\begin{lemma}[The vertical bounds]
The two vertical comparisons satisfy the strict cut inequalities
at $N_0$ and $H_0=(N_0+6R)/7$. Moreover $2N_0'+6R'<B_{X'}$.
\end{lemma}
\begin{proof}
The extra term at seven occurs in
\[
 7L_P=L_X+6R+6f_0 .
\]
Indeed $2H_0<L_P$ is equivalent to $2N_0+6R<L_X+6f_0$.
We have $B_X/2<L_X<B_X$ and $L_P<B_P$ by the two inequalities on
$f_0-w$. Consequently both vertical hypotheses hold, and
\[
 2N_0'+6R'<B_{X'}
 \quad\Longleftrightarrow\quad 2N_0+6R<L_X+6f_0.
\]
In particular the stronger bound $2N_0+6R<L_X$ is unnecessary.
\end{proof}

\subsection{The two coordinate systems}

\begin{lemma}[The lower vertical fields]
On the projection field $I$ at $P$, the earlier directions give
cyclic fields $I_i/I$ of break $f_0$ with distinct character kernels
$E_i$. Transfer over $L_i$ and $KL_i$ supplies the Laurent coordinates.
\end{lemma}
\begin{proof}
The restored slope on $K$ is at most $7-6j<7E$, and the slope on
$KL_i$ is bounded by $7(7-6j)-6f_0<49E$. Hence
\cite[Theorem~40.1]{II} applies on the indicated open halves at
$P,P'$. This supplies the comparisons of degree $m$ for the last
vertical restriction. Proposition~\ref{rt:cyc} gives cyclic fields
$I_i/I$ of break $f_0$ and distinct kernels $E_i$ on characters,
since all nonzero mixed products have distance $f_0$ on $P$.

Over $L_i$ we instead use a truncated triple of integral length strictly
between $7-6f_0$ and $7E$, after refinement. Indeed
\[
 j'<7-6f_0<7E,\qquad H_0'/n<j',\qquad
 j'<7(7-6f_0)-6j'.
\]
For the middle inequality use $N_0>R$ and
$N_0+7R<m(A-f_0)+7f_0\le m(A-6f_0/7)+6f_0$.
The induced length over $KL_i$ exceeds the last expression in the
display by the subgroup formula. Transfer on these fields is arithmetic,
using \cite[\S37 and Lemma~37.1]{II}. The centers and their interior
entries, the primitive tests from \eqref{rt:newcuts} and their variations
retain the restored slope since the disagreements are strictly below it.
The Laurent table therefore gives coordinates and inverses there.
\end{proof}

\begin{lemma}[Descent of the horizontal field]
The conjugate labels of $P$ cut out a cyclic field $M_0/I$ of
break $R$. The horizontal field at the $i$-th earlier direction is
identified with $M_i=M_0I_i$ through the required orders.
\end{lemma}
\begin{proof}
The mixed and Laurent columns at $P'$ are identified on the lines by
the quotient Tate factors. The primary condition follows from the
ratios of determinants on the ground field. If the two trace characters
on $KL_i$ differ by a change of argument $c$, the change of argument
on the projected field is $c^n$ by \cite[(41.2)]{II}. Use
\cite[Theorem~39.1(ii)]{II} at this scale, since $H_0'/n<j'$.
On the primed Laurent pair apply \cite[Lemma~70.3]{II} with
\eqref{rt:newcuts} and the two strict half bounds just proved.
It follows that the seven labels $\mathcal D$ of the conjugates of
$P$ on $I$ restrict to a group on each $I_i$. They already form a
group on $I$. For any two labels their product is a third modulo
$E_i$ for every $i$. Two indices give the same third label, and
their kernels intersect trivially. Write $M_0/I$ for the resulting
cyclic field of break $R$. Since $H_0'>R'$, extension of the comparison
of shifts identifies the primed horizontal field with $M_i=M_0I_i$
through the required orders.
\end{proof}

\begin{lemma}[Restriction of the projected entry]
Below the working order, the projected restriction is induced
from the corresponding Laurent series character.
\end{lemma}
\begin{proof}
For $a_X(V)<N_0$ the projected restriction $\tau_V$ and the
Laurent line $b_i(V)$ satisfy
\begin{equation}\label{rt:restriction}
 \tau_V|_{W_{I_i}}=\Ind_{M_i/I_i} b_i(V).
\end{equation}
Let $\tau_V$ be the projected arithmetic entry of
$V|_{W_K}$ at $P$, of degree seven on $I$, allowing sums and orbits.
Write $b_i(V)$ for the Laurent line of $V|_{W_{L_i}}$ at $X'$,
transported to $M_i$.
Test the left side against lines of order $<H_0'$ on $I_i$.
The vertical comparison at $P$ gives the factors against the
corresponding columns on $KL_i$. Transfer to the Laurent fields
and induce the columns. The norm formula just obtained gives the
same factors as on the right by adjunction. Both slopes are below
$H_0'$ since $N_0'=7H_0'-6R'$. This proves \eqref{rt:restriction}
by \cite[Theorem~17.2 and Proposition~7.3]{II}, including the Euler
terms of the orbit. We may now restore the additive scales.
\end{proof}

\subsection{Exhaustion and descent}

\begin{lemma}[Relations on projected lines]
Every multiplicative relation among the projected lines in the
two intervals holds among the corresponding Laurent series lines.
\end{lemma}
\begin{proof}
Let $M$ be the projection field at $X$, and write $y_V$ for the
line on $M$ whenever the split order is also $<N_0$. For every
finite list in the two intervals one has
\begin{equation}\label{rt:products}
 \prod_V y_V^{e_V}=1\quad\Longrightarrow\quad
 \prod_V b_i(V)^{e_V}=1\qquad(e_V\in\mathbf Z).
\end{equation}
The additive characters on $M,M_0$ have the same last grade
$-A_X$, since $A_X=7(A_P+6n^2j)+6R$.
Take the primitive test of $X'$ in \eqref{rt:newcuts} and its monic
variations of \cite[Lemma~35.5]{II} in the Laurent system. Their
arithmetic inverses transported to $L_i$ have degree $n$. For each
such $C$, adjunction gives
\[
 S_F(X,\Ind_{L_i/F}C)-A_X=(B_{X'}+6f_0)/7=L_X .
\]
A splitting would give equal orders for all constituents since the
twist distance $f_0$ at $X$ is smaller than $L_X$. The cut $B_X$
excludes their degrees, also after unramified enlargement. Hence these
are exterior tests on the same scalar family, at order $L_X$ against
each $V$ as well. Their split orders follow from the spectral exponent.
The quotient of the comparison at $V$ by that at $X$ evaluates $y_V$
at a fixed argument since $2N_0<L_X$. On the Laurent side it evaluates
$b_i(V)$ on the adjusted monic since $2N_0'<B_{X'}$. Ratios of these
arguments generate the principal units by \cite[Lemma~35.5]{II}.
The determinant ratios give the ground restriction, and the original
argument has valuation prime to seven by the primitive Swan and the
scale correction of multiplicity $n$. This proves \eqref{rt:products}
on a uniformizer too.
\end{proof}

\begin{lemma}[Two consecutive orders]
At two consecutive orders between $\max(Q,R+j)$ and $N_0$,
the extensions from $K$ exhaust the projected lines at $X$ and
give every conjugate in \eqref{rt:restriction}.
\end{lemma}
\begin{proof}
Take consecutive integers $d_0,d_0-1$ with
\[
 \max(Q,R+j)<d_0-1<d_0<N_0,\qquad
 7\nmid(d_0-R)(d_0-1-R).
\]
Only two residues are excluded after a sufficiently fine tame dilation.
For either order $c_0$ the conjugate quotients of a character $b$ on
$M_0$ of that order have order $c_0-R>j>f_0$. Thus
$Q_b=\Ind_{M_0/I}b$ and its restrictions to $I_i$ are totally wild.
Its slope is $(c_0+6R)/7<H_0$. The inverse at $P$ is invariant under
conjugation over $F$. Indeed the conjugate line tests differ by
$\mathcal D$ after restriction modulo each $E_i$ by the primed norm
formula. The quotients already belong to $\mathcal D$ on $I$ since
$E_i E_l$ has orders at most $f_0<R$ for distinct indices.
Now use recognition against the lines, since $Q_b$ has these self twists.
The seven extensions to $F$ have arithmetic order $c_0$ at $X$ by
adjunction and therefore split order $c_0$ by the exterior comparison.
They remain distinct after the earlier restrictions by vertical
restriction at $P$. Hence they give all seven conjugates of $b$ on
each $M_i$ by \eqref{rt:restriction}. Modulo unramified twists the
free orbits of size seven and the seven extensions cancel in the
count, giving all characters of this order on $M$.
\end{proof}

\begin{lemma}[Simultaneous lifting]
Through the higher order $d_0$ the line assignments lift, after
conjugation, to a single character group isomorphism $y\mapsto b_y$
between the fields $M$ and $M_0$.
\end{lemma}
\begin{proof}
Let $G,G_0$ be the groups of characters through order $d_0$ on $M,M_0$.
The top order generates, by taking quotients. By \eqref{rt:products}
the assignments extend to homomorphisms $G\to G_0/E_i$. Modulo
$E_i E_1$ the seven possible equalities with a conjugate of the
first map define subgroups covering the top order. If all are proper
on the finite seven-primary unit group of characters, enlarge each
to index seven. Two distinct ones intersect in index $49$, so the
fraction covered is at most $1-1/49$, and if all coincide it is $1/7$.
The fraction of the top order is $1-1/|\mathfrak k|$ for the common
residue field $\mathfrak k$, which we can take of size $>49$.
This forces one choice on that group and then on all of $G$ by the
tame and unramified values, as in \cite[\S72.5]{II}. Make this choice
for each $i$. The first two maps lift uniquely together since
$E_1\cap E_2=1$. At both orders the conjugates are distinguished
modulo $E_i E_1$ by $c_0-R>f_0$. Thus the lift $y\mapsto b_y$
represents all the maps, and is an isomorphism by exhaustion at the top
order.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{rt:return}]
The exterior comparisons with $X$ give equality of the two Tate
factors at both orders. The two unit Fourier inversions of
\cite[\S72.6]{II} extend the equality through $d_0$. The first gives
additivity on units with unit sum, hence on the truncated ring by
differences of units. The second identifies the uniformizers. The
unchanged unramified parameter then gives the full equality.
Finally comparison of $Y$ with an entry at $d_0$ places its split label
$y$ through $d_0$ by the ultrametric. Equation~\eqref{rt:products}
identifies $b_i(Y)$ up to conjugation with $b_y|_{W_{M_i}}$.
By \eqref{rt:restriction} and \cite[Lemma~7.5]{II} we get
$\tau_Y=Q_{b_y}$ before restriction. Adjunction with $P$ and the
Tate equality give the desired factor. Remove the preparation by
\cite[Lemma~18.3]{II}.
\end{proof}

\section{The common scalar comparison in degree 49}\label{rankforty}

Let \(P\) be the sole nonlinear smaller test, of degree seven and
slope \(t\) after division by the common character. Let \(X,Y\)
have degree \(49\). For each \(Z=X,Y\) assume that \(Z\otimes P^\vee\)
has sole break \(s\) and that \(Z,P\) act by distinct scalars at
\(s\). Assume \(7t,343s\) are integers prime to seven. The scalars
of \(X,Y\) may differ.

\begin{proposition}[The comparison at a common scalar test]\label{fn:common}
Under the induction hypotheses at \(i\), the pair comparison for
\(X,Y\) holds on every tame testing field with the prescribed
extensions, for all residues of \(S_F(X,Y)\) modulo seven.
\end{proposition}

Assume that the wild classes are distinct, the diagonal comparison
settling the other case. Use \(t=1\) in numerical inequalities
and the original grading for denominators and ramification groups.
Let \(\kappa\) be the least positive break of a wild
self twist of \(P\), and put
\begin{equation}\label{fn:orders}
 \delta=7(1-s),\quad J=1-\delta,\quad G=7J,\quad
 v=\frac{S_F(X,Y)-A_X}{49},\quad e=J-v .
\end{equation}

\begin{lemma}[Orders at the common test]
Both orders at \(P\) equal \(G\), of denominator seven in the
original units. One has \(0<v\le J\).
\end{lemma}

\begin{proof}
By \cite[Lemma 8.2 and \S70.1]{II} one has
\[
 0<\delta<\kappa\le 7/8,\qquad
 A_X=A_Y=49^2s-49J,\qquad 0<v\le J .
\]
Indeed the last projective break of \(P\) is \(1-\kappa/7\),
strictly below \(s\). Its normalized commutant integral at \(s\) is
\(1-7(1-s)\). Thus the order at \(P\) of either member is \(G\).
In the original units \(G=49s-42t\), so \(7G\) is prime to seven.
This denominator will be used even on a field where the transported
order is integral.
\end{proof}

By a direction of \(Z\) we mean a nontrivial character of order seven
giving a wild self twist, taken up to a nonzero power. When a cyclic
field is required we take a fixed direction on the common Sylow
preparation and its actual cyclic extension, as in
\cite[\S7.3 and Lemma 70.1]{II}. A least direction has the least
break among the wild self twists.

The two ranges are \(\delta<5/7\) and \(\delta\ge5/7\).

\subsection{A tower with a single break}\label{fn:plane}

A permutation break refers to the nonconstant part of the
permutation representation.

\begin{lemma}[The translation plane]\label{fn:onebreak}
Let \(H/F\) be totally ramified of degree \(49\) with one
positive permutation break. After Sylow preparation it admits
two cyclic steps of degree seven, with wild image the translation
plane over \(\F_7\).
\end{lemma}

\begin{proof}
Include the permutation quotient in the finite quotient used for
the preparation. Write \(b\) for the break. At \(b\) the dimension
of the invariants on the permutation space is one, so the image
of the ramification group is transitive. This image is a quotient
of the elementary abelian grade at \(b\). A faithful transitive
abelian group acts regularly, since a point stabilizer then fixes
every point. This proves the assertion about the plane at \(b\).
Wild inertia centralizes this grade. A permutation commuting with
all translations is translation by its value at zero. Consequently
the full wild image is the same plane.

Use the distinguished embedding as zero. The normalizer of the
translations acts by
\[
                 u\longmapsto c(g)+A(g)u .
\]
The image of \(A\) is a seven-subgroup of \(\GL_2(\F_7)\), of
order at most seven, and kills inertia since it kills wild inertia.
Thus the linear part is unramified of order dividing seven.
Choose a nonzero fixed linear form \(\lambda\) on \(V\).
Then \(g\mapsto\lambda(c(g))\) is a homomorphism, surjective on
translations and zero on the stabilizer of zero. Its kernel gives
\(K_1\). On the line \(\ker\lambda\) the linear action is trivial
since \(\F_7^\times\) has order six. The action of the kernel on
that line is therefore by translations with stabilizer the original
point stabilizer. This proves cyclicity of \(H/K_1\).
\end{proof}

\begin{lemma}[Directions and trace orbits]
A common direction on the last grade lifts to cyclic steps on both
sides. The plane orbit calculation of the seventh trace defect
descends to the original fields.
\end{lemma}

\begin{proof}
The dual plane of translations injects into the character group
of the last wild grade. If an opposing fixed direction belongs to
this plane on that grade, it has a unique lift in the plane and
the lift is fixed. For two planes with nonzero intersection use a
fixed nonzero vector of the intersection and lift on both sides.
Indeed a seven-group on a nonzero \(\F_7\)-space fixes a nonzero
vector. Multiplication on the induced summands by the values of
the linear character gives the implementing operator. Its line is
fixed and its seventh power is scalar. This supplies the two actual
cyclic steps. They may coincide, differ by an unramified character,
or have a quotient of smaller positive break. In the last case one
must compute the relative different using the smaller break.
If the planes do not meet in the specified direction, independence
on the grade gives the full relative break by the subgroup formula.

For the valuation estimates we can now extend scalars by the
unramified extension of degree seven. The field \(H\) becomes
elementary abelian there. A cyclic extension of strictly higher
break stays disjoint, since every degree-seven subfield on the
plane has break \(b\). This justifies grouping the terms in the
trace and norm calculations of
\supp{5}{\S\S2660--2661, 2670, 2674, 2681, 2913 and 2929}
by translations. For example a multiplicity vector on the plane
of total mass seven fixed by a nonzero translation is constant
on its orbits of size seven. It must be the indicator of one
coset of a line. In the expansion of
\[
          \frac{\Tr(z^7)-\Tr(z)^7}{7}
\]
the corresponding coefficient is \(-6!\equiv1\bmod 7\).
The other nonconstant vectors with trivial stabilizer give full
trace orbits. Thus in the surviving part of the seventh elementary
coefficient the sign is positive. The trace defect just displayed
is an integral symmetric polynomial in the conjugates. Like
the norm, trace and characteristic coefficients it commutes with
scalar extension. A congruence on original arguments descends by
intersection of ideals. We evaluate all additive characters and
make the two cyclic inductions on the original fields. This use
of scalar extension involves no extraction of a seventh root of a
local constant.
\end{proof}

\subsection{Reduction on the open interval}

\begin{lemma}[Terminal towers]
For \(\delta<5/7\) in normalized units it suffices to treat
two cyclic towers with \(\delta=48\kappa/49\) and both first
breaks strictly above \(\kappa\).
\end{lemma}

\begin{proof}
The interval \((1/7,J/2)\) is available for the logarithmic
prescription since \(J>2/7\). Temporarily restore \(t\), writing \(\delta=7(t-s)\), \(J=t-\delta\), and scale the
other orders in \eqref{fn:orders} accordingly. Denote the two least
breaks by \(k\le K\). The reduction to the two terminal towers
of \supp{5}{\S\S2733--2737} leaves
\begin{equation}\label{fn:towers}
\begin{gathered}
 t/3\le\delta=48\kappa/49,\qquad x=\delta/8,\qquad
 e>\kappa/7,\qquad 0<v\le(t+x)/6,\\
 L=7x+e=t-x-v,\qquad \kappa<L\le k\le K .
\end{gathered}
\end{equation}
To specify the use of this reduction, a common minimizing
character when \(e\) reaches the smaller projective deficit is
taken first, by \cite[Lemma 70.1]{II}. On the remaining high
steps \cite[Lemma 70.2]{II} gives the displayed value of
\(\delta\) and the single intervening commutant interval. The
case of a common high step in the reduction uses the two lower
prescriptions before transport of their quotient
(\supp{5}{\S\S2734--2736}). The last operation there
is specialization, one member at a time. It gives actual towers
of two cyclic steps whose breaks, in the respective integral base
units before scaling, satisfy
\[
                  L\le k_i\le j_i\le 7L/6+o(1).
\]
At a retained first step one specializes only the second. The
error denotes the arbitrarily small excess on the refining tame
grids. The common-step argument has already been made when the
two terminal towers are used.
\end{proof}

\begin{lemma}[The unequal marks]
Outside the range of the low cyclic change, the remaining
calculation has \(S\le15/41\) and a smaller one-break field
of degree \(49\) with \(k<K\).
\end{lemma}

\begin{proof}
In the rest of the open interval argument we retain the notation
of the successive reductions.
Normalize \(L=7\), so \(t=7+x+v\). In these units put
\[
 y=\beta K-6,\quad S=v-y,\quad I=1-x,\quad B_0=1-y,\quad
 V_{\rm pair}=v=S+y .
\]
Here \(S\) is a number, distinct from the pair function \(S_F\).
In the open subregion
\begin{equation}\label{fn:internal}
                S<2I,\qquad V_{\rm pair}<7I
\end{equation}
the low cyclic change of \supp{5}{\S\S2921 and 2926}
uses a strictly smaller ratio \(\delta/t\) for the prime-to-seven
case. In the divisible case it uses the prime-to-seven comparison
at the current ratio. We verify uniformity after the direct comparisons.
In the complement \supp{5}{\S2941.2} gives the following cases. For
\(5S>2\) use the direct comparisons of \supp{5}{\S\S2928--2929}.
For \(5S\le2,\ S>15/41\) use \supp{5}{\S2935}. On the remaining interval
the reducible restriction is the calculation of \supp{5}{\S2937}, and the
pure restriction with sufficiently large drop is that of \supp{5}{\S2938}.
The equal marks and the upper limiting mark are included in these
cases. The remaining smaller inducing field \(H_1\) has degree
\(49\) and just one break \(k\), with \(k<K\). Write
\[
              q=\frac{48}{49}k-7\ge0 .
\]
This local variable measures a drop. It is independent of the
residue cardinality. For \(7\nmid S_F(X,Y)\) one has \(q=0\)
by \supp{5}{\S2638.1}. Lemma~\ref{fn:onebreak}
applies to \(H_1\), including when it is used in the auxiliary
norm calculation for an unequal pair.
\end{proof}

\subsection{The two regions of numerical parameters}

\begin{lemma}[The two polygons]\label{fn:polygon}
For unequal marks in the remaining range the possible
\((S,B_0)\) lie in a quadrilateral and a triangle.
\end{lemma}

\begin{proof}
For the direct computation put
\[
\begin{aligned}
 d_0&=B_0/7,& d_2&=7-B_0,& w_*&=1-d_0,& n&=1+S,\\
 w&=(7+q)/8,& \Delta_y&=7(1-w)-B_0,& U&=V_{\rm pair}-q,& h&=n-w_*,\\
 \theta&=q/7,& c_*&=6\theta,& r&=w_*-x,& \rho_0&=I+\theta,\\
 z&=(6S-y)/7,& g&=z-x/7,& \tau&=z-d_0,& L_s&=7(h-2z).
\end{aligned}
\]
Thus \(L_s=2-5S-B_0\). We use \(\Delta_y\) as the
notation for the difference \(y-(1+7q)/8\). The last comparison
will use the two further bounds
\[
 \delta_0=x+\Delta_y-w=x-q-B_0,\qquad
 \gamma_0=\min(I,\rho_0+\delta_0-c_*).
\]
The first mark bound and \(\delta/t<5/7\) give
\[
 S\ge 1/3-4B_0/21,\qquad x<5(8+S-B_0)/51 .
\]
For the latter substitute \(8x=\delta\) and \(t=8+x+S-B_0\).
When \(V_{\rm pair}\ge7I\), \(x\ge 1-V_{\rm pair}/7\).
Combining the two bounds on \(x\) gives \(S\ge13/43+B_0\)
on the closure. When \(S\ge2I\), the lower bound is instead
\(1-S/2\), whence \(61S\ge22+10B_0\).
In both cases \(B_0\ge0,\ S\le15/41\). Thus, with
\[
             a=15/41,\qquad d=13/43,\qquad b=28/1075,
\]
the two closed polygons in \((S,B_0)\) have vertices
\begin{equation}\label{fn:vertices}
 \begin{aligned}
 &(a,0),\quad(1/3,0),\quad(d+b,b),\quad(a,a-d),\\
 &(22/61,0),\quad(a,0),\quad(a,(61a-22)/10).
 \end{aligned}
\end{equation}
The second polygon is needed at seven.
\end{proof}

\begin{lemma}[Precision on the polygons]
For \(0\le q\le V_{\rm pair}/3\) the seventh power lift has
precision \(D_\zeta>x+L_s\), and \(h<V_{\rm pair}/3\).
\end{lemma}

\begin{proof}
We record the inequalities used in the computation for
\(0\le q\le V_{\rm pair}/3\). Each entry on the left of the table
is strictly greater than the number on its right.
\[
\begin{array}{lc@{\qquad}lc}
\toprule
 V_{\rm pair}/3-h & .059 & 2\gamma_0+q-L_s & .032\\
 2\tau+I-S & .134 & 2z+\gamma_0-h & .135\\
 7g+\tau+\rho_0-h & .174 &14g-2d_0-S & .028\\
 7g+2z-d_0-S & .134 & 3z-h & .094\\
 d_2-n-h-7c_* &2.53& d_2-7x-r &1.06\\
\bottomrule
\end{array}
\]
In addition,
\begin{equation}\label{fn:bounds}
\begin{gathered}
 \tau>\theta,\quad 3\tau>S,\quad 7\tau-c_*>h,\quad
 w_*-c_*>h,\quad w_*>q+\rho_0+r,\\
 \delta_0>r>\theta,\quad 2I>L_s,\quad
 7g>z,\quad 2\cdot7g>L_s,\qquad 7z\ge w_* .
\end{gathered}
\end{equation}
For verification split the minima, substitute the two endpoints
of the interval for \(x\) and \(0,V_{\rm pair}/3\) for \(q\),
and use \eqref{fn:vertices}. This tests affine functions and
is sufficient, including on a common edge. For example the
smallest surplus for \(x-6w/7\) is at
\((S,B_0,x,q)=(15/41,0,33/41,56/123)\), where it is
\(132/164-131/164=1/164\). For the arithmetic comparison prior
to the change of variables use the same test in
\supp{5}{\S2943.2} with the extended bounds of
\S2945.1. In particular, putting \(H_c=S-\theta-w/7\) and
\(u_c=n-w\), we get \(H_c/2-u_c/7>.009\).
The required accuracy of the seventh power lift is
\[
 D_\zeta=\min(w+\Delta_y,x+\Delta_y+w/7,x+g+\Delta_y)>x+L_s .
\]
Indeed \(7g+D_\zeta-n>.163\) and \(n=7z+L_s\).
This is the precision needed after increasing the upper bound on
\(q\) from \(1/14\) to \(V_{\rm pair}/3\).
\end{proof}

\subsection{The two polynomial variables}\label{fn:slots}

\begin{lemma}[The two monic arguments]\label{fn:monics}
For \(q\le V_{\rm pair}/3\) the lower comparison reduces to
opposite monic evaluations, with exponent \(+1\) on the side of
the larger block.
\end{lemma}

\begin{proof}
Use the notation of Lemma~\ref{fn:polygon}. Write \(K_2\) for the
larger first field, \(K_1\) for the chosen first field in \(H_1\),
\(E_0=H_1K_2\) and \(W_c=K_1K_2\). On \(K_2\) take the normalizing
line with coefficient \(y_0\) and scale \(D_0\) of grade \(-d_2\).
On \(H_1\) let \(\beta_1\) be the coefficient of the inducing
character of the smaller member. The normalized coefficient and its
correction on \(E_0\) are
\[
 G_0=(\beta_1-y_0)/D_0,\qquad
 \Gamma=G_0+\chi\zeta .
\]
Here \(\chi\) is the coefficient of the seventh power correction
divided by \(D_0\), and \(\zeta^7\) agrees with \(\beta_1\)
through relative gain \(D_\zeta\). On the larger side \(B/K_2\)
is the actual degree-seven coefficient field of the normalized
inducing block. Write its coefficient in the form
\[
 M=m_0(T)=T+W(T),\quad W=\chi w_{\rm lift},\quad
 w_{\rm lift}^{\,7}\simeq y_0,\qquad R=\operatorname{min}_{K_2}T ,
\]
where the agreement is through relative gain \(w_*\), and use
polynomials of degree less than seven in \(T\).
Here a gain of \(b\) over weight \(a\) means valuation at least
\(a+b\), in ground units. Put
\[
\begin{aligned}
 \mathcal L(T)&=\chi^7(y_0+D_0T),&
 a_0&=\chi^7D_0,& N_W&=N_{B/K_2}(W),\\
 \mathcal H&=\mathcal L-N_W,&
 U_0&=R+\mathcal H,& Y_0&=W^7-\mathcal L,\\
 p_0&=R',& b_1&=m_0',& c_0&=N_W-W^7 .
\end{aligned}
\]
All primes on polynomials indicate ordinary derivatives.

For this reduction and the following coefficient estimates use
\supp{5}{\S\S2932.2, 2943.2--4 and 2945.1}.
The comparison on \(W_c\) is between two blocks of degree
seven, obtained by induction of the normalized smaller line and
restriction of the larger block. The relative wild differents from
\(E_0\) to \(K_2,W_c,H_1\), in that order, are
\(1+\theta,w/7,\Delta_y+w/7\). After the common line is removed the
slope and the order of the difference are \(S-\theta\) and
\(S-w/7\), respectively. Their difference is \(1-w>0\).
The coefficient of the smaller line is available below \(H_c/2\)
by the lift estimate above. Thus the lower comparison at
\((S-w/7)/2\) uses the two actual coefficient fields. Restoring the
line and scale gives, with exponent \(+1\) on the \(B\)-side,
the arguments
\[
        (\min_{K_2}\Gamma)(M),\qquad V'=(\min_{K_2} M)(\Gamma)
\]
up to \(D_0^{49},D_0^7\), respectively. In the first expression
one takes the product over all embeddings of \(E_0/K_2\).

\end{proof}

\begin{lemma}[The change in the second argument]
On the smaller side \(V'=(\min_{K_2}M)(\Gamma)\) agrees with
\(V=U_0(G_0)\) to relative gain at least \(\tau\).
\end{lemma}

\begin{proof}
In the coefficient calculation of Lemma~\ref{fn:monics} write
\[
 m_0(G_0+\eta)=\Gamma,\quad C=V'-V,\quad
 x_1=\chi\zeta-W(G_0),\quad \mathfrak v=1-7n .
\]
The coefficient estimates hold also when the leading coefficient
of the constant term in the second variable belongs to the base.
\begin{equation}\label{fn:power}
\begin{aligned}
 &\ord(V)=\ord(V')=\mathfrak v,\quad
   \ord(\eta)\ge -n+z,\quad \ord(C)\ge\mathfrak v+\tau,\\
 &C\simeq b_1^7p_0\eta+\tfrac12p_0'\eta^2+c_0,\qquad
   b_1^7\eta^7\simeq x_1^7,\\
 &x_1^7\simeq-Y_0-W'(T)^7(V-\mathcal H).
\end{aligned}
\end{equation}
The error in the first congruence has weight \(>\mathfrak v+S\).
The other two agreements have gains \(w_*\) at \(-7n+7z\)
and \(\min(2w_*,D_\zeta)\) at \(-7n+7g\), respectively.
The estimates are obtained before taking residues. In particular the
norm of the divided difference in the first congruence contributes
\(b_1^7\), including the term \(W'(T)^7\).
\end{proof}

\begin{lemma}[Centering the second variable]
One can center the second variable to obtain an isometric
basis while retaining evaluation at \(V=0\) for the phase.
\end{lemma}

\begin{proof}
To describe the coordinates, give \(T,G_0\) weight \(-n\) and
\(V\) weight \(\mathfrak v\). For \(q>0\), choose a polynomial
\(P_0\) of degree less than seven such that
\[
               \widehat V=V-P_0(G_0)
               \quad\text{has weight }\mathfrak v+\theta .
\]
Indeed the prime Euler derivative of \(V\) has this last grade,
by the nonzero derivative of the constant coefficient of \(R\).
Before this grade every initial exponent is divisible by seven.
These initials are represented by the seven powers of \(G_0\)
over \(K_2\), whose derivatives gain \(\rho_0>\theta\).
Successive subtraction gives the assertion. Take \(P_0=0\) if
\(q=0\). The powers \(G_0^i\widehat V^l\), \(0\le i,l<7\),
have distinct weights modulo the value group of \(K_2\), by
the two successive denominators seven. The same derivative
calculation gives full degree for \(\Gamma\).

Write the monic of \(G_0\) as \(U_0^7+Q(T,U_0)\) in the
polynomial variable \(T\), with both degrees of \(Q\) less than
seven. Use the same expansion for the monic of \(\Gamma\), with
\(U_0\) replaced by \(\min_{K_2}M\) and \(Q\) by \(\widetilde Q\).
Put \(J_0=Q(T,0)\), \(J_*=\widetilde Q(m_0(T),0)\), reducing in
the first coordinate. With the common base character understood,
the phase to be evaluated is
\begin{equation}\label{fn:phase}
  \Tr_{B/K_2}\big(M\log(J_*/J_0)\big)
       -\Tr_{E_0/K_2}\big(\Gamma\log(1+C/V)\big).
\end{equation}
The effective cutoffs are \(h\) and \(S-\theta\).
When \(q>0\) the isometric coordinates use \(\widehat V\).
Evaluation at zero in \eqref{fn:phase} is always at \(V=0\).
\end{proof}

\begin{lemma}[Gains after recentering]
Evaluation in the original variable leaves gain at least
\(\gamma_0\) above the constant bound for every nonconstant
term. The two derivative comparisons retain gain \(r\).
\end{lemma}

\begin{proof}
Use the expansion in \(\widehat V\), with second
relation
\(\widehat V^7+\widehat Q(T,\widehat V)=0\).
The coefficient of \(\widehat V^l\) multiplied by \(\widehat V^l\)
has gain over \(7\mathfrak v\) at least
\begin{equation}\label{fn:proper}
                 q+\min(l\rho_0,\rho_0+\delta_0)
                     \qquad (1\le l<7).
\end{equation}
Following \supp{5}{\S2945.2}, divide
the prime derivative of the relation by the inclusion derivative
from \(K_2\), of grade \(1+\theta\). To precision \(\delta_0\)
the derivatives of \(G_0,\widehat V\) after that division are
represented by polynomials in the first coordinate. For the former,
the error from \(\beta_1\) has gain \(x+\Delta_y-w\). For the latter
one uses the coefficient derivative of \(R+\mathcal H-P_0\)
and its ordinary derivative times the first quotient. The leading
term is the derivative of \(R(0)\), and reduction in the first
variable costs \(w_*>\delta_0\). With the weights of the
differentiated variables removed, the resulting relation is
\(\widehat Q_{\widehat V}\simeq B_{\rm der}(T)\widehat Q_T\), where
the multiplier contributes \(\rho_0\) and the accuracy is
\(\rho_0+\delta_0\). Here \(B_{\rm der}(T)\) denotes a polynomial
multiplier, in the low powers.
Derivatives of base coefficients have gain
\(1+\theta\ge\rho_0+\delta_0\). Comparing the coefficient of
\(\widehat V^{l-1}\) gives \eqref{fn:proper} inductively, since
\(l=1,\ldots,6\) are units.

Thus a nonconstant term has extra gain at least \(\gamma_0\)
even on evaluation at \(-P_0\), which loses \(l\theta\).
In particular \(Q_T,J_0'\) have gain \(q\) and \(Q_T-J_0'\)
has gain \(q+\gamma_0\), always charging the formal derivative
weight first. The derivatives \(Q_V,Q_{TV}\) have gain \(q+I\).
Write \(F_{\rm pr}\) for the difference between the fixed probe
polynomial and \(R\) in \supp{5}{\S2942.1}.
The two derivative comparisons of \S2943.4 there give
\begin{equation}\label{fn:der}
      Q_V F_{\rm pr}'\simeq Q_T,\qquad
      W'(T)^7\simeq-a_0/F_{\rm pr}'(T)
\end{equation}
through the additional gain \(r\) at their weights \(q\) above
the formal \(Q_T\)-weight and \(7g\), respectively. These use
\(w_*>q+\rho_0+r\). No division by \(J_0'\) occurs.
\end{proof}

\subsection{A residue with both coordinates moving}

\begin{lemma}[Reduction of the traces]
Through the two cutoffs the traces in \eqref{fn:phase} can be
taken by last coefficients in the algebra of the two reduced
relations.
\end{lemma}

\begin{proof}
Pass to the Laurent representatives in residue characteristic
seven, with coefficient field denoted by \(K^\flat\). We compute in
\[
 \mathcal A=K^\flat[T,V]/(T^7+R(0),V^7+Q(T,V)).
\]
The trace multiplier for the first variable is the original \(p_0\). That for the second trace in \eqref{fn:phase} is
\(Q_T+(p_0+a_0)Q_V\). Indeed one differentiates the original
monics before making the power reductions, and takes their last
coefficients. The additional derivative of the leading seventh
power is invisible by the digit bound \(d_2\).
The low relation changes by relative gain \(w_*\). Reduction in
the centered powers can lose \(q\) in the high relation, and
extraction in the original powers costs at most \(c_*\) once.
With the initial gain \(q\) in the derivatives the net accuracy
is at least \(w_*-c_*>h\). The same bound for the first monic
uses the low error directly on its constant term. This explains
the order of the passage to \(\mathcal A\).
\end{proof}

\begin{lemma}[Motion of the relations]
The simultaneous displacement by \(u(\eta,C)\), with \(u^7=0\),
fixes the pure relation and determines the second relation
uniquely in reduced powers.
\end{lemma}

\begin{proof}
Use a parameter \(u\) with \(u^7=0\). Set
\[
 T_u=T+u\eta,\qquad V_u=V+uC .
\]
There is a unique reduced polynomial \(Q_u\) with
\(Q_u(T_u,V_u)=Q(T,V)\) in \(\mathcal A[u]/u^7\).
Substitution on the reduced powers is the identity modulo \(u\),
so successive solution for the coefficients gives the assertion.
Let \(\mathcal L_u\) take the coefficient of \(T^6V^6\) after
reduction by \(T^7+R(0), V^7+Q_u\). In the polynomial ring write
\[
 V_u^7+Q_u(T_u,V_u)
        =A_u(V^7+Q)+B_u(T^7+R(0)),\qquad A_0=1,\quad B_u|_{u=0}=0
\]
with \(A_u,B_u\) now polynomial coefficients of this identity.
Let \(\mathcal J\) be the Jacobian matrix of \((T_u,V_u)\).
\end{proof}

\begin{lemma}[Change of residue]\label{fn:reschange}
The change of variables transports the residue functional by
the Jacobian divided by the change in the defining relation.
\end{lemma}

\begin{proof}
For every polynomial \(f\) one has
\[
 \mathcal L_u(f)=
  \mathcal L_0\big(f(T_u,V_u)\det(\mathcal J)/A_u\big).
\]
By division first in \(V\), then in \(T\), the functional on
the left extracts \(T^{-1}V^{-1}\) from
\(f/((T^7+R(0))(V^7+Q_u))\), expanding at infinity in \(V\)
first. The substitution tangent to the identity modulo \(u\)
preserves this residue with its Jacobian. Indeed for a fixed
rational differential the derivative of the pulled back form
in \(u\) is a sum of two total derivatives. Each has zero
residue. This proves equality through degree six, since all
six denominators are units. Apply this coefficientwise to the
given differential. The first denominator is unchanged. In the
expansion of the second, each term with a factor \(B_u\) cancels
the first denominator. Its expansion in \(V^{-1}\) then has
polynomial coefficients in \(T\), with zero final residue.
Only \(A_u\) remains, as asserted.
\end{proof}

\begin{lemma}[Derivative of the joint phase]
The joint derivative through degree five determines the phase
\eqref{fn:phase} at the required cutoffs.
\end{lemma}

\begin{proof}
For reduced representatives let \(\phi\) take the constant term
in \(V\), and \(\ell_V,\ell_R\) the last coefficients in \(V,T\).
Multiplication by \(V\) gives
\[\ell_V(f/V)=-\phi(f)/Q_u(T,0)\]
in the moving algebra.
Use a polynomial inverse in this formula before applying
Lemma~\ref{fn:reschange}. Differentiating in \(u\), and then in
the two coordinates, gives
\[
\begin{gathered}
 (\partial_u Q_u)(T_u,V_u)
       =-(Q_{u,T},Q_{u,V})(T_u,V_u)\binom{\eta}{C},
 \\
 (Q_{u,T},Q_{u,V})(T_u,V_u)\mathcal J=A_u(Q_T,Q_V).
\end{gathered}
\]
The second equation uses the pure first relation. The factor \(A_u\)
cancels in the residue. Put \(p_u=p_0(T_u)\), \(m_u=m_0(T_u)\) and
\[
       L_u=\eta+u(\eta C_V-C\eta_V),\qquad
       N_u=C+u(C\eta_T-\eta C_T).
\]
Keep \(\Gamma\) fixed in the second logarithm. The derivative of
the difference of the two logarithms, including the trace
multipliers, is
\begin{equation}\label{fn:joint}
 \mathcal L_0\left(
 \frac{Q_T(p_um_u L_u-\Gamma C)
       +Q_V(p_um_u N_u-(p_0+a_0)\Gamma C)}{V+uC}\right).
\end{equation}

We must justify use of the parameter through degree six only.
In the centered coordinates each substitution gains at least
\(\tau-\theta>0\), and the inverse has the same property.
After the base constant from \(-P_0^7\) is removed, the initial
gain is \(q\). Thus the \(l\)-th positive coefficient in the
first logarithm has gain at least
\(q+l(\tau-\theta)-c_*=\theta+l(\tau-\theta)\). At \(l=7\)
this is \(7\tau-c_*>h\). The same bound holds for the pure
power change of \(V\), and the second logarithm uses
\(\ord(C/V)\ge\tau\). The bounds
\(n+h+7c_*<d_2,\ 7x+r<d_2\) allow the mixed characteristic
calculation on the indicated digits, including the later powering
in \(B\). Integration of \eqref{fn:joint} through degree five
therefore recovers the required value at \(u=1\).
\end{proof}

\begin{lemma}[Cancellation of the moving terms]
After integration the phase depends on the second variable only
through the constant coefficients of \(\eta\) and \(\eta^2\).
\end{lemma}

\begin{proof}
Keep both terms in \eqref{fn:joint}. Relative to the
weight of \(MV\), a gain \(b'\) in the multiplier of \(Q_T\)
contributes at least \(b'+q-c_*=b'+\theta\) against the cutoff
\(S\). For \(Q_V\) one has the additional gain \(I\) after
charging the derivative weights. By \eqref{fn:power}, in the
second parenthesis only
\[
                        -a_0 M p_0\eta
\]
is needed. Indeed \(p_u,m_u,\Gamma\) vary by gain at least
\(z\), and \(N_u-C\) gains \(\tau+z-\theta\) over \(V\).
The error bounds are \(2\tau+I,\ 14g-d_0,\ 7g+2z-d_0\),
all greater than \(S\). By \eqref{fn:der} this surviving term
cancels \((1-b_1^7)M p_0\eta Q_T\), since
\(1-b_1^7=-W'(T)^7\) and \(r>L_s-r\).

In \(L_u\) the term \(b_1^7p_0\eta\) of \(C\) cancels in the
alternating derivative. We may replace \(L_u\) by
\(\eta-u c_0\eta_V\), the quadratic error having gain at least
\(2z+\tau-d_0-\theta\) before adding \(\theta\). Expanding the
remaining factors leaves, apart from \(Q_T/(V+uC)\),
\[
 -Mc_0-b_1c_0\eta+(u-1)b_1p_0\eta^2+
      (u-\tfrac12)Mp_0'\eta^2-u p_0Mc_0\eta_V .
\]
In the denominator retain the linear change only on the first
term. Its \(c_0^2\) contribution vanishes by \(14g-2d_0>S\).
The terms in \(\eta_V/V\) and \(\eta/V^2\) cancel by taking the
\(V\)-derivative of the reduced representative of
\(Q_T p_0Mc_0\eta/V\), whose last coefficient is zero.
The errors of differentiating a reduced product or an inverse
contain the differentiated high relation. They gain \(\rho_0\)
by \eqref{fn:proper}, as does the term differentiating \(Q_T\)
in centered weights. This suffices by \(7g+\tau+\rho_0>h\).
Integrating \(u-\tfrac12\) gives zero and integrating \(u-1\)
gives \(-\tfrac12\). In the last two terms after integration
replace \(Q_T\) by \(J_0'\) using \(2z+\gamma_0>h\).
The result is
\begin{equation}\label{fn:answer}
 \ell_R\left(\frac{J_0'}{J_0}
  \left(c_0M+c_0b_1\phi(\eta)
                    +\tfrac12p_0b_1\phi(\eta^2)\right)\right).
\end{equation}
\end{proof}

\subsection{The two Cartier operations and the return}

\begin{lemma}[Seventh powers and evaluation]
In the last two terms of the residue density, the Cartier
operation permits \(\phi(A)^7\) to be replaced by \(\phi(A^7)\)
for \(A=\eta,\eta^2\).
\end{lemma}

\begin{proof}
Write \(\partial_B\) for the Euler derivative in the prime of \(B\)
and \(\operatorname{res}_B\) for the residue-field trace of the
constant Laurent coefficient. Let \(g_B\) be the multiplier of
the trace character in these coordinates, and set
\[
       D_p=\frac{g_Bc_0}{p_0\partial_BT},\qquad
       D_s=\frac{g_B}{b_1\partial_BT}.
\]
By the derivative and trace identities on \(B\), the expression in
\eqref{fn:answer} has density
\[
 D_pM+D_pb_1\phi(\eta)+\tfrac12D_sb_1^2\phi(\eta^2)
                \quad\text{against }\partial_B\log J_0 .
\]
The last two summands can be raised to the seventh power under
this residue. We verify the commutation with \(\phi\), since a
loss of \(c_*\) before powering would be too large.

For \(A=\eta,\eta^2\), write \(A=\sum_{l=0}^6 A_l\widehat V^l\).
In \(\phi(A)^7\) replace \((-P_0)^{7l}\) by
\((-P_0^7-J_0)^l\). Each extra term is a seventh power times
\(J_0^i\), \(1\le i\le6\). Its product with \(d\log J_0\) is
exact and has zero residue. Compare now
\[
          \phi\big((-\widehat Q)^l\big)
            \quad\text{and}\quad(-\widehat Q(T,-P_0))^l .
\]
The terms constant and linear in
\(\widehat Q-\widehat Q(T,0)\) agree. The others gain at least
\(2\rho_0-c_*\) after reduction, since evaluation is made just
once, and \(2\gamma_0\) without reduction. The logarithmic
derivative has gain at least \(q\). The inequalities needed are
\[
 2\rho_0-c_*+q=2I+3q/7\ge2I>L_s,\qquad
 2\gamma_0+q>L_s .
\]
The first weak inequality is an equality at \(q=0\). This
establishes the two replacements by \(\phi(A^7)\). Relation
errors are covered by \(w_*-c_*>h\ge L_s\).
\end{proof}

\begin{lemma}[The direct comparison]
For \(0\le q\le V_{\rm pair}/3\) the phase gives the individual
character of the larger member on the full multiplicative group.
The pair comparison follows in this range.
\end{lemma}

\begin{proof}
Use \eqref{fn:power} first on \(b_1^7\eta^7\) and then on its
square. Their constant coefficients to the required precision are
\(-Y_0+W'(T)^7\mathcal H\) and
\(Y_0^2-2W'(T)^7Y_0\mathcal H\). In the first retain
\(\mathcal H\) by \(-Y_0=\mathcal H+c_0\) and
\(r,7g>L_s-r\). In the second use \eqref{fn:der}. We obtain
\begin{equation}\label{fn:density}
        D_pM+D_p^7\mathcal H+
        \tfrac12 D_s^7Y_0^2+
        \frac{a_0D_s^7Y_0\mathcal H}{F_{\rm pr}'(T)} .
\end{equation}
This is precisely the density of the individual character of
\supp{5}{\S2942.1}, identified there on the whole
multiplicative group by the two proper degrees and the last
product of \S\S2942.2--5. If the wild different of \(B/K_2\)
is at least \(n\), the trace bounds already give the trivial
correction, as in that calculation.

For the comparison, transport the first argument by the powers
of the edited root. The second argument \(D_0^7V\) is the edited
monic evaluated at \(\beta_1\). Its norm to \(H_1\) is the
upper monic evaluated at \(\beta_1\). The reverse evaluation is
\(D_0^{49}J_0\) at the edited root, by expansion in \(U_0\).
The scalar on the larger field is available at
\(V_{\rm pair}/2\) since \(L_s<V_{\rm pair}/2\), and on the
smaller field by the lift computation. The matrix bound is
\(5V_{\rm pair}/2>x\). The two opposite evaluations thus give
the split comparison of \supp{5}{\S2943.7}. The
scale factors agree by transitivity of the partial norms.
In particular \eqref{fn:density} was identified also on a prime,
so this proves the required identity of the actual factors.
\end{proof}

\subsection{Completion of the open interval}\label{fn:openend}

\begin{lemma}[Change of center for the larger drops]
For \(q>S\) the comparison reduces to the prime-to-seven tests
at the current ratio.
\end{lemma}

\begin{proof}
The complementary calculation is that of
\supp{5}{\S2944}. We describe the overlap with the
preceding calculation. The center change there reduces the
pair order from \(V_{\rm pair}\) to \(V'\), with
\(Q_0=V_{\rm pair}-V'\ge q\). It applies when \(Q_0>S\).
The interior logarithm uses
\[
 h_1=S-Q_0/7,\qquad c_1=S-I-2Q_0/7 .
\]
For \(c_1<0\) the direct projection suffices. Otherwise
\(c_1<h_1/2\) follows from \(S-2I<3S/7\) on
\eqref{fn:vertices}. For the small exterior order \(V'\le2h_1\)
one needs \(r_{\rm ext}-h_1/2>c_1\) with \(r_{\rm ext}=S-z_0\) and \(z_0=w_*/6-d_0\). Here \(Q_0\ge7(y-S)/5\) follows
from \(V'\le2h_1\), so the surplus is at least
\[
           I-z_0+(y-2S)/2>0.
\]
Indeed \(I-z_0>.013\) on the two polygons. This stronger bound
on \(Q_0\) matters at seven. The interior comparison uses the
current prime-to-seven tests against the smaller lines. The
exterior line and the two residues of \S\S2944.2--5 then
identify the ratio of the two actual characters. These steps
require no divisible pair at the current ratio.
\end{proof}

\begin{proposition}[Comparison on the open interval]
Proposition~\ref{fn:common} holds for \(\delta<5/7\) in
the units of \eqref{fn:orders}.
\end{proposition}

\begin{proof}
There is strict overlap, since \(S\le h<V_{\rm pair}/3\).
Take the midpoint of \(S,V_{\rm pair}/3\) as the dividing
value of \(q\). This includes \(q=0\) in the calculation of
\S\ref{fn:slots}. The remaining cases and the induction can now
be arranged as follows. Start below \(33/47\) by
\supp{5}{\S2934}, and fix any closed interval of
ratios extending from a smaller positive starting value to a
number less than \(5/7\). The normalized parameters in
\eqref{fn:towers} have compact closure at zero tolerance.
The direct comparisons just proved apply on neighborhoods of
the closed complement of \eqref{fn:internal}, using the
alternatives in \supp{5}{\S\S2934.1 and 2946}.
In detail, at \(5S=2\) use the sign of each actual correction,
bounding its positive part in the errors. At \(S=15/41\)
one has the strict margins of \eqref{fn:bounds} with the weak
first-mark inequality \(7z\ge w_*\). Near the midpoint one
can use either calculation. For small positive \(q\) the
centering used its exact grade and required no uniform positive
lower bound for \(q\). At the limiting upper mark make the
second-step specialization before changing the retained first
field.

Consequently only a compact subset with both inequalities of
\eqref{fn:internal} strict is left to the low cyclic change.
On it the positive decrease in the ratio for the prime-to-seven
calculation of \supp{5}{\S2926} can be bounded
below uniformly. Indeed the surplus in the family of probes is
chosen first, then a sufficiently small positive break of the
auxiliary field. Both choices persist on a neighborhood by the
strict inequalities. At the two changes of formula use the
additional digit and the surplus as in \S2926. A finite cover
gives the bound. Subdivide the interval into intervals shorter
than this decrease. On each do the prime-to-seven cases first,
using the full comparisons on previous intervals. Then do the
divisible cases by \S2921 on \eqref{fn:internal}, with the
second trace of \S2921.2, and the direct comparisons elsewhere.
Every change of characteristic in this argument uses the
restricted half at a reference of degree seven, with the
equal characteristic table through \(49\). This proves the
open assertion, including its signed tame return.
\end{proof}

\subsection{The complementary interval and the two least steps}

\begin{lemma}[Orders on a cyclic step]
Suppose \(\delta\ge5/7\). It suffices to treat a positive
induction integer. On a cyclic step the normalized reference
order is \(J-\beta c/7\) and the conjugate order is \(J-c/7\).
\end{lemma}

\begin{proof}
Return to \eqref{fn:orders} with \(t=1\). For \(\delta\ge5/7\)
we have \(7/8<G\le2\), whereas \cite[Theorem 56.2]{II} needs
\(G<7/5\). If \(E>1\),
\cite[Theorem 40.1]{II} applies at \(P\), since \(2G\le4<7\)
and the last projective break is below one. We may therefore
assume the induction integer positive. For a cyclic step \(K/F\)
of break \(k\), with corresponding character \(\epsilon\), put
\begin{equation}\label{fn:inactiveorder}
\begin{aligned}
 c&=S_F(P,P\epsilon)-A_P,& d&=\beta k,& z&=k-c/7,& g&=\beta c/7,\\
 T&=1-d,& a&=T-z/7,& j&=J-g,& r&=J-c/7 .
\end{aligned}
\end{equation}
By restriction and the cyclic sum of twists, the witness line
has slope \(T\), the normalized block slope \(a\), its order
against the normalized reference \(j\), and the conjugate order
\(r\), in ground grades. The scale has grade \(-d\).
\end{proof}

For a least direction call the step \emph{inactive} if
\(d<5/7\), and \emph{active} otherwise. The former condition
gives \(7T>2\). It does not imply \(2G<7-6k\).

For the two least steps use subscripts \(s,h\) in order of
increasing marks. In the rest of this subsection both steps
are inactive.

\begin{lemma}[A common inactive step]\label{fn:commoninactive}
If \(7e>c_i\) for either least step, the common cyclic
comparison gives the pair identity.
\end{lemma}

\begin{proof}
We use the compositum computations of \supp{18}{\S\S2--5}.
On a least
step with \(7e>c\), the minimum in \cite[Lemma 70.1]{II}
is at most \(c\). The common direction is available by the
strict transfer of the implementing line. The corresponding
blocks have one paired order \(v\) and the other translates have
order \(r>v\). Thus the common cyclic comparison uses the
fixed constituent. Its strict inequality is \(49v<49r\).
At a low step the loss \(\Delta_i=\delta-z_i\) is at least
\(g_i\) by the least-mark inequality on the inducing block.
For \(j_i<a_i/2\) one has \(\Delta_i>j_i\), whence
\(2\Delta_i>J\) and the derivative can be taken to relative
precision \(g_i\). For \(j_i\ge a_i/2\), put \(l=j_i\) and
\(u=c_i/49\). Then \(6u\le\Delta_i\le l,\ r_i=l-u\).
If \(c_i=k_i\), then \(T_i\le2l+6u\). In the other case
\(k_i=\kappa\), \(\delta=\kappa-c_i/49\), and
\(T_i\le2l+10u\). In particular \(7r_i/2\ge35l/12>a_i\).
These are the two ranges of the low common-step computation
of \supp{18}{\S2}, which keeps the norm term and the
seventh logarithm term together.

For a common high step write \(x=\delta/8,\ h=k/7,\ u=h-x\).
By \cite[Lemma 70.2]{II} one has \(j=r+u,\ a=j+x,\ J=r+7u\),
with \(u>x/6,\ r\ge h/7\). The common-step calculation
separates \(j<x\), \(j\ge x,\ r<x\), and \(r\ge x\).
In the middle case \(7u>j,\ J\le16x/5\), and in the last
case \(u<3r/7,\ 7j/2>J,\ 7r/2>j\).
Indeed \(h<5/42,\ x\ge5/56\) give \(u<x/3\).
When the least marks differ we make the strict transfer first
from the smaller distance.
\end{proof}

Assume henceforth \(7e\le\min c_i\), with the least steps taken
before any replacement. For \(W=K_sK_h\) write \(D_W\) for the
normalized wild different and \(\Omega_i=D_W-d_i\).

\begin{lemma}[Two lower marks]\label{fn:lowmarks}
If both marks are below \(\kappa\), the pair comparison holds.
\end{lemma}

\begin{proof}
Here \(c_i=k_i,\ z_i=d_i,\ g_i=d_i/7\).
For a totally ramified compositum
\[
 D_W=7g_h+\Omega_h,\quad 0<\Omega_h\le g_s,\quad
 \Omega_s=7(g_h-g_s)+\Omega_h,\quad \Delta=\delta-D_W\ge0 .
\]
Indeed \(\delta-d_h\ge g_h\), and \(\Omega_h=g_s\) at unequal
marks. For \(\Delta>J-D_W/7\) one has
\(j_i=J-D_W/7+\Omega_i/7<\Delta+\Omega_i\).
The four open halves of \supp{18}{\S3} are
therefore available. In particular \(6D_W<7d_h\),
\(7D_W-d_i\le7d_h<5\), and
\(8D_W-d_i\le8d_h+\Omega_h<6\).
For \(0\le\Delta\le J-D_W/7\) use instead
\[
 T_h\le 2J-g_h+\beta\Omega_h,\qquad
 J>7g_h/5+(g_h-\beta\Omega_h)/2 .
\]
The first follows by substitution and the second by
\(T_h>14g_h/5\). In particular \(j_i>T_i/7\) and
\(7j_i/2>J\). In the determinant the difference at a matched
pair starts in degree seven with gain \(\delta-d_i\).
At a grade \(I>J/7\) one has \(7I+\delta-d_i>T_i\).
The comparison of the two remaining trace defects is the
low compositum calculation of \supp{18}{\S3} and \supp{19}{Part I}.
At \(\Delta=0\), \(\Omega_h=g_s=g_h\), and
\(5J>9g_h\). Use the choices of lines in
\S\ref{fn:plane} before applying this computation. A relative
unramified step uses the whole orbit and the unramified norm.
\end{proof}

\begin{lemma}[The tied mark]\label{fn:tiedmark}
For larger mark \(\kappa\), the normalized probes, the pair
half and the full compositum satisfy the strict bounds of
\supp{20}{\S\S2--6}.
\end{lemma}

\begin{proof}
Put \(c_*=49(\kappa-\delta)\), so \(0<c_*\le\kappa\)
by the first-mark formula of \supp{5}{\S1808}.
Retain a least direction of mark at most \(c_*\), and otherwise
lift the same first twist of \(P\) on the two sides as in
\supp{20}{\S1}. The lift is unique
on wild inertia because two choices would differ below the
least mark. Thus the fixed twist gives a fixed lift. The new
pairs \((k_i,c_i)\) are \((\kappa,c_*)\) and possibly
\((k_s,k_s)\) with \(k_s<\kappa,\ k_s\le c_*\).
In the totally ramified case \(\Omega_h\le\beta c_s/7\)
since the lifts agree above \(c_*\) when both lifted.
Equality holds on the strictly smaller step. Consequently
\[
 D_W\le\delta,\qquad z_i+\Omega_i/\beta\le\kappa,\qquad
 G_i\ge\Omega_i ,
\]
where \(G_i=\beta c_*/7\) at \(\kappa\) and
\(G_i=\beta\kappa-\beta d_i\) otherwise. These are lower
bounds for the normalized block differents. Use the literal
scalar above \(U_i/7\), where \(U_i=T_i-G_i\). With
\(r_*=J-c_*/7\) we have \(5r_*>2\kappa/7\) from
\(\kappa<5/6\). For the pair half one needs \(7v>2U_i\).
On a tied step use \(v\ge r_*\) and
\(U_i=J+(\kappa-c_*)/7\). On a strictly smaller step
\(7v\ge7J-k_s\), and the surplus is strictly greater than
\[
                5\kappa/7+c_*/7-k_s+2\beta k_s/7\ge0 .
\]
Thus the normalized probes and the pair half in
\supp{20}{\S\S2--6} are available. For the
full compositum the two additional inequalities are
\(7(a_i-\Omega_i)>2T_i\) and \(5(1-D_W)>\kappa\).
The surplus of the former is
\(7(5/7-D_W)+2d_i-z_i\), positive by the preceding bounds
on \(\Omega_h\). The latter follows from \(1-D_W\ge J\).
\end{proof}

\begin{lemma}[A higher mark]\label{fn:highmark}
For larger mark above \(\kappa\), the calibration and the
compositum comparison satisfy the bounds of \supp{20}{\S7}.
\end{lemma}

\begin{proof}
Set \(x=\beta\kappa/7\), so \(\delta=8x\), and write
\(d_i=7x+n_i\), \(n_h=n,\ n_s=u\).
With \(n_i^+=\max(n_i,0)\) and \(n_i^-=\min(n_i,0)\)
the quantities needed for \supp{20}{\S7} are
\[
\begin{aligned}
 z_i&=7x+n_i^-,&
 g_i&=x+n_i^++n_i^-/7,\\
 G_i&=x+n_i^+/7-\beta n_i^-,&
 U_i&=J-8n_i^+/7-n_i^-/7 .
\end{aligned}
\]
Use \(c_i=7(k_i-\beta\kappa)\) above \(\kappa\), and
\(c_i=k_i\) below. At equality a drop \(c_i<\kappa\) would
give \(\delta=\kappa-c_i/49\), contrary to \(\delta=48\kappa/49\).
Since \(7x+n<5/7\le8x\), we have
\(0<n<x\) and \(5J>9x+7n\). In particular
\[
 r_h=J-(x+n)/\beta>(19x+7n)/30,\qquad
 v\ge r_h,\qquad 7j_i/2>J+x\ge U_i .
\]
The surplus in \(7v>2U_s\) is greater than
\(5x/6+7n+(2/7-7/6)u\) for \(u<0\), and than
\(5x/6+7(n-u)+(16/7-7/6)u\) otherwise. This permits the
calibration just above \((J+x)/7\).
For total \(W\) write \(\omega=\Omega_h\le x+u/7\).
Then \(\Omega_s=n-u+\omega\) and
\(1-D_W=J+x-n-\omega\). Substitution gives
\[
  7(a_i-\Omega_i)>2T_i,\qquad
  5(1-D_W)>9x+2n-5u/7>z_i+\Omega_i/\beta .
\]
If the smaller normalized different \(f_s\) is below
\(\Omega_s\), take the larger literal threshold
\((T_s-f_s)/7\). Its two margins are given in
\supp{18}{\S5}.
\end{proof}

\begin{lemma}[The order of the compositum trial]\label{fn:trialorder}
In the cases of Lemmas~\ref{fn:tiedmark} and \ref{fn:highmark}
the trial has the prescribed order and the two partial norms
give the signed comparison.
\end{lemma}

\begin{proof}
If one centered order or the line ratio is strictly largest,
use the distinct-slope comparison. Otherwise take a common
nearest element \(\zeta\in W\). For the two normalized coefficient
fields \(B_i\), put \(\eta_i=D_{B_iW/B_i}\) in ground grades,
\(r_i'=(\Omega_i-\eta_i)/\beta\) and \(Z_i=z_i+r_i'\).
The nearest contacts are \(-1+Z_i/7\), with a common \(Z_i=Z_*\).
Define \(e_0\) by the weight \(-7+\delta+e_0/7\) of the difference
of the normalized monics at this center, the translated variable
having weight \(-1+Z_*/7\). For \(i\ne j\) one has
\[
                  e_0\le c_i/7-7\eta_j/6 .
\]
Indeed a generator of \(\Gal(W/K_j)\) acting minus the identity
gains \(\Omega_j/6\) on coefficients and at least
\(\Omega_j/6-r_j'/7=\eta_j/6\) on the translated variable.
In the difference of the common witness and the \(i\)-th
monic the weight \(-7+\delta\) has denominator \(49\).
The unique leading power about its individual center is
one of \(1,\ldots,6\). Its first binomial term has gain
\((k_i-z_i)/7=c_i/49\), strictly less than the coefficient
gain. Comparing gives the bound. Thus the trial half of
\supp{20}{\S\S4--7} uses the witness only on the
norm ratio. The determinant error gains
\(\delta+e_0/7-Z_*\) when this is positive, by vanishing on
equal multiplication matrices. At zero the symbols are distinct.
This proves the order on the trial, so that \(e_0=e\) by
Mackey. The partial norms give the two full oriented monic
arguments and their opposite resultants cancel the witness.
The upper determinant requires \(7v/2+e>J+x\) in the high
case and \(7v/2+e>1-\beta\kappa\) in the tied case, from
\(5r_h>2x\) and \(5r_*>2\kappa/7\), respectively.
The signed comparison therefore includes the value on a prime.
\end{proof}

\begin{lemma}[Two inactive steps]\label{fn:inactivelemma}
If both least steps are inactive, the pair comparison holds with
its actual scalar at a uniformizer.
\end{lemma}

\begin{proof}
Lemma~\ref{fn:commoninactive} settles \(7e>\min c_i\).
Otherwise use Lemma~\ref{fn:lowmarks} for larger mark below
\(\kappa\) and Lemma~\ref{fn:trialorder} at and above \(\kappa\).
\end{proof}

\subsection{Change of a large first step}

\begin{lemma}[A center for the active step]
An active step gives an induced reference \(U\) with \(A_U=A_P\).
Both members lie in the ball at \(U\) of order \(N\le21/8\).
\end{lemma}

\begin{proof}
Let \(K/F\) now be active. In \eqref{fn:inactiveorder} put
\[
 R=7(1-k),\quad N=\max(G,R+c),\qquad
 \rho=\beta R,\qquad u=N/7 .
\]
Then
\begin{equation}\label{fn:newbounds}
 k\ge5/6,\quad 5/7\le\delta\le R\le7/6,\quad
 c\le G<7k,\quad \rho\le1,\quad u\le3/8 .
\end{equation}
Indeed \(k\le s\), and at \(k\le\kappa\),
\(c\le k\), giving \(R+c\le7-6k\le2\).
If \(k>\kappa\), \cite[Lemma 70.2]{II} gives
\(\delta=48\kappa/49\) and \(c\le\kappa+7(k-\kappa)\).
Then \(R+c\le7-6\kappa=7(1-7\delta/8)\le21/8\).
Also \(c\le7-\delta-6\kappa<G\).

Use the construction of the inducing line in
\supp{21}{\S1}. On \(K\) take the approximation \(Z\)
to the restriction of \(P\) through \(R\). The minimized slope
in the irreducible case is \(R+c/7<R+k\). In the split case
use one constituent and, on an unramified orbit, the fixed
continuation of \cite[Lemma 17.1]{II} through the required order.
For \(U=\Ind_{K/F}Z\) the adjoint calculation gives
\(A_U=A_P\), with conjugate order \(R\) and distance to \(P\)
at most \(R+c\). A self twist of \(U\) of break below
\(\min(k,R)\) would restrict nontrivially on \(K\) to a
conjugate quotient of \(Z\), of order \(R\). Thus the first
break of \(U\) is at least \(\min(k,R)\). Both members lie
in the ball of order \(N\) at \(U\).
\end{proof}

\begin{lemma}[Comparison of the shifts]
The low identification on the inducing square holds through
\(N\), including after the auxiliary cyclic change of break
\(1/2000<f<1/1000\).
\end{lemma}

\begin{proof}
Use the bounds \eqref{fn:newbounds} on the inducing square.
Apply the low-order construction of
\cite[\S\S54--56.1]{II} with the translated test of
\supp{21}{\S2}. Set
\[
 H=\rho+u,\qquad D_1=H-R,\qquad b=k-D_1=1-u,\qquad H_1=H+D_1.
\]
Then
\[
\begin{gathered}
 H\le11/8,\qquad b\ge5/8,\qquad R>H/5,\\
 2H/5+H/25\le121/200<b,\qquad D_1+R/7\le3/8 .
\end{gathered}
\]
On an auxiliary cyclic field \(A/F\) of break
\(1/2000<f<1/1000\), the new \(H,R,k\) after division by
seven are obtained by subtracting \(\beta f\) from each.
The strict inequalities persist with \(b-\beta f\) in the
low cutoff. In particular \(2N<7(1-f)\), \(N<7E\), since
\(E\ge\beta k\ge5/7\). The low calculation needs at most
two successive levels as \(H/b\le11/5\).

For the exterior use only the unprimed translated calculation.
We have
\[
\begin{gathered}
 2k>R,\qquad \rho+4u\le5/2,\qquad 7E>1+\rho,\\
 7(1-2u+R/7)-(1+\rho)=7(1-2u)-1+R/7>0 .
\end{gathered}
\]
A test of order \(7v_0\) with \(v_0\) just below one thus
has restricted slope \(h_0=\rho+v_0\) satisfying
\(7(h_0-H_1)>h_0\). In the polarization of the trace-scale
change fix the same representative of pole order \(R\)
in both terms. An insertion of this representative against an
input at \(H_1\) has total weight \(R+H_1=2H\).
Hence both terms are covered by the low estimate, including the
linear term from changing the argument of the additive character.
The exterior calculation of \supp{6}{\S7} now
gives multiplicativity on the shell after a power prime to
seven. The obstruction on the low group modulo tame characters
is seven-primary. Quotients of shell arguments remove its
restriction to the units, and a shell valuation prime to seven
removes its value at a prime. This gives the low identification
through \(N\). The high tests use the physical degree-seven
comparison. No identification at their orders on the projected
field is needed.
\end{proof}

\begin{lemma}[Compatibility of the two inductions]
The two routes of induction on \(KA/F\) give the same shift
without restriction in degree \(49\).
\end{lemma}

\begin{proof}
For compatibility induce in the two orders on \(KA/F\).
In the route through \(A\) the last induction has output \(49\)
and is tested against degree seven. In the route through \(K\)
the lower induction has output seven and the upper induction
is again tested against degree seven. Both restrictions of tests
are already known. Use the entire induced orbit if there is an
unramified orbit. Mackey on the residual square identifies the
two choices of shift up to a cyclic conjugation, fixed by the
test just beyond the working interval as in
\supp{21}{\S3}. This gives the induction identity
before any use of restriction in degree \(49\).
\end{proof}

\subsection{One order suffices for the inactive member}
\label{fn:oneorder}

\begin{lemma}[Tests of one order]
Suppose only \(X\) has an active step. The two residual entries
for \(Y\) have the same order. Every line of this order gives
a totally wild test of degree \(49\) with inactive least step.
\end{lemma}

\begin{proof}
Use the early cyclic field \(A\) at \(P\) through \(N\).
This step satisfies the
ordinary inequality \(\beta f<1-2N/7\). Denote by \(\Phi_P\)
projection of the split partner followed by the smaller
arithmetic inverse. Let \(M_A/M\) be the residual cyclic field
at \(P\), and put
\[
 V=(\Phi_P Y)|_{M_A},\qquad
 V'=\Phi_{P|A}(Y|_A),\qquad n=7G-6f .
\]
Choose the leading direction of \(A\) outside the finite list of
self twists which would split the two members or the projections.
On the residual field nontrivial combinations of two independent
directions still have distance \(f\), so this exclusion can be
made simultaneously. The entries \(V,V'\) are totally wild of
degree seven. The slope of \(V\) is \(n\), an integer in the
original grading. For \(V'\) the order is again \(n\), since
each twist of distance \(f<G\) leaves the cross order \(G\)
in the twist sum.

Take a line \(z\) on \(M_A\) of order exactly \(n\). Its physical
inverse on \(A\) at \(P|_A\) has degree seven. Its induction to
\(F\) has mean order \(G\) at \(P\) by adjunction and the
twist sum. If it split on unramified preparation, some
constituent would have order above \(f\). Twisting by the
characters of the cyclic step preserves that order, so the
seven constituent orders would all be \(G\). This is impossible
because for two entries of degree seven the order is integral,
whereas \(G\) has denominator seven. Thus we have a totally
wild test of degree \(49\). Its normalized Swan against \(P\)
is \(s\). A last disagreement above \(s\) would give a larger
mean, and agreement at \(s\) a smaller one, since \(P\) acts
by scalars there. The numerator prime to seven gives the
primitive comparison at \(P\). This induction has a self twist
of break \(f\), so its least step is inactive.
\end{proof}

\begin{lemma}[Recovery of the inactive restriction]
The two residual entries for \(Y\) agree, including the
unramified parameter. The earlier tests through \(N\) follow.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{fn:inactivelemma} to the induction and \(Y\).
Adjunction, the strict comparison over \(A\), and the induction
identity on the residual field give, on every tame test,
\[
     \gamma(s',V\otimes z^\vee,\Psi)
       =\gamma(s',V'\otimes z^\vee,\Psi)
                   \qquad (\Sw z=n).
\]
Here \(s'\) is the spectral variable and \(\Psi\) the common
transported character. Both routes use the trace multiplier with
inverse seventh power, as in \supp{6}{\S8}.

The projection before restriction has coprime Swan and is scalar
at its last break. Hence \(V\) acts by a scalar on the grade at
\(n\). This scalar extends to a character \(\chi\) of the
field. To see this also when \(7\mid n\), take a common finite
quotient realizing the grade characters of the scalar and of all
line classes there. In lower numbering the grade injects into
the residue field of the extension and a lift of Frobenius acts
as \(x\mapsto c x^{q_0}\), where \(q_0\) is the size of the
base residue field. Its fixed group has at most \(q_0\) elements,
as does the dual fixed group by equality of the sizes of the
kernel and cokernel of Frobenius minus one. The \(q_0\) unit
grade classes, including zero, attain this bound by reciprocity.

At \(z=\chi\) the conductor gives slope below \(n\) for
\(V'/\chi\) since \(V/\chi\) already has this property.
Taking \(z=\chi\chi_0\) for every line \(\chi_0\) of smaller
order gives the complete tests below \(n\) after division by
\(\chi\). The scalar pulls back on each tame grid. Thus
\cite[Theorem 17.2]{II} yields \(V=V'\), with the actual
unramified parameter. Applying strict comparison and induction
once more supplies all the earlier tests through \(N\).
The ball about \(U|_A\) is contained in that about \(P|_A\)
at this transported cutoff by the equal adjoints, the center
distance and the twist sum. This proves the required identity
for \(Y\) without an unequal-order comparison at the current
integer.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{fn:common}]
The open interval was proved in \S\ref{fn:openend}, and the
two inactive steps in Lemma~\ref{fn:inactivelemma}. For an
active step Mackey on the inducing block with the two compatible
inductions supplies the earlier identity for its member.
For two active steps take the smaller of the two orders \(N\).
The corresponding earlier tests lie in both transported balls,
by the same twist sum. With just one active step use
\S\ref{fn:oneorder} for its opponent.

For the remaining restriction in degree \(49\) the common
restored slope on the earlier field is at most \(7-6f\),
before minimization. This follows at \(U\) from
\(A_U+N<49\) and the slope bound for the ball, and at \(P\)
from the same inequality. Consequently
\[
           E'\ge E/(1-\beta f)>(2501/2500)E .
\]
A further change to the compositum increases that slope bound
by at most the relative ramification index. The integer has
strictly decreased on the required bases. The comparison there
is available against every opponent. Apply the lower vertical
comparison and descend the resulting identification of the
two fixed restrictions as in \supp{21}{\S5}.
Explicitly choose more than \(49^2\) distinct early directions
after the exclusions. They remain distinct on \(K\) since
\(f<k\). If a nonzero intertwiner exists on each cyclic kernel,
but none on the initial group, each kernel supplies a different
nontrivial character eigenspace in the same space of linear
maps. This exceeds its dimension. Applying the argument also
to pairs of constituents and their endomorphisms retains the
multiplicities. We obtain the restriction before the early
change. Finally adjunction on \(K\) and the residual field,
the invariant pair formula and projection at \(U\) give the
claimed factors with the common additive scale. The signed
return removes the auxiliary preparations.
\end{proof}

\part{A sequence of nonlinear tests}

\section{Heights and coefficient fields}\label{geo}
Throughout this part $m=7^k$, $k\ge3$, and the comparison is the
one of Definition~\ref{commondef} at the current integer. Denote
the sources by $X,Y$ and the common test by $T$. We have divided
by the last line of the primitive tests and taken $t=1$ in the
inequalities. The proof uses two lists. The list of Weil
representations can be formed at once. The coefficient fields of
the split presentations will be chosen successively. In particular
the estimates used to choose a new coefficient cannot assume that
this field has already been constructed.

\subsection{Orders at earlier tests}
Index the nonlinear members $T_h$ of the primitive list by the
exponents of their degrees $d_h=7^h$. We use only exponents which
occur. In increasing order, write $T_-$ for the predecessor of $T_h$
and $T_+$ for its successor, using the initial line on the left and
$X$ on the right. Let $s_-,s_h$ denote the incoming and outgoing
disagreements. Put
\[
 H_h=F_{T_h}(s_h),\qquad X_h=d_h H_h,\qquad
 H_-=F_{T_-}(s_-),\qquad
 z_h=F_{T_-}^{-1}(H_--H_h).
\]
For an initial line $s_-=H_-=1$. The outgoing heights at $T$ and
its disagreement are $J,s$ of \eqref{commondata}.

\begin{lemma}[Orders along the sequence]
At every earlier test the two sources have equal orders, determined
by the outgoing height and the degree of the test.
\end{lemma}
\begin{proof}
On the scalar interval the endomorphism dimension is $d_h^2$.
The primitive adjoint identity gives
\begin{equation}\label{height}
 F_{T_h}(s_-)=H_-,\qquad
 H_--H_h=d_h(s_--s_h),\qquad a_{T_h}(X)=a_{T_h}(Y)=X_h .
\end{equation}
For the last identity both sources agree with the successor at
each earlier disagreement. This proof does not require $T_h$
itself to be primitive for $X$.
\end{proof}

\begin{lemma}[Changing the source]\label{uniform}
If $a_X(V)<mJ$ and $\dim V=m$, replacing $X$ by $V$ preserves
the scalar at $s$, the primitive test, all earlier orders and the
induction integer.
\end{lemma}
\begin{proof}
By \eqref{commondata}, $S(X,V)<m^2s$. Without intertwiners on
$G_F^s$ the integral of codimensions through $s$ would already be
$m^2s$. The scalar of $X$ occurs in $V$ there. It is invariant, so
its isotypic space is Weil stable and is the whole space. Comparison
with $T$ gives the single break $s$ and Swan $mDs$. Apply
\eqref{height} at all earlier disagreements. The first nonlinear
slope remains of nonintegral denominator after multiplication by
a tame index. The same index multiplies $v_F(7)$.
\end{proof}

\subsection{The first reference of degree seven}

Suppose the sequence contains $P=T_1$ of degree seven. Write
$H=H_1$ for the outgoing height.

\begin{proposition}[The initial interval]\label{firstball}
If $7H\le1.999$, the comparison holds for any two members of degree
$m$ with $d(X,P),d(Y,P)\le(6+H)/7$.
\end{proposition}
\begin{proof}
Put $G=7H$ and $\delta=1-H$, and let $\kappa$ be the first
mark of $P$. Then $A_P=42$, $v_P=1-\kappa/7$ and
$\delta<\kappa\le7/8$.
The common upper bound is $W=(6+H)/7>v_P$. The cyclic break bound
gives $E\ge\beta\kappa>\beta\delta>.612$.
For $W<E$, transfer at a level just above $W$ gives the result,
since $2G<7$. Otherwise use the earlier field of
\S\ref{rt:operations} with
\begin{equation}\label{tiny}
 .00047<f<.00048,\qquad w=\beta f,\qquad z=w/7,\qquad
 \eta=.000245 .
\end{equation}
Exclude the finitely many self twists of the fixed entries and of
their projections. In the integral units of the earlier field the
new adjoint is $7\cdot42-48\cdot6f$. After removal of a minimizing
line the corresponding data in the original units are
\[
 t'=1-8z,\qquad \kappa'=\kappa-7z,\qquad H'=H-z,\qquad W'=W-7z.
\]
The last two are bounds. Indeed the subgroup rule gives the last
projective break, and all seven twisted distances are at most $W$,
so the induction formula gives the bound $W'$. In particular
$z<.00005878$ and \eqref{gain} applies.

For each source take a cyclic inducing direction of break $j$,
$d=\beta j$, and let $c$ be the order at $P$ of the twist of $P$
by its character. Then $j\le W$, $c\le G$, and $c=j$ below
$\kappa$. We verify the intervals for the three comparisons of
\S\S\ref{rt:operations}--\ref{rt:reference}.

\smallskip
\noindent\emph{Ordinary direction.}
If $d<1-2H$, then $j<(1-2H)/\beta<\delta<\kappa$ since $H>1/8$.
For two such directions of breaks $j\le j_2$ the other break $l$
over the first field is at most $7j_2-6j$. In particular
\[
 49-48j-6l-2(7G-6j)\ge7(7-6j_2-2G)>0 .
\]
This gives the ordinary comparison, also for $j\le f$.

\smallskip
\noindent\emph{Intermediate direction.}
For $1-2H\le d<.5+\eta$ put
\[
 T_0=1-d,\quad g_0=d/7,\quad r_0=j/7,\quad
 a=T_0-g_0,\quad L=H-g_0,\quad \Delta=T_0-H,\quad l=2H-T_0.
\]
Then $d\ge.428857$, $j<.584<\delta$, $H>.249877$, and
\begin{equation}\label{intsurplus}
 g_0-l=a-2L=\Delta-L
 =1-2H-\beta d>2(.001)/7-\beta\eta>.00007571>z .
\end{equation}
We have $0\le l<g_0<r_0<H$, $2\Delta>H$, $3\Delta>T_0$,
$\Delta>a/2>T_0/7$. On the second path substitute
\[
 (T_0-2z,\ g_0-\beta z,\ r_0-z,\ a-8z/7,\
                  L-z/7,\ \Delta-z,\ l)
\]
for the seven quantities in order. The two strict half tests are
$2L<a-z$ and $2(L-z/7)<a-8z/7$ by \eqref{intsurplus}.
Also $2t'/7-H'\ge .001/7-9z/7>0$.
The first mark on the normalized reference over the inducing field
is $\kappa-d>j/7$. The lower operation is ordinary. In comparing
the two identifications one has
$7L>H,\ 7H'>H,\ 7(L-z/7)>\max(L,H')$ and $\beta-d-z>0$.
These give the precision of the two scalar and prime tests of
\supp{22}{\S5} on both paths.

\smallskip
\noindent\emph{Change of reference.}
If $d\ge.5+\eta$, put
\[
 R=7(1-j),\ N=\max(G,R+c),\ u=N/7,\
 H_0=\beta R+u,\ b=1-u,\ D_0=H_0-R .
\]
We have $R\ge\delta$. For $j\le\kappa$ use $c\le j$.
For $j>\kappa$ use convexity on $[\kappa,W]$ with upper endpoint
values $7(1-\beta\kappa),\delta+G$ for $R+c$. Thus
$u\le.5-\eta$. Since $H_0+b=R+j=7(1-d)$, one has
\begin{align*}
 6b-H_0&\ge14\eta,& b-(H_0-\beta R)&\ge2\eta,\\
 5(H_0+b)-6R&\ge14\eta,& 6R-H_0&>1 .
\end{align*}
Subtract $w$ from $H_0,R,j,b$ on the second path. The four losses
are $5w,\beta w,4w,5w$ and the first two satisfy
$5w<.002058<14\eta$, $\beta w<.000353<2\eta$.
Moreover $2N<7(1-f)$, $N<7E$ and
$7\min(b-w,j-w)>H_0$. For the exterior test take $h$ just below
$R+j$. Then $7E\ge6j>R+j$, $j>2D_0$ and the limit of
$7(h-H_0-D_0)$ is $7(1-2u)+R>R$. Both $7(h-H_0)$ and
$7(h-R)$ exceed $h$. This test is only needed on the original side.

For each direction first prove the forward restriction identity of
its own inducing block, using induction on the two horizontal sides
and the lower vertical comparison. On a changed reference this last
operation after removal of the line is arithmetic transfer followed
by the Laurent calculation through $h<7E$. The transitivity
comparisons of degrees $7,49$ are in the lower table.
Move the two identities to a common center using the equal adjoints
and the twist sum. Unless both steps are ordinary, reverse on one
nonordinary step with the other member fixed. Here $j>.5$.
On this field and on the earlier field the slope bounds of the
fixed member, after the common twist, are $1-d$ and $1-w$ in the
original units. Every needed comparison with a pure induced test
of degree $m$ is therefore given by \eqref{gain}. No height
restriction is imposed on that test. Split and orbit contributions
use strict and smaller tests. Descend the restriction by the
intertwining spaces on more than $m^2$ distinct directions, as in
\S\ref{rt:reference}. This proves the assertion. For the two
compositions in the intermediate case see also
\supp{23}{\S\S3--4}.
\end{proof}

\subsection{Order of the arithmetic tests}\label{orderarith}

\begin{lemma}[Arithmetic tests before the choice of coefficients]
The short comparisons use only the arithmetic sequence. For any
pair that remains, the outgoing orders satisfy \eqref{exclusions}
at every indicated degree that occurs.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{firstball} before any choice of the proper
coefficient fields. At degree $49$ with $X_1<2.99$ use the first
test of \S\ref{dk:sec} for $X_2\le5.225$. For a larger $X_1$, or
when the predecessor is a line, first make the separate short
comparison there through $X_2=4.45$. The subsequent arithmetic tests
are in \S\ref{hi:sec}. In the ranges where those tests apply, their
failure leaves the following strict inequalities, imposed only at
the indicated degrees.
\begin{equation}\label{exclusions}
\begin{array}{c|l}
 h&\text{remaining inequalities}\\ \hline
 1&X_1>1.999\\
 3&X_3>5.54,\quad X_3>6.17z_3\\
 4&X_4>10.8,\quad X_4>12.07z_4\\
 h\ge5&X_h>1.75h+6.9 .
\end{array}
\end{equation}
For $X_3\le10.2$ use the further direction tests at $343$ and
their continuation to later references. The short comparison at
$49$ has its own bounds for subsequent degrees. The arithmetic
parts of \S\S\ref{dk:sec} and \ref{hi:sec} are used here. Their
terminal arguments are applied only after the construction below.
\end{proof}

\subsection{Contacts and an index of equality}
For a totally ramified coefficient field $N/F$ of degree $n$, take
a prime $x$ of $N$ and let $x_j$ run over its conjugates. In ground
grades put
\[
 \omega_N=\nu(\disc_{N/F})-1+1/n,\qquad
 \rho_j=\nu(x_j/x-1),\quad
 H_N(y)=\sum_j\min(y,\rho_j),\quad X_N=H_N^{-1}.
\]
Here $\disc_{N/F}$ is the different and $\nu$ extends the ground
valuation. In normalized inequalities all four valuations are divided
by the common initial slope. The identity contributes $y$.

\begin{lemma}[Prime contacts]
The contacts are independent of the choice of prime. Their sum
off the identity is the normalized wild different.
\end{lemma}
\begin{proof}
Expansion in powers of the chosen prime gives a lower bound
for the contacts computed with any other prime. Interchanging the
primes gives the reverse inequality. If $P$ is the Eisenstein
polynomial of $x$, the product of the nonzero differences is
$P'(x)$ up to sign. Dividing the differences by $x$ subtracts
$(n-1)/n$ from the valuation, giving $\omega_N$.
\end{proof}

Put $\ell_N=\omega_N+\max_{j\ne1}\rho_j$ for the last permutation
break and $\ell_F=0$. The functions $H_N$ compose in towers by
\cite[\S57]{II}.

\begin{definition}
Let $N_-$ be the preceding field, with $N_-=F$ for the first
change. At degree $n=d_h$ put $\delta_h=H_--H_h$ and
$Z_h=H_{N_-}(\delta_h)$. An \emph{index of equality} is the first
index or one at which $\delta_h$ reaches the largest nonidentity
prime contact of $N_-$. These definitions apply also to partial
lists, including their last member with closed contact. At an
index of equality of degree $d$ and height $H$ write $Z$ for its
field index and $C=Z/d$.
\end{definition}

\begin{lemma}[Loss between successive equalities]
The loss in height before the next equality is at most $1.2C$.
One can replace $1.2$ by $1.196$ in degree $49$ and by $1.195$
in higher degrees.
\end{lemma}
\begin{proof}
More precisely, the loss is bounded by
\begin{equation}\label{lossat7}
 C\left(1+\frac1{36/7-1/d}\right)
 \ \le\
 \begin{cases}
 1.2C&d=7,\\
 1.196C&d=49,\\
 1.195C&d\ge343 .
 \end{cases}
\end{equation}
Use the sum of the truncated contacts and integrate the
persistence inequality of \cite[Lemma 57.3 and Corollary 57.5]{II}
with $\beta=6/7$. More explicitly let $b_*$ be the largest field index from
the given equality through the last term of this interval. At a
level $u$ list the indices with $Z_j>u$. Each term after the first
contributes at most the reciprocal degree of the preceding term of
this list to the integral. If the index of equality is absent, the
first contribution is at most $1/7$. Since the later reciprocal
degrees sum to at most $1/(6d)$, both $b_*-Z$ and the loss minus
$C$ are at most $b_* /(6\beta d)$. Elimination of $b_*$ gives
the first bound. The last three constants follow by
substitution. This use of the integral retains its dependence on $d$.
\end{proof}

\subsection{Calibration at a partial stop}

\begin{lemma}[A partial stop]
At a saturated equality the provisional ratio of degree times
height to field index is at least the ratio at the prescribed stop.
A drop to half the incoming height forces an equality.
\end{lemma}
\begin{proof}
We use the construction of \cite[\S\S67--68]{II}. The polynomial
at the current degree may at first have been reached only up to a
disagreement $s'\ge s_h$. Write $J'$ for the corresponding height.
On the current relation
\[
                  J'-H_h=n(s'-s_h).
\]
If the arithmetic index is saturated, that is
$H_h=s_h-(1-1/n)z_h$, the field index at an equality stop is
\begin{equation}\label{stop}
        Z'=\frac{s'-J'}{1-1/n}=z_h-(J'-H_h).
\end{equation}
Consequently $nJ'/Z'\ge X_h/z_h$. This calculation does not assume
that the monic has reached the prescribed endpoint. Arithmetic
saturation for the short stop at $49$ and for the remaining small
orders at $343$ follows from the tests just described.

Every preceding loss in \eqref{lossat7} is strictly less than half
the preceding height. At seven use
$H/C=7X_1/(7-X_1)>2.798$ when $Z=1-H$.
At $49$ the ratio is greater than $3.954$ in the short comparison,
and elsewhere the surviving bounds apply. At higher degrees use
\eqref{exclusions}. Hence a stop which has fallen to half the
incoming height must itself be an index of equality.
A stop at $343$ with $343J'\le10.2$ cannot follow the equality at
seven or $49$ without a new equality, since both
$49(1.999-1.2)$ and $7(4.45-1.196)$ exceed $10.2$.
On the small interval with saturated predecessor one has
\[
 Z'+J'\ge.928425-(.928425-4.45/49)/57>.91373.
\]
For a nonsaturated predecessor the level losses are bounded by
$.5845/7+2/343$. Thus the small-order estimates use $Z'>.88$
and $1-s'<.09$ at the actual stop.
\end{proof}

\begin{lemma}[Choice of the derivative]
At each partial stop the last coefficient can be chosen with
the required derivative before the tolerance of the variation is
fixed.
\end{lemma}
\begin{proof}
Choose the last coefficient using the two permissible weights of
\cite[\S67]{II}. Exponents one and two suffice to avoid the one
derivative cancellation, even when the degree ratio is seven.
Choose this derivative first and the positive tolerance $\xi$ of
the variation at $J'-\xi$ afterwards. For an overlap of two
prescriptions use the trace ideal on the common field. At the first
degree seven take the ordinary prescription. At a later equality
use it above height $2.2/7$, and the fixed prescription otherwise.
At $49$ keep the additional differential through order $6.25$ and
on the continuation through $8$ specified in \S\ref{dk:sec}.
\end{proof}

The next section computes the extra character that occurs in
this change of prescription.

\section{Opposite variations at seven}\label{propersec}
\subsection{The seventh term}
Use the two adjacent monics of \cite[\S68]{II}. For this calculation
denote them by $Q,B$, with roots $\gamma,A$ on $N,M$ of degrees
$D,n$ respectively, $7\le D\le n/7$. Put $W=MN$, $R_0=A-\gamma$,
$\nu(R_0)=-s$, where $nDs$ in integral units is prime to seven.
Let $P,J$ be the two heights, $P>J$. Write
\[
 g=s-P,\quad w=\omega_N=g+e,\quad f=\omega_M=g+v,\quad
 \Omega=\omega_W=g+e+v,\qquad 2I_0=s-\Omega .
\]

Here $v$ denotes the increment in $f$. Write
$R=\max(1-w,1-f)$ and let $C$ be the normalized field index $Z/7$
at the initial equality of degree seven. For a polynomial $L$ let
$L^{[j]}$ denote the coefficient of $Y^j$ in $L(S+Y)$.
Take derivatives on reduced representatives unless otherwise indicated.
Denote extraction of the last coefficient on the powers of $A$
by $\ell_B$, and use $\ell_Q$ at $\gamma$.

\begin{lemma}[The seventh logarithmic term]
The logarithm of the norm and the trace of the logarithm agree
through degree six. Their first possible difference is an integral
polynomial of degree seven.
\end{lemma}
\begin{proof}
For $L=M,N$ and $Y\in W$, the six-term logarithm of the norm of $1+Y$
differs from the trace of the six-term logarithm first in degree
seven, by the integral polynomial
\begin{equation}\label{seventhq}
 \mathcal Q_L(Y)=
 \frac{\Tr_{W/L}(Y^7)-\Tr_{W/L}(Y)^7}{7}.
\end{equation}
In the seventh power
of the sum of the conjugates the mixed multinomial coefficients
are divisible by seven. The quotient must be formed before reducing
the coefficients. To see its occurrence, put
$\mathcal L(Z)=\sum_{a=1}^6(-1)^{a+1}Z^a/a$ and compare
$\mathcal L(N_{W/L}(1+Y)-1)$ with $\Tr_{W/L}\mathcal L(Y)$.
The formal identity for the full logarithm proves agreement through
degree six. In degree seven the omitted term on the left has leading
value $\Tr_{W/L}(Y)^7/7$ and the one on the right has value
$\Tr_{W/L}(Y^7)/7$. Thus the difference in degree seven is
\eqref{seventhq}. In particular the additional phase in the pair is
\[
 \mathcal A(Y)=\psi_F\big(\Tr_{M/F}(A\mathcal Q_M(Y))
                -\Tr_{N/F}(\gamma\mathcal Q_N(Y))\big).
\]
\end{proof}

\subsection{The character on the variation group}
Let $x$ on $M^\times$ have order $u\le J/2+\epsilon$ and choose
$b_x$ representing $x$ additively on increments of grade at least
$.46J$, so $\nu(b_x)\ge-f-u$. For a nonzero element represented by
$L(A)$ define
\begin{align}
 E_B(x)(L(A))&=\psi_F\ell_B\left(
     A b_x^7\,\left(\frac{B'L^{[7]}-B^{[7]}L'}{L}\right)(A)\right),\label{odd7}\\
 D_B(x)(L(A))&=\psi_M\left(b_x^2\frac{L'(A)}{2L(A)}\right).\label{even7}
\end{align}
In \eqref{odd7} the entire polynomial quotient is evaluated at $A$.
Use $E_Q(y),D_Q(y)$ in the same way over $N$.

\begin{lemma}[Precision of the odd term]
On $1.999<X_1\le2$, the last-coordinate grade in \eqref{odd7}
is at least $7I_0-R-o(1)$. The correction vanishes outside the
range \eqref{near7}.
\end{lemma}
\begin{proof}
The derivative gain $c$ on $M$
lies between $w+P-\xi_0$ and $w+P$, with $f+J\le c+\xi$.
Here $\xi_0,\xi$ are the two positive probe tolerances of
\cite[\S67]{II}. On the disk of increments of grade $-s$ the
valuation of a reduced polynomial gives its Gauss bound. Applying
this to its derivative and using $jL^{[j]}=(L')^{[j-1]}$ gives
\[
 \nu L^{[j]}(A)\ge\nu L(A)+c+(j-1)s \quad(1\le j\le6).
\]
For $j=7$ we retain the Gauss bound with gain $7s$. With
$i_x=s-f-u$, the grade in \eqref{odd7} after last-coordinate
extraction is at least
\begin{equation}\label{grade7}
              7i_x-1+\min(f,c-P)\ge7I_0-R-o(1).
\end{equation}
Here and below $o(1)$ denotes losses which can be made arbitrarily
small on a fixed finite list by choice of the tolerances.
In obtaining the second term use $\nu B^{[7]}(A)\ge-(n-7)s$.
The two adjacent-field bounds of \supp{24}{\S4} give
$7I_0-R>-.00490C-o(1)$. Unless $7I_0-R>.001C$, they give,
with the tolerances sufficiently small,
\begin{equation}\label{near7}
 .969C<e,v<1.013C,\qquad .380C<I_0<.432C .
\end{equation}
One uses the separate two positions of the last equality here,
as in \supp{25}{\S3}. When $7I_0-R>.001C$, the odd
correction is already trivial.
\end{proof}

\begin{lemma}[The odd change of parameter]\label{oddlemma}
On the lower initial interval $1.999<X_1\le2$, the map
$x\mapsto xE_B(x)$ is an automorphism of the indicated group
of variations, preserving orders. The factor $D_B(x)$ is unchanged
by $x\mapsto x^{-1}$. The two assertions hold also at the preceding
monic. The formulas include the values on primes.
\end{lemma}
\begin{proof}
By the preceding estimate it suffices for the odd correction to
consider \eqref{near7}. The mixed terms of a seventh Hasse derivative
in a product gain at least $2(c-s)$ on $M$, and $2(e-\xi_0)$ on
$N$. In reducing a product one subtracts $BJ_1$. The contribution
of $B'J_1$ in the ordinary derivative cancels that of $B^{[7]}J_1$
in the seventh derivative in \eqref{odd7}. The terms
$B^{[j]}J_1^{[7-j]}$, $1\le j\le6$, gain at least $v$ more, by
the bound on $B'$ and polynomial division on this disk. Thus the
correction is multiplicative and independent of reduction. This
cancellation applies also in degree seven, where the reduced
polynomial itself has zero seventh derivative. The ambiguity in
$b_x$ gains $7(.04J-o(1))$ using the original cutoff $J/2+\epsilon$.
Since $J>1.59C$, this exceeds the loss in \eqref{grade7}.
Mixed terms in $(b_x+b_{x'})^7$ have the additional factor seven.
The bound $E\ge(6/7)(1-H)$ with $H$ the initial height suffices
for these terms. This proves $E_B(xx')=E_B(x)E_B(x')$.
On a principal increment one gains its grade as well, so $E_B(x)$
has order at most $.04C$ and $E_B$ itself is trivial on characters
of such order. The inverse is $x\mapsto xE_B(x)^{-1}$.
For \eqref{even7} the same reduction uses the first derivative
and gives order at most $\xi+2\epsilon$. The square is unchanged
on negating $b_x$. No unit restriction has been imposed on $L(A)$.
\end{proof}

\subsection{The stationary calculation}

\begin{lemma}[The stationary phase]
Near the stationary point the quotient of the unvaried
characters is quadratic times the additive correction $\mathcal A$.
In the exceptional range its linear displacement has grade $>z$.
\end{lemma}
\begin{proof}
Choose the unvaried characters $\lambda_0,\nu_0$ by the six-term
logarithm from $.46J,.46P$ respectively. One has
$7\cdot.46J>1-f$ from $J>1.59C,\ P\le2.8C$ and
$1-s\le(1+1.2/49)C$ in this interval. Use the same estimate on
the preceding field, with the initial character of
\supp{26}{\S4} if this is the first probe.
Take $z<I_0$ near $I_0$, with
$.001C<I_0-z<.0011C$ in \eqref{near7}. On $\nu Y\ge z$ the
quotient of the two characters on $1+Y$ is
\[
          \psi_W(R_0(Y-Y^2/2))\,\mathcal A(Y).
\]
Indeed $3z>2I_0$ and $8z>R$. The terms up to degree six commute
with trace. The seventh term is additive at this precision and
trivial above $R/7$, so write $\mathcal A(Y)=\psi_W(aY)$ there,
with $\nu a\ge-\Omega-R/7$. Then $\nu(a/R_0)\ge2I_0-R/7>z$
in the exceptional range. Otherwise one can take $a=0$.
\end{proof}

\begin{lemma}[Opposite responses]
The quotient of the opposite lower responses is independent of
the upper variation. The responses determine the prescribed monic
with the same even factor on both sides.
\end{lemma}
\begin{proof}
At $b_x/R_0$ and $b_y/R_0$ the two values of $\mathcal A$ are
$E_B(x)(Q(A))$ and $E_Q(y)(B(\gamma))$ respectively. This is
the last-coordinate identity of \supp{25}{\S4}, obtained
by applying the two traces in \eqref{seventhq} before reducing
the cross differences. On completing the square with linear
coefficient $a+l b_x-h b_y$, $l,h=0,1,-1$, the ratio to the
unvaried value is therefore
\[
 \begin{split}
 &(xE_B(x))(Q(A))^{-l}\,
       (yE_Q(y))((-1)^nB(\gamma))^h\\
 &\hspace{45mm}{}\cdot
        \psi_W\left(-\frac{(l b_x-h b_y)^2}{2R_0}\right).
 \end{split}
\]
The mixed term is trivial by choosing $\epsilon+\epsilon_0<(P-J)/2$.
In particular the quotient of the opposite lower responses is
independent of $l$. The unvaried correction is
$\psi_W(-a^2/(2R_0))$. By Lemma~\ref{oddlemma} the new odd
parameter runs over precisely the old character group. The common
factor on the shorter prescribed group is absorbed as in
\supp{25}{\S7}. Thus the two opposite responses still read the
required monic, with the even factor \eqref{even7} on both sides.
On reaching the next equality the odd correction is trivial on the
old tests by \supp{27}{\S3}. This order of the two operations
is needed for the incoming norm.
\end{proof}

\subsection{Completion of the proper coefficients}

\begin{lemma}[The incoming differential in degree forty-nine]
On arrival from degree seven the incoming formula agrees with
the original prescription on the overlap. In the short interval
one keeps the old differential on both members.
\end{lemma}
\begin{proof}
For $X_1>2$ apply \cite[\S\S60--63,67--68]{II} using the adjacent calculation with the literal
prescription. On arrival at degree $49$ from seven the two ranges
are $X_1<2.99$ and $X_1\ge2.99$. Use the continuation of
\supp{28}{\S7} in the former and the two weights of
\supp{29}{\S2} in the latter. In the short interval use
the incoming norm of \supp{30}{\S1} and retain the old
differential on both members.

In the prime coordinate write $Y=Y_0(1+V)$ and denote the
coefficient of the old differential by $C_*(Y)$. The last power
in the alternating determinant on a unit $1+T\widehat b$ contributes
\[
              -\operatorname{Res}(C_*(Y_0)V)^7\,d\log(1+T\widehat b).
\]
If $q_0$ is the grade of the
incoming increment, $b_0$ its positive displacement bound and
$\rho+C$ the trace cutoff, the estimates of
\supp{31}{\S\S4--5} are
$ q_0+2b_0>\rho+C$ and $7q_0>\rho+C$.
Thus the terms containing two changes of prime, or one change
and its differential, vanish. The trace of the six-term logarithm
against $C_*(Y_0)dV$ is the positive-parameter part of its trace
against $C_*(Y)d\log Y$. The seventh term of the norm cancels
the displayed residue. This gives the original prescription on
the overlap. Its application beyond the overlap uses the signed
formula of \supp{31}{\S\S6--8}.
\end{proof}

\begin{lemma}[Higher incoming coefficients]
The corrected prescriptions extend through the proper equalities
of degree at least $343$, including the determinant at a proper half.
\end{lemma}
\begin{proof}
When the next degree is at least $343$, the incoming formula from
seven applies at $nJ'\ge5.6$ with the additional interval of
\supp{32}{\S31.1}. When the preceding equality is
$49$ use \supp{33}{\S\S1--3} with the preceding signed
calculation on the short branch. At $343J'\le7.5$ use the two
prescriptions of \supp{32}{\S\S30--32} also for a
preceding line. Formula \eqref{stop} permits their use at the stop.
The determinant at a proper half is the prefix calculation of
\supp{34}{\S\S2--5} with the above corrections.
\end{proof}

\begin{lemma}[Strict contact at a proper equality]
The contact is strict on every proper field and $Z_h=z_h$
at each proper equality of the constructed list.
\end{lemma}
\begin{proof}
The two opposite
variations determine the monic and then its actual character, as in
\cite[\S68]{II}. Against the current reference the perturbed
induction has mean $s'-\xi/n$ on the split side. Here $n\le m/7$,
so the same mean holds on the Weil side. The argument of
Lemma~\ref{uniform} gives the scalar at $s'$. At boundary contact
two conjugates of the perturbation would differ in grade $-s'$.
On their compositum, of normalized different $\Omega'$, the
tests just made include the grade $s'-\Omega'$. By trace duality
there is an increment of that grade distinguishing the two
characters. This contradicts the scalar assertion. Thus the
contact is strict. On each proper field the diagonal calculation
of \supp{35}{\S2} now gives $Z_h=z_h$. This proves
saturation at each equality of the constructed list. The earlier
uses of saturation in \eqref{stop} came from the arithmetic
comparisons alone.
\end{proof}

\subsection{The terminal notation}\label{lastdata}
Let $d=7^r,H,Z$ be the degree, height and field index at the last
equality, $s_o$ its outgoing disagreement and $N$ the final
coefficient field chosen at minimum derivative. We use
\begin{align}
 x&=dH,\quad C=Z/d,\quad s_o=Z+H-C,\quad M=H-J,\quad
                 0\le s_o-s\le M/(7d),\notag\\
 g&=s-J,\quad w=\omega_N=g+\zeta,\quad b=\ell_N-w,\qquad
                 1-s\le(1-J)/7. \label{term2}
\end{align}
The local use of $g$ here follows \cite[(69.1)]{II}.
In \S\ref{different} we return to $g=a_T(X)$. Put
$\mu_i=m(s-v_{X_i})$, $R_i=J-\mu_i$ with $X_1,X_2$ here
denoting the two sources.

\begin{lemma}[The two first changes]
Either $v>\max(R_1,R_2)$ or $v\le R_1=R_2$.
In the first case put $u_0=J-v$ and in the second $u_0=\mu_1$.
Then $V=J-u_0\ge\max(v,R_1,R_2)$.
\end{lemma}
\begin{proof}
The alternatives follow from the common last endomorphism algebra
of \cite[\S66.3]{II}. In the independent case $V=v$, while in
the common case $V=J-\mu_1=R_1$ and may exceed $v$.
\end{proof}

For both cases write
\[
             q=mV,\qquad \tau=m\min(R_1,R_2).
\]
A bound on $q$ will be used for all pairs above a prescribed bound on $mv$.

\section{Variation of an inducing summand}\label{mo:sec}
Let $m=7^k$, $k\ge3$. Let $X,Y$ be in distinct wild classes with
primitive scalar disagreement at $s$ from the same $T$, of degree
$1<D\le m/7$. Write
\[
 J=F_T(s),\qquad A_X=A_Y=m^2s-mJ,\qquad
 mv=S_F(X,Y)-A_X,\qquad 0<v\le J .
\]
Using the calibrated fields and their probes, we vary proper summands to compare the entries in degree $m$.
The construction also applies when only exterior comparisons are required.

\subsection{The arithmetic on a sequence of fields}
As before, $\omega_M$ denotes the wild different of $M/F$ in ground
units and $\ell_M$ its last permutation break. Write $N=F[\gamma]$ for
the field of the calibrated induction of $T$, with monic $Q$ of
$\gamma$, and put
\[
 w=\omega_N,\quad \ell=\ell_N,\quad \zeta=w-s+J.
\]
A star will denote an old probe, of the same degree, retaining the
scalar at and above $s$. Each line on an inducing field includes its
value on a uniformizer. We keep the tame signs of induction.

\begin{lemma}[Persistence of the primitive scalar]
At each partial field the inducing summand retains the primitive
scalar disagreement with the restricted reference. The compositum
with every retained probe field is total of full degree.
\end{lemma}
\begin{proof}
For a total extension $M/F$ write
$\omega_M=(v_M(\mathfrak D_{M/F})-[M:F]+1)/[M:F]$ for the wild
different in ground units and $\ell_M$ for the last break of the
permutation representation on its embeddings. Here
$\mathfrak D_{M/F}$ is the different ideal. Use the same convention
for relative fields, specifying the units.
At a field $L$ reached on a sequence of cyclic restrictions put
\[
 e=[L:F],\quad r=m/e,\quad f_L=\omega_L,\quad
 S=e(s-f_L),\quad V=T|_{W_L}.
\]
Write $w_L,l_L$ for the relative wild different and last permutation
break of $LN/L$ in $L$ units. Let $P$ be the current summand of
degree $r$.
We show that $P$ separates from $V$ by a scalar at $S$.
In a cyclic step of break $j<S$ the new
index is $7S-6j$, and
\[
 (r/7)D(7S-6j)=rDS-6(r/7)Dj .
\]
Thus the primitive denominator persists even down to $r/7=1$.
The group at $S$ fixes the step labels, and the invariant scalar
persists on inducing back. The denominator forces irreducibility on
wild inertia of the tensor, hence of both factors. In particular the
product with every retained probe field is total of full degree by
the orbit decomposition of its restricted induction.
\end{proof}

Set
\[
 G_L=f_L+w_L/e-w,\quad B_L=J-G_L,\quad
 \mu_L=r(S-v_P),\quad D_L=G_L+\mu_L/e,\quad R_L=J-D_L
\]
for $r>1$. A first direction is a nontrivial conjugation character
on the span of the matrices at $v_P$, as in \cite[\S73.1]{II}.

\begin{lemma}[Distance of a first direction]
A first direction has normalized distance $\mu_L$ on $V$.
After tame preparation it can be realized by a Weil character of
order seven.
\end{lemma}
\begin{proof}
Put $h=H_{P\otimes V^\vee}(v_P)$. Reflection gives
$F_V(h)=\mu_L$. A self intertwiner of smaller distance, tensored
with a complementary operator on $V^\vee$, belongs to the span at
$v_P+$ and is scalar on the first factor. At equality use the span
at $v_P$ and apply a functional on the second factor. This is the
argument of \cite[Proposition~30.1 and \S73.1]{II}, valid also
for $r\le D$. Passing to the inverse image of a Sylow seven-subgroup
on the space of directions gives a fixed nonzero direction by orbit
counting. Schur's lemma on the intertwining line gives an actual
Weil character of order seven.
\end{proof}

\begin{lemma}[Change of the field indices]
At a cyclic step $L'/L$ of break $j$ the indices satisfy
\eqref{mo:step}. If $j>l_L$, then $w_{L'}=w_L=m\zeta$.
\end{lemma}
\begin{proof}
A step is low if $j\le l_L$, and high otherwise. In a low step the
off-diagonal summands at the old field have larger slopes by the
proper contact estimates. The entire change of Swan comes from the
diagonal induction, so the restriction of the defining character to
$LN$ has Swan $D\mu_L$ and $\mu_L\le l_L-w_L$. In a high step the
group at $j$ fixes the old labels and surjects onto the cyclic
quotient. Intersecting with the kernel preserves the earlier orbits.
The full diagonal at $v_P+$ gives
$j=h=w_L+\mu_L$ and $F_V(S)=v_P-w_L+j/r$.
Transitivity of the different and the six nontrivial twists now give,
for $L'/L$ the step field,
\begin{equation}\label{mo:step}
\begin{aligned}
 F_P(S)&=F_V(S)=S-w_L+e\zeta=e B_L,\qquad A_P=r^2S-mB_L,\\
 w_{L'}&=7w_L-6j+6\mu_L,\qquad
 G_{L'}=G_L+\frac{6\mu_L}{7e}.
\end{aligned}
\end{equation}
In particular $w_L=m\zeta$ at a high step and $w_{L'}=w_L$ there.
These calculations apply separately to each probe, even when a step
changes from low to high for that probe. See
\cite[\S75.1]{II} and \supp{35}{\S\S2, 6--7}.
At a terminal line on $A$ one has $F_P(S)=S$, whence
$\omega_{AN^*}=\omega_A+\zeta^*$ and $\omega_A\ge s-J$.
\end{proof}

\subsection{Moving an actual entry of smaller degree}
Let $C$ be a summand at $L$ of degree $1<r\le m/7$.
Choose $v_C<A'<A_0<S$ on a tame grid with $r^2A'$ integral
prime to seven. The letter $A_0$ denotes the incoming bound on
the projective break. Set $h=r^2A'-A_C$. For a simultaneous
second summand $C^*$ require $v_{C^*}<A'$ and
$0<c=S_L(C,C^*)-A_C<h$.

\begin{lemma}[The common primitive test]
The two summands admit the same primitive smaller test, with
scalar disagreement $y\ge S$.
\end{lemma}
\begin{proof}
A primitive smaller test $U$ of $C$, of degree $l$, has normalized
pair Swan $y\ge S$. Otherwise $U$ would agree with $C$ at $S$,
contrary to integrality against $V$. The disagreement is scalar
by \cite[Lemma~29.2]{II}. At equality $l=D$ by the denominators,
and $V$ itself may be taken. The second summand, when used, agrees
at $A'$ and above, so we use the same test. A common line for $l=1$
is first removed and afterwards restored.
\end{proof}

\begin{lemma}[Insertion in the monic]
There is a one-parameter change of the assigned monic which
retains the primitive prescription on the overlap, including its
square at an attained half.
\end{lemma}
\begin{proof}
Use $l$-scaled units as in \cite[\S74.2]{II} and put
\[
 q=r/l,\quad g=l^2y-A_U,\quad b=qg=r^2y-A_C,\quad
 w_0=-qA_U-(q-1)g,\qquad u=h/q .
\]
Here $0<h<b$ and $0<g<B_U$. The low basis times the first
$q$ powers, starting with power zero, of the preceding monic fills
the grid of denominator $q$. Choose a reduced term $E_0$ of
weight $w_0-u$. For the monic $P$ of the assigned entry use
\begin{equation}\label{mo:edit}
 P_z=P+[z]E_0
\end{equation}
with $[z]$ the residue lift. This insertion has gain $g-u>0$.
Regard it as a multiplicity-one change after $P$, also for $h<b/2$.
At zero retain the original extension. For $z\ne0$ the new
relative rule on increments of grade $I\ge u/2$ is obtained by
matching their starting vectors on the old field. The difference
of the multipliers has grade at least $I+g-u>g/2$, with commutator
against the preceding coefficient of grade at least $I-u$.
Thus we use the old value, the old strict action on the difference,
and the divided trace on $Y-Y^2/2$ for the new column applied to
an increment $Y$. At the old half take a threshold just below $g/2$
with $2I>u$ and $2I+B_U>2g$ above it. Mixed terms have grade at
least $2I+g-u>g$. This proves agreement with the primitive
prescription there, including its square at an attained half.
\end{proof}

\begin{lemma}[The moving entries]
The insertion \eqref{mo:edit} gives actual entries $C_z$,
with $C_0=C$ and $S_L(C_z,C)=r^2A'$ for $z\ne0$. At fixed precision
the prescribed digits have bounded degree independently of residue
dimension.
\end{lemma}
\begin{proof}
For fixed precision the digits of these operations have bounded
total degree over $\F_7$, independently of residue dimension.
Indeed the carry polynomials at a fixed digit have bounded weighted
degree. Only boundedly many positive increments can occur in one
term of a principal product. Inversion is used after removal of a
fixed invertible initial. Extend the field character down one
grade at a time, using a residue basis. On each lifted generator
take a seventh root of its value on the seventh power, fixing the
choice at zero. This is extension of a character of an abelian
group, with a section on a fixed finite set of exponent digits.
No equality of factors is deduced by cancellation of seventh powers.
Prescribe the residue and uniformizer values at their original
values. Use the inverse correspondence in degree $r$. The first
new symbol gives
\[
 S_L(C_z,C)=A_C+h=r^2A'\qquad(z\ne0).
\]
The denominator and scalarity now give agreement above $A'$ and
disjoint scalar actions at $A'$.
\end{proof}

\begin{lemma}[A simultaneous insertion]
One may move both summands while preserving their mutual order
$c$ and its oriented tame argument.
\end{lemma}
\begin{proof}
For $c\ge b/2$ insert the same term in both monics. Their first
difference persists. For $c<b/2$ first take a common monic by
projection, with quotient character of order $c$. The two added
columns cancel on the new prescribed units. For $c\ge h/2$ the
leading functional is thus retained there. For $c<h/2$ prescribe
the old functional at $c$ and triviality above it before the lower
extensions. The graded trace pairing gives the same oriented tame
argument in either case. This proves the construction of
\cite[Lemma~74.6]{II} at seven.
\end{proof}

\subsection{Reading the monic and specializing}

\begin{lemma}[Recovery by interior tests]
The preceding test and interior variations determine the initial
and the monic digits through gain $\beta_0>g/2$, also in degree $m$.
\end{lemma}
\begin{proof}
Apply \cite[Lemmas~74.4--74.5 and
Theorem~74.9]{II}. Choose
\[
 g/2<\beta_0<\beta_1<B_U/2,\qquad
 \theta=g-\beta_1,\qquad 3\theta>g,\quad 2\theta+B_U>2g .
\]
The preceding test determines the initial by the $l$-th power
on residues. Choose an interior test at $j<g$ with
$q(g-j)<\beta_1-\beta_0$ and denominator greater than $q$ over
the parameter grid. Opposite variations read the square of the
character evaluation on the principal ratio of the two monic
values. The two inequalities on $\theta$ kill the terms of degree at least three,
as in \cite[\S35.1]{II}. Two is a unit on the primary exponents.
The $q$ powers occupy distinct cosets, and reading their digits
in order loses at most $(q-1)(g-j)$. Beyond gain $\beta_0$ one
may use the tails at zero after an edit of order $<g/2$.
\end{proof}

\begin{lemma}[Recovery on the inducing field]
The unvaried tests and their perturbations determine the character
on all principal units and on a uniformizer, with bounded digit degree.
\end{lemma}
\begin{proof}
For the scalar let $f$ be the preceding monic and let
$u_0=f(C_z)$ denote evaluation at the moving coefficient.
Its field valuation $-w_1=-q(A_U+g)$ is prime to seven. To reach
a principal grade $i$ choose a large $a$ with $aw_1\equiv i$
modulo the current degree. Take a polynomial of constant one with
last coefficient of ground valuation $(i-aw_1)/r$ in degree $r$.
On a finer tame grid choose the intermediate coefficients with
strictly increasing positive successive gains at $1/u_0$ of sum
$i$. Both the polynomial and its truncation before degree $a$
split by width-one Newton sides. Their ratio begins with
$1+c_a u_0^{-a}$. Taking norms back multiplies the initial by a
degree prime to seven. Vary $c_a$ and continue by grades.
Thus the unvaried tests against $f$ and its perturbations determine
bounded digits on all principal units by \cite[Lemma~35.5]{II}.
The center and the two coprime valuations determine a uniformizer.
\end{proof}

\begin{lemma}[Order and oriented argument]
If two monics first differ at gain $\alpha\le g/2$, their order
is $q(g-\alpha)$ and the norm of the leading difference gives the
oriented argument. For larger gain the quotient character suffices.
\end{lemma}
\begin{proof}
For a pair of monics differing first at gain $\alpha\le g/2$ put
$u=g-\alpha$. In the divided prescription choose $\theta_0$ just
below $g/2$ and $a$ just below $u/2$ with
\[
 2a>\theta_0,\quad 3a>u,\quad 2(a+\alpha)>g,\quad
 2a+\alpha>u,\quad 2a+B_U>g+u .
\]
At $u=g/2$ first choose $\theta_0$ and then $a$. The discrepancy is
additive from $a$ and trivial above $\theta_0$. Its successive
last-coordinate corrections have weight at least $w_0-\theta_0$,
so the leading difference gives order $qu$ and its norm gives the
oriented argument. If the gain is larger, edit to a common monic
and use the quotient character below the open half. Its functional
at the last grade and triviality above that grade are detected on
a residue basis. The divided square retains the value at equality.
This calculation on the split side in degree $m$ uses no unproved
arithmetic comparison there.
\end{proof}

\begin{lemma}[Specialization with a fixed opponent]
Against an opponent $W'$ with $a_C(W')>h$ the change preserves
the exponent and tame argument, and the primary ratios have bounded
digit degree. The same bounds hold on the nonidentity double cosets
for simultaneous changes.
\end{lemma}
\begin{proof}
For a fixed opponent $W'$ over $L$ or over an unramified orbit field,
it suffices that $a_C(W')>h$. Its separation then precedes the change
\eqref{mo:edit}. In one evaluation the ratio of the monics is
principal, and in the other the first nonzero homogeneous term is
unchanged. The separated calculation therefore gives constant
exponents and tame arguments and bounded primary digits for the
ratios to zero. Even when $W'$ has degree $m$ this uses only a
strict comparison. Restrict the fixed opponent, keeping the full
orbit factors, and induce the resulting product. For two simultaneous
changes omit the identity double coset first and let the parameters
vary independently on the other cosets. The bounds are uniform in
each variable with the other fixed. By extending bases in the two
spaces of functions, the matrix of values belongs to their tensor
product. We may now put the parameters equal. The identity coset uses
the lower comparison in degree $r$ with the order and initial just
preserved.
\end{proof}

\begin{lemma}[Specialization to the original summand]
If the comparison of the moving entries holds away from a fixed
finite exceptional set of parameters, it holds at zero.
\end{lemma}
\begin{proof}
Upstairs the tests at $T$ and the interior columns of degree $D$
just below $DJ$ have the scalar of $T$ at and above $s$. Their
restrictions give order $r^2S-A_C>h$. The strict row thus supplies
the preceding recovery of the upper monics and their full characters
before any generic comparison. If equality holds away from zero,
the bounded digit identities for the order and initial extend to zero
before division. Indeed a nonzero function supported at zero in
residue dimension $n$ has reduced degree $6n$. Finitely many excluded
points can be isolated by affine factors. At $v=J$ use just one
change and the two distinct primitive initials. In either case the
remaining discrepancy is primary by \cite[Theorem~12.2]{II} and
the same argument applies to its exponent digits after normalization
at one generic point. This gives the comparison at zero over arbitrarily
large residue extensions of degree prime to seven. Apply the tame tests
and \cite[Lemma~18.3]{II}. Later refinements for each generic member
are removed before specializing that parameter.
\end{proof}

\subsection{Choice and order of the changes}

\begin{lemma}[The first break after variation]
At a proper vertex a single variation bounds the first break
in terms of the permutation break, the different and the
incoming order.
\end{lemma}
\begin{proof}
At a proper vertex with incoming bound $A_0$ put $d_0=r(S-A_0)$.
For any small $\varepsilon>0$ one change suffices to impose
\begin{equation}\label{mo:first}
 j\le\max\{l_L,(w_L+d_0)/(1-1/r)+\varepsilon\}.
\end{equation}
We impose the bound before deciding whether to continue together.
A violation has
$\mu_L>d_0$ and $v_P<A_0$. Choose $A'$ near $A_0$ as above, avoiding
coincidences of $r^2(A'-v_P)$ with the old self-twist breaks on the
grid. Write $d'=r(S-A')$. For a new first mark $i>l_L$ on the
offending side put $i_0=\min(i,j)$. The primitive tensor of old and
new entries at $A'$ gives
\[
 r(i_0-w_L-d')=r^2(A'-\max(v_{\rm old},v_{\rm new}))\le i_0 .
\]
Indeed a self twist of either twists the tensor. Thus $i_0<j$ and
$v_{\rm new}>v_{\rm old}$. The last conjugation character is now
on the new factor alone, giving equality and
$i=(w_L+d')/(1-1/r)$. For a mate already satisfying the unperturbed
bound a higher new mark is excluded by the same comparison if its
projective break increases. For equal projective breaks use
\cite[Lemma~73.2]{II}, and for a decrease use the coincidences
excluded on the grid. This proves \eqref{mo:first}.
\end{proof}

\begin{lemma}[Continuation of matched blocks]
For $v<R_L$ on the common branch there is a unique continuing pair
of order $mv$. At equality the two paths may be taken separately.
\end{lemma}
\begin{proof}
While the two blocks are matched their order is $mv$. If $v$ exceeds
both $R_L$ they separate by distinct scalars at
$S-e(B_L-v)/r$. Otherwise the two $R_L$ coincide and a common
direction exists by the reflection argument of
\supp{35}{\S2}. On restriction the six nonidentity self orders
all equal $mR_L$. Indeed subtract the adjoints in
\[
 A_P=7A_{P'}+42(r/7)^2j+6c
\]
and use \eqref{mo:step} to get $c=mR_L$. The seven cross orders sum
to $mv+6mR_L$. By the ultrametric any one larger than $mR_L$ would
force all seven to be that large, and at most one is smaller. Thus
for $v<R_L$ continue with the unique smaller pair, of order $mv$.
At equality start separate paths. When the two fields differ by an
unramified twist of order seven this calculation on wild inertia
can be made over the unramified extension, keeping the actual fields
for the factors.
\end{proof}

\begin{lemma}[Separation of the other branches]
At every proper vertex the incoming bound permits the required
change, and the other branches satisfy the fixed-opponent inequality.
\end{lemma}
\begin{proof}
The next bound is $7v_P-6j$. At equality the two actions are
disjoint there by $(r/7)^2(7v_P-6j)-A_{P'}=mR_L$. At a strict
match both projective breaks and the mutual separation are below
the incoming bound whenever a simultaneous change is needed, since
$v<R_{\rm parent}$ and $G_L+d_0/e=D_{\rm parent}$. Choose $A'$
above all three. A separate continuation uses the smaller of the
transported projective and separation bounds. At the first divergence
of any other branch the disjoint actions are retained on the
ramification group contained in every continuing subgroup. Thus
the normalized Swan there is at least $A_0>A'$ for either choice
of the other parameter, verifying the fixed-opponent test. One
change per proper vertex suffices. The bounds for the next step
are checked only after \eqref{mo:first}, at every partial field.
\end{proof}

\begin{lemma}[Successive bounds]
With the parent bound the product of successive factors is at
most $6/5$. With independent separation fixed the total low increase
of $G_L$ after the first high step is at most $(\ell-w)/7$.
\end{lemma}
\begin{proof}
In the parent procedure $\mu_L$ is nondecreasing and all steps after
a high one are high. The products of the successive factors
$(1-7^{-j})^{-1}$ are at most $6/5$, since
$\prod_{j\ge1}(1-7^{-j})\ge 1-\sum_{j\ge1}7^{-j}=5/6$.
The sum of the excesses of
the tail products is bounded by
$(6/5)\sum_{j\ge1}j7^{-j}=7/30$.
When the independent separation $s-u_0/m$ is held fixed instead,
$d_0=u_0$ and the high bound becomes
$\mu_L/m\le(\zeta+u_0/m)/(r-1)$ up to tolerance. Low steps can
then recur. Put $x_L=(l_L-w_L)/e$. The sum $G_L+x_L$ is
nonincreasing at a low step by $l_{L'}\le7l_L-6j$, while a high
step divides $x_L$ by seven. The total further low increases of
$G_L$ after the first high step are therefore at most $(\ell-w)/7$.
\end{proof}

\begin{lemma}[Independent high reduction]
Suppose $\ell-w<d_0=J-v<\min(\mu_X,\mu_Y)$ and $s-J/m>\ell$.
The least break stays above $Z=w+d_0$. An offending initial step
can be replaced with initial bound $Z/(1-7/m)$.
\end{lemma}
\begin{proof}
On each summand the transported
threshold is $S-d_0/r$. The ramification group just above $Z$
and below the preceding steps acts transitively on the new labels.
Its intersection with a block stabilizer acts irreducibly, since
a proper invariant subspace would give a proper invariant sum
of its translates. Thus the least break stays above $Z$.
If it exceeds $Z/(1-1/r)$ use the single change just proved.
The sole-jump argument of \cite[Proposition~74.3]{II} and
\supp{35}{\S5} gives the final line induction there.
Otherwise use a least cyclic step. One can first replace an offending
initial step by varying its degree-$m/7$ block, giving initial bound
$Z/(1-7/m)$, or retain the original first step.
\end{proof}

\begin{lemma}[The terminal permutation break]
For the replaced and the original first step, respectively,
the terminal break satisfies the two bounds below. For a retained
probe with $\ell_{N^*}<Z$ and $\omega_{N^*}=w$ one has
$\omega_{AN^*}=\omega_A+w/m$.
\end{lemma}
\begin{proof}
Put $q_0=m(J-d_0)$, $T_0=m\min(R_X,R_Y)$, where
$R_X,R_Y$ are the two $R_L$ at $L=F$, and
$P_0=7(k-2)/8+7/6$. In the two cases respectively the last
permutation break on the terminal field $A$ satisfies, up to tolerance,
\begin{align*}
 m(\ell_A-Z)&\le(49/8+P_0)Z,\\
 m(\ell_A-Z)&\le\max\{q_0-T_0,6(q_0-T_0)/7+P_0Z\}.
\end{align*}
Indeed a step $j$ followed by a tail of break $u$ gives the bound
$\max(j,6j/7+u/7)$. In the first calculation the coefficient of
$Z/m$ at the first inversion is at most $6/(1-7/m)\le49/8$,
the intermediate ones at most $(6/7)/(1-1/r)\le7/8$ for $r\ge49$,
and the last $7/6$. In the second retain the maximum at the first
inversion. This replaces the final estimate of
\cite[Theorem~74.10]{II}. The group at $Z$ fixes all old labels
and is transitive on the new ones. Thus for $\ell_{N^*}<Z$ and
$\omega_{N^*}=w$ one has $\omega_{AN^*}=\omega_A+w/m$ and the
relative break over $A$ is at most $\ell_{N^*}/m$ in ground units
by \cite[Corollary~74.11]{II}.
\end{proof}

\section{The two terminal coefficients and their comparison}
\label{mo:coeff}
Let $A$ be a terminal field of degree $m$, $f=\omega_A$, and
$\eta$ its inducing line. Use the valuation $\nu$ extending $v_F$
and write $\psi_A=\psi_F\circ\Tr_{A/F}$.

\begin{lemma}[Pairing on the terminal field]
The quotient of the terminal and reference lines on $W=AN$
has order $l=s-\Omega$ in ground units, where $\Omega=f+\zeta$.
\end{lemma}
\begin{proof}
The additive character
on $A$ pairs a coefficient $\alpha$ trivially with increments of
grade $i$ if $\nu\alpha+f+i>0$, and at equality the residue pairing
is perfect. A component with a residue extension is treated first
over its unramified part, using residue trace duality.
The last linear segment of the subgroup formula subtracts the wild
different $\omega_W=\Omega$ from $s$. This gives the asserted order
and likewise $l^*=s-\Omega^*$ on $W^*=AN^*$.
\end{proof}

\subsection{Two successive adjustments}

For a field $M$ write $X_M(u)$ for the integral up to $u$ of the
number of orbits of the upper ramification group on its embeddings,
divided by $[M:F]$. Its last segment is $u-\omega_M$.
Let $I<B_1<l$ be the two prescription grades, with
\begin{equation}\label{mo:adjust}
 X_A(\ell)<B_1+\zeta,\qquad 7B_1>l+2\zeta,\qquad
 7I>B_1+\zeta .
\end{equation}
A literal quotient with coefficient $D$ means the trace character
on $D\mathcal L(Y)$ at $1+Y$, where
$\mathcal L(Y)=\sum_{a=1}^6(-1)^{a-1}Y^a/a$.
On a range starting at $i$ this linearizes any character of order
$<7i$, since its product defect starts in degree seven.

\begin{lemma}[The first adjustment]
Under \eqref{mo:adjust} the first prescription gives a coefficient
$\alpha_1$ for $\eta$ from grade $B_1$ with
$\nu(\alpha_1-\gamma)=-s$ at every embedding and $F[\alpha_1]=A$.
\end{lemma}
\begin{proof}
Choose $z_0$ of trace one from $W$ to $A$ with
$\nu z_0\ge-\zeta$ by the trace ideal. Put
$\alpha_0=\Tr_{W/A}(z_0\gamma)$. The internal contact bound gives
$\nu(\alpha_0-\gamma)\ge-s-\zeta$.
Use the first prescription at grade $B_1$ with literal change in
this range and literal quotient against the old line on $W$.
Extend it from this grade to a character of $A^\times$.
Its quotient from $\eta$ pulls back to order at most $l+\zeta$.
An order larger than $l+2\zeta$ on $A$ would lose exactly $\zeta$
on pullback by the first inequality in \eqref{mo:adjust}.
Thus we can add a coefficient of valuation at least
$-f-l-2\zeta=-s-\zeta$ by the second inequality.
The resulting $\alpha_1$ gives the actual line from $B_1$.
Since $l>B_1$, comparison of the highest nontrivial grade on $W$
now forces $\nu(\alpha_1-\gamma)=-s$ at every embedding.
Hence $\nu Q(\alpha_1)=-Ds$ and $F[\alpha_1]=A$ by
$7\nmid mDs$.
\end{proof}

\begin{lemma}[The second adjustment]
The second prescription gives $\eta$ from grade $I$ with
coefficient $\alpha$, preserving all primitive initials. On a new disk
the old norms can be tested separately from grade $I_H\ge I$.
\end{lemma}
\begin{proof}
Use the prescription from $I$ at this located point. Its quotient
from $\eta$ has order at most $B_1$ after pullback and thus at most
$B_1+\zeta$ on $A$. The last inequality in \eqref{mo:adjust}
permits an addition of valuation at least $-s+l-B_1$.
The required change of prescription is literal in just this range.
We obtain $\alpha$ giving the actual character from $I$, without
changing any primitive initial. This proves the two adjustments of
\cite[Lemma~76.1 and Proposition~76.2]{II} with the possibly different
prescriptions of \supp{36}{\S\S3--4}. At a new terminal disk
the old norms are tested from a separate grade $I_H\ge I$.
For a drop $\delta$, the gain $6\delta/7$ there gives the old norm
grade $I_H+6\delta/7>J/2$ when $mI_H>\max(\delta,I_H+6\delta/7)$ and the relative contacts
are at least $\delta/m$ by \cite[(62.1), Lemma~76.3]{II} with
\supp{36}{\S4}. This does not require
$\delta\ge J/2$.
\end{proof}

\subsection{The stationary calculation}
Consider a component $B$ of two terminal fields or of an old probe
product, with different $\Omega_B$, arithmetic level $a$ and line
quotient of order $L=a-\Omega_B>0$. On a probe $a=s$.

\begin{lemma}[Logarithmic defect on a component]
On the ordinary interval the terms of degree at least seven
are negligible at the stationary half if $7a-6P_0+f_0>2$, where
$P_0$ bounds the permutation breaks above and $f_0$ the constituent
differents below.
\end{lemma}
\begin{proof}
In degree $j\ge7$ of the logarithm of the norm
group the terms by orbits of the multiplicity vector. If an orbit
of one label has length $r$ and that of the vector has length $r'$,
then $jr'\ge r$ on a label orbit met by its support, by summing the
vectors. Integration up to $P_0$ gives a trace gain at least
$\max(P_0-f-j(P_0-\Omega_B),0)$ for a constituent of different $f$.
At the limiting half the total gain is at least
$\{j(a-P_0)+P_0-f\}/2$. Thus $7a-6P_0+f_0>2$ suffices against a
coefficient of valuation at least $-1$ with the remaining trace
gain $f$. For the shortened degree-seven test on a fixed disk
one uses instead
\[
 \min\{8e,\,7e+\max(0,\Delta-6b')\}
\]
for the defect, where $\Delta$ is the additional different and $b'$
the largest relative contact. Indeed the seven-element subsets
satisfy $1/r'-1/r\le6/r$, giving the displayed extra gain on
integrating. All other seventh terms have an intermediate elementary
factor gaining $\Delta$. These estimates concern the actual
stationary half, as required in \supp{36}{\S5}.
\end{proof}

\begin{lemma}[Opposite signs on a probe]
For a literal stationary quotient and admissible displacements
the ratio for opposite probe signs is $y((-1)^mP(\gamma^*))^2$,
where $P=\min_F\alpha$.
\end{lemma}
\begin{proof}
Suppose the norm prescriptions on the component give the literal
quotient at a grade $e$ just below $L/2$, with $3e>L$.
Then the coefficient difference $D_0$ has valuation $-a$ by
trace duality at the larger of the actual and the putative orders.
Only $D_0(Y-Y^2/2)$ remains on this range.

Let $x$ be an upper variation of order $v$ and $y$ a probe variation
of order $<J/2+\varepsilon$. Write $b_x,b_y$ for logarithmic
representatives on the required norms. The bounds are $-f-v$ and
$-w^*-J/2-\varepsilon$ on their valuations. For the signs $\pm1$
or the trivial variation let $b$ be the signed difference of these
coefficients. Take $e$ also below $a-f-v$ when the upper character
moves, still with $3e>L$, and verify the norm bounds at this $e$.
Averaging the Tate sum above $L-e$ restricts the argument to
$D_0(1+Y)$ with $\nu Y\ge e$. After the values at $D_0$ are removed
the phase is
\[
 \psi_B(D_0Y^2/2-bY).
\]
Translation by $b/D_0$ preserves this lattice and contributes
$\psi_B(-b^2/(2D_0))$, including at an integral half. At a probe
the mixed term has grade after trace at least $J/2-v-\varepsilon$,
positive in the moving range. The correction is even in each sign.
Thus for $P=\min_F\alpha$ the ratio of the two probe signs is
$y((-1)^mP(\gamma^*))^2$, including the partial norm on a uniformizer.
\end{proof}

\begin{lemma}[The exceptional probe]
In the short exceptional interval the same ratio holds after
an invertible change of the test character, including its unramified
part.
\end{lemma}
\begin{proof}
In the short exceptional test of \supp{25}{\S16} the terminal
line is fixed. The degree-seven norm defect
$(\Tr Y^7-(\Tr Y)^7)/7$ is an integral polynomial and may be visible.
Its additive phase has the form $\psi_{W^*}(a_1Y)$.
The same translation gives the constant
$\psi_{W^*}(-a_1^2/(2D_0))$ and a term linear in the signed
variation. By \supp{36}{\S6} the constant is the old scalar
correction at $(-1)^mP(\gamma^*)$ and the linear term replaces
the arithmetic test $x_0$ by $y=x_0 E(Q^*,x_0)$ in the ratio.
Here the homomorphism $E(Q^*,\cdot)$ has image of order at most
$.04C$ in the Swan filtration and is trivial on that subgroup,
where $C$ is the contact of the disk. Thus its correction is
inverted by $y\mapsto y/E(Q^*,y)$. Keep any unramified part of
this inverse when taking the partial norm.
\end{proof}

\subsection{A relative choice on the identity component}
Suppose now the two lines $\eta_\pm$ are on $A$ and their quotient
has order $v$ in ground units. For $v\le I$ take the same coefficient,
increasing $I$ slightly at equality. For $v>2I$ the two individual
formulas apply at the identity half. Within $I<v\le 2I$ use the
moving signs just proved when their displacement bounds hold.

\begin{lemma}[Relative displacement]
For $q_0<v\le2I$ one can choose the two coefficients before
recognition so that the ratio of matched units near the half belongs
to the actual range of the minus line.
\end{lemma}
\begin{proof}
For the remaining interval $q_0<v\le2I$ take $I\le q_0<J/2$
as in \supp{37}{\S1}. Choose a representative $D_{\rm rel}$ of
the actual quotient above a grade between $v/7$ and $\min(v/2,I)$.
Before recognition set
\[
 \alpha_+=\alpha_-+D_{\rm rel},\qquad \nu D_{\rm rel}=-f-v,\qquad
 b=s'-f-v>0,
\]
with $s'=s$ on the preceding disk and $s'=s-\delta/m$ on a new one.
For $i$ just below $v/2$ we have $i+b>I$. For units $1+Y_\pm$
given by the same reduced expression at $\alpha_\pm$ with increments
of grade at least $i$,
\[
 \nu(Y_+-Y_-)\ge i+b .
\]
Every factor in a reduced monomial changes with relative gain at
least $b$, and the distinct valuation classes give the assertion
for their sum. Thus $1+R=(1+Y_+)/(1+Y_-)$ is in the actual range
of the minus line. On the ordinary interval the defect of the
six-term logarithm in this division has grade at least $7i+b$,
since it contains $R$. The required bound $7i+b>1-f$ follows
from $5v/2>1-s'$.
\end{proof}

\begin{lemma}[Changes of the potentials]
On the fixed disk of degree $d\ge49$ the changes of the potentials
and the coefficient approximants have the gains $R_j b$ in
\eqref{mo:phase}, with the fixed offsets given below.
\end{lemma}
\begin{proof}
Write
$H,d,Z,C=Z/d$ for the height, degree, index and contact of that disk.
For a new disk use $V=J-\delta$, $m$, $z=w+\delta$, $c=z/m$
instead. In the residue coordinate of \cite[\S58]{II} write
$D_j$ for the ground-prime potentials and $B_j$ for the coefficient
approximants at powers $R_j=7^j$, $R_{l_0}=d/7$. A hat denotes the
residue series in the chosen uniformizer. Before the additional
differential, the phase is
\begin{equation}\label{mo:phase}
\begin{split}
 \Phi_\alpha(Y)={}&-\operatorname{Res}
 \left(D_1\widehat\alpha+
       \sum_{1\le j<l_0}(D_{j+1}-D_j)B_{j+1}\right)d\log(1+\widehat Y)\\
 &-\operatorname{Res} D_1\mathcal L(\widehat Y)\,d\widehat\alpha .
\end{split}
\end{equation}

Use the bounds and carry convention of \supp{36}{\S2}.
For $u_o$ the deficit of the disk disagreement from $1$,
\[
 \nu\Delta D_j\ge Z+R_j b,\qquad
 \nu\Delta B_j\ge-1+(u_o-C-\varepsilon)_++R_j b .
\]
Indeed the prime monomial changes with gain $C+b$ by expansion on
the closed disk. At an index of exact seven-part $P\ge R_j$ use the
excess $(Z-PC)_+$ and gain $P(C+b)$ in reduction. At $P=R_j$
the single carry is excluded by $E+Z-PC>1$ on the retained powers.
For $P\ge7R_j$ use the gain $E+(P/7)(C+b)$ and $E\ge6Z/7$.
For the second bound the index excess is
$(u_o-(P+1)C-\varepsilon)_+$. The supports remain on the indicated
powers. By
$\operatorname{Res} W^R d\log U=(\operatorname{Res} W d\log U)^R$
for $R$ a power of seven, each such positive unit degree gains at
least $Ri$. This identity follows by factoring $U$ into the
elementary factors $1-aX^j$.
\end{proof}

\begin{lemma}[The relative prescription]
On matched units near the half the phase of the quotient is
the absolute residue trace of the difference of the two corrected
expressions \eqref{mo:phase}.
\end{lemma}
\begin{proof}
First compare the two phases on a single unit. Telescope the
potentials after changing the approximants. The intermediate powers
disappear by $R_j(i+b)>H+R_j C+\varepsilon$ and the last by
$R_{l_0}(i+b)>1-Z$, with $i+b>(1-Z)/7$ in the corrected degree-$49$
case. The remaining coefficient term is the literal quotient with
coefficient $D_{\rm rel}$ by integration by parts. Now divide the two matched
units using $1+R$. For the first differential the required inequality
is $7i+b>H+2C$, and for a correcting differential of multiplier
order $\rho+C$ use $7i>\rho+C$. In degree $49$ here $\rho=(1-Z)/7$.
The first bound follows from $5q_0/2+s'-f>H+2C$.
The weakened component-specific bounds and the change of the
correcting differential are given in \supp{36}{\S7}.
Thus after absolute residue trace the phase of
$\eta_+(1+Y_+)/\eta_-(1+Y_-)$ is the difference of the two
expressions \eqref{mo:phase}, including the prescribed corrections.
Only this quotient is asserted at grades below $I$.
\end{proof}

\subsection{The last determinant}

\begin{lemma}[The zeros of the last determinant]
The last insertion has gain $J-v$. In the signed determinant
each proper zero reaches its actual prescription and the last zero
gives the matched minus unit.
\end{lemma}
\begin{proof}
The sum of the component levels in one row of embeddings is $ms-J+v$
by \cite[\S77.3]{II}, with the residue multiplicities included.
Thus the product of the differences in that row gives the last
monic difference weight $-ms+J-v$. By the distinct reduced weights
the insertion gain is $J-v$. For $v=J$ compare the distinct primitive
initials directly. Otherwise take $i$ just below $v/2$. The needed
strict inequalities are
\[
 3i>v,\qquad 2i+J>2v,\qquad
 i+B'-v>B'/2\quad (B'\ge J).
\]
In the signed determinants of \cite[\S59]{II} put the insertion
parameters successively equal to zero. The offsets of the reduced
basis cancel in every principal minor. At a zero of height $B'$
the unit term of degree $l$ has grade at least $li+B'-v$, since
the paired factors cancel when any intervening insertion vanishes.
In particular every proper zero reaches its actual prescription.
At the last zero the multiplicity is one, giving the matched minus
unit. Here use the quotient just proved. No derivative in a later
parameter is required at this zero.
\end{proof}

\begin{lemma}[Positive parameter exponents]
For the derivative in the last parameter the high-degree test is
$7i+J-v>H+2C$ on the preceding disk and $7i+V-v>V+2c$ on a new disk.
\end{lemma}
\begin{proof}
For the derivative in the last parameter retain only positive
exponents. Give the parameter weight $-(J-v)$ on the preceding
disk. The relation now has $\nu P_-(S_0)\ge-ms$ at the varying
point $S_0$. By factorization it remains on the disk. The bounds
for the phase in this weight follow first with a strictly smaller
loss and then by a limit as in \cite[\S59.2]{II}. Restore the gain
at each positive exponent. In high unit degree the first test is
therefore
\[
 7i+J-v>H+2C,
\]
which follows from $5q_0/2+J>H+2C$ in the relative interval.
On a new disk spend only $V-v$. The corresponding relation has
valuation at least $-ms+\delta$, so the point remains on the new
disk, and the test becomes $7i+V-v>V+2c$.
\end{proof}

\begin{lemma}[The last divisions]
The signed divisions leave the prescribed repeated action and
the centered square also for the relative prescription.
\end{lemma}
\begin{proof}
The parameter derivative deals with every positive exponent prime
to seven. On the remaining exponents the common seventh-power
approximant has zero derivative. Apply the switch calculations of
\cite[\S61]{II} with \supp{38}{\S\S1--4} and \supp{36}{\S\S8--9}, using the effective
grade $i+B'-v$ at each earlier zero. In the correction of degree
$49$ write $Y=Y_0(1+V_0)$ with $Y_0$ the joint seventh-power part
of the old monomial. The surviving high difference, new minus old,
is
\[
 -\operatorname{Res}(C_*(Y_0)V_0)^7\,d\log(1+T\widehat b)
\]
in the notation of \supp{31}{\S\S4--5}, with $T$ the unit
parameter and $\widehat b$ its increment. The single carry of a
multiple of $49$ enters the coefficient of degree seven in the
denominator change. After absolute trace the power identity and
integration by parts give the positive residue with differential
$C_*(Y_0)dV_0$, exactly the old correction on the remaining zeros.
At the short degree-$343$ correction first perform the determinant
at the repeated action with grade just below $J/2$ and then at the
last relation with grade just below $v/2$. The first calculation
removes the proper evaluations at their halves. The second keeps
both terminal evaluations, as in \supp{36}{\S9}.

Through degree two the trace of the quadratic commutator against
each companion vanishes because the specialized unit commutes
with that companion. Terms of higher ordinary degree in the
alternating trace have grade at least $3i-v>0$. Thus the successive
divisions leave exactly the prescribed repeated action and the
centered square at the last change. This proves the determinant
step of \cite[Lemma~77.3]{II} also for the relative prescription.
\end{proof}

\subsection{Identification by the proper probes}

\begin{proposition}[Terminal comparison]\label{mo:result}
Under the cyclic, norm, stationary and determinant bounds above,
the strict rows through $m$ and the comparisons through $m/7$
give the comparison of $X,Y$, also on any exterior interval
satisfying these bounds.
\end{proposition}

In the following three lemmas we assume the hypotheses of
Proposition~\ref{mo:result}.

\begin{lemma}[Identification of the terminal monic]
The proper probes determine the terminal monic through $J/2$,
including a supported half.
\end{lemma}
\begin{proof}
Use the cyclic bounds at each partial field and the indicated
corrections on the respective terminal disks.
Fix the two adjustments, including the relative choice when required,
before reading the assigned monic. The weight $\nu Q(\alpha)=-Ds$
and $7\nmid mDs$ give the primitive relation by the reduced slots.
The determinant just calculated gives its repeated action at the
proper half. In the comparison using both signs on a common field
write $\eta_\pm=\eta x^{\pm1}$ up to tame twists. The square root on
the primary characters is unique since seven is odd. The central
line retains the scalar at the attachment by the displacement bounds.
Otherwise identify the lines individually.

For an interior probe with root $\gamma^*$ choose the depth loss
$\xi>0$ sufficiently small after fixing the upper presentation.
Use the two opposite variations of \cite[\S68]{II}.
The ratio on the arithmetic side is $y((-1)^mP(\gamma^*))^2$
by the stationary calculation, including the relabeling on the
exceptional interval. The assigned monic gives the same expression
with its own polynomial by the split calculation and the strict tests
of degree $D$. Division by two is permitted on the primary exponents.
A discrepancy of constant initials gives a first term of gain
$(m/D)\xi$ after dividing by their ratio. A later discrepancy of gain
$b'$ in slot $i$ gives gain $b'+i\xi$. Choose $\xi$ avoiding the
finitely many ties with $(m/D)\xi$ smaller than the available
precision surplus. The opposite variations thus exclude all
discrepancies through $J/2$, including a supported half. Edit the
assigned monic to $P$.
\end{proof}

\begin{lemma}[Identification of the line]
After the edit to $P$ the proper probes determine the remaining
scalar on the full multiplicative group.
\end{lemma}
\begin{proof}
The remaining scalar quotient kills the ground group by the center
and is primary by totality. With two signs use the ratio of the two
discrepancies, since the remaining quadratic phase is even. The
unvaried tests show this quotient is one on $Q^*(\alpha)$.
For a highest nontrivial principal grade $b'$ take $2(m/D)\xi<b'$.
Distinct leading residues separate the $m/D$ powers by the
Vandermonde matrix of \cite[Proposition~78.1]{II}, while products
of two corrections have grade $>b'$. Thus the quotient is trivial
on principal units. The norm of the probe argument from an auxiliary
tame grid of degree $a'$ prime to seven has valuation $-a'mDs$,
which determines the prime value. This proves identification on
the full multiplicative group.
\end{proof}

\begin{lemma}[Separated terminal entries]
For a separated pair the primary value and the oriented resultant
agree with those of the split calculation.
\end{lemma}
\begin{proof}
For a separated pair the primary value, writing $P_\pm$ for the
two monics and using the trace from the respective fields, is
\[
 \eta_+(P_-(\alpha_+))^{-1}
 \eta_-((-1)^mP_+(\alpha_-))
 \psi_F\bigl(m\Tr\alpha_+-m\Tr\alpha_-\bigr).
\]
Indeed multiply the component norms at each embedding. The same
partial norms give the oriented resultant for inverse tame variation.
The split calculation gives both expressions by
\cite[Proposition~77.4]{II}. The sign and Gaussian ambiguities are
removed by \cite[Theorem~12.2]{II}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mo:result}]
The preceding lemmas compare the separated entries after the changes.
At a common monic divide by the diagonal. Write $\xi_0$ for the
line quotient including its tame factor. The identity component has
scale $\psi_A$. On the nonidentity components reversal negates the
quadratic denominator and preserves the numerator, so these phases
cancel, also on self-reversing orbits by summing over embeddings.
When $v\le I$ the stationary norms already exceed $I$ and only
the initial evaluations occur. Multiplying the nonidentity
differences gives $\xi_0(P'(\alpha))^{-1}$. This changes the identity
scale to $\psi_A(P'(\alpha)^{-1}\,\cdot)$, the scale of the split
projection for $mv<mJ/2$. The diagonal and the Euler comparison
restore the full factors. Finally specialize the changes in reverse
order, removing each auxiliary preparation before the preceding
specialization.
\end{proof}

\section{A reference of degree 49}\label{dk:sec}

We consider \(m=7^k,\ k\ge3\). Let \(W\) be a reference of
degree \(49\) in the common scalar sequence, \(P\) its predecessor,
and write
\[
 X=X_1,\; B=X/7,\; H=H_2,\; x=49H,\;
 A=(7-X)/8,\; S=1-A/7 .
\]
When the predecessor is a line use \(B=1,\ X=7\).
Only the visited degrees are used. The comparison at the first
nonlinear term allows us to suppose \(X>1.999\).
Use \(t=1\) in inequalities. The cut at \(W\) is \(49B=7X\).
Whenever \(W\) has the single interval given by
\(7(B-H)>1\), or is the first nonlinear term, its reflected
index is
\[
                         Z=S-H .
\]
The same identity holds at an equality of degree \(49\) on the
calibrated sequence, by the contact calculation. We use it before
calibration only in the arithmetic cases just indicated.

We first treat small \(x\) with arbitrary subsequent references.
We then treat all mutual orders when \(49\) is the last equality.
Each prescribed trial uses an actual inducing field of the
specified member.

\subsection{The first trials}\label{dk:trials}

\begin{lemma}[Lower preceding height]
For \(1.999<X<2.99\) the comparison holds through \(x=5.225\)
regardless of the later references.
\end{lemma}

\begin{proof}
Suppose \(1.999<X<2.99\) and \(x\le5.225\).
Then \(X-x/7>1\) and \(P\) has first mark
\(\kappa_P=7A/6\ge28.07/48>.5845\).
For a direction of break \(j>.5845\) use the changed
degree-seven reference. The upper order required there, divided
by seven, is at most
\[
          \max(X/7,1-\beta j,1-\beta\kappa_P)
          =\max(X/7,1-\beta j,(1+X)/8)\le.499 .
\]
Indeed the twist distance at \(P\) is at most \(j\) up to
\(\kappa_P\), and at most \(7(j-\beta\kappa_P)\) thereafter.
For \(j\le.5845\) both twist distances are \(j\), and the ordinary
square at \(W\) has surplus
\[
        7X-6j-2x>7(1.999)-6(.5845)-2(5.225)=.036 .
\]
Use a common early step \(.00065<f<.00070\). If the ordinary
direction is greater than \(f\), descend on it. The tests on
the changed side suffice by inclusion of the earlier balls.
If it is smaller than \(f\) it gives the earlier identity at
\(P\) itself. For two small directions the transported second
break is at most \(.007\) when both are below \(.001\), and the
cut after the first step is at least \(7\cdot49(B-.001)\). The further factor \(1-.007/.8\) leaves room for the required
half. These are the two alternatives of
\supp{28}{\S2}. The absolute bound is
\(E\ge\beta\kappa_P>1/2\), and \(1/(1-\beta f)>2501/2500\).
\end{proof}

In the rest of the short comparison take \(X\ge2.99\) and
\(x\le4.45\). Intermediate comparisons will use \(x\le4.46\).

\begin{lemma}[Changing the reference]
After an ordinary test fails, the changed reference supplies
two sufficient cuts. Together they cover all remaining breaks
\(j\ge Z\).
\end{lemma}

\begin{proof}
For a character \(\epsilon\) of an inducing step of break \(j\)
write \(a,c\) for its twist distances on \(P,W\) divided by
their respective degrees. The ordinary test is
\[
          0<c\le H,\qquad 2H<B-(a-c).
\]
If it fails, the break is above the first mark of \(P\)
(with mark zero on a line). Write
\[
         R=49(S-j),\qquad N=\max(x,R+49c).
\]
The changed-reference tests of \supp{11}{\S\S3--4} are
\begin{equation}\label{dk:rev}
       2N+6R\le7X-.035\quad\text{or}\quad
       4(N+R)\le49S-.04 .
\end{equation}
For example the first gives the upper cut since \(49f<.035\).
It implies \(N+7R<49S-42f\) by \(R\le N\).
In the second test the restricted cut is \(b_1=7j+R\).
At auxiliary order \(T=2N-R\) the lower order
\(h=(T+6R)/7\) satisfies
\[
             7(b_1-2h)=49S-4(N+R)\ge.04>42f .
\]
Use this shorter order when \(2R-N>.01\). Otherwise the
exterior order \(T=2N\) is available by the same calculation
with \(4N+6R\) subtracted from \(49S\), using
\(2R\le N+.01\) and the bounds of \supp{11}{\S3}.
The trace multiplier in both changes is the one for the actual
earlier field. These tests include \(j\ge Z\), since then
\(R\le x,\ N\le x+Z\), so \(4(N+R)\le8x+4Z<49S-.04\).
\end{proof}

\begin{lemma}[The exact restricted half]
For \(j<Z\) after failure of the ordinary test, one can test
the transported order \(7x-6j\) directly against the half of
\(7R+j\), allowing a margin of \(.004\) before halving.
\end{lemma}

\begin{proof}
For \(j<Z\) we have \(49c=j,\ R>x\), so \(N=R+j\).
There is a further test, on the restricted member itself,
\begin{equation}\label{dk:exact}
                   2(7x-6j)+.004\le7R+j .
\end{equation}
Indeed \(7x-6j\) is its transported order while the new
restricted center has cut \(7R+j\). The usual estimate using
all the upper conjugates would charge another \(6j\).
In \supp{13}{\S\S2--9} the upper center is first made
invariant by the twist. The two line images there are compared
by a second induction on the Laurent field. The vertical
identity on the restricted member then needs only the exact
half \eqref{dk:exact}. The interval \(.00065<f<.00066\)
leaves the surplus \(6f<.004\). This calculation and the
ordinary and changed tests still apply separately to the two
members. For the small extension to \(4.46\) the bounds in
the nonordinary case are \(j>.761,\ R<8.16,\ N\le8.92\),
and \(X-R/7>1.82\) whenever the extra test is needed.
See \supp{39}{\S3} for the endpoint substitutions.
\end{proof}

\begin{lemma}[Bounds on a failing direction]
Two passing directions suffice for the comparison. Failure of
a direction forces \(j<Z\), \(x/Z>3.954\) and \(j/Z>.909\).
\end{lemma}

\begin{proof}
Call a direction passing if its ordinary, changed-reference or
exact restricted test succeeds.
Two passing directions give the comparison by the cyclic
identities and descent, using the shared earlier step even
when the two tests are different. For any direction which
fails them all,
\begin{equation}\label{dk:fail}
 j<Z,\quad R+j\le2x,\quad
 4(2R+j)>49S-.04,\quad 7R+13j<14x+.004 .
\end{equation}
Eliminating \(R\) gives
\[
\begin{gathered}
 \frac jS<1-\frac{45-.04/S}{388}<.88414,\\
 \frac xS>\frac{330(45-.04/S)/388+13-.004/S}{14}>3.65944 .
\end{gathered}
\]
Here \(S\ge51.99/56\). Consequently
\begin{equation}\label{dk:strong}
\begin{gathered}
 x>3.397,\quad x/Z>3.954,\\
 (7x-6j)/2>10.154S,\qquad j/Z\ge1-(x/Z-1)/48>.909 .
\end{gathered}
\end{equation}
The lower bound on \(j\) from \(48j\ge49S-2x\) is
\(.762\) through \(4.45\) and \(.761\) through \(4.46\).
It is important here to use \eqref{dk:exact} as well as the
two trials in \eqref{dk:rev}.
\end{proof}

\subsection{Two retained steps and a prescribed step}\label{dk:prescribed}

Consider two members without a passing direction. We also allow
one member to be induced from a prescribed cyclic step of break
\begin{equation}\label{dk:pres}
                      .902Z\le f\le.907Z .
\end{equation}
In this assertion \(x\) is allowed up to \(4.46\) and the
actual degree-\(49\) ancestor \(W_0\) may have smaller order
\(L\le x\) with the same predecessor. For two failures take
\(L=x,\ W_0=W\). Put \(Z_0=S-L/49\).

\begin{lemma}[Ordinariness of the prescribed step]\label{dk:prescribedordinary}
The prescribed step is ordinary at the ancestor. If its opponent
fails, then \(f>.875Z_0\) for the reflected index \(Z_0\) there.
\end{lemma}

\begin{proof}
Use the tests at \(L\). The prescribed step is ordinary there.
Above the mark of \(P\) we have \(49S-48f>2L\), and below
it the ordinary condition holds directly. Thus when the
other member passes we are done. Otherwise \eqref{dk:fail}
and \eqref{dk:strong} apply with \(L,Z_0\) in place of \(x,Z\).
In particular
\[
         f/Z_0\ge .902(1-4.46/(49S))(1+3.954/49)>.875 .
\]
\end{proof}

\begin{lemma}[Ordinary tests farther along the sequence]
A failing direction becomes ordinary at the first occurrence
of \(X_3\le10.154S\), \(X_4\le13.9\), or
\(X_h\le1.75h+6.9\) for \(h\ge5\).
\end{lemma}

\begin{proof}
If degree \(343\) occurs with \(X_3\le10.154S\), a failing
direction is ordinary there. In fact
\[
    49F_{W_0}(z_3)=L-X_3/7>j,\qquad 6j<7L-2X_3 .
\]
The first inequality places \(j\) below \(z_3\), using
irreducibility through \(Z_0\) on \(W_0\). In the second
test the loss multiplied by \(343\) is at most \(6j\),
since the new normalized distance \(j/343\) is subtracted.
For a later trial take the first occurrence of \(X_4\le13.9\)
or \(X_h\le1.75h+6.9\) for \(h\ge5\).
Write \(B'\) for its incoming height and \(i_0\) for the
last earlier exponent with \(j<z_{i_0}\). Such an exponent
exists by the failure at \(W_0\). The persistence and derivative
rules of \cite[\S\S30--32]{II} give
\[
       F_{\rm prev}(j)\le j/7^{i_0},\qquad
       H_{i_0}-B'\le7j/(6\cdot7^{i_0}) .
\]
For the second inequality sum the loss integrals, all ending
by \(j\). At each \(u<j\) list \(i_0\) followed by the
contributing exponents with reflected index above \(u\).
The derivative in each contribution is at most the reciprocal
degree of the preceding listed member. Each such degree is
charged at most once. Integration of the geometric bound gives
the assertion also with skipped degrees. Thus
\[
 \frac{F_{\rm prev}(j)}{B'}
   <\frac{.88414}{3.65939-7(.88414)/6}<.337
\]
when \(i_0=2\), and the bound \(1/(9.42-7/6)\) works later.
The new height is less than \(.212B'\), so the step is
ordinary. In the prescribed case the passing member supplies
the earlier tests by inclusion, and in the other case use
two ordinary squares. Here \(E\ge\beta Z_0>.71\).
\end{proof}

\begin{lemma}[Location of the last equality]\label{dk:location}
After the later ordinary tests, it suffices to treat last
equality \(49\) with \(u_0\le b\), where \(b\) is the largest prime
contact of the minimizing field.
\end{lemma}

\begin{proof}
On the surviving sequence the loss from degree seven forces an
equality at \(49\), since \(2.99/7-4.46/49>1.2/7\).
With preceding line it is the first equality. The last
permutation break of the minimizing field, and the reflected
index of every subsequent equality, are at least \(Z_0\).
Thus \(u_0>b\) is impossible, where \(b\) is the largest
prime contact of the final minimizing field. It would require
both least breaks above that permutation break.
A later last equality is covered by the low comparison of
\supp{40}{\S6}. At \(343\) the bounds needed there are
\(X_3>10.154S\) and \(X_3/Z_3>10.46\), the latter following
from \(Z_3\le S-X_3/343\). This permits the low inequalities
of \supp{32}{\S13} even when \(X_3<10.2\).
At later equalities we have just imposed the required thresholds.
\end{proof}

\begin{lemma}[The proper monics]\label{dk:proper}
At last equality \(49\) the proper monic comparisons hold at
each stop of the construction, including a change of contact.
\end{lemma}

\begin{proof}
Suppose the last equality is \(49\). Put \(C=Z_0/49\),
\(\lambda=L/Z_0\), \(M=L/49-J\). For the proper monics use
\supp{31}{\S\S2--8} and \supp{30}{\S1}.
We specify the bounds also at a stop of height \(J'\) during
the construction. At an equality stop, \(Z'=Z_0-(J'-L/49)\)
by arithmetic saturation and the identity between the height
and disagreement increments. In particular \(49J'/Z'\ge\lambda\).
Up to the next equality the different is \(s-J+\zeta\), with
\[
 M\le1.196C,\quad \zeta\le1.004C,\quad
 M+b\le1.397C,\qquad b\le1.367C .
\]
For example, if \(X_N\) is the inverse contact function of the
minimizing field, integration gives
\(M+X_N(Z_0)\le(1+49/251)C\), and its slope above \(Z_0\)
is at most \(1/7\) until the last break. Thus
\(7b\le7X_N(Z_0)+M-C+\zeta+b\), which gives the combined
bound. In the switch to a new contact \(c\) one has
\(c/C<.171\). In the old prime monomial keep the terms with
all remaining exponents divisible by seven. Division by that
part leaves an increment of grade at least \(C-7c/6>.800C\)
in the limit, by the largest contact on the new field.
Its seventh power therefore supplies the approximation on
multiples of \(49\). The denominator change has grade at least
\(\min(Z_0-7C+7(C-7c/6),49(C-7c/6))>1/2\).
These are the hypotheses for cancellation in the alternating
determinant of \supp{31}{\S5}. In the incoming norm
the old differential is kept with its sign whenever visible.
\end{proof}

\begin{lemma}[Cost of the retained directions]
For two failures the accumulated cost, including \(M\), is at
most \(1.811C\), and at most \(1.397C\) on a low path. Each
projective loss is at most \(.201C\).
\end{lemma}

\begin{proof}
On a matched start retain the common failing direction, with an
unramified discrepancy allowed. On independent separation
retain the two given directions. For two failures both breaks
are at least \(.900 Z_0\). At remaining degree \(7^n\) let
\(z'\) denote the excess \(\zeta/C\) at the first high step.
The first retained field contributes at least \(42(.900)C\)
to the different. For \(n=1\) the orbit just below \(Z_0\)
has size at least seven and below \(j\) has seven disjoint
translates. The different is thus at least
\((42+6(.900))C\). The inverse subgroup formula gives
\[
 6z'\le .6+(7\cdot1.196-1+z')/6,\qquad z'<.320 .
\]
For \(n=2\) the bound is \(.238\), and for \(n\ge3\) it is
\((48+1.397-37.8)/(7^n-1)\).
The successive cost sums \(7/6,637/288,n+.234\) of
\supp{28}{\S4} now bound the accumulated cost
including \(M\) by \(1.811C\), or \(1.397C\) on an entirely
low path. Every projective loss is at most \(.201C\).
\end{proof}

\begin{lemma}[Two failing directions]\label{dk:twofails}
The terminal comparison for two failures holds both on separate
fields and on the common field.
\end{lemma}

\begin{proof}
For a component of different \(\Omega\) at level \(a\), put
\(P_*=\lambda-(a-\Omega)/C\). On products with old probes
\(P_*\le2.401\), and otherwise \(P_*\le2.429\).
Indeed with a high step the latter follows from
\(1.811+.320+.201=2.332\). On two low paths separated at
remaining degree at least \(49\) use
\(1.397+1.004+1.367/49<2.429\). At the final seven labels
the relative extension has degree at most seven and the bound
is \(1.397+\beta(1.004+1.367/7)<2.429\).
Take \(I/C\) just above \(i_*=(\lambda+2)/7\).
The final component and determinant margins include
\[
 2.5\lambda-3.5(2.429)-1.367>.016,\qquad
                 5(1.279)/2-2-1.196=.0015 .
\]
On the common field use the additional dividing order \(1.279C\).
It lies between \(I\) and \(\min(J/2,2I)\), and the translation
margin \(\lambda-1.811-i_*-1.279\) exceeds \(.013\).
These are the bounds of \supp{41}{\S\S5--7} for the literal
quotient, opposite variations and common-field comparison.
For the extended endpoint \(4.46\) use \supp{39}{\S4}.
After multiplication by \(Z_0\) the remaining tests are affine
at \(A=0,.50125\) and \(L=3.954S/(1+3.954/49),4.46\).
\end{proof}

\begin{lemma}[Independent separation at the prescribed step]\label{dk:indpres}
On separate fields the terminal comparison remains valid with
one prescribed step, even if its character does not minimize
the last twist distance.
\end{lemma}

\begin{proof}
Let \(\chi\) be the character of the prescribed step and
\(T\) the final reference of degree \(D\).
Put \(h=d_T(\chi)/D\). For the inducing block the restricted
tensor has Swan \((m/7)D(7s-6f)\) prime to seven, so the
restricted reference and the old probes remain pure. Their
heights \(7J-6h\) computed on that block agree. By the
direction formula \(\mu_Q\le h\le b\), where \(Q\) denotes
the prescribed induction and \(\mu_Q=m(s-v_Q)\) uses its
last projective break. The initial cost is \(6h/7\) and the
incoming bound at the next step is \(6h/7+u_0/7\le h\).
No lower bound \(h\) on the next cost is necessary.
With \(.875Z_0\) in the orbit calculation the three bounds
on \(z'\) become \(.340,.260,(48+1.397-42(.875))/(7^n-1)\).
The accumulated cost is now at most \(1.857C\). The permutation
bound \(1.857+.340+.201=2.398\) preserves both product bounds.
For a terminal field of different \(f_1\) put
\(F_*=\lambda-(a-f_1)/C\). Then \(F_*\le1.861\), and for
\(F_*>1.405\) its largest contact divided by \(C\) is at most
\(\max(.340+.201,1.397+.340+.201-1.405)<.542\).
These give the character comparison on the separated fields by
\supp{39}{\S4} and \supp{9}{\S3}.
The common-field calculation has not been applied with these
weaker bounds.
\end{proof}

\begin{proposition}[The prescribed interval]
The short comparison holds for two failures and for one
prescribed induction as in \eqref{dk:pres}, in the latter case
through \(x=4.46\).
\end{proposition}

\begin{proof}
Use Lemmas~\ref{dk:prescribedordinary}--\ref{dk:location}
to reduce to the last equality \(49\). Lemma~\ref{dk:proper}
supplies the proper tests. For two failures use
Lemma~\ref{dk:twofails}. With one prescribed step a matched
start retains the common failing direction, so the same
common-field estimate applies. On independent separation use
Lemma~\ref{dk:indpres}.
\end{proof}

\subsection{Recognition on an interval and the small auxiliary break}
\label{dk:localized}

We now treat one passing member. Write \(\Phi\) for projection at
\(W\) followed by the inverse in smaller rank, with coefficient
field denoted by \(M\). Write \(\Phi_A,M_A\) for the corresponding
objects at \(W|_A\), where the earlier cyclic extension \(A/F\)
has generic break \(f\) satisfying \eqref{dk:pres}.
For a member \(Y\) of the ball the required identity is
\begin{equation}\label{dk:restrict}
                     \Phi_A(Y|_A)=\Phi(Y)|_{M_A}.
\end{equation}

\begin{lemma}[The largest label tests]
A new comparison in the converse for \eqref{dk:restrict} can
arise only from a label of degree \(m/343\). In the scalar case
its witness sequence reaches an ancestor \(W_0\) of order at
most \(x\) against \(W\).
\end{lemma}

\begin{proof}
The induction identity at this step requires only strict and
smaller comparisons. In the converse, a new pair of degree \(m\)
can occur only through a label test of degree \(n/7\),
\(n=m/49\), with physical inverse \(C'\) of degree \(m/7\)
and totally wild induction \(Q=\Ind_{A/F}C'\).
All other tests use the strict comparisons, with entire orbits in
the nonsplit case.

Here is the localization of these largest tests. For a nonscalar
primitive witness use the independent nonscalar comparison.
Otherwise take the scalar witness \(T\) of \(Y\), of degree
\(D\), at \(s\). We can follow its primitive sequence down to
degree \(49\) retaining order at most \(x\) against \(W\).
Indeed if \(U\) has primitive witness \(T_1\), a smaller entry
\(V\) cannot have strictly smaller normalized Swan against \(U\)
than \(T_1\) has. Otherwise the ultrametric gives
\(S_F(V,T_1)=(\dim V/\dim U)S_F(U,T_1)\), contradicting
integrality. Apply this with the available test \(W\).
The preceding scalar at \(P\) persists, and its denominator
forces the degree to be a multiple of \(49\) until that degree
is reached. This gives the ancestor \(W_0\) used above.
\end{proof}

\begin{lemma}[Localization at the disagreement]\label{dk:local}
The necessary largest probes may be confined to the side of
\(\Phi_A(Y|_A)\) strictly beyond its disagreement with the
projected witness.
\end{lemma}

\begin{proof}
Let \(B_1=\Phi_A(Y|_A)\), \(\Theta=\Phi_A(T|_A)\), avoiding
accidental splitting on the grid. By the projection formula of
\cite[\S36]{II} and the strict comparison over \(A\),
\begin{equation}\label{dk:div}
 S_{M_A}(B_1,\Theta)=mD(7s-6f)-n(D/49)A_{W|_A}.
\end{equation}
In the actual integral coordinates this is divisible by seven,
even for \(m=343,\ D=49\). For a primitive test of \(B_1\)
of degree \(n/7\), its normalized Swan is strictly smaller
than the normalized Swan with \(\Theta\). The opposite strict
inequality was just excluded. At equality the Swan on the
left of \eqref{dk:div} would be the primitive numerator times
\((D/49)/(n/7)\), hence nonintegral or prime to seven.
A witness of strictly smaller degree requires only smaller
tests in the multiplicity argument.

In applying \cite[Theorem 17.2]{II}, take the intermediate
level strictly between the two disagreements. The twists
isolating a least summand in the stabilizer can be taken below
the transported intermediate level. At that level the induced
test is a sum of conjugates of the fixed type. Every constituent
therefore shares a type with \(B_1\) there, and by normality
has the same normalized restriction. A totally wild constituent
of degree \(n/7\) is already the whole test by dimension.
Thus all necessary largest probes lie strictly on the \(B_1\)
side of the disagreement with \(\Theta\). This argument,
including the stabilizer changes of numbering, is
\supp{9}{\S2}.
\end{proof}

\begin{lemma}[Restriction on the prescribed interval]\label{dk:presrestriction}
For a generic \(A/F\) in \eqref{dk:pres} the restriction identity
\eqref{dk:restrict} holds.
\end{lemma}

\begin{proof}
For any probe from Lemma~\ref{dk:local}, projection subtracts
the same normalized adjoint term in the two comparisons with
\(\Theta\).
Consequently \(d(C',T|_A)=7s-6f\), where \(d\) is Swan divided
by the product of the dimensions. The formula
\[
 S_F(Q,T)=S_A(C',T|_A)+6f(m/7)D
\]
gives \(d(Q,T)=s\). Since \(T\) acts by scalars at \(s\),
this is precisely the primitive attachment there. Its new
induction has the prescribed step \(f\). The comparison proved
in \S\ref{dk:prescribed} gives this test. We have proved
\eqref{dk:restrict} without a general assertion on equal
orders in this ball.
\end{proof}

\begin{lemma}[A fixed small cyclic field]
The restriction identity \eqref{dk:restrict} also holds with
\(A\) replaced by a fixed cyclic field \(K/F\) of break
\(0<\ell\le.00070\) in the short comparison.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{dk:presrestriction} twice, with
\(.903 Z<f<.905 Z\), over \(F\) and over
\(K\). For the second use put
\(a=d_P(\chi_\ell)/\dim P,\ \Delta=\max(0,a-\ell/49)\),
where \(d_P\) denotes the unnormalized twist distance.
The early restriction calculation gives
\[
 B'=7(B-\Delta)-6\ell/49,\qquad
 s'=7((6+B)/7-\Delta/49)-6\ell .
\]
For \(\Delta>0\) the predecessor has degree seven. Removing
its preceding character gives \(t'=(7s'-B')/6=7+a-7\ell\).
For \(\Delta=0\) the predecessor is a line. This is possible
only at the first mark of a nonlinear \(P\), and
\(t'=B'=7-342\ell/49\). Hence, with \(X'=7B'/t'\),
\[
 7-7\ell\le t'\le7-6\ell,\qquad |X'-X|<.005,\qquad
                        2.99\le X'\le7 .
\]
For \(X\le3\) use \(a=\ell/7\) and \(X'\ge X\).
In the other cases the error follows by bounding separately
\(X(7-t')\) and \(49\Delta+6\ell/7\) by \(49\ell\).
For \(3.397\le x\le4.455\) the transformed orders satisfy
\[
 0\le(7x-6\ell)/t'-x<.0026,\qquad
             |(7f-6\ell)/t'-f|<.00020 .
\]
The change of \(Z\) is less than \(.00015\), so the enlarged
intervals through \(4.46\) and \eqref{dk:pres} suffice.

Over \(A\) the comparison on the compositum is available by
the smaller integer, or by the half comparison at integer
zero. Over \(K\) we used only the previously proved assertion
for the prescribed interval. The two routes of the ordinary
square give identical restrictions to the compositum.
Choose more than \(n^2\) distinct leading lines, with the
identification over \(K\) fixed. Since \(f>\ell\) the lines
remain distinct in the transported degrees. The intertwiner
argument descends the identity to \(K\). This argument does
not presume a decrease of the integer from \(\ell\).
\end{proof}

\begin{proposition}[The short comparison at degree 49]
For \(X\ge2.99\) the comparison holds through \(x=4.45\)
regardless of later references.
\end{proposition}

\begin{proof}
For a passing direction of break at most \(.00070\) we now
have the partner's restriction on that field. For any other
passing direction take \(.00065<f_0<.00066\), and descend
on the larger step by the earlier identities just proved.
For a changed center the necessary enlarged bound is at most
\(\max(2x,x+Z)\le8.90\) through \(4.45\). Twice it is below
\(7X-49f_0\). Extension to this bound uses the same projected
entries and the unique compatible shift up to cyclic conjugation
as in \supp{39}{\S7}. With two failures use
\S\ref{dk:prescribed}. This completes the short comparison.
\end{proof}

\subsection{The lower preceding height at the last equality}
\label{dk:transition}

Now let the last equality be \(49\), the final reference degree
\(D\ge49\), and let \(J\) be the final height. Use \(C=Z/49\),
\(M=H-J,\ s=S-C-\varepsilon,\ 0\le\varepsilon\le M/343\).
For a minimizing field write \(w=s-J+\zeta\) for its normalized
wild different, \(b\) for its largest prime contact and
\(\ell_N=w+b\) for its last permutation break. Write
\(u_0\) for the initial loss, \(V=J-u_0,\ q=mV\) and
\(\tau=m\min(R_1,R_2)\), with \(R_i=J-m(s-v_i)\) in terms
of the last projective breaks \(v_i\). On an independent
start \(V=v\) with \(v=(S_F(X_1',X_2')-A_{X_1'})/m\)
for the two attachments \(X_1',X_2'\). On a matched start
\(V=R_1=R_2\ge v\). We use the initial common direction
when matched.

In this subsection take \(X<2.99\) and \(x>5.225\).

\begin{lemma}[Two directions beyond the last break]
If \(u_0>b\), both members admit the changed comparison at the
preceding reference.
\end{lemma}

\begin{proof}
At an equality
\(Z=A+B-H>7A/6>.5845\) by the preceding permutation break.
If \(u_0>b\), both first directions have break \(j>Z\),
and the formula \(F_P(j)=j-A\) up to the outgoing disagreement
gives the changed cutoff divided by seven at most \(.49875\).
This argument uses equality at \(49\). The stronger inequality
\(7(B-H)>1\) need no longer hold.
\end{proof}

\begin{lemma}[The matched field at the lower endpoint]
For \(u_0\le b\) the aligned field satisfies
\(49(a-f)\ge x-Q_*Z\), with \(Q_*=2.34\) through \(5.38\)
and \(Q_*=2.43\) from there through \(5.54\).
\end{lemma}

\begin{proof}
For \(u_0\le b\) we give the improvement for the matched field.
Put \(R=7(1-Z)=A+x/7\), \(j_0=x-1.196 Z\), so that
\(49J\ge j_0\). In the bound on the different of an aligned
field use
\[
  49(a-f)\ge x-Q_* Z,\qquad
 Q_*=\begin{cases}
  2.34&x\le5.38,\\
  2.43&5.38<x\le5.54,\\
  2.602&x>5.54 .
 \end{cases}
\]
Here \(a\) is the component level and \(f\) the field different.
For the improvement below \(5.54\) failure of the earlier
test on the common direction forces
\((7X-2x)/6\le j\le.5845\).
Every nontrivial partial field on this matched path contains
its cyclic field. In remaining rank seven, the orbit length
is at least seven below \(Z\), and at least \(49\) below \(j\)
by disjoint translation over the cyclic step. Integrating gives
\[
                f_L\ge\beta Z+\beta j/7 .
\]
In the notation of the earlier cost calculation this gives
\(6\zeta/C\le7+.397-6j/Z\), hence \(\zeta/C<.655\) and
the cost is at most \(1.397+(7/6)(.655+1.367/49)<2.20\).
In remaining rank \(49\) use \(f_L\ge\beta j\), giving
\(f_L/Z\ge(7X-2x)/(7Z)>.55\) for \(x\le5.38\).
The two maxima in \supp{28}{\S\S4--5} are then
\(2.322,2.427\), respectively, as upper bounds. This proves
the displayed improvement, also with the unchanged estimates
in larger remaining degrees.
\end{proof}

\begin{lemma}[Transition from the smaller height]
For \(u_0\le b\) the terminal comparison at the lower preceding
height holds with the differential correction through \(x=8\).
\end{lemma}

\begin{proof}
Take \(49I\) just above \(i_*=(x+2Z)/7\) through eight,
and just above \(\max(i_*,R)\) thereafter. Keep the differential
correction through eight. The limiting aligned inequality on
the corrected interval is
\[
          x-Q_*Z-2i_*-\max(i_*,R)>.009 .
\]
To check it, substitute \(R=A+x/7,\ Z=1-R/7\) at
\(A=.5,.625625\) and the endpoints \(5.225,5.38,5.54,8\),
testing both values at the divisions. At the right limit of
\(5.54\) with \(A=.625625\) the surplus is \(>.00907\).
At \(5.225\) the unmodified value \(2.602\) would fail.
For the separated and old products the cost including the
loss of level is at most
\[
 P_1=\max(3.807Z,\,3.606Z+1.2/7,\,7Z/6+1+4.6/7)
\]
in units multiplied by \(49\). The same endpoint substitutions
give \(x-2i_*-P_1>.127,\ j_0-4i_*>.316\) in the corrected
range and \(x-2\max(i_*,R)-P_1>1.59,\ j_0-4\max(i_*,R)>.032\)
in the other range, where \(x<17\) follows from \(Z>7/12\).
For the displaced prime term \(i_*+7(.06)-R>.0079\) on the
corrected range.

On arrival from \(P\) take \(I_0=H/2-A/49\) in the limit,
and \(L_0=I_0+\beta(B-H)\). The new norm reaches
\(\min(7I_0,I_0+A/49)=H/2\). For \(H\le B/2\) we have
\(7L_0\ge(1/4+\beta/2)X-A/7>1\) and
\(7I_0+2\beta(B-H)>B+A/6\).
For \(H>B/2\) one has \(7I_0>B+(1-B)/7+1/49\),
the margin being at least \(3X/28-15A/49-1/49>.0017\).
These are the incoming norm tests of
\supp{28}{\S7}. The alternating determinant and the
two terminal adjustments there and in \S6 of the same calculation apply with these
bounds, proving the comparison also after any subsequent
nonequalities.
\end{proof}

\subsection{The preceding disk and the change before half}
\label{dk:old}

From now on take \(X\ge2.99\) and \(4.45<x\le22.2\).

\begin{lemma}[The earlier prescription]\label{dk:oldpresc}
Suppose \(u_0\le b\) and \(u_0\le J/2\). The comparison holds
for a matched start. For an independent start it holds from
\(5.19S\) at \(D=49\), and from \(5.46S\) at \(D>49\).
\end{lemma}

\begin{proof}
We specify the choices in
\supp{42}{\S\S2--5}. Put \(y=x\) if \(D=49\) and
\(y=x-1.196Z\) otherwise, so \(49J\ge y\). Write
\(R=7(1-Z)\) and take \(49I\) just above
\[
 \begin{cases}
 (x+2Z)/7 & x\le6.25,\\
 \max((x+2Z)/7,R)&6.25<x\le15.4,\\
 (x+7A+Z+.004)/7&15.4<x .
 \end{cases}
\]
Use the corrected character in the first interval. At the
last use the ordinary prescription. The upper bound on
\(49(1-s)\) in the ordinary interval is \(7A+Z+.004\).
For \(u_0\le b\) the estimates give the matched comparison and
the independent one from \(5.19 S\) at \(D=49\), or \(5.46 S\)
at \(D>49\). The two lower endpoints refer to the independent
case only. In fact the test on the mixed term of the product
bound at \(x=5.46S\) is
\[
              x-3.606Z-1.2/7-2(x+2Z)/7>.003 ,
\]
using \(A=0,.50125\). The other linear bounds are the four
bounds in \supp{42}{\S4}, with the extra matched inequalities
there when the initial step is retained.
\end{proof}

\begin{lemma}[The seventh elementary coefficient]
The seventh elementary coefficient gains at least the positive
part of the relative different minus six times the largest
relative prime contact, in addition to seven times the input grade.
\end{lemma}

\begin{proof}
On a component of relative different \(\Delta\) and largest
relative prime contact \(b'\), a variable \(Y\) of grade at
least \(e>0\) satisfies
\begin{equation}\label{dk:seventh}
 \ord e_7(Y)\ge7e+\max(0,\Delta-6b').
\end{equation}
On a component \(L/E'\) let \(\Omega,f\) be the two ground
differents, \(\Delta=\Omega-f\) the relative different and
\(b'\) the largest relative prime contact. Group the seven-element
subsets of the embeddings into
orbits. Each contribution is a trace from the field fixed by
the setwise stabilizer. At each positive upper index let
\(l,l'\) be the orbit lengths of one embedding and of the subset,
respectively. The union of the translates contains the orbit of
any one of its elements, so \(l\le7l'\). Integrate
\(1/l'-1/l\le6/l\) through the final break \(\Delta+b'\).
The left integral is the difference between \(\Delta\) and
the different of the trace field. The right integral is
\(6b'\) by the subgroup formula. This proves \eqref{dk:seventh}
by the trace ideal, including residue extensions. For the
logarithm truncated after degree six the
difference of the norm logarithm and the trace logarithm has
grade at least
\[
                \min(8e,7e+\max(0,\Delta-6b')) .
\]
All lower degrees cancel, and the other seventh-degree terms
contain an elementary coefficient of degree one through six,
with trace gain \(\Delta\).
\end{proof}

\begin{lemma}[The remaining independent orders]
The independent comparison of Lemma~\ref{dk:oldpresc} extends
to the remaining \(x>4.45\).
\end{lemma}

\begin{proof}
Put \(\lambda=x/Z\) and
\(P_*=\lambda-(a-\Omega)/C,\ F_*=\lambda-(a-f)/C\).
In the remaining range \(\lambda>4.8945\). The low path
estimates of \supp{43}{\S\S2--5} give \(P_*\le3.20\).
Use \(e\) just below \((a-\Omega)/2\). Thus
\(7e>H+C\) by \(2.5(4.8945)-3.5(3.20)-1>.036\).
For the derivative of the old coefficient it remains to cover
the extra loss
\[
            c'+3.5P_*-2.5\lambda,\qquad
 c'=(\ell_{E'}-f)/C\le1.367 .
\]
For \(P_*\le3.10\) it is negative. Otherwise one side satisfies
\(F_*\le2.338,\ b'/C\le3.20-P_*\), and the other satisfies
\(F_*\le1.401,\ b'/C\le3.37-P_*\).
Adding \(6b'/C\) to the loss gives respectively less than
\(.581,\ 1.601\), both less than \(P_*-F_*=\Delta/C\).
Also \(8e>H+c'C\) from \(3\lambda-4P_*>1.88\).
This proves the required vanishing on the pulled characters.
The individual prescriptions have remained at their original
grades. The quotient and probe comparison of
\supp{43}{\S\S7--8} now finishes this case.
\end{proof}

\begin{lemma}[The first part of the intermediate interval]
For \(b<u_0\le J/2\) the preceding disk suffices outside the
four intervals below, and within them up to \(49u_0=1.75S\).
\end{lemma}

\begin{proof}
For \(b<u_0\le J/2\), the intervals requiring the additional
comparison are given in the table. The last columns give the
cost constants for each row.
\[
\begin{array}{llccc}
\toprule
 &\text{start}& x & c_2&c_3\\ \midrule
 D=49&\text{independent}&[5.70,11.70]&1.50&1.32\\
 D=49&\text{matched}&[6.20,9.80]&.50&.32\\
 D>49&\text{independent}&[5.95,8]&.24&.21\\
 D>49&\text{matched}&[6,11.2]&.095&.067\\ \bottomrule
\end{array}
\]
Outside them use the elementary earlier tests and stationary
inequalities of \supp{42}{\S\S5--7}. In the table, up to
\(49u_0=1.75S\) use \(Y=49V\ge y-1.75S\).
The two permutation bounds are
\(\max(1.397Z+1.2h_0,x-Y+c_2)\), with \(h_0=1/7\) or \(1/49\)
according as \(D=49\) or \(D>49\). The different and aligned
lower bounds are \(Y-c_3\). Testing the endpoints of the table
split at \(6.25\), with \(A=0,.50125\) and the lower value of
\(Y\), gives surplus at least \(.064\) in the corrected
calculation and \(.337\) in the uncorrected one, by
\supp{44}{\S2}.
\end{proof}

\begin{lemma}[Change of disk before half]
For \(b<u_0\le J/2\) and \(49u_0>1.75S\) the change of disk
completes the comparison in the four remaining intervals.
\end{lemma}

\begin{proof}
For \(49u_0>1.75S\) make the change to the new disk by setting
\[
 z=w+u_0,\qquad c=z/m,\qquad a=s-u_0/m .
\]
The largest contact on the old probes satisfies
\(49b\le (1+1.196/6)Z+49w/(6m)<1.224S\).
Thus \(5u_0/7>b\). In degree \(343\) we have
\(q\ge7x/2\ge19.95\), and in the other degrees
\(q\ge7^{k-2}(5.70-1.196)/2\).
These give the two grades of \supp{44}{\S\S3--5},
with the old probe grade just below half the available
separation and the individual grade just above
\((q/7+z)/m\). In particular the old grade plus
\(6u_0/7\) exceeds \(J/2\). This is where the preceding norm
must be evaluated on the earlier prescription. The new
comparison and the relative calculation on the common field
now give the entire interval through \(J/2\).
\end{proof}

\subsection{The new disk and the two successive orders}
\label{dk:near}

\begin{lemma}[The cuts for successive orders]
For \(u_0\ge J/2\), after the three exterior comparisons one
may use a member with \(mR_i\le T\). The upper and lower cuts
then require only two inequalities on the upper order.
\end{lemma}

\begin{proof}
Write \(Q,T\) for the thresholds. The three exterior
comparisons concern
\begin{enumerate}[label=\textup{(\roman*)}]
\item independent separation with \(q\ge Q\),
\item a matched start with \(q\ge T\),
\item independent separation with \(q<Q,\ \tau\ge T\).
\end{enumerate}
This proves every comparison with \(mv\ge\max(Q,T)\),
using \S\ref{dk:old} as well. In the complement some
\(R=mR_i\le T\). Throughout the proof the exterior comparisons
precede the use of the two successive orders.

Let \(j=w+J-R/m\) be the actual high break
of this member. Write \(A_1=w+J,\ n=m/7\) and take the earlier
break \(f_0\) as in \supp{17}{\S6}. Put
\[
 L_X=m(A_1-f_0)+f_0,\qquad L_P=n(7A_1-6j-f_0)+f_0 .
\]
The lower order for an upper order \(N\) is \(H_0=(N+6R)/7\).
Since \(7L_P=L_X+6R+6f_0\), the required strict inequalities are
\begin{equation}\label{dk:two}
               2N<L_X,\qquad 2N+6R<L_X+6f_0 .
\end{equation}
Indeed the second gives \(2H_0<L_P\). For
\(c'=7c-6f_0\) on orders and breaks, the two transported
cuts are \(7L_X-6f_0,\ 7L_P-6f_0\). Substituting into the
upper short-order inequality
\(2N'+6R'<7L_X-6f_0\) gives exactly the second inequality
in \eqref{dk:two}. The term \(6f_0\) is needed at the
lower endpoint in degree \(343\).
\end{proof}

\begin{lemma}[Successive orders above degree 343]
For \(k\ge4\) the exterior comparisons and both inequalities
of \eqref{dk:two} hold for a common choice of thresholds.
\end{lemma}

\begin{proof}
For \(k\ge4\) use the three exterior comparisons of
\supp{45}{\S2} with
\(Q=1.4k+15.4,\ T=\max(1.4k+8.7,1.8k+3)\).
The choice \(N\) just above \(\max(Q,T)+1\) is permitted since
\[
 m(J-b)\ge7^{k-2}\big(4.45-1.397(1-4.45/49)\big)
               >2(\max(Q,T)+1)+6T .
\]
The left side exceeds \(155\) at \(k=4\) and is multiplied by
seven at each step. The right side starts at \(129.8\) and
increases by at most \(14.4\). Thus \eqref{dk:two} holds
for \(f_0\) sufficiently close above \(w+b\).
\end{proof}

\begin{lemma}[First thresholds at degree 343]\label{dk:firstthresholds}
For \(k=3\) the first exterior comparisons and the successive
orders leave only \(x<12.05\), \(q<15.65\) and some \(mR_i<8.8\).
\end{lemma}

\begin{proof}
For \(k=3\) we have \(D=49,\ J=H,\ w=56Z/57\) on the high
branch. The first exterior comparison uses
\[
\begin{array}{c|cc}
 x&Q&T\\ \hline
 [4.45,12.55]&15.65&8.8\\
 (12.55,13.5]&15.8&9\\
 (13.5,22.2]&16.35&9.55
\end{array}
\]
with \(z=w+u_0\). For \(q\le19.6\) the bounds on the excess
of the permutation breaks over \(z\), multiplied by \(343\),
are \(49z/6,\ 2.234z,\ \max(q-T,6(q-T)/7+49z/24)\) in the
three cases. Denote these bounds by \(D_0\). Use a separation
grade just below \(W_0/343\), where \(W_0=q-D_0-z\) in the
independent cases and \(W_0=q-D_0-1.21z\) in the matched case.
Then
\[
 W_0/2>q/7+z+\max(z/7,u_0),\qquad
 W_0/2>2.67,\qquad 7W_0>q+14z+D_0 .
\]
These follow by substituting \(z\le1-q/343\),
\(u_0\le x/49-q/343\) and the right endpoint in each row,
taking \(q=Q,T,Q\) respectively as in
\supp{45}{\S4}. Above \(19.6\) use the larger-order
calculation there. The two adjustments therefore give all the
indicated exterior comparisons.

At \(f_0=w+b\) the quantity \(L_X+6f_0\) is
\(7x+7w-336b\). The six maximal contacts give
\(b\le C+w/(6m)\), so this is at least
\(7x-8Z/57>7x-1/6\).
Consequently \(2Q+6T<L_X+6f_0\) in the first row from
\(x=12.05\) and throughout the last two rows. We also have
\(T+1<Q,\ R\ge j>f_0\). A small increase of \(f_0\)
and then of \(N\) above \(Q\) proves \eqref{dk:two}.
It remains to handle \(x<12.05,\ q<15.65\) with some
\(R<8.8\).
\end{proof}

\subsection{Interpolation with one fixed inducing field}

\begin{lemma}[Common orders in the interpolation]
Through order \(13.1\) the common-order comparisons needed at
degree \(343\) hold for distinct leading symbols or one specified
early induction.
\end{lemma}

\begin{proof}
Let \(Y\) be an attachment at \(W\) of degree \(343\) and order
\(x\). Take an early induction from a cyclic field of break
\(.00065<f<.00070\). Consider \(x\le u\le13.1\) at \(W\) or
at a reference continuing its scalar at \(P\) with the same
data. We have
\[
         7(B-u/49)\ge2.99-13.1/7>1,\qquad
         Z_u=S-u/49>.661 .
\]
The last equality is \(49\). In the first case the initial
loss is zero. In the second \(u_0>b\) would force the two
least breaks above the last permutation break, at least
\(Z_u\), whereas one self twist has break \(f\).
Thus \S\ref{dk:old} gives all these comparisons.
\end{proof}

\begin{lemma}[One fixed inducing field]
The attachment \(Y\) compares with every totally wild induction
\(Q'\) of degree \(343\) from a cyclic field of break
\(.00065<f<.00070\) with \(a_W(Q')\le13\).
\end{lemma}

\begin{proof}
Use \cite[\S\S51--52]{II} with the intervals of
\supp{46}{\S1}. At equal order the preceding
observation applies. Otherwise a primitive reference \(T\)
for \(Q'\) has degree \(49\), with the same preceding
comparison, by the denominator at \(P\). A nonscalar exit
is already known. Put
\[
             g'=a_T(Q'),\qquad g=x,\qquad h=a_W(T).
\]
Then \(g'\le a_W(Q')\), \(h\le13\), and \(h\) in integral
coordinates cannot equal either of the orders of denominator
seven. For \(h<\max(g,g')\) use the reference of the smaller
order. In the different-order interpolation all nonzero tests
at the larger order have distinct symbols after removal of the
unique possible coincidence. Zero is the sought value, so no
lower bound \(x\) on the smaller order is needed.
For \(h>\max(g,g')\) orient the calculation with \(Q'\) on the
inducing side. Its actual \(f\)-step has changed cut at least
\(7X-49f>20\). The three moving inductions retain this step
and have common order just above \(h\), of the form
\(h+1/(7e_0)\) on a refining grid of index \(e_0\).
The fixed probes of the recovery and the additional probes of
the ratio have strictly larger orders, which can all be taken
below \(13.1\). They therefore use the distinct-symbol
interpolation just verified. On the inducing field the moving
blocks have degree \(49\) and their comparisons are strict or
smaller. The order of the tolerances is given in
\supp{47}{\S2}. First fix the gap to the preceding
order, then shrink the two exterior surpluses and finally the
variations of the moving columns. This proves the asserted
comparison without using an unrestricted different-order
induction at \(343\).
\end{proof}

\begin{lemma}[Cutoffs for one high direction]
The comparison with one fixed inducing field suffices for
\(x\le7.825\) or \(X\ge5.25\) in the range left by
Lemma~\ref{dk:firstthresholds}.
\end{lemma}

\begin{proof}
Choose the initial high direction of the side with smaller
\(r=mR_i\). Then \(r\le8.8\). Put
\[
\begin{gathered}
 \theta=49Z/57,\qquad j=w+x/49-r/343,\\
 R=49(S-j)=\theta+r/7,\qquad N=x+\theta .
\end{gathered}
\]
The twist distance at \(W\) divided by \(49\) is at most
\(j-w\). Thus the required upper order is at most \(N\).
In particular \(R<2.05,\ j>.88,\ N<13\).
The earlier induction tests all have order at most \(N\) at
\(W\) by the twist mean and equal adjoints. This is exactly
the assertion just proved. Hence the one-sided descent of
\supp{48}{\S2} applies whenever
\begin{equation}\label{dk:one}
 2N+6R\le7X-.035
 \quad\text{or}\quad
 \big(4N+6R\le49S-.04,\quad 2N\le7X-.035\big).
\end{equation}
In the second test take the exterior order just above \(2N\). For the lower order \(h=(2N+6R)/7\) in the limit,
\(7(7j+R-2h)=49S-4N-6R>.0294\).
The vertical difference uses \(7X-2N\). The scale correction
here is essential when the translation is within the lower
interval. Substituting \(r\le8.8\) into the second test covers
\(x\le7.825\), and substitution into the first covers
\(X\ge5.25\). Indeed the respective upper endpoints at
\(X=2.99,5.25\) are
\[
\begin{gathered}
 \frac{49S-.04-490S/57-6(8.8)/7}{4-10/57}>7.825,\\
 \frac{7X-.035-392S/57-6(8.8)/7}{2-8/57}>12.10 .
\end{gathered}
\]
Both increase with \(X\).
\end{proof}

\subsection{The final interval in degree 343}

We have reduced to \(2.99\le X<5.25,\ 7.825<x<12.05\).
In particular \(7.825<y=x/S<13\). We redo the exterior
comparison with
\begin{equation}\label{dk:newcuts}
\begin{array}{c|cc}
  &Q/S&T/S\\ \hline
 y\le9.5&14.72&7.99\\
 y>9.5&15&8.10
\end{array}
\end{equation}
and the same three alternatives as in \S\ref{dk:near}.
We give the two refinements to the terminal estimates.

\begin{lemma}[Saving on the independent components]
In the independent cases \textup{(i)} and \textup{(iii)} with
\(q\le19.6\), the last interval saves \(.12z\) on the field
and \(.018z\) on the component in units of \(1/m\).
\end{lemma}

\begin{proof}
First write \(\delta=u_0,\ z=w+\delta,\ c=z/m,\ a=s-\delta/m\).
For \(q\le19.6\),
\[
\begin{gathered}
 z/S=1-(1-y/49)/57-q/(343S),\\
 \delta/S=y/49-q/(343S),\qquad z>.845,\quad\delta>.102 .
\end{gathered}
\]
On independent separation let \(D_0\) be \(49z/6\) in
case (i) and \(6(q-T)/7+49z/24\) in case (iii). The
first excess in units multiplied by \(343\) is bounded by
\(B_1=343z/48\) or \(B_1=q-T\), respectively. Through the
second step the bound is
\(\max(B_1,6B_1/7+49z/48)\).
The second term is \(D_0-49z/48\). In case (iii),
\[
          D_0-B_1=49z/24-(q-T)/7>.9z
\]
since \((q-T)/S\le6.90,\ z/S>.93\). In case (i) the
same conclusion follows directly. Thus on the last interval
of length \(.9z/m\) only seven labels can move over a fixed
prefix. On a pair of embeddings the orbit length is at most
\(49\), irrespective of the intersection of the fields.
For the terminal field different \(f\) and any component
different \(\Omega\), integration of one minus the reciprocal
orbit length gives
\begin{equation}\label{dk:save}
     m(f-z+c)\le D_0-.12z,\qquad
     m(\Omega-z)\le D_0-.018z .
\end{equation}
Through \(z\) use transitivity on one field, and the upper
bound one for the integrand on a component. Earlier termination
only improves the estimate.
\end{proof}

\begin{lemma}[Two testing grades]
With the thresholds \eqref{dk:newcuts} the exterior comparison
holds for \(mv\ge Q\). In the remaining case there is a member
with \(r=mR_i\le T\).
\end{lemma}

\begin{proof}
Use different testing grades on the new field and against the
old probe. Take \(U\) just below \(W_*/m\) with
\[
 W_*=q-D_0-.982z\quad\text{in (i), (iii)},\quad
 D_0=2.234z,\quad W_*=q-3.45z\quad\text{in (ii)} .
\]
On independent separation \eqref{dk:save} gives \(a-\Omega>U\).
Writing \(l=s-f-w/m\) gives \(ml\ge W_*+.102z+2\delta\).
Take \(I\) just below \(U/2\), and \(I_H\ge I\) below
\(\min(l/2,U)\). We need
\begin{equation}\label{dk:grades}
\begin{gathered}
 mI>q/7+z,\qquad mI>2.1,\qquad 7W_*>q+14z+D_0,\\
 mI_H>q/7+z+\max(z/7,\delta).
\end{gathered}
\end{equation}
The first limiting inequalities on the independent rows are
\(5q/7>(49/6+2.982)z\) and
\(6T>q+7(49/24+2.982)z\), respectively. The worst value is
\(q=Q\) in each. The gain for the old probe is at least
\(.051z+\delta>\max(z/7,\delta)\). For the matched row use
\(I_H=I\), and impose in addition \(2.25W_*>q+2z\) for
the relative calculation. For verification the table gives
lower bounds for the two independent differences just displayed,
the matched difference in the last inequality of
\eqref{dk:grades} at \(mI_H=W_*/2\), and the matched relative
difference, each divided by \(S\).
\[
\begin{array}{c|cccc}
 &\text{(i)}&\text{(iii)}&\text{(ii), probe}&
              \text{(ii), relative}\\ \hline
 y\le9.5&.00173912&.06081421&.06000405&.59047831\\
 y>9.5&.19686931&.42545363&.02564101&.71887544
\end{array}
\]
Substitute \(y=9.5,13\), respectively, taking \(q=T\) for
the last two columns. For the remaining inequalities use
\(W_*/S>6.05,4.66,5.07\) in order and substitute \(q=Q,T,Q\)
in \(7W_*-q-14z-D_0\).
In particular the coefficient \(.982\) in the independent
calculation cannot simply be rounded to one.

In the two adjustments of \supp{49}{\S3}, the character
on the new disk uses \(2I<U\). Its comparison against the
old norm uses \(2I_H<l\), and
\(I_H+6\delta/7>J/2\). The product of two new fields uses
only the former grade. Thus the two grades give precisely
the quotient on the products and the comparison with the
old probes needed before specialization. We obtain the
exterior for \(mv\ge Q\), and in the complement some
\(r=mR_i\le T\).
\end{proof}

\subsection{Restriction at the physical block}\label{dk:block}

\begin{lemma}[The cut on the physical block]
The one-field test suffices through \(y=8.76\). Above this point
the inducing block of the member with \(r\le T\) has cut
\(B_{P_1}=x+6\theta+6r/7\).
\end{lemma}

\begin{proof}
For \(y\le8.76\) use \eqref{dk:one} again. Indeed
\(4x+10\theta+6r/7\le49S-.048\), by division by \(S\) and
substitution of \(\theta/S=(49-y)/57\) and \(r/S\le7.99\).
Also \(2(x+\theta)<7X-.035\).
For \(y>8.76\) call the member with \(r\le T\) by the name
\(U_1\), and write \(U_1=\Ind_{K/F}P_1\) on its actual
step of break \(j=w+x/49-r/343\). Thus \(\dim P_1=49\).
We claim the exact cut on this field is
\begin{equation}\label{dk:blockcut}
 L=49(j-w)=x-r/7,\quad R_*=\theta+r/7,\quad
          B_{P_1}=7R_*+L=x+6\theta+6r/7 .
\end{equation}
To see it, \(P_1,W|_K\) have scalar disagreement at
\(7s-6j\) of Swan \(343\cdot49s-49^2\cdot6j\), prime
to seven. Their smaller tests and cuts coincide by the
equal-degree denominator argument. At \(j\) the diagonal
commutant on \(W\) persists by the span strictly above the
last projective break of \(U_1\), since the embeddings are
fixed there. Thus the twist order on \(W\) is exactly \(L\),
including the endpoint. The normalized distance on its
predecessor is \(j-(S-B)>j-w\). The rank formula of
\supp{47}{\S4} gives the intermediate order
\(49B-49(j-S+B)+L=R_*+L\). The predecessor on \(K\)
has degree seven and the cut is \(7(R_*+L)-6L\), proving
\eqref{dk:blockcut}.
\end{proof}

\begin{lemma}[Cuts after early restriction]
For generic \(.00065<f_0<.00070\) the primed cuts are
\(49x-48f_0\) and \(7B_{P_1}-48f_0\).
\end{lemma}

\begin{proof}
Take \(.00065<f_0<.00070\) generic. All four twist distances
at \(U_1,W,P_1\) and the predecessor of \(P_1\) equal \(f_0\)
in their integral conventions. For the last assertion induce
that predecessor to \(F\). Its order at \(W\) is
\(R_*+L=x+\theta\), so its deficit at \(P\) is
\((7X-x-\theta)/7>1\). A self twist through \(f_0\) would
transfer to \(W\), impossible by irreducibility through \(Z\).
Restrict this action to the stabilizer of a summand. The early
group still maps onto the cyclic quotient of break \(j\).
This gives the assertion on the inducing field. Consequently
the primed cuts are
\[
           B_{U_1'}=49x-48f_0,\qquad
           B_{P_1'}=7B_{P_1}-48f_0 .
\]
In the early restriction formula a scalar interval of length
strictly greater than \(f_0/\dim P_1\) is available on the
lower side since the last projective gap multiplied by the
degree is at least \(j-w=L/49>.1\). This justifies the cut
calculation before use of an equal comparison on the primed
fields.
\end{proof}

\begin{lemma}[The primed square]
The two short comparisons on the primed square are available
for \(N\) sufficiently close above \(Q\).
\end{lemma}

\begin{proof}
Take \(N\) just above \(Q\), \(H_1=(N+6r)/7\), \(t_1\)
just above \(2N-r\) and \(h=(t_1+6r)/7\).
The short auxiliary comparison is used only on the primed
square. With \(a'=7a-6f_0\) on orders, its two requirements
\(2t_1'+6f_0<B_{U_1'}\), \(2h'+6f_0<B_{P_1'}\) become
at the limit
\begin{equation}\label{dk:primed}
           4Q-2r+6f_0<7x,\qquad
           4Q+4r+42f_0<7x+42\theta .
\end{equation}
The first holds even omitting \(2r\).
In the second the surplus before \(42f_0\), divided by \(S\),
is at least
\[
          7y+42(49-y)/57-4(Q+T)/S .
\]
This is increasing within each row. At the left endpoints
\(8.76,9.5\), multiplication by \(.928\) gives lower bounds
\(.121,2.97\), both greater than \(42f_0\).
Also \(r\ge j>.88,\ L>6.6,\ N>r+j,\ h<11\). In
particular \(h-r<L-\beta f_0,\ 5(L-\beta f_0)>r\).
These are the triangular action and scale conditions of
\supp{15}{\S2} on the block of degree \(49\).
The two inequalities in \eqref{dk:primed} supply the
two shifts at the shorter order, by \supp{16}{\S1}.
All comparisons of degree \(343\) needed for the restriction
identity now occur on the earlier field or its compositum.
The degree on the lower projected side is seven.
\end{proof}

\begin{lemma}[Transport of the inner labels]
All products needed to transport the inner labels follow from
the exterior, including their values at a prime.
\end{lemma}

\begin{proof}
The primitive witness of \(U_1'\) has degree \(49\). Its inner
variations induce back at order
\[
                 L_A=(B_{U_1'}+6f_0)/7=7x-6f_0 ,
             \qquad 2N<L_A<7x .
\]
They are totally wild by the cut and twist mean. Every member
of order \(<N\) at \(U_1\), and each such induction, has
the identical scalar at \(s\). Their cross order is \(L_A\).
Thus the exterior just proved supplies all the products used
to transport the labels, even when neither member of the
product is \(U_1\). On dividing by the comparison with \(U_1\),
the original labels evaluate on one argument for each probe,
and the primed labels use \(2N'<B_{U_1'}\). The monic ratios
generate the principal units, the determinant gives ground
values, and the primitive argument has valuation prime to
seven while the scale valuation is divisible by \(49\).
This gives the product identity also at a prime.
\end{proof}

\begin{lemma}[Exhaustion by two consecutive orders]
The comparison on the physical block descends to the original
pair in the remaining degree-\(343\) interval.
\end{lemma}

\begin{proof}
On a fine grid choose two consecutive orders in \((Q,N)\),
neither differing from \(r\) by a multiple of seven in the
restored grading. The projected inductions have degree seven
and slopes \((d+6r)/7\) for these two orders \(d\). The
denominator forces total wildness, including after the early
restriction. Their physical inverse at \(P_1\) has degree
\(343\) on \(K\). The seven extensions to \(F\) have the
prescribed order by adjunction. These extensions are compared
with \(U_1\) and the opponent using only the exterior.
The larger-order comparison puts the opponent's split label
through that order by the ultrametric. The two inversions of
\cite[\S72.4]{II} now apply, with the seven-element fibers
and the primed restriction identity verified in
\supp{47}{\S6}. Descend the identification by the
intertwiner argument over the earlier directions and use
adjunction on \(K\). This proves the full comparison.
\end{proof}

\begin{proposition}[Comparison at a degree-\(49\) reference]\label{dk:result}
At any visit the comparison holds through \(x=5.225\) if
\(X<2.99\), and through \(x=4.45\) otherwise. At last equality
\(49\) it holds at every mutual order for \(X<2.99\), and
through \(x=22.2\) otherwise.
\end{proposition}

\begin{proof}
The early assertion is \S\S\ref{dk:trials}--\ref{dk:localized}.
For the last equality use \S\ref{dk:transition} at the lower
preceding height and \S\S\ref{dk:old}--\ref{dk:block} in the
other case. The earlier comparisons at prescribed inductions
were proved before the unrestricted returns, so none of these
uses requires the conclusion for its own pair. The remaining
heights lie in \(x>2.6r+17\) with \(r=2\).
\end{proof}

\section{Arithmetic comparisons at degrees at least 343}\label{hi:sec}

At successive degrees the failing directions may belong to
different sources. We retain both directions, including after
a small outgoing order at degree \(343\).

\subsection{Heights and directions}
Remove the final line of the primitive tests and measure breaks
and orders in units of the resulting slope \(t\). Thus the initial
slope is one, \(E=v_F(7)/t\), and \(\beta=6/7\). Congruences refer to
integral orders before normalization. Write \(F_U=J_U/\dim U\),
where \(J_U\) is the integral of commutant dimensions in the same
units. At a visited entry \(U\) of degree \(n\) let \(V\) be its
closest smaller primitive witness of minimum continuing degree. Denote by \(r,s\) the incoming and
outgoing scalar levels and by \(D,J\) their heights on \(U\).
Write \(K_U\) for the first mark, \(v_U<s\) for the last projective
break and \(z_U=F_V^{-1}(D-J)\). Call \(U\) saturated if
\(F'_V(z_U-)=1\).

\begin{lemma}[Heights at a visited entry]
The scalar loss satisfies \(n(r-s)=D-J\). At a saturated
entry one has \(J=s-(1-1/n)z_U\).
\end{lemma}

\begin{proof}
The scalar disagreement and reflection formulas give
\begin{equation}\label{hi:height}
 F_V(r)=D,\quad r-s=(D-J)/n,\quad z_U=F_V^{-1}(D-J)<K_U,
 \quad F_V(s)=D-z_U/n .
\end{equation}
For a line predecessor \(r=D=1\) after the initial twist. In
general \(\beta<s<r\le1\). At a saturated entry reflection shows
that the commutative algebra of
dimension \(\dim V\) at \(z_U\) has the same distinct lines through
\(s+\), so \(F'_V=1\) on this interval including the outside one-sided
limits. Thus \(J=s-(1-1/n)z_U\). For these identities see
\cite[\S\S30--32]{II} and \supp{32}{\S\S1,5}.
\end{proof}

At the degree currently being tested write \(W,P\) for \(U,V\),
\(d=7^h\) for \(n\), \(x,y\) for \(r,s\), \(B,H\) for \(D,J\), and
\(Z=z_W\), \(X=dH\). Consider two sources of the same degree
\(m\ge7d\), with \(a_W\) at most \(X\). They agree with the scalar of
\(W\) strictly above \(y\). For each choose a least cyclic inducing
step of break \(k<y\) after preparation. For primitive \(y\) strictness
follows from the denominator. Put
\[
 T_1=1.995,\quad T_2=4.45,\quad T_3=5.54,\quad T_4=10.8,\qquad
 T_j=1.75j+6.9\quad(j\ge5).
\]
The first slightly weakens the preceding degree-seven bound.
We assume the strict comparisons, the full lower correspondence and
the equal comparisons at smaller induction integer.

Suppose each earlier visited order \(X_j\) exceeds \(T_j\) and,
if degree \(343\) was visited earlier, \(X_3>6.17z_3\).
For \(h\ge4\) call the two directions high if \(W\) is saturated,
\(X\le2.6h+17\), and both satisfy \(Z<k<y\) and
\begin{equation}\label{hi:both}
 d(Z+H-k)\le 3+Z+\frac{1.195}{7d}+\frac{3X+h+.234}{7}.
\end{equation}

For \(h=3\) consider the following alternatives for each
direction. Here \(R\) denotes its reversed order at \(W\).
\begin{equation}\label{hi:343}
 \text{ordinary},\qquad k\ge Z,\qquad R\le10.2 .
\end{equation}

\begin{proposition}[Arithmetic comparisons]\label{hi:arith}
The comparison holds for two high directions and throughout the
initial interval at each higher degree. In degree $343$ it extends
through order $10.2$ under the individual alternatives \eqref{hi:343}.
\end{proposition}

\subsection{Two tests at one reference}

\begin{lemma}[Ordinary and reversed squares]
An ordinary direction gives the early square for
\(F_V(f)<D-2J\). For reversal at \(n\ge49\) the upper and block
cuts reduce to two linear tests on \(N,R\).
\end{lemma}

\begin{proof}
At \(U\) write \(\epsilon\) for the character of the chosen step and put
\[
 a=\frac{S_F(V,V\epsilon)-A_V}{\dim V},\qquad
 c=\frac{S_F(U,U\epsilon)-A_U}{n},\qquad \Delta=(a-c)_+ .
\]
Here \(c\le J\) by the self twist of the source and \(a\le F_V(k)\)
by the first agreement integral. When \(c=0\) the first direction
formula gives \(a\ge n(r-v_U)>D-J\). A step with \(c>0\) and
\(\Delta<D-2J\) is ordinary. It gives the ordinary square
with a generic cyclic extension of degree seven and break \(f\) if
\(2J<D\) and \(F_V(f)<D-2J\). For reversal set
\begin{equation}\label{hi:orders}
 R=n(D-a),\quad N=\max(nJ,R+nc),\quad H_1=(N+6R)/7 .
\end{equation}
The direct test at degree \(n\ge49\) is
\begin{equation}\label{hi:direct}
 2N+6R<n(D-F_V(f)),\qquad N+6R<n(k-\beta f).
\end{equation}
It is used with \(a>c\), \(f<\min(k,R)\), \(N,H_1<nE\) and, for
a line predecessor, \(2R<n/7\). We can use \(.999nD\) in the first
inequality when \(f<.00070\), by convexity.

Indeed the reversed center of degree \(n\) has the same adjoint
and lies within \(N\) of \(U\). The inducing block has degree \(n/7\)
with nonidentity conjugate order \(R\). The upper and block cuts
satisfy \(B_1=nD\), \(7b_1\ge nD+6R\). All the blocks in question
are within \(H_1\), since orders above \(R\) are common. On the earlier
extension write \(u'=7u-6f\) for transported orders. Then
\[
 B_1'\ge7\{nD-(nF_V(f)-f)_+\}-6f,\qquad 7b_1'\ge B_1'+6R' .
\]
Apply the cut formula first to the center and then to a closest
smaller witness of the restricted center at its primitive endpoint.
The first inequality of \eqref{hi:direct} gives
\(2N'+6R'+42f<B_1'\) and \(2H_1'+6f<b_1'\). The second gives
\(H_1<nk/7\) and \(H_1'<nk'/7\). These are the open halves and
probe bounds of \supp{32}{\S3}. For an unramified
orbit apply the construction to one member and transport with the
orbit.
\end{proof}

\begin{lemma}[The early break]
On the early extension and on a larger inducing step, each
equal comparison uses a smaller induction integer when \(E<1\)
and the working open half when \(E\ge1\).
\end{lemma}

\begin{proof}
Take \(.00065<f<.00070\) except in the degree-\(343\) argument and
its continuation, where we take \(.00050<f<.00052\). Choose the
breaks away from jumps and accidental splittings. In either interval
\(1/(1-\beta f)>2501/2500\). Before a further minimization the new
slope is bounded by \(7-6f\). On an inducing field with \(k>f\) the
analogous bound is \(7-6k\). The absolute index is multiplied by seven,
and the subgroup formula shows that the slope divided by the absolute
index cannot increase under further extension. Thus for \(E<1\) every
such comparison in degree \(m\) is made at a smaller integer. For
\(E\ge1\) use the transfer on the working open half. In particular
when \(X_3\le10.2\) use the earlier argument below before a high
test at \(2401\), since \(2H<B\) need not hold at \(2401\).
\end{proof}

\begin{lemma}[Descent from a common ancestor]\label{hi:descent}
Two successful squares give the full pair comparison if the
reversed directions are tested at the same ancestor. An ordinary
direction may be used at \(W\) against a reversed one.
\end{lemma}

\begin{proof}
Each successful square gives the identity between projection after
early restriction and restriction of the projected entry. On the
original field induction of the block uses the strict tests.
Restriction of the block to the composite has degree \(m/7\). The
residual degrees are at most \(7m/n\le m/7\) for \(n\ge49\). At \(n=7\)
use the exterior calculation with physical degree \(49\). By adjunction
the identity for one source gives its tests against all inductions
of degree-\(m/7\) blocks on the early field in the transported ball.
If both directions are reversed, retest them at the same successful
ancestor, taking the smaller cutoff for descent. The larger ball
contains the smaller one by the twist sum. In a mixed comparison with
ordinary break \(k_0>f\), descend at \(W\). The tests agree with the
transported scalar above \(y\), so their orders at each earlier
reference are \(7nJ-6f\le7N-6f\) by successive scalar disagreements.
If \(k_0<f\) use the ordinary square with \(f\) at the successful
ancestor, where \(2nJ\le2N<n(D-F_V(f))\). When both directions
are ordinary and below \(f\), use the two small directions together
since \(F_V(.01r)\le.01D<D-2J\) here.

For descent take more than \(m^2\) distinct early lines, enlarging
the family for several constituents. Their quotients remain distinct
on the field for descent since the other break is larger. In the
wild Hom space of dimension at most \(m^2\), at least one cyclic
quotient contributes no nontrivial eigenspace. An intertwiner on
that restriction already intertwines before it. This recovers
multiplicities as well, using one block in the orbit case. For the
actual shifts and the mixed inclusion see
\supp{32}{\S9}. An ordinary step below \(f\) is used
only for induction and lower restriction.
\end{proof}

\subsection{Moving to an ancestor}

\begin{lemma}[Failure of the direct test]\label{hi:firstfailure}
Let \(h\ge4\), with \(X_3>10.2\) if degree \(343\) occurs earlier.
In the small-order and high cases only the first inequality of
\eqref{hi:direct} can fail. For \(h\ge5\) a failure forces the
preceding exponent to be \(h-1\).
\end{lemma}

\begin{proof}
Use \(T=13.9\) at \(h=4\) and \(T=T_h\) for \(h\ge5\).
Call \(X\le T\) the small-order case, treating \eqref{hi:both}
separately. Since the normalized thresholds decrease,
\(dB\ge7T_{h-1}\), using \(10.2\) at exponent three.
For small order \(H/B<.195\) at \(h=4\), \(<.208\) at \(h=5\),
and \(<.162\) thereafter. For \eqref{hi:both} the corresponding
bounds are \(.384,.397,.309\). In the first case every nonordinary
direction has
\[
 B-a+c\le2H,\qquad k\ge x(1-2H/B)>.50,\qquad R\ge Z.
\]
Here \(E\ge\beta Z\ge\beta^2(1-H/B)>.58\). In the second case
saturation gives \(R=d(Z+H-k)>Z\) and \(N\le X+Z\) by convexity
of \(Z+H-u+F_W(u)\) on \([Z,y]\). Then \(k\ge x-R/d>.85\).
In both cases \(a>c\) for the steps to reverse and
\begin{equation}\label{hi:rough}
 R\le2T,\qquad 2N+6R\le16T,\qquad N+6R\le14T .
\end{equation}
For the high directions substitute \(X\le2.6h+17\) in
\eqref{hi:both}. These linear bounds hold at four and the
margins increase. Since \(16T/d<.093\), only the first test of
\eqref{hi:direct} can fail. Failure with the stronger bound gives
\(.999dB\le16T\). A missing preceding degree would give
\(.999dB\ge.999\cdot49T_{h-2}>16T\) for \(h\ge5\).
\end{proof}

\begin{lemma}[Loss along a nonsaturated stretch]
After a saturated entry the outgoing order, divided by the degree
ratio, has a lower bound depending only on the initial exponent.
\end{lemma}

\begin{proof}
After a saturated entry of exponent \(i\), a nonsaturated stretch
ending at \(j\) has outgoing order greater than
\begin{equation}\label{hi:stretch}
 7^{j-i}(\beta T_i-43/42).
\end{equation}
Indeed the loss of normalized height is at most
\(J_i/7+\beta z_i/7^i+1/(6\cdot7^i)\). At each index in the
ramification integral list the references with reflected point
above that index. Each charge after the first is bounded by the
reciprocal of the preceding listed degree. The first charge after
\(i\) is at most \(1/7\) between \(z_i\) and the outgoing level there.
Summing gives the bound. For one nonsaturated step after
degree \(n\) the loss is at most \(1/n\), since its reflected point
is at most the first mark of the preceding entry.
\end{proof}

\begin{lemma}[Orders under reflection]
Suppose \(U\) is saturated, the next reflected point exceeds
\(K_U\), and the next degree is \(7n\). For \(K_U<k<v_U\)
the reversed order \(R_U\) equals \(R_+/7+\theta_U\).
\end{lemma}

\begin{proof}
If \(U\) is saturated and the next reflected point exceeds \(K_U\),
the slopes of \(F_U\) on the successive intervals cut by \(K_U,v_U\)
are \(1/n,1,n\), and \(v_U=s-K_U/(ne)\) for successor degree \(e\).
This follows by reflecting the first jump as in \cite[\S32.5]{II}.
If \(e=7n\) and \(K_U<k<v_U\), put
\(\theta_U=z_U-(1-1/n)K_U/7\). For the order \(R_+\) at the
successor one obtains
\begin{equation}\label{hi:move}
 R_+=7n(s-k)+(1-1/n)K_U,\quad
 R_U=\theta_U+R_+/7,\quad N_U=nJ+\theta_U .
\end{equation}
Indeed \(F_U(k)=k-(1-1/n)K_U\) and
\(F_V(k)=D-z_U/n-(s-k)\). The formula for \(N_U\) uses
\(\theta_U>0\), which holds whenever \(z_U>.7\) and also in
the degree-\(49\) applications below. At each move use all
directions selected for reversal, including any that passed the
previous test.
\end{proof}

\begin{lemma}[Saturation of the first ancestor]
For \(h\ge5\) failure forces \(P\) saturated. At \(h=4\) failure
requires \(\dim P=343\).
\end{lemma}

\begin{proof}
For \(h\ge5\) the first failure forces \(P\) saturated. Otherwise
\eqref{hi:stretch} gives at least \(7(\beta\cdot10.2-43/42)>54\)
at \(h=5\), or \(7(\beta\cdot10.8-43/42)>57\) at \(h=6\),
against \((d/7)B<2.29T\). The lower bound grows faster thereafter.
Here \(b=\dim P=d/7\) and \(b(B-H),ba>1\). Thus \(Z,k>K_P\)
and \(k<y<v_P\). The same holds for \(h=4\), \(b=343\) and \(P\)
saturated. Then \(x-k\le R/d\) and we can subtract \(6\cdot.845\)
at \(h=4\) or \(6\cdot.85\) at \(h=5\) from \(16T\).
Indeed for \(k<Z\) one has \(dc=k\) and \(R\le2T-k\), while for
\(k\ge Z\) one has \(R\le X\). For \eqref{hi:both} substitute directly.
If \(h=4\) and \(b=49\), the first failure gives \(49B<4.55\),
so \(P\) is saturated by the single-step loss. Again
\(49(B-H),49a>1\), giving the same sharpening, impossible since
\(217.33<.999\cdot49\cdot4.45\).
\end{proof}

\begin{lemma}[A second failure]\label{hi:secondfailure}
If \(P\) is saturated and the direct test fails there too,
its predecessor has degree \((\dim P)/7\). The second cut
and digit bounds are strict.
\end{lemma}

\begin{proof}
Let \(Q\) of degree \(b_0\) and outgoing height \(C\) precede \(P\).
For \(P\) saturated, on failure at \(P\) we have \(b_0=b/7\), by
\eqref{hi:move} and \(.999\cdot49T_{h-3}>2N_P+6R_P\) for a
skipped degree. The upper bounds, rounded outwards, are
\[
\begin{array}{c|rrrrr}
 h& bB & R & R_P& N_P& b_0C\\ \hline
 4&31.08&26.955&4.71&31.94&13.18\\
 5&35.09&30.45&5.209&35.95&14.76
\end{array}
\]
Divide the sharpened bound by \(6.993\), use \(\theta_P<.858\)
in \eqref{hi:move}, and divide \(2N_P+6R_P\) by \(6.993\) for
the last column. For \(h\ge5\) we can also use \(R_P<1+2T/7\),
\(N_P<2.29T+1\), \(b_0C<.91T+1.15\). The second test and the
digit bounds hold since \((N_P+6R_P)/b<.18\) and \(k>.845\).
\end{proof}

\subsection{Completion above the fourth exponent}

\begin{lemma}[The second ancestor]\label{hi:secondancestor}
After two failures for \(h\ge5\), \(Q\) is saturated.
For \(h\ge6\) the direct test succeeds at \(Q\).
\end{lemma}

\begin{proof}
For \(h\ge5\) the bounds of Lemma~\ref{hi:secondfailure}
force \(Q\) saturated by
\eqref{hi:stretch}. At \(h=5\) the nonsaturated lower bound
would exceed \(19\), and at \(h=6\) it would exceed \(54\). Saturation
of \(P\) gives \(K_Q<z_P<k<v_Q\), so \eqref{hi:move} applies again.
For \(h\ge6\),
\[
 N_Q<.91T+2.15,\quad R_Q<1+1/7+2T/49,\qquad
 2N_Q+6R_Q<.999\cdot7T_{h-3}.
\]
The last upper estimate on the left is less than \(47.09\) at six
and increases by less than \(3.62\) per step. The right side exceeds
\(71.32\) there and is greater than \(75\) at seven with \(T_4=10.8\).
Thereafter it increases by at least \(12.23\). The normalized upper
estimate is below \(.02\), giving the remaining tests.
\end{proof}

\begin{lemma}[The fifth exponent]\label{hi:fifth}
For \(h=5\) the only possible further obstruction after the
degree-\(49\) test has a degree-seven ancestor with \(7D<2.86\).
\end{lemma}

\begin{proof}
At \(h=5\) one has \(R_Q<1.603\), \(N_Q<15.62\). A further failure
forces degree \(49\) with order below
\((2\cdot15.62+6\cdot1.603)/6.993<5.85\).
This entry is saturated since \(7(1.995-1)>6.96\). The corresponding
bounds by \eqref{hi:move} are \(R<1.091\), \(N<6.711\).
Here \((N+6R)/49<.28\) and \(2R<7\). One last failure forces a
degree-seven ancestor with height \(D\) and \(7D<2.86\).
\end{proof}

\begin{lemma}[The degree-seven exterior test]\label{hi:seven}
For \(k>.5845\) below the outgoing level, the degree-seven
test succeeds if \(D\le.4155\). On the plateau preceding a
saturated degree-\(49\) entry it succeeds through \(D=.4274\).
\end{lemma}

\begin{proof}
If
\(D\le.4155\), put \(\delta=1-D\ge.5845=.501/\beta\).
For the first mark \(\kappa\) one has \(\delta<\kappa\).
Write \(R_7=7(1-k)\) and let \(c_7\) be the undivided twist
distance at this entry. For \(k>.5845\) below the outgoing level,
\(N_7=\max(7D,R_7+c_7)\le.499\cdot7\).
For \(k\le\kappa\) use \(c_7\le k\), and otherwise use convexity
of \(7(1-u)+J_V(u)\) between \(\kappa\) and \(1-\delta/7\), with
endpoint values \(7-6\kappa\) and \(1+6D\). Also \(R_7\ge\delta\),
\(2N_7<7(1-f)\) and \(N_7<7E\). These give the exterior test of
\supp{32}{\S7}. If the next saturated entry has
degree \(49\) and \(k\) lies strictly between \(\kappa\) and \(v_V\),
then \(\kappa=49(1-D)/48\) by reflection and
\(R_7+c_7=7-6\kappa\) on this interval. This permits \(D\le.4274\)
there. The endpoint \(1+6D\) cannot be used for this enlargement.
\end{proof}

\subsection{Two simultaneous failures at degree 2401}
Here \(b=343\). Write \(U=343B\), \(Y=49C\) when \(Q\) has degree
\(49\), and \(D\) for the preceding height at a line or degree seven.
Put \(R_*=R_Q\), \(N_*=N_Q\).

\begin{lemma}[The surviving degree-\(49\) ancestor]
At \(h=4\) the remaining ancestor \(Q\) is saturated of
degree \(49\), with degree-seven predecessor and \(D>.4274\).
\end{lemma}

\begin{proof}
If \(P\) is nonsaturated, \eqref{hi:stretch} and \(U<31.81\)
force a saturated predecessor \(Q\) of degree \(49\) with
\(U>24.15\), \(Y<5.55\). Write \(x_0\) for the disagreement of
\(P,Q\). Then \(x_0-x\le1/(49\cdot343)\) and \(z_Q>.75\).
Persistence gives \(49F_P(z_Q)\le z_Q\) whereas
\(49F_P(k)\ge(U-27.8/7)/7>2.88\). Thus \(k>z_Q\).
If \(F'_P(k+)<1\), the powers of seven among the slopes would
give \(49F_P(k)\le z_Q+7(1-z_Q)<2.5\). Consequently
\(x-k\le27.8/2401\) and \(k>.845\). Go directly to \(Q\), where
\[
 R_Q=z_Q+49(x_0-k)<1.572,\qquad N_Q\le Y+z_Q<6.55.
\]
For the second inequality use convexity on \([z_Q,x_0]\) as for
\eqref{hi:rough}.

If \(P\) is saturated we have \(Y<13.18\) after failure at \(P\).
A nonsaturated \(Q\) gives \(7D<1+13.18/7\) and hence \(D<.4155\).
For saturated \(Q\) we have \(R_Q<1.534\), \(N_Q<14.05\).
A line predecessor gives \eqref{hi:direct} immediately in both
saturated-\(Q\) cases. For degree seven and \(D\le.4274\) the
preceding test applies on the plateau, since
\(K_V<z_Q<k<x_0<v_V\). Thus take \(D>.4274\) and put
\(S=(7+D)/8>.928425\). Reflection gives \(z_Q=S-Y/49\).
\end{proof}

\begin{lemma}[Exterior comparison on the ancestor]
At \(Q\) the exterior comparison holds for \(R_*<1.572\),
\(N_*<10\) and \(7S-\beta R_*-4N_*/7>6f\).
\end{lemma}

\begin{proof}
The exterior order just above
\(2N_*\) gives lower order \(h_*\) just above \((2N_*+6R_*)/7\)
on the block. Its two cuts are
\[
 b_1=7k+R_*=7S+\beta R_*,\qquad B_1=49D=R_*+7\ell,
 \qquad \ell=7D-R_*/7 .
\]
The sufficient conditions of \supp{32}{\S8.3} are
\begin{equation}\label{hi:ext}
 R_*<1.572,\qquad N_*<10,\qquad
 7S-\beta R_*-4N_*/7-6f>0 .
\end{equation}
Indeed \(\ell>2.767\), \(h_*<4.21\), \(b_1-2h_*>6f\),
\(h_*-R_*<\ell-\beta f\), \(h_*+36f/7<7k\) and
\(5(\ell-\beta f)>R_*\). The upper window follows from
\(2N_*<49D-7f\). If \(K_V\le f\), direct reversal works using
\(D-F_V(f)=S-f\). Otherwise \(F_V(f)=f/7\).
In the affine scale comparison one uses the norm bound
\(\ord(N(u)/u^7-1)\ge e+6\ell\) in the Laurent field for a unit
\(u=1+z\), \(\ord z=e>0\). Indeed the elementary symmetric terms
of degrees \(1,\ldots,6\) in the conjugates of \(z\) are sums of free
trace orbits and have grades at least \(ie+6\ell\) in degree \(i\).
Evaluating the characteristic polynomial at \(z\) then gives
\(\ord(N(z)-z^7)\ge7e+6\ell\), accounting for the full subset
as well. See \supp{12}{\S2}. The bound exceeds
\(R_*+\ell\) in the required comparison. This is why the additional
inequality \(b_1-2h_*>2h_*/7\) is unnecessary.
\end{proof}

\begin{lemma}[Consecutive saturations]\label{hi:consecutive}
The exterior test succeeds when \(P\) is nonsaturated or
\(Y\le8.7\).
\end{lemma}

\begin{proof}
Condition \eqref{hi:ext} covers nonsaturated \(P\). For consecutive
saturations integrate the profile leading to \eqref{hi:move}.
The resulting identities are
\begin{equation}\label{hi:successive}
 \begin{aligned}
 z_Q&=S-Y/49,& S_P&=S-z_Q/57,& z_P&=S_P-U/343,\\
 \theta_Q&=49z_Q/57,&\theta_P&=343z_P/400,&
 q&=Z+X/2401=S_P-z_P/400 .
 \end{aligned}
\end{equation}
Indeed \(z_Q=(1-1/343)K_Q\) and \(z_P=(1-1/2401)K_P\).
Now \(N_*=Y+\theta_Q\) and \(R_*=\theta_Q+R_P/7\).
For \(Y\le8.7\) the third left side of \eqref{hi:ext} is bounded
below by
\[
 7S-(10/7)(49/57)(S-Y/49)-6\cdot4.71/49-4Y/7-6f>0.
\]
The minimum uses \(S=.928425\), \(Y=8.7\), \(f=.00070\).
\end{proof}

\begin{lemma}[Independent failures for high directions]
For \(Y>8.7\), failures of the high directions impose two
affine upper bounds on \(U,Y\) with independent deficits.
\end{lemma}

\begin{proof}
Suppose \(Y>8.7\). For \eqref{hi:both} use
\(\bar R=3.00008+Z+(3X+4+.234)/7\), since
\(1.195/(7\cdot2401)<.00008\). If the direct tests fail at
\(W\) and \(P\) there exist \emph{independent} \(w,p_0\ge0\) with
\begin{equation}\label{hi:coupled}
 U=f+\{2(X+Z)+6\bar R\}/7-w,\qquad
 Y=f+\{2U+8\theta_P+6\bar R/7\}/7-p_0 .
\end{equation}
Here \(F_P(f)=f/343\), \(F_Q(f)=f/49\).
Set
\[
 \widehat R=\theta_Q+\theta_P/7+\bar R/49,\qquad
 M=7S-6\widehat R/7-4N_*/7-6f .
\]
Then \(R_*\le\widehat R\). A lower bound for \(M\) is therefore
a lower bound for the last margin in \eqref{hi:ext}.
\end{proof}

\begin{lemma}[The residual interval at small order]
For small orders and \(Y>8.7\) the short tests reduce the
problem to \(15.43<U<26.8\), \(8.7<Y<11.96\).
\end{lemma}

\begin{proof}
In the small-order case the short tests of
\supp{32}{\S8.5} reduce the remaining range to
\(15.43<U<26.8\), \(8.7<Y<11.96\). We detail the cut bounds
for this reduction. For \(D\ge.86\) and \(Y\le10\) take the exterior
order just above \(2N_*-R_*\). Then
\(4N_*-2R_*<41.722<49D-7f\) and
\(7S-4(R_*+N_*)/7>.013\). For \(U\ge26.8\) the directions with
\(k\ge Z\) pass at \(W\). In the others \(N=R+k\), \(R<26.955\).
The successive block cuts are
\[
 b_1=7R_P+U-R/7,\qquad B_0=7R_Q+Y-R_P/7,\qquad
 B_{00}=7k+R_Q.
\]
They follow by two adjoint subtractions on the primitive testers.
Writing \(g_1=b_1/7\), one has \(g_1<8.61\) and
\[
 B_0-2g_1=Y+7\theta_Q-2U/7-8\theta_P/7-6R/49>.057.
\]
Use \(Y\ge8.7\), \(U<31.08\) and \(\theta_P<.858\).
At order \(t\) just above \(2N-R=R+2k\), the lower margin
\(b_1-2(t+6R)/7\) exceeds \(.023\) by \(\theta_P>.6573\).
This permits the short affine comparison, since the transported
margin is \(7(b_1-2(t+6R)/7)-36f\). The bounds on \(Y\) and the
remaining lower bound on \(U\) now follow from
\(6.993Y\le2(U+.858)+6\cdot4.71\) and failure of the preceding
tests, with the sharper residual bounds of
\supp{32}{\S8.6}.
\end{proof}

\begin{lemma}[Independent failures at small order]
In the residual interval the fourth-exponent bound implies
\(X/Z\le12.07\). The short test at \(W\) replaces the first
bound of \eqref{hi:coupled} and leaves the second unchanged.
\end{lemma}

\begin{proof}
By \eqref{hi:successive}, \(q>.928425(56/57)(399/400)>.9098\).
Thus \(X\le10.8\) implies \(Z>.905\) and \(X/Z<12.07\). Assume
\(X/Z\le12.07\). For \(k\ge Z\) we have \(R\le X\), \(N\le X+Z\)
and \(2N+6R\le8X+2Z<7(U-f)\). Otherwise \(R>X\),
\(k=q-R/2401\), \(R+k\le2X\). Put
\[
 K=(2401q-2X)/2400,\qquad \bar R=2X-K .
\]
Then \(R\le\bar R\). For the short test at \(W\) the sufficient
lower margin becomes
\[
 7U+49\theta_P>8R+4k+42f .
\]
Indeed a failure of the direct test gives \(R>9.9\). Thus
\(U-R/7>11.57\), \(t<29\), \(2t<7U-7f\) and
\((t+6R)/7-R<.29\). The cut \(B_0\) has the same strict margin
as above. On the block of degree \(343\) the primitive tester of
degree \(49\) has first mark above \(f\) by its drop \(7\theta_Q/49\).
Consequently its normalized height at \(f\) is \(f/49\).
This gives \(b_1'\ge7b_1-48f\), so the displayed margin suffices
also after transport. See \supp{32}{\S10}.
As \(8R+4k\) increases with \(R\) at fixed \(q\), failure here and
at \(P\) now gives, for \(a=12.07\) and \(v,w,p_0\ge0\),
\begin{equation}\label{hi:lowcoupled}
 X=\frac{a q}{1+a/2401}-v,\quad
 U=(8\bar R+4K-49\theta_P+42f)/7-w,
\end{equation}
with the second equation of \eqref{hi:coupled} unchanged.
\end{proof}

\begin{lemma}[Elimination of the two deficits]\label{hi:eliminate}
Both systems give the exterior comparison at \(Q\), with an
enlarged upper window only in the small-order calculation.
\end{lemma}

\begin{proof}
Eliminate the two deficits in each system.
In the first put \(X=27.4-v\). Substitute \eqref{hi:successive}
and the respective expression for \(X\) on the right of the two
equations for \(U,Y\). If these right sides are \(A(U,Y),B(U,Y)\),
put \(L=1-\partial(A,B)/\partial(U,Y)\), with \(1\) the identity
matrix. Multiply \((A(0,0),B(0,0))^{\rm t}\) by \(L^{-1}\).
The entries below are coefficients of \(N_*,M\), with error
less than \(.00001\) in each displayed number.
\[
\begin{array}{c|rrrrr}
 &S& f&v&w&p_0\\\hline
 N_*\ \eqref{hi:coupled}&2.23541&1.26100&-.23298&-.27804&-.98296\\
 M\ \eqref{hi:coupled}&4.88682&-6.70102&.13686&.15433&.54669\\
 N_*\ \eqref{hi:lowcoupled}&10.339434&2.689409&-.890635&-.283916&-.985911\\
 M\ \eqref{hi:lowcoupled}&.00665350&-7.494279&.529759&.157635&.548467
\end{array}
\]
Thus the minima for \(M\) on the enlarged closed ranges occur at
\(S=.928425\), \(f=.00070\), \(v=w=p_0=0\). Direct substitution gives,
respectively,
\[
 \frac{1894998634409}{1876704674600000}>.001,\qquad
 \frac{382125593833}{410323985480000}>.00093 .
\]
In the second case \(N_*<10.342\). If \(N_*\ge10\), then \(S>.966\)
by the same coefficients, so \(D>.728\). In this case
\(\ell>4.87\), \(h_*<4.28\), \(R_*<1.534\) and \(49D>35.67\),
which give the enlarged upper window in \eqref{hi:ext}. This
completes the argument at the fourth exponent.
\end{proof}

\subsection{The tests at degree 343}

\begin{lemma}[The first tests at degree 343]\label{hi:343first}
For \(d=343,\ X\le10.2\) the second cut holds on the
nonordinary directions under consideration. For a line or
degree-seven predecessor the first cut holds as well.
\end{lemma}

\begin{proof}
Take \(d=343\), \(X\le10.2\), \(L=49B\), so \(L\ge4.45\).
Consider the three alternatives in \eqref{hi:343}.
When \(P\) has degree \(49\) and is saturated the last bound can be
increased to \(\max(10.2,11.155q)\) where \(q=Z+X/343\).
We prove this together with the first assertion of
Proposition~\ref{hi:arith}.

Since \(2H/B\le20.4/(7\cdot4.45)<.655\), the ordinary square
applies. Use \(7L-.2\) in the first direct test as \(343f<.179\).
On a nonordinary step \(R+343c\le2X\), \(R\ge Z\),
\(k\ge x(1-2X/(7L))\), \(a>c\). If \(k<Z\) then
\(N=R+k\le2X\) and \(R>X\). If \(W\) is saturated and \(k\ge Z\)
then \(R\le X\), \(N\le X+Z\). The second test follows from
\(N+6R\le14X\le142.8\) and \(k>.49\) below. The bound \(E>1/2\)
follows from \(E\ge\beta Z\), since \(Z>.86\) in the saturated
degree-\(49\) predecessor case and otherwise
\(Z\ge x(1-X/(7L))>.677\).

A line predecessor passes directly. For \(\dim P=7\) we have
\(L>7\cdot1.995\) and \(7(B-H),7a>1\). Thus \(W\) is saturated
and \(k\ge x-20.4/343>.797\). For \eqref{hi:343} use
\(N\le11.2\) on the nonordinary directions. For \(X\le
\max(5.54,6.17Z)\) a low nonordinary direction gives
\(2N+6R\le16X-6k<94\). This again suffices.
\end{proof}

\begin{lemma}[A nonsaturated predecessor]
If \(P\) has degree \(49\) and is nonsaturated, the required
test at \(343\) succeeds at the degree-seven reference or
directly at \(W\).
\end{lemma}

\begin{proof}
Suppose \(P\) of degree \(49\) is nonsaturated. Its predecessor
\(Q\) of degree seven has height \(D\) and \(L\ge7(7D-1)>6.965\).
If \(D\le.4155\) then \(k>.5845\). Indeed otherwise \(k<Z\) and
\(k\le1-D<K_Q\). The recurrence in \cite[\S32.1]{II} gives
\(F_P(k)\le\max(F_Q(k),k-(1-D))=k/7\). Hence
\(7k\ge49a=L-R/7\), giving \(48k\ge7L-2X>28.355\),
a contradiction. Apply the degree-seven test. If \(D>.4155\)
then \(L>13.359\) and \(49F_P(Z)=L-X/7>7\). Thus \(F'_P(Z-)\ge1\)
and reflection gives saturation at \(W\). The alternatives in
\eqref{hi:343} pass directly. For the first assertion of the
proposition use \(X\le6.17\). If \(D\le.425\), then
\(Z<x\le1-(1-D)/7<.918\), whence \(X<5.67\). Otherwise
\(L>13.825\). In either case \(16X-6k<7L-.2\).
\end{proof}

\begin{lemma}[The saturated profile]
For saturated \(P\) of degree \(49\) the remaining nonordinary
directions have \(R\le M,\ N\le U<12.155\) and \(k>.879\).
\end{lemma}

\begin{proof}
Suppose then \(P\) of degree \(49\) is saturated. Use \(D=1\) at a
line and put
\[
 S=(7+D)/8,\quad z_P=S-L/49,\quad
 \theta=(49S-L)/57,\qquad q=S-\theta/49 .
\]
Since \(49(B-H)>1\) and \(49a\ge L-20.4/7>1\), the profile gives
\[
 Z=q-X/343,\quad k=q-R/343,\quad
 r=R_P=\theta+R/7,\quad n=N_P=L+\theta,\qquad
 \ell=L-R/7 .
\]
Here \(W\) is saturated. As before if \(D\le.4274\) the degree-seven
plateau gives the comparison. Otherwise \(S>.928425\). Set
\[
 M=\max(10.2,11.155q),\qquad U=M+q-M/343 .
\]
Then \(R\le M\), \(N\le U\) for every nonordinary step under
consideration. For \(k<Z\) use \((342/343)R+q\le2X\).
If \(X\le5.54\), \(q>.912\) gives \(R<10.2\). If \(X\le6.17Z\) use
\[
 R\le\left(\frac{2\cdot6.17}{1+6.17/343}-1\right)
       \frac{343}{342}q<11.155q .
\]
It follows that \(U<12.155\) and \(k>.879\).
\end{proof}

\begin{lemma}[Overlap of the two cuts]
For \(L\ge13.1\) the direct test succeeds. Below \(13.1\)
failure of either short cut at \(W\) implies both cuts at \(P\).
\end{lemma}

\begin{proof}
For \(L\ge13.1\) we have \(2U+6M<91.25<7L-.2\). For
\(4.45\le L<13.1\) the tests at \(W\) and \(P\) are respectively
\begin{align}
 4U+.2&<7L,&7L+49\theta-4(M+U)&>.03,\label{hi:wtest}\\
 L&<8.1,&49S-6(\theta+M/7)-4(L+\theta)&>.03.\label{hi:ptest}
\end{align}
To see the coverage let \(m_0\) be either \(10.2\) or \(11.155q\)
and replace \(M\) by \(m_0\). For fixed \(S\), the second left side
of \eqref{hi:wtest} increases with \(L\) and the second left side
of \eqref{hi:ptest} decreases. Let \(L_0\) be the point where the
first of these functions equals \(.03\). The following table gives
\(L_0\) and the excess of the other function there over \(.03\)
to within \(.00001\).
\[
\begin{array}{cc|rr}
 m_0&S&L_0&\text{excess}\\\hline
 10.2&.928425&7.50160&.04843\\
 10.2&1&7.05630&4.64339\\
 11.155q&.928425&7.50794&.02000\\
 11.155q&1&8.08637&.02531
\end{array}
\]
Both quantities are affine in \(S\). If the first test of
\eqref{hi:wtest} fails, \(L<6.975<L_0\). Consequently failure
of either test at \(W\) implies both tests at \(P\).
\end{proof}

\begin{lemma}[The vertical block cut]\label{hi:vertical}
Either pair of inequalities gives the short comparison.
On the \(W\)-side the transported cut satisfies
\(b_1'\ge7b_1-48f\).
\end{lemma}

\begin{proof}
For \eqref{hi:ptest} one has \(n<8.961\), \(r<2.455\). A line
or \(K_Q\le f\) gives direct reversal, since \(2n+6r<32.66\).
Otherwise the exterior test at \(P\) uses block cut
\(7k+r=7S+\beta r\) and limiting lower order \((2n+6r)/7\).
The lower margin exceeds \(.03/7>6f\) and
\(7D-r/7>2.641\), \(2n<49D-7f\). These are the same exterior
windows as in \eqref{hi:ext}, with the enlarged bound on \(r\).

For \eqref{hi:wtest} use the short comparison at \(W\), of order
\(T\) just above \(2N-R\) with lower order \(h_*=(T+6R)/7\).
The block cut and limiting excess are
\[
 b_1=7r+\ell=L+7\theta+6R/7,\qquad
 b_1-2h_*=L+7\theta-4(R+N)/7-o(1).
\]
The excess is strictly greater than \(.03/7\) with a small enough
choice of surplus. Also \(2T<7L-.2\), \(\ell>2.856\),
\(5(\ell-\beta f)>R\) and \(h_*-R<\ell-\beta f\).
For the vertical comparison the degree-seven primitive tester of
the block has cut \(7k+r\). Indeed for \(\dim Q=7\) the cut is
\(49(1-k)+7(k-S+D)\), equal to \(7k+r\) by \(8S=7+D\)
and \(r=49(S-k)\). For a line it is \(7(7-6k)\).
Its reflected point is \((7k+r)/7-b_1/49>.29\), since
\(k>.879\) and \(b_1<28.7\). Thus its normalized height at \(f\)
is \(f/7\). The drop on the block is \(7\theta/49>.08\), so the
cut calculation gives
\[
 b_1'\ge7\{b_1-(49f/7-f)\}-6f=7b_1-48f .
\]
Hence \(b_1'-2h_*'>.03-36f>6f\). This precise loss on the
block is needed at seven. For the triangular comparison and
the transport at the upper cut see
\supp{32}{\S\S20--21} and
\supp{50}{\S2}. This completes the tests at \(343\).
\end{proof}

\subsection{A later degree after a small order at 343}

\begin{lemma}[Persistence after a small order]
If \(5.54<X_3\le10.2\), a later direction below the
degree-\(343\) reflected point incurs total height loss at most
\(7k/(6d_i)\) after the last earlier \(i\) with \(k<Z_i\).
\end{lemma}

\begin{proof}
Suppose \(5.54<X_3\le10.2\). Write \(W_i\) for the actual visited
entries in order, \(d_i\) for their degrees, \(H_i\) for their outgoing
heights and \(Z_i\) for their reflected points. These indices now
count entries. For a direction at \(W_j\) lying below the reflected
point at degree \(343\), let \(i<j\) be the last index with \(k<Z_i\).
Then
\begin{equation}\label{hi:persist}
 H_i-H_{j-1}\le7k/(6d_i),\qquad F_{W_{j-1}}(k)\le k/d_i .
\end{equation}
The second is persistence of the earlier restriction. For the first
sum the losses \(F_{W_{l-1}}(Z_l)\) for \(i<l<j\). They all end by
\(k\). At each \(u<k\) list \(i\) and the subsequent \(l\) with \(u<Z_l\).
The derivative for a term after the first is at most \(1/d_b\)
where \(b\) precedes it on this list, by irreducibility of the earlier
restriction and commutativity of the later commutant. Charge each
\(b\) once and sum the geometric series. This proves
\eqref{hi:persist}, also for skipped degrees.
\end{proof}

\begin{lemma}[Ordinariness at the later entry]\label{hi:laterordinary}
In the small-order case a direction failing at \(343\) is
ordinary at the later entry. In the high case both directions
pass at \(343\).
\end{lemma}

\begin{proof}
It follows that \(F_{W_{j-1}}(k)/H_{j-1}<1/(5.54-7/6)<.229\).
The ratios \(H_j/H_{j-1}\) are at most \(13.9/(7\cdot5.54)<.359\)
and \(27.4/(7\cdot5.54)<.707\) in the two cases. Hence \(k<Z_j\)
by \eqref{hi:height}. This excludes the direction from the high
case. In the small-order case \(d_jc=k\) and
\(\Delta\le F_{W_{j-1}}(k)<H_{j-1}-2H_j\), so it is ordinary.
Thus both high directions pass at \(343\). Every direction failing
there in the small-order case is ordinary at \(W_j\) and has
\(k>.67\) by \supp{32}{\S21.2}. If just one passes
at \(343\), its identity supplies all tests of the later ordinary
descent by the scalar inclusion above. Use the same \(.00050<f<.00052\)
for both.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{hi:arith}]
More precisely, the initial interval at exponent $h$ is given by
\[
 X\le
 \begin{cases}
 \max(5.54,6.17Z)&h=3,\\
 \max(10.8,12.07Z)&h=4,\\
 T_h&h\ge5.
 \end{cases}
\]
We verify the cases in increasing order of the first test used.
At \(h=3\) combine Lemmas~\ref{hi:343first}--\ref{hi:vertical}.
For a later visit after \(X_3\le10.2\) use
Lemma~\ref{hi:laterordinary}. Otherwise
Lemmas~\ref{hi:firstfailure}--\ref{hi:secondfailure} give
the successive ancestors. For \(h\ge6\) use
Lemma~\ref{hi:secondancestor}, and for \(h=5\) follow
Lemma~\ref{hi:fifth} by Lemma~\ref{hi:seven}, since
\(2.86/7<.4155\). For \(h=4\) use Lemma~\ref{hi:consecutive}
or Lemma~\ref{hi:eliminate}. At every move retest all selected
directions at the same ancestor. Lemma~\ref{hi:descent} now
gives the assertion, with arbitrary subsequent references.
\end{proof}

\section{Terminal comparisons after a higher equality}\label{hi:terminal}

Apply Proposition~\ref{hi:arith} before constructing the proper
fields, minimizing probes and inducing towers of
\cite[\S\S67,73--75]{II}. Let the last equality have degree
\(d=7^r\ge343\) and take \(X\le2.6r+17\). In the normalization of
\S\ref{hi:sec} put
\[
 H=X/d,\quad C=Z/d,\quad \lambda=H/C,\qquad
 M=H-J,\quad g=s-J,\quad w=g+\zeta,\quad b=\ell_N-w .
\]
Here \(Z,y\) are the reflected index and disagreement at this
equality, \(s,J\) the level and height of the terminal primitive
attachments at the final reference of degree \(D\ge d\), \(w\) the
normalized wild different of the old monic field \(N\), and \(\ell_N\)
its last permutation break. Write \(m=7^k>D\). The contact
estimates, with arbitrarily small losses on the probes, are
\begin{equation}\label{hi:contacts}
 M\le1.195C,\qquad M+b\le1.395C,\qquad
 b\le1.366C,\qquad \zeta\le1.0005C .
\end{equation}
For the two projective levels \(v_i\) put
\[
 \mu_i=m(s-v_i),\quad R_i=J-\mu_i,\quad
 \tau=m\min(R_1,R_2).
\]
For mutual order \(v\) put \(u_0=J-v\) in the independent case
\(v>\max R_i\), and \(u_0=\mu_1\) on the matched branch
\(v\le R_1=R_2\). Thus \(V=J-u_0\ge\max(v,R_1,R_2)\).
The diagonal comparison is already known.

\subsection{Two precisions on the last disk}

\begin{lemma}[A dividing order for the last disk]\label{hi:dividing}
On the last disk the comparison through a dividing order
\(v_0\) needs only the nonidentity halves and the old norm
prescription when \(v_0\) lies in the interval below.
\end{lemma}

\begin{proof}
Use the actual probe different, with \(\zeta^*\le\zeta+o(1)\) by
\cite[(67.3)]{II}. Take first \(X\ge10.2\) for \(r=3\), \(\lambda\ge12.07\) for \(r=4\),
and \(X\ge1.75r+6.9\) for \(r\ge5\). For \(r=3\),
\(Z\le(343-X)/342\) gives \(\lambda>10.4\). We use \(Z>.784\)
throughout these ranges. For \(u_0\le b\) or
\[
 dV> G=3+(3X+r+.234)/7
\]
the contact calculation of \supp{32}{\S\S11--13}
applies. We describe the replacement of the uniform half condition
in this calculation. Write \(f\) for a constituent different,
\(\Omega\) for a product different and \(a\) for the separation
level on a component. Take \(I\) just above \(C+H/7\). Let \(B_0\)
be a lower bound for \(a-f\) on nonidentity components and for
\(s-f\) on the common field. It suffices to choose \(v_0\) with
\begin{equation}\label{hi:vzero}
 \begin{aligned}
 \max\{I,2(H+2C)/7,2(1+7H)/d,2(7I-B_0)/5,2C\}
   &<v_0,\\
 v_0&<\min\{J/2,B_0-I,2B_0/3,2I\}.
 \end{aligned}
\end{equation}
Indeed for \(0<v\le v_0\) the nonidentity comparisons have
\(a-\Omega>2I\) and \(a-f-v>\max(I,(a-f)/3)\). Thus the grade
just below the smaller of the critical half and the displacement
is above \(I\), and three times this grade exceeds the component
order. The old norm reaches the prescription since \(v<J/2\).
The two opposite variations have equal stationary corrections.
\end{proof}

\begin{lemma}[The identity component above the dividing order]
For \(v_0<v\le2I\) the actual character on the identity
component gives the literal quotient. The other components
retain the original halves.
\end{lemma}

\begin{proof}
For \(v_0<v\le2I\) take \(i\) just below \(v/2\). The identity component
requires the actual character from \(i\). Trace duality represents
the quotient of the actual and prescribed characters, trivial from
\(I\), by a coefficient of grade at least \(-f-I\). It can be added
to the coefficient without moving its initial. Indeed for two points
of relative contact \(C+\rho\) the positive Hasse terms gain the
extra \(\rho\), also in the parts of exact seven-part \(P\ge7\) with
one carry, since
\[
 E+(P/7)(C+\rho)\ge PC+\rho
\]
at the retained powers. The quotient test is consequently
\(7i>H+7C+\eta-\rho\) with an arbitrarily small \(\eta>0\).
For the adjustment use \(\rho=s-f-I\). For the two adjusted
coefficients the actual quotient at \(I\) has order \(v>I\) and
their difference has grade \(-f-v\), so one may take \(\rho=B_0-v\).
Both tests hold since \(5v/2>7I-B_0\) with strict slack.
At each earlier height \(B\ge J\) the effective grade \(i+B-v\)
is above \(B/2\). At the last determinant \(3i>v\) and \(2i+J>2v\).
This gives the literal quotient on the identity component while
the other components use the original halves.
\end{proof}

\begin{lemma}[Choice of the dividing order]\label{hi:dividingchoice}
The contact comparison holds for \(u_0\le b\) or \(dV>G\)
in the ranges of Lemma~\ref{hi:dividing}.
\end{lemma}

\begin{proof}
For \(r=3,4\) and \(u_0\le b\) take \(B_0/C=\lambda-r-.641\)
up to tolerance. The projective and preliminary character tests
reduce to
\[
 5\lambda/7>r+3.8615,\quad
 7(\lambda-r-1.8615)>\lambda+r+.641+3\cdot1.0005+.195+14.
\]
At \((r,\lambda)=(3,10.4),(4,12.07)\) the fourth left entry of
\eqref{hi:vzero} divided by \(C\) tends respectively to \(4.2564\)
and \(4.6564\). The four right entries have lower bounds
\[
 \begin{array}{c|rrrr}
 3&4.602&4.273&4.506&4.971\\
 4&5.437&4.704&4.952&5.448
 \end{array}
\]
and slopes at least \(2/7\) in \(\lambda\). The fourth left entry
is constant in \(\lambda\) at the limit, and
\(2(1+7H)/Z<3.85\). This proves \eqref{hi:vzero}. On the other
branch \(dV>G\), the lower bound on \(d\) times the component order is
\[
 \min\{2+(3X-1.2)/7,\ X-1.195-1.395-1.0005-1.2/7\}>2+2X/7.
\]
The matched bound gives \(B_0>3I\), and the independent separation
is \(V>2I\). Thus in the matched case the right side of
\eqref{hi:vzero} is at least \(\min(J/2,2I)\) and the fourth left
entry is below \(1.6I\), as required. For \(r\ge5\) the original
contact bounds suffice in these two ranges, as in
\supp{32}{\S14}.
\end{proof}

\subsection{A high initial direction}

\begin{lemma}[The high initial breaks]\label{hi:highinitial}
For \(u_0>b,\ dV\le G\) the high-direction test suffices if
\(r\ge4\). At \(r=3\) one has \(u_0>C\) and \(5u_0/7>b\).
\end{lemma}

\begin{proof}
It remains here to take \(u_0>b\) and \(dV\le G\). The two original
directions have breaks \(j_i=s+e-R_i\) with \(e=w/m\), \(w=g+e\).
The last equality gives saturation and
\[
 d(Z+H-j_i)=Z+d(y-s)+d(R_i-e)
 \le Z+1.195/(7d)+G .
\]
Both \(j_i>Z\) by the high direction identity, so
Proposition~\ref{hi:arith} applies for \(r\ge4\). For \(r=3\) put
\[
 \delta=u_0,\quad q=mV,\quad z=w+\delta,\quad c=z/m,\quad
 \lambda_1=6\delta/7,\quad F_3=X-G .
\]
Here \(z\) is the new index, \(Z\) the old one. We have
\(d\delta\ge F_3-dM\), \(F_3\ge2.3665\). Thus \(\delta>C\) and
\(5\delta/7>b\) by \eqref{hi:contacts}. These bounds also hold for
the probe contacts. In particular \(1>z>Z>.784\) and \(E\ge\beta z\).
We need no lower bound \(J/2\) on the drop \(\delta\).
\end{proof}

\begin{lemma}[The three exterior ranges]\label{hi:highranges}
For \(r=3\) in the high case, the excess of the permutation
levels and the component orders satisfy the three bounds in
the table below, in units of \(1/m\).
\end{lemma}

\begin{proof}
Set \(Q_0=2.5k+8.5\), \(T_0=2.5k+3\), and put
\[
 P=7(k-2)/8+7/6,\quad K=49/8+P,\quad S=k-1+.234,\quad F=1.2.
\]
In units \(1/m\) the next table gives the upper bound \(D_0\) for
the excess of the permutation levels over \(z\) and the lower bound
\(W\) for the component orders.
\[
\begin{array}{l|c|c}
 &D_0&W\\\hline
 \text{independent},\ q\ge Q_0&Kz&q-D_0-z\\
 \text{matched},\ q\ge T_0&Sz&q-D_0-Fz\\
 \text{independent},\ \tau\ge T_0,\ q\le Q_0&
 \max(q-T_0,\beta(q-T_0)+Pz)&q-D_0-z
\end{array}
\]
For the independent branches apply \cite[Theorem~74.10]{II}.
The first cost is at most \(49/8\), intermediate costs at most
\(7/8\) and the last at most \(7/6\), in units \(z/m\). In the third
row retain the original first directions, whose excess is bounded
by \((q-T_0)/m\), before taking the maximum in \cite[(74.9)]{II}.
For the matched case impose the incoming bound before changing
each step. In \cite[(75.13)]{II} each product of
\((1-7^{-j})^{-1}\) is at most \(6/5\) and the sum of the excesses
over one is bounded by \((6/5)\sum_{j\ge1}j7^{-j}=7/30\).
\end{proof}

\begin{lemma}[Grades on the new disk and the old probe]
In each exterior range one may choose \(mI\) just above
\(q/7+z\) and \(mI_H\) just below \(W/2-.05z\). On matched
components \(m(a-f)>3mI\).
\end{lemma}

\begin{proof}
For \(L_B=a-\Omega\), \(l=s-f-e\), the resulting bounds are
\[
 0\le f-z+c\le D_0/m,\quad mL_B\ge W,\quad ml\ge W+2\delta .
\]
In the matched case we have in addition
\begin{equation}\label{hi:match}
 m(a-f)\ge q-Sz,\qquad m(s-f)\ge H_0=q-(S-F+1)z+\delta .
\end{equation}
The latter uses the product sum through the parent of the final
step, at most \(k-2+1/30<S-F\), then the last different increment
at most \(e\) in addition to the preceding cost.
Choose \(i=mI\) just above \(q/7+z\) and \(h_0=mI_H\) just below
\(W/2-.05z\). Then
\[
 h_0>4,\qquad h_0>q/7+z+\max(z/7,\delta),\qquad W>2i .
\]
Indeed \(z/7>\delta\). At \(k=4\) the limiting lower bounds for
\(h_0\) in the three rows are respectively \(4.179,4.233,4.49\).
For the third row check the difference with \(q/7+8z/7\) also at
\(q=Q_0\). The bounds increase at the indicated endpoints with \(k\).
For the matched row \(q-Sz>3i\) and \(H_0-2i>h_0\). The latter
margin at the limit is
\[
 3q/14-(S/2-3F/2+2.95)z+\delta .
\]
It exceeds \(.018\) at \(k=4\), \(q=13\) and increases thereafter
at \(q=T_0\) since \(7.5/14>1/2\).
\end{proof}

\begin{lemma}[The norm of the probe]
The grade \(I_H\) has norm grade above \(J/2\), with the
precision needed for both coefficient corrections.
\end{lemma}

\begin{proof}
The norm from \(I_H\) reaches \(L=I_H+\lambda_1>J/2\) by
\cite[(62.1)]{II}. Indeed \(m\delta>(7/5)(K+1.1)\) suffices.
At \(D=d\) use \(m\delta\ge7^{k-3}F_3\), and at \(D>d\) use
\(k\ge5\) and \(m\delta\ge7^{k-3}(F_3-1.195)\). Also
\(7I_H+2\lambda_1>J+b\) since \(7I_H>V\) and \(5\delta/7>b\).
In freezing the coefficient slices in \cite[\S63.3]{II}, retain
the gain \(7I_H\) before using any power support. In unit degree
\(n\ge7\) the logarithmic differential of \(1+TY\) contains \(n\)
factors of \(Y\) counting the differentiated one. Logarithmic
differentiation in the prime variable preserves the weight. Thus
the two tests needed at \(d=343\) are
\[
 7L>H+8C,\qquad d\lambda_1+49I_H>7(1-Z)+Z/7 .
\]
For the second, the left side is bounded below, up to tolerance, by
\[
 \beta(F_3-1.195)+\frac{49}{2d}
 \left(G-\frac{K(4)+1.1}{7}\right)
\]
where \(K(4)\) denotes \(K\) at \(k=4\). At \(X=10.2\) this exceeds
\(1.45\), whereas the right side is at most
\(1+7X/343+1/7<1.352\). The lower bound has the larger slope.
The two correction terms of \cite[\S76.4]{II} consequently apply
using \(h_0>q/7+z+\max(z/7,\delta)\) for the distinct powers in
\cite[(62.10)]{II}, as detailed in
\supp{32}{\S16}.
\end{proof}

\begin{lemma}[The common-field calculation]
On a common field the two opposite variations have the same
stationary correction through \(2I\). Above \(2I\) the ordinary
critical half suffices.
\end{lemma}

\begin{proof}
At a common-field order \(0<v\le2I\), take a grade just below
\(\min(L_B/2,a-f-v)\) on a nonidentity component and just below
\(\min(l/2,s-f-v)\) on an old probe. By \eqref{hi:match} the
former exceeds \(I\), the latter \(I_H\), and three times each
grade exceeds its corresponding order. Thus the probe variation
is invisible while the opposite variation of order \(v\) belongs
to the stationary lattice. The two signs have the same correction,
including at a divided half. Ordered off-diagonal corrections
cancel, and the identity derivative yields the projected scale.
For \(v>2I\) use the ordinary critical half and the determinant
at grade just below \(v/2\), since the insertion gain
\(\delta+V-v\) retains the new disk with \(V-v\) available on each
positive term. See \supp{32}{\S17}.
\end{proof}

\begin{lemma}[Return from the exterior]\label{hi:highreturn}
At \(r=3,\ X\ge10.2\) the comparisons in the three exterior
ranges give the comparison at every remaining order on the
high branch.
\end{lemma}

\begin{proof}
In the complement of the three rows \(q<Q_0\) and there is an
actual direction with \(mR_0<T_0\). If
\(m(J-b)>2Q_0+6T_0\), take \(m\theta_0J=Q_0\) and \(m\theta J\)
just above \(Q_0\). Every exterior comparison \(v\ge\theta_0J\)
is supplied by the first two rows since \(V\ge v\).
With \(j=w+J-R_0\) choose \(f_0\) just above \(\ell_N\). Then
\[
 \max(\ell_N,(1-E)/\beta)<f_0<j,\quad
 f_0/D<f_0-w<J/2,\quad
 2\theta J+6R_0+f_0-w<J,\quad m\theta J>mR_0+j .
\]
Here \(b\ge\ell_N/D\) by summing prime contacts, \(w>.78\),
and \(Q_0-T_0=5.5\). These are \cite[(69.20)]{II}.
Apply the interior return of \cite[\S79]{II} with the two
consecutive orders between \(\max(Q_0,mR_0+j)\) and \(m\theta J\),
avoiding \(mR_0\) modulo seven after tame refinement.

For \(X\ge18\) the interior inequality holds since
\(7^{k-3}(X-1.395)>20k+35\) already at \(k=4\) and the left side
then grows geometrically. For \(X\le18\) in the complement use
both actual directions at \(343\), with
\(R\le Z+1.195/(7\cdot343)+7^{3-k}Q_0<3.65\), \(N\le19\).
A direct failure gives \(6.993L\le38+6\cdot3.65\), \(L=49B<8.57\).
Thus the predecessor has degree \(49\). If nonsaturated, its
predecessor has height below \((1+8.57/7)/7<.4155\). Otherwise
\(R_P<1.383\), \(N_P<9.431\) by \eqref{hi:move}. The line test,
the degree-seven plateau, or \eqref{hi:ext} through \(Y=8.7\)
applies. This completes the high direction comparison.
\end{proof}

\subsection{The short range at degree 343}

\begin{lemma}[A retained low direction]\label{hi:lowretained}
For \(d=343,\ X\le10.2\), every remaining pair has \(X>5.54\),
\(\lambda>6.17\) and a low direction of break
\(.96Z<k_i<Z\).
\end{lemma}

\begin{proof}
We now take \(d=343\), \(X\le10.2\) and \(\lambda>6.17\), \(X>5.54\),
since the earlier comparisons apply otherwise. On the actual
directions those comparisons use only the inducing block and
\(k_i<y\), by \supp{32}{\S22.1}. At a matched start
a common direction which passes serves for both entries. Thus
a remaining pair has at least one low direction, with
\begin{equation}\label{hi:low}
 Z>.88,\quad 343(Z-k_i)\le R-X\le X-k_i,\qquad
 .96Z<k_i<Z ,
\end{equation}
where \(R\) is its reversal order in \eqref{hi:orders}. Indeed the
earlier degree-seven height exceeds \(.4155\). With a nonsaturated
predecessor use
\(Z>1-.5845/7-2/343-10.2/343>.88\), and with saturated
predecessor of degree \(49\) use \(q\ge(56/57)\cdot.928425\)
in \(Z=q-X/343\). For the second inequality integrate the plateau
on the predecessor from \(k_i\) to \(Z\). In the nonsaturated case
\(49F_P(k_i)\ge L-20.4/7>10\) already gives \(F'_P(k_i+)\ge1\).
The last lower bound follows from \(\lambda<10.2/.88\).
\end{proof}

\begin{lemma}[Orbits above the retained step]\label{hi:loworbit}
At a matched start or with two retained low starts, every
nonidentity or separated component and each old probe satisfies
\(a-\Omega>H-2.396C\).
\end{lemma}

\begin{proof}
This low step is retained. On a partial field \(L_0\) of remaining
rank \(r_0\), write \(X_{L_0}\) for the integral of reciprocal
ramification orbit lengths. The orbit just above \(k_i\) below \(Z\)
has length at least \(343/r_0\) and lies over one embedding of
the retained cyclic field. Below \(k_i\) its seven translates are
disjoint. Consequently
\[
 X_{L_0}(Z)/(r_0 C)\le1-\beta k_i/Z\le.177143 .
\]
At a first high step of remaining rank \(r_0=7^n\) the identity
\(r_0\zeta=w+G-f_{L_0}\) of \cite[\S75.5]{II}, with accumulated
cost \(G\le b\) and \(f_{L_0}\ge Z-X_{L_0}(Z)\), gives
\[
 z=\zeta/C\le\min\{(.177143r_0+.395)/(r_0-1),343/(.88r_0)\}.
\]
Using \cite[(75.13)]{II}, the normalized cumulative bound is
\(1.395+(n+.234)(z+1.366/7^{n+1})\). For \(n=1,2,3,4\) this is
below \(1.767,1.827,1.976,2.083\), respectively, and for \(n\ge5\)
below \(1.517\). The additional projective loss on the high portion
is at most \(.2z+1.2\cdot1.366/7^{n+1}\), in units of \(C\).
On a low portion use \(b/7\). With a matched start or two retained
low starts this gives on every nonidentity or separated component
and on every old probe
\[
 a-\Omega>H-2.396C.
\]
For the probe use its actual different \(f_A+\zeta^*\) over a
terminal field \(A\) of different \(f_A\). For a path low throughout
use \(\beta(\ell_A-Z)\le f_A-Z+X_A(Z)\) from the orbit integral
above \(Z\). See \supp{32}{\S23}. Thus one can take
\(I\) just above \(C+H/7\), since \((5/7)6.17>4.396\). The
relative calculation on a common field uses
\(5I/2+H-2.10C>H+2C\) as in \supp{37}{\S\S1--4}.
\end{proof}

\subsection{The other independent direction}

\begin{lemma}[Independent separation with one retained step]
One retained step preserves strict independent separation
through the proper changes. Only first high steps of ranks
\(49\) and \(343\) on the other side require sharper product
estimates.
\end{lemma}

\begin{proof}
Now only one low direction need be retained. The fixed separation
from the other entry is imposed before each proper change. At an
offending vertex of remaining rank \(r_0\) use the transport of
\(s-u_0/m\) as threshold. The projective break lies strictly below
it, and a change just below the threshold retains the disjoint
scalars there. Thus the comparison required in
\cite[Theorem~74.9]{II} remains strict even if a later step is low.
At level \(a\) write
\[
 P=(H-a+\Omega)/C,\quad F_A=(H-a+f_A)/C,\quad
 U_A=(H-a+\ell_A)/C .
\]
Here \(a=s-u_0/m\) at separation, \(a=s\) on a probe. We seek
the bounds of \supp{32}{\S\S24--25}, namely
\begin{equation}\label{hi:prod}
 P<3.99,\quad F_A<3.10,\quad U_A<4.25,
 \qquad\min_A F_A<2.20
\end{equation}
on each product, with the minimum over its two fields.
We include the tight part of the estimate. Put \(t=M/C\) locally.
For a high step let \(a_{r_0}\) be its loss divided by \(C\),
\(h=G/C\) and \(e=m/r_0\). Then
\[
 a_{r_0}\le\frac{z+u_0/(eC)}{r_0-1},\qquad
 h_{\rm next}=h+\beta r_0a_{r_0}.
\]
After a first high step the total additional low cost is at most
\(b/(7C)\), since its remaining contact is divided by seven.
For \(z\le.273\) the product bound just used gives
\(t+D_0/C<2.29\) for \(n\le3\) with \(D_0\) the cumulative cost,
and \(r_0\zeta<1\) suffices thereafter. An initially high step
uses \cite[(75.12)]{II}, with \(z<343/(.88m)\).
For \(z>.273\) the retained side stays low. The first high step
after a low prefix on the opposite side has remaining rank
\(7,49\) or \(343\). The case \(7\) gives \(F_A<2.40\) directly.
\end{proof}

\begin{lemma}[Product estimates at the last two ranks]\label{hi:lowproduct}
The two remaining ranks satisfy \eqref{hi:prod}. In particular
on every product at least one field has \(F_A<2.20\).
\end{lemma}

\begin{proof}
For \(r_0=49\) let \(L\) be the field at the end of the low prefix
and \(y_1=(f_L-\beta Z)/C\). Write \(q\) for the largest of
\(\min(1,Z_j/Z)\) over later reflected indices, zero for the empty
list. Then \(q\ge t/1.195\), \(y_1\ge42q\) by the two orbit bounds.
Using the constant \(\beta\) through \(Z\) in the cost integral, the
excess contributes at most \(y_1/343\). The interval above \(Z\)
contributes at most \((t+b/C+z-1)/7\). Thus
\[
 t+h\le\beta+.552t+y_1/343+z/6<1.778-.727z ,
\]
where \(t\le1.195y_1/42\) and \(y_1\le48(1-z)+1.395\).
If both final steps are high this gives
\[
 F_A<1.778-.727z+1.875z+(7/8+1/7)1.366/49+.00057<2.957 .
\]
Let \(c^+\) be the maximum of \(b/C\) and its old probe bounds.
If both high steps are active in the inverse at \(w+c^+C\),
then \(X_A(w+c^+C)/C=z+(c^+-h)/49\). Hence
\(P\le F_A+z+c^+/49<3.99\). If the first is inactive use
\(h+49a_{49}\le c^+\), and if the second is inactive use
\(h+42a_{49}+7a_7\le c^+\). These give respectively \(P<3.41\)
and \(P<2.56\). A low final step gives \(F_A<2.16\).
For \(r_0=343\) the prefix has \(f_L<\beta Z\), so \(q<1\).
With \(y_1=f_L/Z\), integration through \(qZ\) gives
\(t\le7y_1/6\), \(h\le y_1-.629t\) and \(z\le1-y_1+t/342\).
The incoming loss is at most \(y_1/6\). Summing the three high
charges gives
\(F_A\le t+h+2.735z+1.03y_1/6+.00057<2.74\).
An omitted high charge is at least \(\beta z>b/(7C)\).
This proves the requisite bounds also for a later low step.
The side retained in \eqref{hi:low}, or the old probe, provides
the last inequality of \eqref{hi:prod}.
\end{proof}

\subsection{The differential at the first power of seven}

\begin{lemma}[Approximating the prime monomial]
The old prime monomial admits an approximation over the
terminal field \(A\) to relative grade \(C-\zeta/6>.833C\).
This suffices for the preliminary adjustment.
\end{lemma}

\begin{proof}
For this independent case take
\[
 \rho=C+H/7,\qquad I\ \text{just above }(H+2C)/7,\qquad
 B_* =s-f_A-\zeta-.11C .
\]
We have \(1-Z<47C\), \(B_*/C>\lambda-4.10\),
\(B_*>\rho\), \(7B_*>H+8C\) and \(I+7\cdot.11C>\rho\).
At the preliminary adjustment approximate the old prime monomial
by an element of \(A\) to relative grade \(C-\zeta/6>.833C\).
Indeed on a total cyclic step of degree seven the power basis
of a prime has a unique lowest nonconstant term. Applying
\(\sigma-1\) to it adds the relative normalized wild different
divided by six, since the exponent is prime to seven.
Retain the constant term, and repeat down the prepared tower.
Transitivity sums the losses to \(\zeta/6\). Every embedding
extends to the original tower, so the conjugate differences
retain the current precision at each descent. From a tame
extension \(A'/A\) descend the approximant \(a'\) by
\(\Tr_{A'/A}(ha')\) with \(h\) integral of trace one. Only the
part supported on multiples of \(49\) is needed. Its error gains
\(49\cdot.833C\) after pullback, and the seventh-power test costs
at most \((47+7-49\cdot.833)C<13.19C<7B_*\). This gives the
first adjustment of \supp{32}{\S26}.
\end{proof}

\begin{lemma}[Correction of the first seventh power]
The seventh power correction defines a character from \(I\)
and leaves every proper character unchanged.
\end{lemma}

\begin{proof}
In the notation of \cite[\S58]{II} write \(G_1,G_2\) and \(a_1,a_2\)
for the parts of the prime and coefficient series supported on
multiples of \(7,49\), respectively. Let \(y_1\) now denote the reduced
prime monomial and put
\[
 L_7(Y)=[V^7]\frac{\overline G_1(Y(1+V))}{\overline G_1(Y)},\qquad
 C_7(Y)^7=L_7(Y)(\overline a_1(Y)-\overline a_2(Y)).
\]
The root exists over the perfect residue field. At grade \(1/343\)
the two lower bounds are \(\nu(L_7)\ge Z-7C\) and
\(\nu(C_7)\ge-\rho-C-\eta/7\). To the fixed phase in
\cite[(58.17)]{II} on \(1+Y\) add, with the same residue trace,
\begin{equation}\label{hi:correction}
 \Res\,\mathcal L(\widehat Y)\,C_7(y_1)\,d\log y_1 ,
\end{equation}
where \(\mathcal L\) is the truncated logarithm of that formula.
This gives a character from \(I\), since \(7I>H+2C+\eta\),
\(49I>1-Z\) and the norm uses the trace identity for differentials.
On a proper field of height \(H'\) the derivative estimate is
\(\nu(d\log y_1)\ge H-H'-.195C\) up to arbitrarily small losses.
It follows by evaluating the linear Hasse term at the endpoint
of the orbit integral, as in \supp{32}{\S27.1}.
Thus \(H'/2+\nu(d\log y_1)\ge H/2-.195C>\rho+C+\eta\)
since \((5/14)6.17>2.195\). The proper characters are unchanged.
\end{proof}

\begin{lemma}[The corrected quotient]\label{hi:correctedquotient}
For two reduced prime monomials of relative contact at least
\(C\), the corrected quotient is the trace phase of the
coefficient difference at every grade passing the four tests
below.
\end{lemma}

\begin{proof}
For two points with \(y'_1=y_1(1+V)\), \(\nu(V)\ge C\), the
quotient is the literal trace phase of the coefficient difference
at grade \(e\) if
\begin{equation}\label{hi:literal}
 7e>H+C+\eta,\quad49e>1-Z,\quad e+C>\rho+\eta,\quad
 e+\nu(d\log y_1)>\rho+\eta .
\end{equation}
For contact \(C+\sigma\) the last condition may be replaced by
\(e+7\sigma>\rho+\eta\). Indeed in the first potential the change
through grade one is \(-L_7(y_1)V^7+W_{49}+R_7\), with \(W_{49}\)
a \(49\)th power of grade at least \(Z+49\sigma\) and \(R_7\) a
seventh power of grade at least \(Z+7C\). This follows by separating
the exponents of exact seven-part \(7\) and \(49\) in the binomial
expansion. Their carries disappear since \(E+Z-49C>1\).
The contribution of \(R_7\) vanishes by the first test. After
Cartier the seventh root of \(W_{49}\) has zero differential, so
integration by parts kills this term by the last test. The negative
sign of the potential in the phase leaves
\(\Res C_7(y_1)V\,d\log(1+\widehat Y)\) after Cartier and absolute
trace. This is \(-\Res\mathcal L(\widehat Y)d(C_7(y_1)V)\) at
the stated precision. The change of \eqref{hi:correction} cancels
it, the remaining terms gaining one extra \(C\).
See \supp{32}{\S27.2} for the carried ratios.
\end{proof}

\begin{lemma}[Stationary comparison for independent directions]\label{hi:independent}
With one low step retained, the corrected character gives the
stationary comparison on separated products, even when the
component grade lies below \(I\).
\end{lemma}

\begin{proof}
Apply Lemma~\ref{hi:correctedquotient} first at \(B_*\) and
then from \(I\) with
\(\sigma=.11C\). This gives the second adjustment of
\cite[Lemma~76.1]{II}. On a product take \(e\) just below
\((a-\Omega)/2=(\lambda-P)C/2\). Then
\(7e>H+1.37C\), \(49e>1-Z\) and \(e+C>\rho\) by \eqref{hi:prod}.
The norm reaches the actual character since
\[
 e+\Omega-f_A\ge(\lambda-3.10)C/2-o(1)>I .
\]
On the better of the two fields the derivative gains at least
\(\min(E,\Omega-f_A)\) and \((\lambda-2.20)/2>1+\lambda/7\).
Thus \eqref{hi:literal} holds on the product, even if \(e<I\).
The pullback uses the logarithmic norm error against the coefficient
differential, whose cost after adjustment is at most \(H+1.37C\),
and differential trace for \eqref{hi:correction}. The determinant
uses the unchanged earlier halves. The first insertion gain is
at least \((7\cdot4.45-10.2)/343>\rho+C+\eta\), so the added
phase has no positive powers of that parameter. With the actual
unit and prime values this gives the stationary comparison by
\supp{32}{\S28}.
\end{proof}

\subsection{Proper changes through the short interval}

\begin{lemma}[A proper entry of degree 343]\label{hi:properentry}
A proper degree-\(343\) entry with \(X\le10.2\) is an equality
and satisfies \(Z>.88,\ 1-y<.09\) before any decision on
boundary contact.
\end{lemma}

\begin{proof}
An order at most \(10.2\) at degree \(343\) cannot come from a
nonequality after degree \(49\) or seven, by the bounds
\(7(4.45-1.196)\) and \(49(1.995-1.2)\), respectively.
For a moving equality the height increases and the reflected
point decreases by the same amount, by \cite[(67.1)]{II}.
The proof of \eqref{hi:low} gives \(Z>.88\) through \(X=10.2\),
and \(1-y<.09\). Indeed in the saturated predecessor case
\(Z+H\ge.928425-(.928425-4.45/49)/57>.91373\).
Otherwise use \(.5845/7+2/343<.09\) for the loss.
Thus these estimates are valid before deciding whether there is
boundary contact.
\end{proof}

\begin{lemma}[The next proper determinant]
At the next equality the effective grade of the proper
determinant covers both the seventh and the forty-ninth
powers, including the mixed denominator term.
\end{lemma}

\begin{proof}
Write \(n\ge7d\) for the next equality degree, \(B\) for the last
proper height before it, \(J\) for the new height, \(\delta=B-J\),
\(Z'\) for the new index and \(c=Z'/n\). Then
\[
 Z'=Z+H-J-C+c-\epsilon,\quad
 0\le\epsilon\le(H-J)/(7d)<.005C,\quad
 c/C<.163,\quad H-B\le1.195C .
\]
If \(n=7d\) then \(B=H\). In the proper determinant of
\cite[(61.3)--(61.4)]{II} the effective grade \(q\) satisfies
\(q\ge(B-1/d)/2>(\lambda-2.332)C/2\) up to tolerance.
In particular \(7q>H+2C+\epsilon+\eta\) and
\(49q>\max(1-Z+7C,1-Z'+49c)\). At the mixed denominator term
use \(7q>J+8C+6c+\epsilon+\eta\). For \(\delta\le1/d\) this follows
from \(2.5(\lambda-2.332)>8+6\cdot.163+.005\).
For \(\delta>1/d\) use \(q\ge J/2+\delta-C\), which increases with
\(\delta\) at fixed \(B\). The positive insertion term gains the
drop before applying this estimate. These are the separate terms
of \supp{32}{\S30.2}.
\end{proof}

\begin{lemma}[Adjacent norms at degree 343]
The adjacent norm identity holds on entering and leaving
degree \(343\). For \(0<d\delta<1.45\) on exit it suffices
to correct the old norm alone.
\end{lemma}

\begin{proof}
In the adjacent norm when leaving \(343\) with \(d\delta\ge1.45\)
the varying norm calculation of \cite[\S63]{II} uses
\(dL>X/2-.102\) at the transported grade \(L\).
Indeed the excess over \(X/2\) is at least
\(-1.195/2+5\cdot1.45/14-1/49\) if \(B<H\), and is positive
if \(B=H\). In particular \(dL>X/7+2Z\) and \(7dL>X+8Z\).
For \(0<d\delta<1.45\) use \eqref{hi:correction} on the old
norm only, where its actual value is trivial. Let \(w'\) be the
different in \cite[(63.1)]{II} and take \(I\) just below
\(J/2-w'/n\), with \(w'/n\le c\). The tight test is
\[
 7I>J+8C+6c+\epsilon+\eta .
\]
For \(n\ge49d\) the limiting excess before \(\epsilon,\eta\) in
units of \(C\) is bounded below by
\[
 2.5(6.17-1.195-1.45/.88)-8-13/(49\cdot.88)>.0166.
\]
For \(n=7d\) omit \(1.195\) and replace \(49\) by seven, giving
excess greater than one. The remaining first-power difference
has the sign of the old term minus the new term after taking
its seventh root and differentiating. As in \eqref{hi:literal}
Cartier and integration by parts cancel the old term against the
correction in the denominator. For the other differentiated factor
use the derivative gain \(\delta(1-1/n)\) on the product. For the
full identity at the norm grade and at entry into degree \(343\)
see \supp{32}{\S31} and \supp{50}{\S5}.
The small margin at entry is
\[
 (5/14)6.17-16/7+(8/7)(4.45/49-6.17/343)>.00108 .
\]
\end{proof}

\begin{lemma}[Strictness at the boundary]\label{hi:properstrict}
On the same disk the adjacent norms have trivial correction,
and equality at the boundary contact is impossible.
\end{lemma}

\begin{proof}
On the same disk the adjacent grade of \cite[\S67.3]{II}
satisfies \(I_0>H/2-1.599C\). At \(i\) just below \(I_0\) one has
\(7i>H+2C+\eta\), \(49i>1-Z\), \(i+C>\rho+\eta\) and
\(7i>\rho+C+\eta\). Both norms reach their proper prescriptions
and the derivative bound from the different gives the last test
of \eqref{hi:literal}. The correction is trivial on both norms.
At the boundary displacement \(i'=s'-\Omega'\) one has
\(i'>H-3.57C\) and
\[
 di'>X-3.57Z>\max(Z+X/7,1+6X/d).
\]
The uncorrected weak quotient of \cite[(58.18)]{II} therefore
suffices. Trace duality gives a nontrivial value at exact contact,
contradicting agreement with the specified scalar there. This
proves the necessary strictness of the stops with the smaller
threshold, as in \supp{32}{\S32}.
\end{proof}

\begin{proposition}[The terminal comparison at a higher equality]
After the arithmetic tests, the terminal comparison holds for
\(d=7^r\ge343\) through \(X=2.6r+17\).
\end{proposition}

\begin{proof}
For \(r\ge4\) the thresholds of Proposition~\ref{hi:arith}
leave the ranges of Lemma~\ref{hi:dividing}. The same is true
for \(r=3,\ X\ge10.2\). Use Lemma~\ref{hi:dividingchoice} for
\(u_0\le b\) or \(dV>G\). In the complement use
Lemma~\ref{hi:highinitial} for \(r\ge4\) and
Lemmas~\ref{hi:highranges}--\ref{hi:highreturn} for \(r=3\).

In the short interval at \(343\) retain the direction supplied by
Lemma~\ref{hi:lowretained}. Lemma~\ref{hi:loworbit} gives the
matched comparison and the case of two low starts. For the
remaining independent start apply Lemma~\ref{hi:independent}
with the product estimates of Lemma~\ref{hi:lowproduct}.
Lemmas~\ref{hi:properentry}--\ref{hi:properstrict} justify
the proper changes in this interval. Thus the inducing towers
of \cite[\S\S67,73--75]{II} use the prescribed characters at
every proper stop and the actual factors at the terminal step.
\end{proof}

\section{Large final heights}\label{wide}

We use the notation of \S\ref{lastdata} and put $Y=dJ$, $u=1-s$.
In particular $d=7^r$, $m=7^k>D\ge d$, and $x=dH$. The bounds
in this section are in units $t=1$. We use the proper fields already
calibrated, with the two variations at each preceding height. All
strict inequalities below allow a sufficiently small loss for the
finitely many probes and partial fields.

\begin{proposition}[Large final heights]\label{wide:large}
For $r\ge2$ and $x>2.6r+17$ the scalar comparison holds for every
pair at the given attachment. There is no restriction on the number
of intervening degrees between $d$ and $D$.
\end{proposition}

\subsection{The preceding disk}\label{wide:old}
In this subsection suppose $x>2.6r+17$ and $u_0\le J/2$.

\begin{lemma}[Contacts at the derivative minimum]
At the derivative minimum the height loss is at most $1.196C$,
and the same contact estimates apply before and after variation.
\end{lemma}
\begin{proof}
The calibrated fields, including the unvaried one, satisfy
\begin{equation}\label{wide:cal}
 M\le1.196C,\quad Y>x-1.196>2.6r+15.804,\qquad
 \zeta_*<1.004C,\quad b_*<1.367C .
\end{equation}
By the contact sum, $\zeta_*\le C+M/(7d)$ up to tolerance, and
$6(b_*-C)\le C+(1+1/(7d))M$ if $b_*>C$, by the last cluster
of contacts.
\end{proof}

As in \cite[\S69.1]{II} let $g+\Theta$ bound the permutation
breaks and $s-\alpha$ bound the separating levels from below,
including the nonidentity components. Put $U=J-\Theta-\alpha$.
We also need a lower bound $B_0$ for $a-f$ on the aligned
nonidentity components of level $a$, and for $s-f$ at the old
probes and on the aligned field, with $f$ the corresponding
terminal different. For a matched path this uses $J-\max_L D_L$,
in the notation of \S\ref{mo:sec}.

\begin{lemma}[Partial paths with small initial displacement]
For $u_0\le b$, both partial losses, multiplied by the degree of
the last equality, are at most $1.04r+3.1$.
\end{lemma}
\begin{proof}
For $u_0\le b$ the bounds on partial paths are
\begin{equation}\label{wide:low}
 d(\Theta+\alpha)\le1.04r+3.1,\qquad
 d\max_L D_L\le1.04r+3.1 .
\end{equation}
For $P_i=\prod_{j=i}^n(1-7^{-j})^{-1}$
we have $P_i\le1.2$ and $\sum_i(P_i-1)\le1.2\cdot7/36<.234$.
After the low steps, with $n$ high steps left, the sum of the
increases in \eqref{mo:step} multiplied by $d$ is at most
\[
 (n+.234)\left(\min(1.004,7^{r-n})+
                       \frac{1.367}{7^{n+1}}\right).
\]
This follows by iterating \eqref{mo:first}, using $d\zeta<1.004$,
$w_L=m\zeta$ in a high step and $db<1.367$ for the incoming
low displacement. For $n=0$ there is no further increase. For $1\le n\le r$ the
displayed expression is at most
$1.032(r+.234)$, and for $n>r$ it is largest at $r+1$ and smaller.
The last term $d\mu_L/m$ is $<.24$ after subtracting $d\zeta$
from the corresponding product bound. At a low step it is at
most $db/7$. Including the initial $db$ and $d\zeta$ proves
\eqref{wide:low}. An independent high start in this interval costs
at most $d(7+1.2(k-1))/m\le1+1.2r/7$ in addition to $db$,
with $d(\mu_L/m+\zeta)\le1.2/7$. This also gives \eqref{wide:low}
for that start.
\end{proof}

\begin{lemma}[Uniform lower bounds]
On the preceding disk one may take both the working grade and
the lower bound for the available precision greater than $.42J$.
\end{lemma}
\begin{proof}
For $u_0\le J/2$ one has $U>.42J$, and one may take, up to
arbitrarily small loss,
\begin{equation}\label{wide:B}
 dB_0=\min\{Y-1.04r-3.1,\ Y/2-(r+.234)/7\}>.42Y .
\end{equation}
If $u_0>b$, use $\zeta=w/m$, $\mu_L/m+\zeta\le1.2/m$,
initial cost $u_0+7/m$ or $u_0$ in the matched case, and subsequent
cost $(k-1+.234)/m$. Thus
\[
 d(\Theta+\alpha)\le Y/2+1+(r+1.434)/7,\qquad
 d\max_L D_L\le Y/2+(r+.234)/7
\]
with the second assertion on the matched path. The old probes fit
since $b_*+\zeta_*<2.371C$.
To verify the two bounds substitute $Y=2.6r+15.804$ and compare
the affine functions at $r=2$ and their slopes. An independent
separation has $v=V\ge J/2$. After a match the separation has
at least the matched lower bound.
\end{proof}

\begin{lemma}[The ordinary prescription]
If $H>2.2/7$, one may take $I$ just above $(J+u)/7$ and use
the ordinary prescription.
\end{lemma}
\begin{proof}
If $H>2.2/7$, then $J>2/7$ by \eqref{wide:cal}. Use the ordinary
prescription with $I$ just above $(J+u)/7$. Since
$u\le(1-J)/7$, we have $I<.195J$ and $5I/2>u$.
The linear generator gives $\zeta_*\le u$ up to tolerance.
Thus $7I>\max(1-g,J+\zeta_*)$ and $B_0>2I$, as required for
the relative calculation.
\end{proof}

\begin{lemma}[The fixed prescription]
For $H\le2.2/7$ one may take $I=C+H/7+\varepsilon$.
With either prescription the two adjustment bounds
\eqref{mo:adjust} hold for $B_1$ just below $l$.
\end{lemma}
\begin{proof}
For $H\le2.2/7$ we necessarily have $d\ge343$ and $x>24.8$.
Take $I=C+H/7+\varepsilon$. Then
\[
 I<.195J,\quad dI>1+7H,\qquad
 7I>\max(J+2\zeta_*,H+2C).
\]
The absolute bounds for the fixed formula follow from
$Z\ge(6/7)(1-H)>7/12$ and $E\ge(6/7)Z$. Before the first
adjustment use $X_A(Z)\le C$ and $f-Z+C\le\Theta+M$ on the
terminal field $A$. The first intermediate power in
\supp{36}{\S3} requires
\[
 7U>H+\Theta+.196C+2\zeta+14C .
\]
Indeed $d\Theta\le Y-dU$ and $8dU>3.36Y>x+Y+16.204$.
Use $U>2C$ for the later powers and $dU>2dI>2+14H$ for
the last. For the adjustments take $B_1$ just below
$l=s-f-\zeta$. We have $l\ge U>2I$, $J-\zeta>J/2$ and
$X_A(\ell_N)<l+\zeta-2I$ by the permutation bound. These give
\eqref{mo:adjust} also on the ordinary interval.
\end{proof}

\begin{lemma}[Comparison on the preceding disk]
The comparison holds for $u_0\le J/2$.
\end{lemma}
\begin{proof}
On the ordinary interval the preceding inequalities suffice.
In the relative calculation on the fixed interval take $q_0$ with
\[
 \max\{I,2(H+2C-B_0)/5\}<q_0<
 \min\{2I,J/2,B_0-I,2B_0/3\}.
\]
For existence use $4I<J$, $B_0>2I$ and
\[
 3.5dB_0>x+2+2.5(1+x/7).
\]
For the last inequality insert \eqref{wide:B} and $Y>x-1.196$.
It holds at $r=3$, $x=24.8$, and along $x=2.6r+17$ the slopes
on the left are $3.5(2.6-1.04)$ and $3.5(1.3-1/7)$, both
larger than $2.6(1+2.5/7)$. Also $5I+B_0>7I>H+2C$.
Thus the lower bound is less than both $2I$ and $B_0-I$,
whose minimum is at most $2B_0/3$. Since $B_0\le J$ the two
tests of \supp{37}{\S1} follow. The bounds were taken at
every partial field, so Proposition~\ref{mo:result} applies.
\end{proof}

\subsection{An auxiliary criterion on the new disk}
Here we allow smaller $x$ as well. Use the calibrated fields and
products of \S\ref{mo:sec} and the direction and transitivity
hypotheses of \cite[\S69.3]{II}. For $d=49$ take $x\ge4.45$ with
a line predecessor or $X_1\ge2.99$, and for $d\ge343$ take
$x\ge7.5$.

\begin{lemma}[Range of the proper prescriptions]
The preceding height restrictions in \supp{51}{\S1} can be
replaced here by the proper comparisons already obtained. For
$d=49$, $x>22.2$ implies $X_1\ge2.99$ when applicable.
\end{lemma}
\begin{proof}
Those restrictions supply
the proper prescriptions and comparisons. Once these have been
obtained on the enlarged intervals of \S\ref{propersec}, the
calculations below use only the last contacts and \eqref{term2}.
For $d=49$ and $x>22.2$ the bound on $X_1$ when present already
follows from $x\le7X_1$.
\end{proof}

Suppose $u_0=\delta\ge J/2$ and $V=J-\delta>0$. Put
\[
 e=w/m,\quad w=g+e,\quad Z'=w+\delta=1-u-V+e,\quad
 c=Z'/m,\qquad a=s-\delta/m .
\]
Here $e<u$, $Z'<1$ and $E\ge(6/7)Z'$ by the high direction.
For this subsection $e$ denotes the indicated small number.

Put
\[
 Q_1=1.4k+15.4,\qquad Q_2=\max(1.4k+8.7,1.8k+3).
\]

\begin{proposition}[Comparison on the new disk]\label{wide:criterion}
For independent first changes it suffices that $q>Q_1$ or
$\tau>Q_2$. For matched first changes it suffices that $q>Q_2$.
\end{proposition}

\begin{lemma}[Excess and adjustment grades]
In each case of Proposition~\ref{wide:criterion} the first
adjustment grade can be chosen below every component contact
after subtraction of the different.
\end{lemma}
\begin{proof}
Take the following values up to arbitrarily small tolerances,
retaining both first directions in the last row.
\[
\begin{array}{@{}llll@{}}
 \toprule
 \text{Directions}&\text{Condition}&\Delta&U\\
 \midrule
 \text{Independent}& q>Q_1 &(k+6)c& V-(k+7)c\\
 \text{Matched}& q>Q_2 &(k-1+.234)c& V-(k+.45)c\\
 \text{Independent}& q\le Q_1,\ \tau>Q_2
       &(q-\tau+k-5/6)/m&(\tau-k-.25)/m\\
 \bottomrule
\end{array}
\]
The first row uses $49/8+k-2+7/6<k+6$ in the independent
estimate of \S\ref{mo:sec}. For the last row keep the first
excess $(q-\tau)/m$, followed by at most $(k-2+7/6)c$.
In the matched case the product sum above gives the asserted
$\Delta$, using $s-a_{ij}\le1.2c-e$ for the component levels
$a_{ij}$. The first row gives $V-U=\Delta+c$, the second
$V-U>\Delta+1.2c$ and the third $m(V-U-\Delta)=13/12>mc$.
Consequently for each terminal field $A$ of different $f$ the
contact and different calculation of \cite[\S69.3]{II} gives
\begin{equation}\label{wide:products}
 0\le\Lambda=f-Z'+c\le\Delta,\qquad
 l=s-f-e\ge U+2\delta/m,\qquad a_{ij}-\Omega_{ij}\ge U .
\end{equation}
Here $\Omega_{ij}$ is the different of that component. For example
$l=V-2e+c-\Lambda$, and $c-e=\delta/m$.
At a matched separation $v\ge V-\Delta>U$, and at an independent
one $v=V$. Thus the same grade in \eqref{wide:products} works for
all components of the product.
\end{proof}

\begin{lemma}[The common grade]
In all three rows the choice $I=I_H$ just below $U/2$ satisfies
\eqref{wide:grades} and the absolute and last-power tests.
\end{lemma}
\begin{proof}
Use the same grade $I=I_H$ just below $U/2$ in all three rows.
Then
\begin{equation}\label{wide:grades}
 mI_H>2+q/7,\quad 7I_H>V+14c,\quad
 7U>V+14c+\Delta,\quad 7I_H>U+e .
\end{equation}
Indeed the lower bounds on $mU$ in order are $q-k-7$,
$q-k-.45$ and $\tau-k-.25$. In the third row
$(Q_2-k-.25)/2\ge .2k+4.225>2+Q_1/7$.
They also give $mI_H>4$ in every row, which proves the remaining
inequalities with $\Delta<V$.

Use the ordinary prescription for $V>2.2/7$. Then $7I_H>1$
by $U\ge V-(k+7)(1-V+1/m)/m$ in the first two rows, while
the last has $V\le Q_1/m<.058$. Otherwise
\[
 Z'\ge(6/7)(1-V)>7/12,\qquad
 w+6\delta/7\ge(6/7)(1-V)>1/2 .
\]
Thus $E>1/2$. In addition
\[
 mI_H>\max\{7(1-E),7(1-Z')+1,7(1-w-6\delta/7)\}
\]
since $7u\le1-J$ and all three terms are at most
$2+7V\le2+q/7$. These are the absolute and last-power tests of
\supp{36}{\S4}.
\end{proof}

\begin{lemma}[The norm on the proper field]
The old norm reaches grade $L=I_H+6\delta/7>J/2$.
Thus the variations at the old half disappear.
\end{lemma}
\begin{proof}
Set $\lambda=6\delta/7$ and $L=I_H+\lambda$. We claim
\[
 L>J/2,\qquad 7I_H+2\lambda>J+b,\qquad b<\lambda .
\]
Indeed $L>V/7+6\delta/7$ and $7I_H+2\lambda>J+5\delta/7$.
The contact sum with excess $e$ gives
$db\le(1+1.196/6)Z+1/42<1.224$.
Hence $b<5J/14$ for $Y\ge6.304$. At $49$ the same bound follows
from $Z\le1-x/49$, $Y\ge x-1.196Z$ and $x\ge4.45$.
The old norm reaches $L$ by the relative contacts
$\ge\delta/m$ and $mI_H>4$. In particular the variations at the
old half disappear there. For $7I_H>1$ the two formulas are
literal. Otherwise the gain in the old coefficient is
$u-b+\lambda$. If $7L>1$, apply \cite[\S62]{II} with the carried
prime estimate $w+\lambda$ of \supp{33}{\S2}. Retaining
this estimate through the carry is needed for the derivative.
\end{proof}

\begin{lemma}[The old powers]
If $7L\le1$, the old powers satisfy \eqref{wide:oldpowers}.
The old norm gives the multiplier of \cite[(62.4)]{II} from degree
seven onward and literal traces in the first six degrees.
\end{lemma}
\begin{proof}
Suppose $7L\le1$. Then $H\le2.2/7$ by $L>J/2$ and
$M\le1.196C$. The bounds for the old powers are
\begin{equation}\label{wide:oldpowers}
\begin{aligned}
 7L&>H+2C,\quad 7^j(L-2C)>H\quad(1\le j<r-1),\\
 dL&>\max\{7(1-Z)+Z,7(1-E)\}.
\end{aligned}
\end{equation}
For $r\ge3$ use $dL>Y/2\ge(x-1.196)/2$, $x\ge7.5$.
This exceeds $x/7+2$ and $2+7H$. The latter bounds both
last terms. Also $7\lambda\ge3J>H+8C$ and
$d\lambda\ge3Y/7>1+7H+1/7$, which permit the coefficient
replacements through the last power.

For $r=2$ we have $m(V-U)\le k+7$, using
$Q_1-Q_2+.25\le6.95$ in the third row. Thus, up to a small loss,
\[
 dL\ge \frac{19}{28}Y-\frac{49(k+7)}{2m}
 \ge
 \begin{cases}
  19x/28-5/7 & (D=d),\\
  19(x-1.196)/28-11/98 &(D>d).
 \end{cases}
\]
In the first case $J=H$ and in the second $k\ge4$.
At $x=4.45$ these lower bounds exceed $2.30$ and $2.09$.
They exceed $(x+2)/7$, $7-6(.9239-x/49)$ and $1.60+3x/49$
there and thereafter by their slopes. Use $Z>.9239-x/49$ from
the preceding height, $6u<.60$ and $7(1-E)\le1+6u+6V$.
This proves \eqref{wide:oldpowers}, including invisibility of
the old differential. For the last coefficient retain $7I_H$
in the unit differential. Its test is
$49I_H+d\lambda>7(1-h_1)$ with $h_1=Z-C$, exactly the
first last-power bound in \eqref{wide:oldpowers}. There are no
intermediate powers for $r=2$.
The old norm therefore gives the multiplier of
\cite[(62.4)]{II} in degrees at least seven and literal traces
in the first six, by \supp{33}{\S2}.
\end{proof}

\begin{lemma}[Adjustment on the new disk]
The choice $B_1=U$ permits both adjustments. The second
adjustment stays on the new disk.
\end{lemma}
\begin{proof}
Use $B_1=U$ in \eqref{mo:adjust}. We have $7U>l+2e$,
$7I>U+e$ and $X_A(\ell_N)<c<U$. The preliminary coefficient
approximations use
\[
 h_j=Z'-7^{j-1}c,\qquad n_j=(u-e-7^{j-1}c-\Delta)_+ .
\]
The first test is $7U>V+14c+\Delta$, the later intermediate
ones follow from $U>2c$, and the last from \eqref{wide:grades}
and the absolute bounds above. On the old product the common
series supported on multiples of $m$ suffices for all approximants
since the rough approximation gains $u-e$. The last denominators
use $w+\lambda$ as above. This gives the first adjustment of
\S\ref{mo:coeff}. Internal contact at the provisional points follows
from the relative contacts over $N$, since a difference of smaller
valuation would be detected from $U$ on that component.
On the aligned field $f+U<a$ by the matched allowance.

Form the new prime monomial from $Q(\alpha_1)$ and the ground
prime as in \cite[\S76.4]{II}. A perturbation by a multiple
of $Q$ of weight $-ma+\xi$ gives different $\le Z'+\xi$
by the derivative gain $w+J$ of $Q$ and last weight $-ma+V$.
The old norms just proved give the prescribed comparison from
$I_H$. The second adjustment has grade at least
$-s+l-U\ge-s+2\delta/m>-a$, so it stays on the disk.
The switch to the appended equality uses $mV>Q_2>7.5$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{wide:criterion}]
On separated lines and at a matched identity with $v>2I$
use individual coefficients. At $v\le I$ on the matched field
use the same coefficient on both sides, since $I<J/2$ and all
nonidentity orders exceed $2I$. Finally for $I<v\le2I$ use
the relative choice with $B=a-f=V-\Lambda>U$.
In the fixed case
\[
 (5/2)I+B>4.5I>V+2c,\qquad (5/2)I+V>V+2c
\]
by $2.25(q-k-.45)>q+2$, a consequence of $q>1.8k+3$.
In the ordinary case $7I>1$ and $1-a=u+\delta/m<.15$.
For the last determinant retain $J-v$ as the actual gain and
give the parameter weight $-(V-v)$ only. The relation still
has gain $\delta$. With $i$ just below $v/2$ the derivative test
is $7i+V-v>V+2c$ in the fixed case. Restoring each positive
power gives the effective grade $i+V-v\ge V/2-\varepsilon$
at the switch. For an earlier ordinary prefix with $H>2.2/7$
use $7(i+J-v)\ge21J/4-o(1)>1$. The old probes are tested above
$I$, where their norms reach strictly beyond $J/2$.
Proposition~\ref{mo:result} now gives the three assertions.
\end{proof}

\subsection{The return}

\begin{lemma}[A sufficient condition for return]
Once the preceding disk has been treated, it suffices to fit two
exterior orders and the retained direction below the two cuts of
Proposition~\ref{rt:return}.
\end{lemma}
\begin{proof}
Suppose the comparison is known for $u_0\le J/2$. Put
$Q=\max(Q_1,Q_2)$. Then the remaining comparisons follow if
\begin{equation}\label{wide:enough}
 \begin{aligned}
 2(Q+1)+6Q_2+m b_0&<mJ,\qquad b_0<J/2,\\
 b_0&=\max\{b,(1-E)/\beta-w\}.
 \end{aligned}
\end{equation}
Proposition~\ref{wide:criterion} supplies the
remaining exterior $mv>Q$, since $q\ge mv$. In a pair left
over we can select the first member with $mR_0\le Q_2$,
where $R_0$ is its $R_i$. Indeed this follows from the matched
row or the row retaining both independent directions. The chosen
break is $j=w+J-R_0$.
Take $N_0$ just above $Q+1$ and $f_0$ just above
$w+b_0$. Then $N_0>mR_0+j$ since $j<1$, and
$2N_0+6mR_0+m(f_0-w)<mJ$. Thus $f_0<j$.
Also $f_0/D<f_0-w$ by $b\ge\ell_N/D$ from the contact sum.
These inequalities imply \eqref{rt:retconditions} with $R=mR_0$.
In particular the two consecutive orders can be taken strictly
above $Q+1$ by a sufficiently fine tame dilation. The comparison
used to put the remaining split label in the interval is exterior.
All its test members have the same attachment by the primitive
denominator and the strict bound on the order at $X$. Thus we have
used the exterior for pairs in the family, including when neither
member is the originally specified one.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{wide:large}]
The preceding disk was treated in \S\ref{wide:old}, so it remains
to verify \eqref{wide:enough}. By \eqref{wide:cal},
\[
 b/J<1.367/Y<.066,\qquad
 mJ>7^{k-r}(2.6r+15.804)\ge7(2.6k+13.204).
\]
The minimum in the second bound occurs at $k-r=1$.
As $E\ge\beta j$ and $w\ge(6/7)(1-J)$,
\[
 (1-E)/\beta-w\le-23/42+5J/7+R_0\le J/6+R_0 .
\]
For $J\le.6$ the first bound is negative since
$R_0\le Q_2/m<.038$. It suffices that
\[
 2(Q+1)+6Q_2<.934\cdot 7(2.6k+13.204).
\]
At $k=3$ the left side is $118.6$ and the right exceeds $137$.
The respective slopes are at most $14.4$ and more than $16.9$.
For $J>.6$ it suffices that $2(Q+1)+7Q_2<7^k/2$.
At three the left side is $131.5$, and it increases by at most
$16.2$ per step. The half bound for $b_0$ follows in both cases.
Apply Proposition~\ref{rt:return}.
\end{proof}

\section{The last comparison}
Use the notation of \S\ref{lastdata}. Until the proof of
Theorem~\ref{commonthm}, suppose that the last equality is in
degree seven. The final reference can have higher degree.
Here $C=(1-H)/7$. By Proposition~\ref{firstball} we may assume
\[
     H>1.999/7,\qquad H/C>2.79804,\qquad C<.1021 .
\]

\subsection{The two first directions}

\begin{definition}
For $H\le .320$ call a member \emph{exceptional} if none
of its cyclic inducing directions on an allowed preparation has
break $j$ satisfying
\begin{equation}\label{gooddir}
              \beta j<1-2H\qquad\text{or}\qquad \beta j\ge .501.
\end{equation}
\end{definition}

\begin{lemma}[Choice of the first directions]\label{goodpair}
Suppose $H\le .320$. The comparison holds if neither member is
exceptional. If a
first direction is common to the two members and one member is
exceptional, the different contributed by that direction exceeds
$3.6C$.
\end{lemma}
\begin{proof}
Let $\kappa$ be the first mark of the reference of degree seven.
For two nonexceptional members choose one direction on each side
satisfying \eqref{gooddir}. In the first case $j<1-H<\kappa$ and the ordinary comparison
with the line predecessor applies. In the second case $j\ge .5845$,
$R=7(1-j)\ge1-H$, and the upper order after changing the reference,
divided by seven, is at most
\[
          \max\{H,1-\beta j,1-\beta(1-H)\}\le .499 .
\]
For $j\le\kappa$ use the twist distance at most $j$. For $j\ge\kappa$
use convexity on $[\kappa,(6+H)/7]$, with endpoint bounds
$1-\beta\kappa$ and $(1+6H)/7$. Here $E\ge\beta\kappa>.582$.

Choose $.00047<f<.00048$ and put $w_0=\beta f$.
Writing $N$ for this upper order we have $2N<7(1-f)$ and
$N<7E$. With $H'=\beta R+N/7$ and $b'=1-N/7$ the four differences
\[
 6b'-H',\quad b'-(H'-\beta R),\quad 5(H'+b')-6R,\quad 6R-H'
\]
are bounded below respectively by $.014,.002,.014,1$ before the
losses $5w_0,\beta w_0,4w_0,5w_0$. This is the comparison of
\S\ref{rt:reference}, with the endpoint checks of
\supp{23}{\S\S3--4}. At an exterior order just below $R+j$
one uses $6j>R+j$ and $N/7<1/2$. For two ordinary directions use
the two restrictions, including the case of a tie. With one ordinary
direction its earlier identity holds also below $f$. For two changed
directions use the smaller of the two cutoffs. All the auxiliary
degrees through $49$ are at most $m/7$. The rank $m$ comparison
after the earlier change is available by \eqref{gain} or, on the open
half, by transfer. This use of \supp{22}{\S4} requires only the
current induction on $i$.

If a common first direction is retained and one
member is exceptional, then
\[
 1-2H\le\beta j<.501,\qquad j<.5845,\qquad
 \beta j/C\ge7(1-2H)/(1-H)\ge63/17.
\]
In particular the different on a partial field containing this
direction is greater than $3.6C$. The possibility $j=\ell_N$ is
excluded since $\ell_N\ge7C\ge.680$. If $u_0>b$, both directions
are high and have already been treated. For the endpoint bounds see \supp{52}{\S\S4--5}.
\end{proof}

\subsection{The preceding disk}

\begin{lemma}[The different before the last change]
A low initial sequence followed by at most one high change satisfies
the bounds for the preceding disk, whether or not there are
intermediate strict steps.
\end{lemma}
\begin{proof}
We explain the estimates on the passage to the field of a line.
Write $f_L$ for the normalized different of a low partial field $L$,
$Y$ for its last permutation break, and $X_N$ for the normalized
subgroup function of the old field. The excess $G$ in the partial
different satisfies
\[
          G\le f_L/7-6(Y-7X_N(Y))/49 .
\]
This follows by integrating the subgroup indices up to $Y$.
If $D=7$, $X_N(Y)=Y/7$ throughout the low interval. In the general
case separate $Y$ according as it reaches the beginning of the last
segment of slope $1/7$ or precedes it. On an entirely low path, with
terminal different $f$, put $V_1=f-g$. In the first case
$V_1\le C-23M/42$. With one final high change the corresponding
bound is $G+\zeta\le C-23M/42$. In the second case one has
$8G+\zeta\le C+M/6$. For example, in that case the bound for the
loss of precision and the bound for the sum of the two excesses are
\begin{align*}
 (293\zeta+43(C+M/6))/288&\le1.167C-.49M,\\
 (89\zeta+7(C+M/6))/48&\le2C-.91M.
\end{align*}
In the first case use $43(G+\zeta)/36$ and $2(G+\zeta)$,
respectively. The costs of two or more high changes are summed
geometrically. On an initially high path retain the absolute bound
$1.2/m$ for the first loss. On a partial path this is at most
$.0035(7C+H)$. The separate initial cost is needed when $H$ is
close to one. These estimates, with the indices of the two changes
of coefficient, are detailed in \supp{53}{\S4} and
\supp{25}{\S\S11--13}.
\end{proof}

\begin{lemma}[The two norm tests]\label{bothnorms}
For a matched first direction the norm tests on the preceding disk
suffice. For independent directions the remaining loss is controlled
by the transitive orbit of the last field.
\end{lemma}
\begin{proof}
We first bound the trace of a monomial in the norm.
At half grade $z=(a-\Omega)/2$, with $a$ the order of the argument,
$\Omega$ the different of the smaller field and $P$ the last
permutation break of the upper field, one uses
\[
 iz+\max(P-f-i(P-\Omega),0)\ \ge\
             \big(i(a-P)+P-f\big)/2 .
\]
For a monomial of degree $i$ in the conjugates, sum the multiplicities
over its orbit of size $n'$ under a positive ramification group.
The resulting vector is constant on each orbit of labels and is
nonzero on at least one. Thus $in'\ge X_A'/X_W'$ for the two
subgroup indices of the upper and lower fields. The trace from the
stabilizer gains at least the integral of
$\max(X_A'-iX_W',0)$. This proves the asserted estimate also on a
product of fields. For $a>P$ the test $7a-6P+f>2$ disposes of the
terms from degree seven on. To reach a prescribed grade $I$ one
compares $\min(7z,z+\Omega-f)$ with $I$. Requiring $z>I$ here
would omit some of the relative comparisons.

For $H>.320$ and $b<u_0\le J/2$ use the independent prescription
just above $(1-f)/7$ when it is required. The smallest surplus in
the norm test is at $H=.320$, $M=1.2C$ and $s_o-s=M/49$, where
it exceeds $.008$. For $u_0\le b$ the single high ending on an
independent path gives the two lower bounds
\[
             5H-14C+1.53M+4.8G,\qquad 5H-14C+.45M
\]
in the respective cases above. On the matched path use the retained
different. The two upper bounds on $\zeta/C$ obtained by intersection
of the affine bounds in $M/C$ are $.840$ and $.715$. The respective
costs are less than $11.4C$ and $11.84C$, both less than $5H-2C$.
For the entirely low ending write $a_A=7f-6P_A$, where $P_A$ is
the last permutation break on the final field. Denote by $T_1,T_2$
the surpluses in the two norm tests of \supp{25}{\S15}. On a
matched path either the earlier orbit contributes $6j/7>3.57C$
or transitivity gives $a_A\ge(1-7/m)j$. In the latter case
\[
  (T_1+T_2)/(2C)>-.0098-.35\cdot1.2+
              (48/49)3.70/(2\beta)-7/6>.51 .
\]
The first case uses the larger of $3.57C$ and $5M$ in $T_1$.
On an independent path put $h=u_0$. Then
\begin{equation}\label{twosurpluses}
       (3T_1+T_2)/4\ge5H-14C+.83M+a_A/4-7h/m .
\end{equation}
All these calculations use the first adjustment before the norm
estimate. In particular the lower bound $w$ for the different is
available up to the prescribed tolerance.
\end{proof}

\subsection{A small displacement}

Assume the first directions are independent and write $h=u_0$.

\begin{lemma}[The seventh derivative]
If $h\ge .0013$, the upper correction on the reduced old argument
is trivial. The lower correction gives the same change of label
for the two comparisons.
\end{lemma}
\begin{proof}
By Lemma~\ref{bothnorms} we need only check the last orbit. The initial separation is preserved.
The induced member is scalar strictly above $s-h/m$, and the first
self-twist break is at least the inverse subgroup index at $h$.
Transitivity through $7h$ gives $a_A\ge(1-7/m)7h$. The right hand
side of \eqref{twosurpluses} is greater than
\[
       -.0098C+\big((1-7/343)7/4-7/343\big)h>.0011.
\]
For the old product the exceptional range of
\supp{25}{\S16} has $M<.011C$ and
$\min(V_1,\zeta)>.994C$. Now $a_A>.085C$. Write $b_A=P_A-f$
and let $q_0$ denote the largest excess among the nonidentity
differences of the terminal roots. The mixed contact estimate gives
\[
     6b_A=f-a_A<6.926C,\qquad
     q_0\le\max(b_A/7,b_A-\zeta).
\]
The gain $t_7$ in the seventh derivative therefore satisfies
\[
 t_7\ge V_1-6q_0>
     \min(.994-6.926/7,\ .994+6\cdot .994-6.926)C>.004C.
\]
After extraction the grade divided by $C$ is at least
\[
 5\cdot2.79804-8-.011/49+7\cdot .004-7+.994-o(1)>.011 .
\]
Thus the upper correction is trivial on the reduced old argument.
For $D=7$ the monic $Q$ satisfies $Q^{[7]}=1$ and a reduced
argument $L$ has $L^{[7]}=0$. For larger $D$ keep the lower
correction of Lemma~\ref{oddlemma}. On the unreduced argument use
the quotient cancellation there before reduction. The mixed term
of the square is precisely the odd change of label, with the sign
for the dual argument. The even term is the same for both signs.
The details at both degrees are in \supp{53}{\S5}.
\end{proof}

\begin{lemma}[Displacement of an exceptional member]\label{moveex}
If $h<.0013$, each remaining exceptional member admits a
deformation through its inducing block which preserves the
separation and is nonexceptional away from the origin.
\end{lemma}
\begin{proof}
By the first norm test, the one-high estimate
and the old-product estimate, failure can remain only if
\[
               H\le2.801C,\qquad M<.03C,\qquad \zeta>.98C .
\]
In particular we are in the range of \eqref{gooddir}. On an
exceptional member every first direction satisfies
\[
     .49982<(7/6)(1-2\cdot2.801/9.801)\le j<.5845<7C\le\ell_N.
\]
Retain one such direction through the first adjustment. Two high
changes are excluded by $\zeta>.98C$. A single high ending gives
$G\le .023C$ and $f_L=g+G-6\zeta<.18C$, contrary to
$f_L\ge\beta j$. On the entirely low path $f\ge w-o(1)$ and its
last break $Y\ge6C$ satisfies
\[
        Y-7X_N(Y)\le(7/6)(M+6(C-\zeta))+o(1)<.18C .
\]
Before the last orbit of size seven the slope of $X_N$ is at most
$1/49$. Consequently the last segment has begun before $Y$,
$a_N=7w-6\ell_N<.19C$ and the whole interval of the chosen $j$ is
interior to it. For $D=7$ take $a_N=0$. At an interior point the
subgroup on the old field maps onto the cyclic quotient, since its
orbits are unchanged immediately above the point. We obtain
\begin{equation}\label{mu7}
         \mu=m(s-v_X)=(j-a_N)/7>
                     (.49982-.19\cdot .1021)/7>.06862 .
\end{equation}

Let $P$ be the actual inducing block of rank $n=m/7\ge49$ and put
$S=7s-6j$. Since $C\ge1/9.801$, $S<3.287$. Choose
\[
       .0013<d'<.0014,\qquad A'=S-d'/n,
       \qquad n^2A'\text{ integral and prime to seven}
\]
on the refined grid. The primitive weight $nDS$ is prime to seven.
For $n=D$ use the strictly higher smaller witness of
\supp{35}{\S3}. We have $v_P<A'<S-h/n$, by
$n(S-v_P)\ge\mu$ and $d'>h$. Vary this block as in
\S\ref{mo:sec}. The scalar at $s$ and the fixed separation persist.
If a changed member at a nonzero parameter were exceptional, its
block $P_z$ would again satisfy \eqref{mu7}. The first mark of
$P\otimes P_z^\vee$ would then be
\[
 n^2\big(A'-\max(v_P,v_{P_z})\big)>
       n(.06862-.0014)\ge3.29378>S>A',
\]
which exceeds its only break. Hence all the changed members at
nonzero parameters admit a direction in \eqref{gooddir}. Move the
exceptional members separately. For each nonzero choice on the first
side specialize the second side first, and then the first side.
Bounded specialization uses only the comparisons on proper blocks
and the strict rows. This finishes the preceding disk, including the
case $D=7$ and the cases with intervening strict inequalities.
\end{proof}

\subsection{The last high directions}

We now assume $H>.320$ and $u_0>J/2$. The order $q$ and
the smaller projective deficit $\tau$ are as in \S\ref{lastdata}.

\begin{lemma}[Direct comparisons on the last disk]\label{directhigh}
The direct comparisons cover the exterior. In every remaining
pair at least one first direction satisfies the smaller cut
of \eqref{highcuts}.
\end{lemma}
\begin{proof}
Put $\delta=u_0$ and write
\[
 U=1-s,\quad e=w/m,\quad z=w+\delta=1-U-V+e,\quad
 c=z/m,\quad\lambda=\beta\delta.
\]
Both directions are high. The bound $g\le7.2C$ gives $e<.022C$.
We have $J>.2034$, $U<.100$, $b<5J/14<\lambda$ and $E\ge\beta z$.
We use the following cuts, either row being allowed at a common
endpoint.
\begin{equation}\label{highcuts}
 \begin{array}{ccrr}
 \toprule
 k&H&Q&T\\ \midrule
 3&[.320,.340]&14.10&7.65\\
 3&[.340,.400]&14.50&8.50\\
 3&[.400,1]&16&10\\
 \ge4&[.320,1]&2k+14&2k+6\\ \bottomrule
 \end{array}
\end{equation}
The direct cases, in order, are independent changes with $q\ge Q$,
a matched change with $q\ge T$, and independent changes with $q\le Q$
and $\tau\ge T$, retaining the first directions. We verify the
precision in these three cases.

Put $P=7(k-2)/8+7/6$, $K=49/8+P$. Set
\[
 (F_0,S_0)=
 \begin{cases}
 (343/288,637/288)&k=3,\\
 (6/5,k-1+7/30)&k\ge4 .
 \end{cases}
\]
In the first case subgroup inversion gives first cost $49z/8$ and
the later costs have sum at most $Pz$. In the second case the
products begin in degree $m/7$ and the bounds for the maximum and
sum are $F_0z,S_0z$. When retaining a direction we must take the
larger of its first break and six sevenths of that break plus one
seventh of the subsequent bound. Thus in order the costs $D_0$ in
the bound $z+D_0/m$ for the permutation breaks are
\[
              Kz,\qquad S_0z,\qquad
             \max\{q-T,\beta(q-T)+Pz\}.
\]
Write $W=q-D_0-Fz$, where $F=F_0$ in the second case and $F=1$
otherwise. These are the bounds of \supp{54}{\S5} on the
actual factors of the old products. The relative contacts are at
least $\delta/m$. One uses the incoming threshold on a partial
field before adding the next term.

Suppose $V\le .320$. Take $mI=i_0$ just below $W/2$ and
$mI_H=h_0$ just below $W/2+\delta$, and $2I<U_1<W/m$ with
$U_1$ sufficiently close to $W/m$. The required inequalities are
\begin{equation}\label{newgrades}
\begin{aligned}
 i_0&>q/7+z,& h_0&>q/7+z+\max(z/7,\delta),\\
 7W&>q+14z+D_0,& h_0&>7(1-E),\\
 i_0&>7(1-z),& h_0&>7(1-z)+\max(z/7,\delta),\\
 W&>7(1-z)+1,& (9/4)W&>q+2z\quad\text{in the matched case}.
\end{aligned}
\end{equation}
To check the first line at $k=3$, use the two endpoints $H_-,H_+$
of each interval. We may take
\[
 z\le1-(1-H_+)/7+.003-q/343,\qquad
 \delta\ge H_- -1.2(1-H_-)/7-q/343 .
\]
For the three columns the minima of the resulting bounds for
$W/2-q/7-z$ occur respectively at $Q,T,Q$. Lower bounds in the
order of \eqref{highcuts} are
\[
  \begin{array}{c|ccc}
   H_- &\text{independent}&\text{matched}&\text{retained}\\\hline
   .320&.1915&.3376&.0843\\
   .340&.2930&.6247&.4013\\
   .400&.3746&.9406&.7320
  \end{array}
\]
Indeed the second term in the maximum on the retained branch
dominates since $q-T\le6.45<7(49/24)z$. The slopes in the first
two columns are positive and that in the last is negative, also
after adding $\delta-z/7$. At the respective endpoints
$\delta>z/7$. The margins in the tests on $7W$ and $(9/4)W$
exceed $7.98$ and $1.003$. For the absolute tests use $z>.841$,
$W>4.63$ through $q=20$, and $z>.582$, $W>10$ above it. For
$k\ge4$ use $z\le1$ in the costs. At $k=4$ the matched bound is
$W\ge14-3-7/30-1.2>9.56$ and the independent bounds give
\[
 W\ge22-\max\{49/8+35/12,8,48/7+35/12\}-1>11.22 .
\]
The bounds increase with $k$ at the required rates. For the absolute
tests use $7U\le1-J$ and $J\ge2V$, whence
$z\ge(6-5V)/7>.628$. See \supp{25}{\S19} for the individual
substitutions.

On the old field put $L=I_H+\lambda$. We have $L>J/2$ and
$7I_H+2\lambda>J+5\delta/7>J+b$. If $7L\le1$, the bound
$(q-W)/m<.027$ gives $J<.231$, $M>.089$, $V<.116$.
In particular $D\ge49$. Here $w>.669$, $w-6b>.445$, $E>.672$.
Apply the calculation of \supp{33}{\S6} with
$1-E<.328<.445$, $7L>.86$ and $E+7\lambda\ge E+3J>1$.
Outside the multiples of $49$ there is no carry. At the multiples
of $49$ a varying positive index prime to seven costs two powers of
seven. This gives the required incoming norm also in this case.
For $D=7$ use the reduced degree-seven calculation of
\supp{55}{\S2}.

At the first adjustment use the bound on $7W$. At the second,
test against $RI_H$ and $7RI_H$ separately for each remaining
degree $R\ge7$. The excesses required over $V$ are
$Rc+\max(Rc/7,R\delta/m)$ and $2Rc$, respectively. These follow
from \eqref{newgrades}. At the earlier half use
$7J/2+48z/49>1$ and $7J/2+g>1$, and at the determinant use
$21J/4>1$. The matched relative tests follow from the last
inequality in \eqref{newgrades}. Only the individual comparisons
use $I_H$ on the old field. For $V>.320$ we have $U_1>V-.027$,
and the ordinary choice $I=.24U_1$, $I_H$ just below $U_1/2$
suffices. This proves the three direct comparisons by
Proposition~\ref{mo:result}, with the norm and determinant tests
of \supp{53}{\S6}.

Since $q\ge mv$, every exterior pair is included. A pair outside
these three cases satisfies $q<Q$. For a matched change one has
$\tau\le q<T$, and for independent changes the third case fails
only if $\tau<T$.
\end{proof}

\subsection{The two remaining orders}

\begin{lemma}[The two orders for the return]\label{lastreturn}
In every case left by Lemma~\ref{directhigh}, two consecutive
exterior orders can be chosen so that the return applies.
\end{lemma}
\begin{proof}
Use $Q,T$ from \eqref{highcuts} and the direction of smaller
deficit. We check the room for Proposition~\ref{rt:return}. The exterior
$mv>Q$ is covered since $q\ge mv$. Of the remaining pairs each
requiring a return has a direction with $R=mR_i\le T$ and
$j=w+J-R/m$. Choose $f_0$ just above $\max\{\ell_N,(1-E)/\beta\}$.
At the endpoint $\ell_N$,
\[
              L_X+6f_0=m(J-b)+7\ell_N .
\]
For $k=3$ and $D=49$ there is only one intervening strict step,
of index $7M$, so $6b\le w-6M$ and $M\le(1.2-1/7)C$. For
$D=7$ use $M=0$, $b=C+e/6$. The resulting bounds, compared
with the required cuts, are
\[
\begin{array}{c|rrr}
 H_-&D=49&D=7&2Q+6T\\ \hline
 .320&75.207&81.077&74.10\\
 .340&83.083&88.781&80\\
 .400&106.712&111.892&92
\end{array}
\]
For $k\ge4$ use
$m(J-b)\ge7^k(.320-1.404\cdot .680/7)>2Q+6T$.
At the other endpoint
\[
       (1-E)/\beta-w\le -23/42+5J/7+R/m.
\]
For $J\le .6$ the right hand side is negative. Otherwise it is
at most $J/6+R/m$, and $2Q+7T<5mJ/6$ suffices. Consequently
$f_0/D<f_0-w<J/2$, $f_0<j<1$, $2Q<L_X$ and
$2Q+6T<L_X+6f_0$ as in \supp{53}{\S7}.
Since $Q>T+1$ we may choose $N_0$ just above $Q$ satisfying
\eqref{rt:retconditions}. Refine tamely to take consecutive
integral orders with both differences from $R$ prime to seven.
The same bounds cover $m/7=D$.
\end{proof}

\subsection{Completion at the common order}

\begin{theorem}[The common comparison]\label{commonthm}
Under the induction hypothesis of \S\ref{second}, the common
comparison holds at the current integer over every base field
and after every finite tame extension.
\end{theorem}

\begin{proof}
For $m=49$ this is Proposition~\ref{fn:common}. Take $m\ge343$.
First form the arithmetic list of \S\ref{orderarith}. The trials of
Propositions~\ref{firstball}, \ref{dk:result} and \ref{hi:arith}
use the actual directions and give \eqref{exclusions} whenever
the comparison has not already been obtained. These inequalities
are imposed only on the degrees visited. A failed test on one
member gives information on that member alone.

Choose the proper monics in order of increasing degree. At a stop
of degree $n$, the provisional height satisfies
$J'-H_h=n(s'-s_h)$. At a saturated arithmetic equality its field
index is $z_h-(J'-H_h)$. This is the lower bound on the quotient
of $nJ'$ by the provisional field index required in the contact
test of \S\ref{geo}. Perturbation gives mean $s'-\xi/n$ by the
completed degree $n\le m/7$ comparison, whereas boundary contact
would give a nontrivial trace at $s'$. Thus the stops are strict
at the required endpoints. The direction calculation now identifies
the actual indices. This order of the construction avoids assuming
saturation of an unconstructed coefficient field.

For the last equality the alternatives are as follows.
\begin{enumerate}
\item At $d=7$ use Lemmas~\ref{goodpair}--\ref{moveex} on the
preceding disk, and Lemmas~\ref{directhigh} and \ref{lastreturn}
for the remaining high directions.
\item At $d=49$ and $X_1<2.99$ use the transition of
\S\ref{dk:transition}. For a larger first order or a line
predecessor use Proposition~\ref{dk:result} through $x=22.2$.
\item At $d\ge343$ and $x\le2.6r+17$ use \S\ref{hi:terminal},
including the further trials through $x=10.2$ at $d=343$.
\item For $d\ge49$ and $x>2.6r+17$ on the remaining paths use
\S\ref{wide}. Here the larger working order is taken above
$\max(Q_1,Q_2)+1$, also when $Q_2>Q_1$.
\end{enumerate}
The operations at each partial field are those of \S\ref{mo:sec}.
Use the two variations and specialize in reverse order. At a
coincident monic the ordered off-diagonal quadratic terms cancel
in opposite pairs. The derivative in the identity component
changes the additive scale to the projected one. This is the last
part of the proof of Proposition~\ref{mo:result}.

We specify the quantifier in the returns used here. For a fixed
attachment all comparisons in the exterior must be made before
using two orders in that exterior. This includes products neither
of whose entries is the original $X$. By Lemma~\ref{uniform} each
entry strictly inside the attachment has the same scalar at $s$,
the same minimized slope and the same integer. Their mutual order
is measured from the same $A_X$. Fix the proper fields through the
coefficients deciding the exterior bound, and then choose the last
derivative tolerance for the finite set of probes required for
the pair. The direct comparisons and the earlier comparisons
therefore apply to every product required in the return. The
separate two cuts in \S\ref{dk:block} are used in this order as
well. See \supp{56}{\S\S4--6} and
\supp{52}{\S\S2--3, 9}. Proposition~\ref{rt:return}
finishes the comparison wherever a return remains.
\end{proof}

\part{Comparison at different orders and conclusion}

\section{Comparison at different orders}\label{different}

We retain the hypotheses of \S\ref{second}. Fix a first member $X$
of degree $m$ with $i_F(X)=i$. By Propositions~\ref{linethm}
and~\ref{nonscalar} it remains to consider a nonlinear primitive
test $T$ of $X$ with scalar disagreement at $s$. Let $W$ be a
primitive test of $T$. Put
\[
 D=\dim T,\quad e=\dim W,\quad q=m/D,\quad Q=D/e,\quad
 x=s(T,W),\quad B=B_T,\quad g=a_T(X).
\]
In particular $x>s$, $g=D^2s-A_T$, $B=D^2x-A_T$,
$0<g<B$, $7\nmid qg$ and $7\nmid B$.
We use the common comparison of Theorem~\ref{commonthm} at the
current integer, allowing all mutual Swan conductors.

\begin{proposition}[Comparison at all orders]\label{hist:all}
For every totally wild $Y$ of degree $m$ the pair $X,Y$ satisfies
\eqref{eps}. No condition on the primitive tests of $Y$ is required.
\end{proposition}

Write $l=a_T(Y)$.

\begin{lemma}[Coincident orders]
If $l=g$, the common comparison applies.
\end{lemma}
\begin{proof}
The last disagreement of $Y,T$ is
$s$ by strict increase of the commutant integral, and the scalar
of $T$ above $s$ occurs throughout $Y$ there. Moreover
$S_F(Y,T)=S_F(X,T)$ is prime to seven.
\end{proof}

\subsection{A smaller witness for the tame argument}

\begin{lemma}[Additivity of tame initials]
For three entries agreeing after normalization above one
grade, the oriented tame initials at that grade are additive.
\end{lemma}
\begin{proof}
First normalize to finite order. Suppose three entries $X_j$ of
degrees $d_j$ dividing a power $M$ of seven have the same normalized
restriction strictly above a positive grade $s_0$. For a pair
separating there let $b_{ij}$ be the initial of the argument of
inverse tame variation raised to $M^2/(d_i d_j)$, and set
$b_{ij}=0$ for a pair still agreeing at the grade. Then
\begin{equation}\label{hist:add}
 b_{ij}+b_{jk}=b_{ik}.
\end{equation}
Indeed pass to a common totally wild finite preparation as in
\cite[Lemma~51.1]{II}, using the trace additive character. After
repetition to degree $M^2$, the parts without invariants just above
$s_0$ have the same initial. On the invariants the weights of the
elementary abelian quotient at $s_0$ form a translate
$\xi_i-\xi_j+A$, where $A$ stabilizes one fixed normalized
restriction under twisting. To see this, a weight in the Hom
space gives an intertwiner after a twist. All conjugates have the
same weight since the commutators are strictly above $s_0$.
Transitivity and equal multiplicities on the next subgroup give
a common multiplicity after repetition which is a power of seven.
The last unit pairing gives an additive injection $\alpha$ of
the weight group into one homogeneous component. The polynomial
\[
 L(Z)=\prod_{\eta\in A}(Z+\alpha(\eta))
\]
is additive, since adjoining one generator with image $a$ replaces
$L$ by $L^7-L(a)^6L$. Thus, up to the common initial, $b_{ij}$
is a seven-power of $L(\alpha(\xi_i)-\alpha(\xi_j))$, including
the zero case. Graded injection proves \eqref{hist:add} on the
original field.
\end{proof}

\begin{lemma}[Reduction to primary values]
If $l\ne g$, the strict comparisons against $T$ determine the
exponent and tame argument of the pair $X,Y$.
\end{lemma}
\begin{proof}
With $M=m$ the two strict comparisons against $T$ now give the
oriented initial at the larger disagreement when $l\ne g$.
The corresponding split separation has the same difference by
\cite[Corollary~6.9]{II}. This determines the exponent and the
class of the argument modulo principal units, as in
\cite[Corollary~51.2]{II}. With the matched centers it therefore
suffices to compare primary central values by \cite[Theorem~12.2]{II}.
We restore scale and unramified twists at the end.
\end{proof}

\subsection{The exterior comparison}\label{hist:exterior}
After a preparation prime to seven choose a cyclic inducing
extension $K/F$ of degree seven with character $\epsilon$ and
break $k$. Here any actual inducing step as in \S\ref{st:sec}
will do. Use $I,R$ there, with the translating line restored in
each induction. Put
\[
 \begin{gathered}
 X=IC,\quad V=RT,\quad R_0=6k,\quad c=a_T(T\epsilon),\quad
 r=a_W(W\epsilon),\\
 \ell=B-\max(0,Qr-c),\qquad A=7\ell-6c,\qquad v_0=7g-6c.
 \end{gathered}
\]
By \eqref{st:step} and the adjoint formula,
\[
 k<s,\quad A_V=7A_T-D^2 R_0+6c,\quad B_V=A,\quad
 a_V(C)=v_0,\quad 0<c<g<\ell\le B .
\]
Here $\ell$ is integral and $7\nmid c$. Denote the primitive
predecessor of $V$ in \cite[Proposition~31.1]{II} by $Z$.

\begin{lemma}[The exterior probes]
On two separated intervals the nonlinear probes may be taken
in the last two slots, and the line probes at two odd orders
differing by two grades.
\end{lemma}
\begin{proof}
By a probe we mean one of the entries with its allowed character
variations in \cite[\S34.1]{II}. Use finite lists, separating
the order intervals before tame refinement. At a nonlinear last
cut $B'$ the last two slots have residues $2B',3B'$ modulo seven.
The required congruences modulo the reference degree and odd
parity can be imposed on a fine grid. At a line a sufficiently fine tame grid
contains two successive odd orders in the required interval.
\end{proof}

\begin{lemma}[Exterior probes in smaller degrees]
If $q>7$ and $l\ne g$, both interpolation steps use
auxiliary inductions of degree at most $m/7$.
\end{lemma}
\begin{proof}
For $q>7$ use orders $u$ near $g$ in $(c,\ell)$ and
$w=7u-6c$ over $V$. The restricted opponent orders are $7l-6c$
if $l>c$ and at most $c$ otherwise, by conjugacy and the cyclic
mean formula. The two slots at $V$ give $w\equiv2c,3c\bmod 7$
since $A\equiv c$. Thus
\[
 7(A_T+u)=7A_T+w+6c
\]
is a unit modulo seven. Even for $D=7$ and $W$ a line use
the last proper slot at $V$, restoring the translating line
before induction. The normalized Swan against $T$ is close
to $s$ and above $k$ and $v_T$. The corresponding restricted value
is above $v_V$. Scalarity gives a single break and the denominator
gives pure induction in degree $7D\le m/7$. Use the two orderings
of \cite[Proposition~34.4 and the calculation following it]{II},
\[
 g<I_1<I_2<l\qquad\text{or}\qquad l<I_2<I_1<g ,
\]
with induced probes in $I_1$ and upper columns in $I_2$.
In the first the exact signed multiplicity is $q/7$, so the
reversed relation has degree zero. In the second the valuations
are $q(A_T+g)$ and $7(A_T+u)$, the latter a unit modulo seven.
\end{proof}

\begin{lemma}[Interpolation at the preceding reference]
Suppose $q=7$, $\ell<B$. Put $Y_0=IZ$ and $L=a_{Y_0}(Y)$.
If $L\ne\ell$, the exterior interpolation at $Y_0$ has exact
valuation relation with source exponent prime to seven.
\end{lemma}
\begin{proof}
Put
\[
 N=D/7=\dim Z,\qquad d=B-Qr,\qquad
 a=d+c/7,\qquad b=d+Qr/7 .
\]
Then $d>0$, $d<a<b\le B_Z$, $\ell=d+c$ and $A=7a$.
In fact $r\le J_W(k)<B/Q$, and the paired endpoint identity
gives $J_Z(7x-R_0)=b$. The denominator at the comparison with
$RW$ excludes a closer smaller test. A line has infinite cut.
The nonidentity conjugate orders of the restored $Z$ are all $d$
by the adjoint formula, and the source order at $Z$ is $a$.
The entry $Y_0$ continues the scalar at $x$ and has
$A_{Y_0}=A_T$, $a_T(Y_0)=\ell$. Explicitly the paired
endpoint and adjoint calculations give
\[
 A_Z=N^2(7x-R_0)-b,\qquad A_T=7A_Z+DN R_0+6d .
\]
Thus $L\ne\ell$ gives
$l=\max(L,\ell)>g$, and $l>\ell$ gives $L=l$.

A lower probe of order $w$ near $a$ in $(d,b)$ retains the scalar
at $7x-R_0$ and induces purely in degree $D$ at order $7w-6d$
over $Y_0$. For an upper column $U$ of degree $d_U$ and order
$L_1$ over $Y_0$ the lower mean is
\[
 \frac{N}{d_U} S_K(RU,Z)-A_Z
 =\frac{A_T+L_1}{7}-N^2R_0-A_Z=a+\frac{L_1-\ell}{7}.
\]
If one lower order exceeds $d$ all equal this mean. Otherwise
all are at most $d$. This separates the intervals in both orderings
around $\ell$, including for a reducible restriction.

For $N>1$ take the slots $2B_Z,3B_Z$ modulo seven at $Z$.
At least one makes $D_w=A_Z+N^2R_0+w$ a unit modulo seven.
For $N=1$ translate by the inducing line. Now $r=k$, $b=d+k$,
and in $d<w<d+k$ the perturbation of a conjugate quotient has
order at most $\max(0,w-k)<d$. Use the two odd orders differing
by two in this interval. One makes $R_0+w$ a unit. In this line
calculation keep both the uniformizer and the unit contributions
to the degree character of \cite[Proposition~34.1]{II}.

Take the two orderings $\ell<I_1<I_2<L$ or $L<I_2<I_1<\ell$,
using $7w-6d\in I_1$ and the upper columns in $I_2$.
In the first ordering the signed multiplicity is seven. In the
second, the actual exponents are $7(A_T+\ell)$ and $7D_w$.
Choose a row with unit $D_*$. Fix the finite list and let $7^j$
annihilate the original primary values of this row. Add one
unramified translate of order $7^{j+1}$. The valuation congruence
obtained by testing this translate is divisible by seven.
Divide that congruence by seven, raise the character relation to
$D_*$ and add a multiple of $7^j$ copies of the distinguished row.
Indeed if the defect after division is $7^j b_0$, multiplication
by $D_*$ makes the defect $7^j b_0 D_*$, removed by these copies.
This gives the exact equation
\begin{equation}\label{hist:val}
 \sum_w n_wD_w=D_*(A_T+\ell)
\end{equation}
with source exponent $D_*$ prime to seven. The initial integral
relations come from the finite duality argument of
\cite[\S34.6]{II}, approximating the seven-adic kernel by integral
relations after Smith reduction. The characters still occur with
their full signed multiplicities. In particular the division in
\eqref{hist:val} extracts no root of a character value.
\end{proof}

\begin{lemma}[The exterior comparison]\label{hist:outside}
The comparison holds in the following two cases.
\begin{enumerate}
\item $q>7$ and $l\ne g$.
\item $q=7$, $\ell<B$ and $L=a_{Y_0}(Y)\ne\ell$ for $Y_0=IZ$.
This includes $l>\ell$.
\end{enumerate}
\end{lemma}
\begin{proof}
The two preceding lemmas give the insertions of \cite[Proposition~51.3]{II} with the
slots as in \supp{57}{\S3}. If the final insertion is at
or beyond $B$, the comparison uses the unchanged earlier prefix,
whose gain at an earlier departure $m'$ is $m'-s_0/2>m'/2$
for the later order $s_0<m'$. In both cases the upper columns
and auxiliary inductions have smaller degree. On $K$ the
restriction of $Y$ if pure of degree $m$ is paired only with a
smaller block or probe. For a split restriction multiply the
factors, and for a transitive orbit take the full induced factor
over the unramified orbit field, with norm on its argument and
trace on the phase.
\end{proof}

\subsection{Reduction to two positions}

\begin{lemma}[The two interior positions]
For $q=7$ and $l<B$, after the nonscalar case the entries
either admit a common reference or their references separate at
an integral order greater than both primitive orders.
\end{lemma}
\begin{proof}
Suppose henceforth $q=7$. For $l<B$ take a primitive test $T'$
of $Y$. Its normalized distance from $Y$ is at most that of
$T$, strictly below $x$. Thus $T'$ retains the scalar at $x$
and has the same disagreement with $W$ there. The denominator
$De$ forces $D\mid\dim T'$, hence $\dim T'=D$ since $m/7=D$.
It follows that $A_{T'}=A_T$, $B_{T'}=B$. If $Y,T'$ have
nonscalar common restriction above their disagreement, apply
Proposition~\ref{nonscalar} with members interchanged and the
functional equation. Otherwise put
\[
 g'=a_{T'}(Y),\qquad h=S_F(T,T')-A_T .
\]
Both $g$ and $g'$ have reduced denominator seven, while $h$ is
integral. If $h<\max(g,g')$, retain the reference of the smaller
order. Agreement of the two references at the larger disagreement
preserves its scalar primitive comparison. This gives one reference
for the two members. If $h>\max(g,g')$, then $l=h$ and we have
an integral separation. The only remaining possibility for $l\ge B$
is $\ell=B$, by Lemma~\ref{hist:outside}.
\end{proof}

\subsection{Motion with a fixed opponent}\label{hist:motion}
Orient the one-reference case with $g<l<B$, choosing the
inducing step for the member of smaller order. Since $7l$ is a
unit the equality $l=\ell$ is impossible, and $l>\ell$ has
already been treated. Set $u=l$ in the remaining case. We give
the construction also for
\[
 g<u<\min(l,\ell),\qquad 7u\text{ integral and prime to seven},
\]
where the opponent can be arbitrary of order $l<B$. In this
second version we shall deduce the comparison at zero from those
at the nonzero parameters.

\begin{lemma}[A motion at a prescribed order]
There is a family $X_z$ with $X_0=X$ and with scalar primitive
comparison against $T$ at order $u$ for $z\ne0$.
\end{lemma}
\begin{proof}
Let $f,G,P$ be the chosen monics of the split partners of
$T,V,C$. Work over fixed tame grids followed by unramified
enlargements of degrees prime to seven. With brackets for residue
lifts, put
\begin{equation}\label{hist:motionformula}
 v=7u-6c,\qquad P_z=P+[z]H,\qquad \nu(H(\widehat V))=-A_V-v
\end{equation}
in the low basis of $G$ and in degree-$D$ units. We have
$v_0<v<A$ and $A_V+v\equiv 7u\bmod 7$. Use the inverse
in degree $D$ to obtain $C_z$, taking the divided character
prescription near $v/2$ with the existing character at zero.
It is available there since $v_0<v$. For $z\ne0$, $X_z=IC_z$
has a scalar primitive comparison with $T$ at $u$. Indeed
\[
 S_F(X_z,T)=A_V+v+D^2R_0=7(A_T+u).
\]
There is a single break above the original scalar threshold and
the numerator has the required denominator property.
\end{proof}

Use $f,G,P,H$ and $P_z$ from \eqref{hist:motionformula}.
Bounded degree refers to the degree of the residue digits
in coordinates over $\F_7$, for a fixed precision independently
of the final residue dimension, as in \cite[Lemma~35.2]{II}.

\begin{lemma}[Recovery of the monic]\label{hist:recover}
The partner of $X_z$ admits a monic $F_z$ with bounded-degree
digits, the prescribed monic at zero and a single initial
variation proportional to $z^7$.
\end{lemma}
\begin{proof}
We show that the initial at $u$ is $f^7+[\xi z^7]H_0$ in one
fixed low line, $\xi\ne0$. The same calculation applies starting
with $G$, or with the restricted reference of another continuation
of the same twist distance. At the corresponding origin take the
product of the seven twists.
Choose $\beta_0,\beta$ with
\[
 \begin{gathered}
 u/2<\beta_0<\beta<\min(\ell/2,v/2),\qquad
 7\beta-6c<v/2<7(u-\beta),\\
 3(u-\beta)>u,\qquad 2(u-\beta)+B>2u,\qquad
 u-\beta>\max(g,c)/2 .
 \end{gathered}
\]
At $\beta=u/2$ the two middle bounds about $v/2$ both have
surplus $3c$. Take a degree-$D$ test at $u<j<\ell$ with
$7(j-u)<\beta-\beta_0$ and denominator greater than seven
over the parameter grid. Its restriction has order $7j-6c<A$,
and the two adjoints give twist distance $c$. A variation of
order $t<\beta$ has restricted order at most
\[
 t+6\max(t,c)-6c=\max(t,7t-6c)<v/2 .
\]
This includes the unshifted summand. The two restricted tests
can therefore use the same field. Take the quotient of the
opposite variations and divide by the corresponding quotient at
zero. The lower argument is the principal ratio $P_z/P$ evaluated
at the fixed test. The scale determinant cancels.

On the upper side the same quotient reads the square of the
test character on $F_z/F_0$ at its coefficient, up to orientation.
Indeed for a test $f+E$ the term $E$ dominates on the source
and $(-E)^7$ on the test. An increment gains $j-t$ and the last
preceding reduction gains a further $B-j$. The determinants at
the first zero and their first derivatives cancel by elimination.
The quadratic contribution is even and the higher terms vanish
by the displayed inequalities. The argument at zero uses the
orders $g$, or $0,c$ on the twists. This is the exterior form of
\cite[(35.3), Lemma~51.4]{II}. Squaring is invertible on primary
values. Character separation recovers the evaluated ratio through
gain $\beta$. The denominator of $j$ separates the cosets of
$1,f,\ldots,f^6$. Reading at $u$ loses at most $7(j-u)$, so
the digits before gain $\beta_0$ have bounded degree. Keeping
the remaining digits at their original values edits only at
order $\le u-\beta_0<u/2$ and preserves the divided prescription
above that order. Finally compare the leading resultants at
$z\ne0$ and at $1$. The lower ratio is $z^D$ and the residue
norm raises this to the seventh power. The upper ratio is the
$D$-th power of the ratio of the low constant initials. This
proves the assertion on the initial by injectivity of Frobenius.

\end{proof}

\begin{lemma}[Recovery of the character]
On arguments with invertible low initial the primary character
values relative to zero have bounded-degree digits if the
arguments and their inverse initials do.
\end{lemma}
\begin{proof}
Strict comparison on an exterior monic $f+E$ gives the required
bound by the fixed restricted test and \eqref{hist:motionformula}.
To generate principal arguments take the least positive grid
grade $\delta$ and an exterior scalar at $u+\varepsilon$ with
$28\varepsilon<\delta$. For a term $Lf^i$ of grade $s'>0$,
$0\le i<7$, divide $L$ by the degree of the further tame grid
and apply the Vandermonde formula \cite[(35.5)]{II} with seven
distinct nonzero residue lifts. Its linear tail starts at
$s'+(7-i)\varepsilon$ and products start at
$2(s'-i\varepsilon)>s'$. Thus the norm gives $1+Lf^i$ through
its first grade. Successive basis lifts generate to any fixed
precision. This does not divide by $f$ at a product origin.
Signed copies of exterior monics of two consecutive orders on a
fine grid give arbitrary low weight, since no detecting variation
is needed for this last operation. Remove the residue unit and
cancel the extension degree prime to seven. At an attained half
use the actual prescribed value throughout. This proves the
character assertion as in \cite[Lemma~51.5]{II}.
\end{proof}

\begin{lemma}[Specialization with a fixed opponent]
Two scalar primitive comparisons with the same reference at
different orders give the full comparison. For $u<l$, comparison
of $X_z$ with $Y$ off zero implies that at zero.
\end{lemma}
\begin{proof}
When $u=l$ the initial of the monic of $Y$ agrees with that of
$F_z$ at a unique $z_*\ne0$. On $w=z-z_*\ne0$ both upper
arguments have initials proportional to $w^7$, including at $z=0$.
On a lower constituent of degree $r'=D$ or $7D$ the two powers
are $w$ and $w^{r'/D}$. In fact the scalar of the restriction at
the disagreement has the same coincidence by \eqref{hist:add}
and the strict comparisons at $T$. The first evaluation is
affine in $[z]$, and the reverse follows by the two resultants.
The calculation applies on the orbit field as well. Thus after
removing residue factors the primary discrepancy relative to zero
has bounded-degree digits in $w,w^{-1}$ by Lemma~\ref{hist:recover}
and the character calculation.
For residue dimension $n$, a degree bound $b$ uses at most
$\sum_{j=0}^b(2n)^j$ multiplicative characters. Indeed each
coordinate is a linear combination of Frobenius powers. An
indicator of one point on the punctured field requires all
$7^n-1$ characters. The common comparison at the nonzero
parameters with distinct initials therefore implies equality at
zero for large $n$.

When $u<l$, the initials are fixed and there is no excluded
parameter. Even if the restriction departs at an earlier symbol,
the preceding gain of \S\ref{hist:exterior} preserves its initial.
Now an indicator at zero has reduced degree $6n$, so comparison
at all nonzero parameters implies comparison at zero. In both
arguments descend by \cite[Proposition~12.6]{II}. This proves the
two assertions of \cite[Proposition~51.6]{II} in the present
range, with the digit estimates of \supp{57}{\S4}.
\end{proof}

\subsection{Integral separation strictly inside the cut}
Suppose
\[
 \max(g,g')<h<\ell,\qquad d=7h-6c<A .
\]

\begin{lemma}[A common frame]
The restriction $V'=RT'$ is totally wild, with the same
adjoint as $V$. The two divided prescriptions may be read in
one frame, including at the half.
\end{lemma}
\begin{proof}
Every constituent of $RT'$ has order $d$ at $V$. Comparison
with $Z$ forces degree divisible by $D$, whence $V'=RT'$ is
totally wild. It has the same primitive disagreement against
$Z$, the same adjoint and the same twist distance $c$ on the
original field. Denote the monics for $T',V'$ by $f',G'$.

We use both reference frames at an upper bound $u$ close to $h$
from above. The change preserves the filtration. A low carry or
the approximation of a commuting increment by the corresponding
linear map in the new frame gains $B-u$. At grade $I$ sufficiently
close to $u/2$ we have
\[
 3I>u,\qquad 2I+B>2u,\qquad I+B-u>B/2 .
\]
Use the determinant character on the linear part and the strict
prescription on the remaining quotient. Mixed terms have grade
at least $2I+B-u>u$, and the quadratic commutator on the linear
part has trace zero. Thus the divided rules may be used in one
frame, retaining their values at the half. The same argument
applies below with $A$ in place of $B$ as in \cite[\S52.1]{II}.
\end{proof}

\subsubsection{Three motions}
Take $e_0=7^n-1$ for large $n$ prime to seven, adjoin the
$e_0$-th roots of unity and an $e_0$-th root of the prime, and put
\[
 u=h+\frac1{7e_0},\qquad v=d+\frac1{e_0}.
\]
The residue degree for the roots of unity divides $n$. Use the
same $[z]H$ of \eqref{hist:motionformula} on $P,G,G'$, giving
$P_z,G_z,D_z$ respectively. Write $X_z,X_z^0,Z_z$ for the
induced entries with products of twists of $T,T'$ at the last
two origins.

\begin{lemma}[The common first digit]\label{hist:digit}
In all three upper monics the change from zero through a fixed
positive relative gain $\eta$ at $u$ consists of the same term
$[\xi z^7]H_0$.
\end{lemma}
\begin{proof}
In Lemma~\ref{hist:recover} choose $\sigma=7(j-u)$ in a fixed
small interval and $0<\eta<1/3$ such that
$3\eta<\sigma$ and $\sigma+2\eta<\min(c,u/2)$.
The lower increment in the evaluated ratio has grade $\sigma$.
It is additive through gain $\sigma+2\eta$, since
$2\sigma>\sigma+2\eta$ and residue lifting has fixed positive
error gain. Decrease $\eta$ if necessary. Variations below $c$
do not increase on restriction. Opposite responses therefore
give additivity above by separation of characters, and
equivariance by transport of tests. Reading the monic loses at
most $\sigma$.

Normalize tame inertia to act on the new prime by $\zeta^D$
for a primitive $e_0$-th root $\zeta$. Its action on the lower
parameter is multiplication by $\zeta^{-1/7}$, the exponent
taken modulo $e_0$. In the coefficient of $f^i$, $0\le i<7$,
a possible first digit has weight
\[
 -(7-i)(A_T+h)+b/e_0,\qquad
 0\le b+(7-i)/7\le e_0\eta .
\]
Its inertia character is $\zeta^b$. The additive polynomial in
$z^7$ gives $b\equiv-7^j\bmod e_0$ for some $j$.
The positive representatives are at least
$e_0-7^{n-1}=e_0-(e_0+1)/7$, whereas the lower bound gives
$b\ge-1$. Thus only $b=-1$, $i=0$ is possible. The resultant
calculation of Lemma~\ref{hist:recover} gives the same digit in
all three cases since $G'-G$ and $P-G$ have orders $d,v_0<v$.
Subtract its lift and repeat the character calculation. No digit
remains in the indicated range. This also proves the assertion
in the $f'$ frame.
\end{proof}

\begin{lemma}[A moving second member]
One can choose $Y_z$ with $Y_0=Y$ and primitive order $u$ at
$T,T'$ off zero. For $X_z$ and $X_z^0$ the primary split ratios
against $Y_z$ have bounded-degree digits.
\end{lemma}
\begin{proof}
Let $L$ be the actual monic for $Y$ at $f'$ and set
$L_z=L+[\xi z^7]H_0$. Take the inverse in the strict matching at
rank $m$ off zero and keep $Y_0=Y$ here, writing $Y_z$ for this
family. The strict tests at $T',T$ give scalar primitive order
$u$ at both. For the character use the formal positive filtration
at $u$. Its successive quotients have the same additive bases
even at zero, where the graded terminal relation is $(f')^7=0$.
Extend downwards by seventh roots on lifted generators, with
bounded sections on exponent digits and the given values at zero.
Fix the residue lifts and one element of valuation one in the low
lattice. Its powers are independent of the units. Divisibility
extends the character on the remaining valuation group. Only
the controlled values occur on arguments of fixed low initial.

The first two upper monic differences against $L_z$ have gain
$1/e_0$ with fixed low initial from $(f'-f)^7$. The common
changes cancel by Lemma~\ref{hist:digit}. Take
$\beta_0-u/2>1/(2e_0)$ with fixed surplus. The edits in
Lemma~\ref{hist:recover} preserve the prescription through a
neighborhood below $(u-1/e_0)/2$. Hence the correction in the
divided identity \cite[(42.18)]{II} is zero and the two primary
split ratios to zero have bounded-degree digits.
\end{proof}

\begin{lemma}[A uniform upper bound after restriction]
All orders of $RY_z$ against the moving block with monic
$D_z$ lie below a fixed $a_*<d$ for sufficiently large $e_0$.
\end{lemma}
\begin{proof}
The third difference has gain bounded away from zero since
both monics start at $f'$. The Swan calculation through the half,
and projection after an edit below the half beyond it, give
\[
 S_F(Z_z,Y_z)\le 49(A_T+u)-7\eta_1\qquad(z\ne0)
\]
for some fixed $\eta_1>0$, using Theorem~\ref{commonthm} at
$T'$ without a condition on the mutual Swan. The lower mean
order against the moving entry with monic $D_z$ is at most
$v-\eta_1$. Nonidentity conjugate orders are $v-c$ by adjoint
subtraction. If one order exceeds $v-c$, all equal the mean.
At zero we have the bound $\max(c,7g'-6c)$. Thus all lower
orders are bounded by a fixed $a_*<d$ for sufficiently large
$e_0$. These are the estimates of \cite[Lemmas~52.1--52.2]{II}
with the inertia residues as in \supp{57}{\S5.1}.
\end{proof}

\subsubsection{The product of the restrictions}

\begin{lemma}[Recovery of the product]
The product of the monics of $RY_z$ has bounded-degree digits
through a gain strictly greater than $d/2$ in the weights at some
$a<d$ arbitrarily close to $d$.
\end{lemma}
\begin{proof}
Write $\mathcal Q_z$ for the product of the monics of $RY_z$
at $D_z$, including the entire orbit factor. We need a truncation
of this polynomial in powers of $D_z$, without choosing a varying
character of its algebra. Choose $a_*<a'<d$, then $b,\beta_1$
slightly above $d/2$ with $b<\beta_1$, and $r_*$ slightly above
$d$ with $r_*<\min(A,2b)$. Finally choose $a<d$, $v>d$ and
$j>v$ sufficiently close to $d$ that
\begin{equation}\label{hist:gaps}
\begin{gathered}
 a'<a,\quad b+7(j-a)<\beta_1,\quad I=j-\beta_1>a'/2,\quad
 3I>j,\quad 2I+A>2j,\quad j<A,\\
 56(r_*-a)<\min(d-v_0,A-r_*),\qquad 56(v-a)<r_*-v.
\end{gathered}
\end{equation}
All surpluses exist in this order. In prepared units require
$A_V+j,A_V+r_*$ prime to seven and a detecting denominator
greater than seven at $j$ over the parameter grid.

A fixed probe over $G'$ at $j$ or $r_*$ induces at order
$(j+6c)/7$ or $(r_*+6c)/7$ between $u$ and $\ell$. Its
comparison against $Y_z$ is known by \S\ref{hist:motion}
at $T'$, including at zero. If the step for the smaller order
has a shorter cut, Lemma~\ref{hist:outside} applies there. Thus
this comparison requires no integral separation.

Take opposite variations below $\beta_1$ at $j$. At the companion
of $\mathcal Q_z$ in the weights at $a'$ the increment gains at
least $I>a'/2$. At the test the leading power $D_z^7$ dominates.
Each preceding projection gives the additional gain from the
successive cut differences ending in $A-j$. The determinants at
the first zero agree by elimination of the final variables, and
so do their logarithmic derivatives. At all parameters one, the
trace difference is the degree of $\mathcal Q_z$ times the
derivative of the test companion trace by \cite[(20.9)]{II}.
This cancels the explicit phase. The quadratic term is even and
the higher terms vanish by \eqref{hist:gaps}. The scale determinant
of the varying opponent cancels in the opposite quotient. Hence,
as in \cite[Lemma~52.3]{II}, we recover the square of the test
character on $\mathcal Q_z$ at the test. Decode, subtract the
known $D_z^7$, and read the seven distinct cosets. Reading at $a$
loses at most $7(j-a)$. Thus the truncation $\mathcal Q^\circ$
before relative gain $b$ at $a$, including $D_z^7$, has
bounded-degree digits.
\end{proof}

\subsubsection{A signed product}

\begin{lemma}[Cancellation on the truncated companion]
One can complete $P_z/G_z$ by fixed exterior probe pairs to a
signed product of degree zero evaluating to one on the truncated
companion to any fixed precision.
\end{lemma}
\begin{proof}
Keep the choices in \eqref{hist:gaps}. Let $C_0$ be the companion of $\mathcal Q^\circ$. Start with
$R_1=P_z$, $R_2=G_z$, $n_1=1$, $n_2=-1$. Both orders over
$D_z$ are $d$, since the motion cancels. Adjoin pairs of fixed
probes at $r_*$ over $G'$ with opposite multiplicities so that,
to arbitrary fixed precision,
\begin{equation}\label{hist:signed}
 U=\prod_i R_i^{n_i},\qquad \sum_i n_i=0,\qquad U(C_0)=1 .
\end{equation}
Here the exponents have bounded-degree digits. Indeed the initial
ratio differs from one in grade at least $d-v_0$. To remove a
term of grade $s'\ge d-v_0$, change from $D_z$ at $a$ to $G'$
at $v$, losing at most $7(v-a)$. For a term $L'(G')^i$ take
a low shift $H_*$ at $r_*$ and $H_\lambda=\lambda H_*$ with
seven distinct nonzero residue lifts. Use
\[
 \prod_\lambda\left(1+
 \frac{d_\lambda H_\lambda H_*^i L'}{H_\lambda-G'}\right),
 \qquad
 \sum_\lambda d_\lambda\lambda^{-j}=\mathbf 1_{i=j}
 \quad(0\le j<7).
\]
The Vandermonde determinant is a unit. The linear tail gains
$r_*-v$, a low carry gains $A-r_*$ and products have grade at
least $2(s'-7(r_*-a))$. By \eqref{hist:gaps} the improvement is
strict with fixed surplus. Use fixed basis lifts in the numerators
and the varying digits as integer exponents. Each factor comes
from a pair of actual probes with the same initial. Iteration on
the fixed grid gives \eqref{hist:signed}.
\end{proof}

\begin{lemma}[Replacement of the product]
In the signed primary comparison one may replace the full
product by its truncation on the probe characters and omit the
product character on $U$.
\end{lemma}
\begin{proof}
Interpolate
\[
 \mathcal Q^\circ+\tau(\mathcal Q_z-\mathcal Q^\circ)
\]
in the terminal relation at $D_z$. Each insertion gains $b$,
and the preceding projection at $B_j$ gains another $B_j-r_*$.
We have $b+A-r_*>A/2$ and $2b>r_*$. Thus the linear formula
suffices even for the change of companion times the increment.
At each first zero the determinant of the change of multiplication
by $U$ equals the signed product of the determinants of the
evaluation changes on the probes. Elimination gives the two
orientations of the same resultant ratio. This cancels also
their derivatives. At ones, take the logarithmic derivative
using the actual inverse of the original multiplication matrix.
Cyclicity of trace leaves only
\[
 \left(\sum_i n_i\deg R_i\right)
 \frac{d}{d\tau}\Tr C_\tau\bigg|_{\tau=0}=0
\]
for the interpolated companion $C_\tau$. The omitted error in
\eqref{hist:signed} can be placed beyond all character bounds.
This proves the replacement also for repeated factors and
unramified orbits by \cite[Lemma~52.4]{II}. It uses only the
divided prescriptions on the split side.
\end{proof}

\begin{lemma}[Integral separation]
If $\max(g,g')<h<\ell$, the full comparison holds.
\end{lemma}
\begin{proof}
Take the quotient of discrepancies for $(X_z,Y_z)$ and
$(X_z^0,Y_z)$, normalized by its value at zero. On the lower
side add the same probe pairs with the same multiplicities in
numerator and denominator, applying the replacement in the
numerator. Truncated and actual evaluations have identical low
initials. For the first two probes use the characters chosen in
\eqref{hist:motionformula}. Each added pair in the denominator
acts on the fixed restriction by a fixed principal ratio.
The unit exponents are bounded and the varying opponent's trace
and scale terms cancel by $\sum n_i=0$. Thus the primary digits
have bounded degree. Remove the added probes by the known
exterior comparisons. On the upper side we already have the
bound for both pairs. Off zero both comparisons follow from
Theorem~\ref{commonthm}. At zero the second is a product of
strict comparisons and the first discrepancy is primary by
\eqref{hist:add}. The degree $6n'$ of the point indicator in
residue dimension $n'$ proves constancy at zero as well. Descent
proves the assertion for $\max(g,g')<h<\ell$ as in
\cite[Proposition~52.5]{II} and \supp{57}{\S5.2}.
\end{proof}

\subsection{Changing the cyclic step and the two endpoints}
Take a degree-$D$ probe $P$ over $V$ at $v<A$ sufficiently near
$A$, with $7\nmid A_V+v$ in prepared units. Write
\[
 s'=(A_V+v)/D^2,\quad y=(A_V+A)/D^2,\quad
 u=(v+6c)/7,\quad \rho=D/\dim Z .
\]

\begin{lemma}[Least self twist of a high probe]
The least break of a wild self twist of $P$ is
$(A-v)/(\rho-1)$.
\end{lemma}
\begin{proof}
Since $s'>v_V$, the disagreement is scalar and the reduced
denominator is $D^2$. Thus $P$ continues $V$ at $y$ with the
same primitive disagreement against $Z$, and $IP$ is primitive
over $T$ at $u$. We have $\rho=7$ if $\ell<B$ and $\rho=7Q$
if $\ell=B$.

Put
$\delta=A-v$, $w=\max(v_P,v_V)$ and $b=D(\dim Z)(y-w)$.
By \cite[Proposition~30.1]{II} the first self-twist break of
$P\otimes V^\vee$ is
\[
 D^2(s'-w)=\rho b-\delta .
\]
On the two tensors with $Z^\vee$ the indices opposite $w$ have
$J$-value $b$ and hence are at most $b$. The matrices at $w$
commute with the action strictly above $b$ on these tensors.
Consequently the commutators on $P,V$ are scalar, with the
same scalar as on $Z$. They cancel on $P\otimes V^\vee$.
Some matrix at $w$ is nonscalar, so irreducibility through the
least break implies $\rho b-\delta\le b$. Take
$\delta/(\rho-1)$ smaller than the least self-twist break of
$V$ and than $D(\dim Z)(y-v_Z)$, with $v_Z=0$ for a line.
Then $w>v_Z$. If $w=v_V$, a last nonscalar matrix on $V$
would give a self twist of break $b$ on $V\otimes Z^\vee$
acting on $V$ alone, a contradiction. Thus $w=v_P>v_V$.
On both tensors with first member $P$ the least twist is now
realized on $P$ alone, and every twist of $P$ acts on both.
Their least breaks coincide, giving
\begin{equation}\label{hist:new}
 k_1=b=\rho b-\delta=\frac{A-v}{\rho-1}.
\end{equation}
This is the reflection argument of \cite[Lemma~52.6]{II}.
\end{proof}

\begin{lemma}[Changing the step]
The induction $IP$ admits a cyclic step with cut
$u<\ell_1<B$. If $\ell<B$, one may take $\ell_1>\ell$.
\end{lemma}
\begin{proof}
Take $k_1$ of \eqref{hist:new} below $k$ and below the first positive adjoint breaks
of the nonlinear members among $T,W$. A self twist of $P$ at
$k_1$ extends uniquely at this break to the original wild inertia.
Indeed the cyclic kernel surjects onto the quotient by the group
at $k$ and the character kills their intersection. The extended
twists of order dividing seven through $k_1$ form a nonzero
stable vector space. After a preparation prime to seven a Sylow
group fixes a nonzero vector by orbit counting. Its intertwiner
for $IP$ spans a stable line by wild irreducibility. Conjugation
gives the actual character of order seven, since the seventh
power of the intertwiner is scalar. This supplies the new cyclic
step. Its distances on $T,W$ are $k_1$, by irreducibility through
this index or by the line calculation. Thus
\[
 \ell_1=B-(Q-1)k_1<B .
\]
When $\ell<B$ take $\ell_1>\ell$. When $\ell=B$ we still have
$u<\ell_1$, since $A-v=7(B-u)$ and $7(Q-1)<7Q-1$.
\end{proof}

\begin{lemma}[The two endpoints]
The comparison holds at $h=\ell<B$ and for $l\ge B=\ell$.
\end{lemma}
\begin{proof}
For $h=\ell<B$ move $X$ by \eqref{hist:motionformula} to $u$
just below $\ell$ and keep $Y$ fixed. At each nonzero parameter
the new step puts $h$ strictly inside $\ell_1$ and above both
orders. Apply the integral comparison just proved, descending
from the preparation for that parameter before applying the
fixed-opponent assertion of \S\ref{hist:motion} at zero.

For $l\ge B=\ell$ choose $g<I<J<B$ sufficiently near $B$ and
take degree-$D$ probes over $V$ on $7I-6c$ in the slots $2c,3c$.
Their inductions have degree $m$. Each compares against $Y$ by
Lemma~\ref{hist:outside} on its new step, since $l\ge B>\ell_1$.
Degree-$D$ probes over $T$ on $J$ are strict. In the reversed
relation of \cite[Proposition~34.4]{II} the restricted orders are
$7l-6c\ge A$ and $7j-6c<A$ for $j\in J$, both above the lower
probe interval, whereas the target $C$ lies below it. On the
upper field the exponent at $j$ is $7(A_T+j)$ for the target
and for every auxiliary induction. Thus the signed multiplicities
can be taken with exact sum one. The reversed relation has degree
zero and permits $l=B$ as well as an earlier departure. All
degree-$m$ auxiliary comparisons were obtained on the new step
using auxiliary inductions of degree $D$. This settles the last
endpoint by \cite[\S52.5]{II} and \supp{57}{\S6}.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{hist:all}]
The alternatives exhaust the positions of $Y$. Each use of the
common comparison in degree $m$ was below $B$ at $T$ or at a
continuation retaining the same disagreement with $W$ at $x$.
After the minimizing line twist the slope is the same $t$, of
nontrivial seven-power denominator by \eqref{scalarlevels}.
Tame scaling preserves this denominator, so no further line
twist can lower the slope. The absolute ramification index scales
by the same factor, leaving $i_F$ unchanged. This also applies
on interchanging the two entries in the one-reference case.
Over wild fields every comparison involving degree $m$ had a
smaller opposing degree. Thus the two inductions are respected
for arbitrary preceding degrees. Restoring the tame arguments,
scale and unramified twists proves \eqref{eps}, as in
\cite[Theorem~52.7]{II}.
\end{proof}

\section{Completion of the construction}
\subsection{Induction on the integer}

\begin{proposition}[Passage to the next degree]\label{allmixed}
In mixed characteristic the full correspondence through degree
$m/7$ implies Theorem~\ref{main} through degree $m$.
\end{proposition}
\begin{proof}
The case $m=7$ is Corollary~\ref{rank7}. For $m\ge49$ the strict
comparison of Proposition~\ref{st:exist} gives the pair identities
with the second degree at most $m/7$. The additive character can be
changed by \eqref{scale}. Duality and the functional equation allow
the two entries to be interchanged. Lemma~\ref{euler} gives the Euler factors in equal degree.
On one wild class Proposition~\ref{diag} gives the epsilon factors as well.

Consider two distinct wild classes in degree $m$. If either member
has a primitive character test, use Proposition~\ref{linethm}. For
a nonscalar restriction use Proposition~\ref{nonscalar}. Otherwise
fix the first member $X$ and its primitive test $T$, and use the
integer of \S\ref{second}. At $i=0$ the minimized slope has
nontrivial denominator a power of seven, so $v_F(7)>t$. At each
place requiring the comparison after an earlier change the open
half is therefore available by transfer. At $i>0$ the comparisons
after a decrease of this integer hold for all opponents by
induction. Theorem~\ref{commonthm} gives the common comparison
at $i$ on all bases. Proposition~\ref{hist:all} then gives the
comparison against every $Y$ of degree $m$. This proves the
induction step with precisely the same quantifier on the second
member. Since $v_F(7)>0$, every member is reached at a finite
integer. The assertion about $\gamma$ follows from the two Euler
factors and the epsilon factor.
\end{proof}

\subsection{An invariant under an earlier restriction}

For the next proposition use the original units. Suppose $m\ge343$
and the first nonlinear reference $P$ has degree seven and slope
$t$. Denote its first mark by $\kappa$.

\begin{proposition}[A restricted induction]
When the height at $P$ is at most $.240t$ and exceeds
$t-\kappa$, the comparison against every opponent follows by
induction restricted to a neighborhood of $P$.
\end{proposition}
\begin{proof}
For a member $Z$ of degree $m$ put
\[
      e=v_F(7),\qquad v_P=t-\kappa/7,\qquad
      J_P^*(Z)=\big(7S_F(Z,P)/m-A_P\big)/7 .
\]
Suppose the distinguished
member has $J_P^*(X)\le J$ and
\begin{equation}\label{smallerball}
   t-\kappa<J,\qquad
   J-t/8\le .160\big(t-(8/7)\max(v_P-e,0)\big).
\end{equation}
In particular $J\le .285t$. Conversely $J/t\le .240$ suffices
for the second bound under the first. Indeed $e\ge6\kappa/7$
gives $v_P-e\le t-\kappa<J$, and
$.240(1+.160\cdot8/7)<.285$.

For two members inside this interval use the half comparison if
$v_P\le e$. Otherwise take the two restrictions at the working
height $.285t$ with $.00065t<f<.00070t$ as in
\supp{58}{\S\S1--4}. The larger interval of
Proposition~\ref{firstball} uses \eqref{tiny}. In ground units
put $z=6f/49$. On removing the minimizing line the new bounds are
\[
 t'=t-8z,\quad \kappa'=\kappa-7z,\quad v_{P'}=v_P-7z,\quad
 e'=e,\quad J'=J-z .
\]
Indeed in the integral units of the new field,
$A_{P'}=7A_P-48\cdot6f$ by the adjoint twist sum. Use $A_P=42t$
and the numbering change for $v_P$. Agreement strictly above
$(6t+J)/7$ subtracts $7z$ from the bound for the pair mean.
Consequently $J'-t'/8=J-t/8$ and
\[
        t'-(8/7)(v_{P'}-e')=t-(8/7)(v_P-e).
\]
Also $t'-\kappa'<J'$. If $v_{P'}\le e'$ apply transfer at once,
since $2J'<t'$. Otherwise \eqref{smallerball} persists and
$e'/t'>(2501/2500)e/t$.

For an outside opponent the strong triangle inequality gives $l>g$
at the primitive test of $X$. For $q>7$ use the exterior calculation
of \S\ref{hist:exterior}. For $q=7$ we have $D=m/7>7$,
and the comparison with $P$ bounds the preceding disagreement
$x$ by the inside mean. Thus $l>B$ and the exterior calculation
and the endpoint change of \S\ref{different} apply. On the inside
the ordinary comparison uses only lower restrictions and strict
inductions. In the intermediate case the normalized first cost
$d=\beta k_0$ is at least $1-2\cdot .285$. The resulting reference
has normalized slope $1-8d/7<.509<e/t$, so the lower comparison
is on the open half. On the changed reference use transfer and
the Laurent series calculation.

In the remaining comparison on the earlier field the restored
first member is in the smaller interval just proved. A pure
induced opponent there is covered either by that interval or by
the exterior argument. The other outputs have smaller degree or
use a strict row. This gives the restricted induction of
\supp{59}{\S\S1--3}. In the full proof
the decrease of the integer suffices without the preservation
of \eqref{smallerball}.
\end{proof}

\subsection{The family over all bases}
\begin{proof}[Proof of Theorem~\ref{main}]
Start with local reciprocity. In positive characteristic use
Proposition~\ref{equalchar}. In characteristic zero apply
Proposition~\ref{allmixed} successively to $m=7,49,343,\ldots$.
Finite extension and transport by field isomorphisms preserve the
characteristic, so these assignments satisfy the required identities
over all the indicated bases. Comparison against the trivial character with $\psi$ and
$\psi(c\,\cdot)$ first recovers the central character by
\eqref{scale}. Given the assignments below $m$, any
family satisfying the theorem must answer every test in
\eqref{st:test}. The singleton assertion of Proposition~\ref{invert}
gives equality of the actual representations in degree $m$. In equal
characteristic the same argument applies to the strict tests of
Proposition~\ref{equalchar}. Induction proves uniqueness.
\end{proof}

\section{Application of the bounded reduction}

\begin{corollary}[The correspondence in all degrees]\label{general}
Over local fields of residue characteristic seven,
Theorem~\ref{main} extends uniquely to the local Langlands
correspondence in all degrees. It preserves the local factors
of all pairs, including pairs with monodromy.
\end{corollary}
\begin{proof}
We first construct bijections
\[
       \mathcal L_{F,n}\colon\mathcal G_n(F)\longrightarrow
       \mathcal A_n(F)\qquad(n\ge1)
\]
which take determinants to central characters and commute with
twists, contragredients and field isomorphisms. For any two
irreducible Weil representations $\sigma,\tau$ we require
\begin{align*}
 L_F(s,\mathcal L_F(\sigma)\times\mathcal L_F(\tau))
   &=L_F(s,\sigma\otimes\tau),\\
 \varepsilon_F(s,\mathcal L_F(\sigma)\times\mathcal L_F(\tau),\psi)
   &=\varepsilon_F(s,\sigma\otimes\tau,\psi)
\end{align*}
for every nontrivial additive character $\psi$.

Fix $k\ge0$. On every tame extension $K/F$ take the family of
Theorem~\ref{main} in degrees $7^a$ with $0\le a\le k$. Its
domain is (TW) of \cite[Theorem A]{I}. The bijections and local
reciprocity on lines give (PP1). The central character, transport,
twist and duality identities give (PP2). Substitute $Y^\vee$ for
$Y$ in \eqref{L} and \eqref{eps} over $K$. This gives (PP3),
including the pair of degrees $7^k,7^k$. Taking endo-classes in
\eqref{lift} and applying \cite[Lemma 4.3]{II} gives (TL) for
every finite tame Galois extension of $K$, including the unramified
extension of degree seven. For the sign of \cite[Lemma 21.6]{I}
one can also use the first identity of \cite[Lemma 19.1]{II},
since seven is odd.

The bounded reduction now supplies the unique extension in degrees
$n<7^{k+1}$. The restriction of the extension for a larger bound
satisfies the same conditions and hence agrees on this range.
Taking $7^{k+1}$ larger than both degrees of a given pair gives
the asserted identities for that pair.
The segment and quotient rules of \cite[\S24]{I} give the
extension to Frobenius-semisimple Weil--Deligne representations
and irreducible admissible representations, including uniqueness
with these rules. They preserve both displayed identities and
hence the $\gamma$-factors. This applies the reduction as in
\cite[Corollary 81.1]{II}, with the prime-power input proved here.
\end{proof}

\clearpage

\section*{Supplementary calculations}

The references S1, S2, \ldots\ identify the supplementary calculations
by order of first use. The section numbers in each reference are
local to the indicated calculation. The grouped extracts on trace
densities and degree $49$ retain the original numbers of their
sections. The index accompanying the calculations gives the
corresponding sections of the present paper.
\begin{list}{}{\setlength{\leftmargin}{3.5em}\setlength{\labelwidth}{3em}
\setlength{\itemsep}{3.2pt}\setlength{\parsep}{0pt}}
\small
\item[\hypertarget{source:1}{\textup{S1}}] Arithmetic and Laurent series comparisons.
\item[\hypertarget{source:2}{\textup{S2}}] Local inputs in the strict construction.
\item[\hypertarget{source:3}{\textup{S3}}] Strict rows in the induction.
\item[\hypertarget{source:4}{\textup{S4}}] Strict comparison at a scalar primitive disagreement.
\item[\hypertarget{source:5}{\textup{S5}}] Trace densities, low steps and comparisons in degree 49.
\item[\hypertarget{source:6}{\textup{S6}}] Coprime slopes and the scalar step in degree 49.
\item[\hypertarget{source:7}{\textup{S7}}] The nonscalar equal comparison after strict inversion.
\item[\hypertarget{source:8}{\textup{S8}}] Cyclic projections and shifts.
\item[\hypertarget{source:9}{\textup{S9}}] The short interval at a reference of degree 49.
\item[\hypertarget{source:10}{\textup{S10}}] The additive character in the affine comparison.
\item[\hypertarget{source:11}{\textup{S11}}] Early comparisons in degree 49.
\item[\hypertarget{source:12}{\textup{S12}}] The full orbit in the Laurent norm and early comparisons.
\item[\hypertarget{source:13}{\textup{S13}}] A cyclic comparison with the exact restricted half.
\item[\hypertarget{source:14}{\textup{S14}}] A nonlinear predecessor in the cyclic calculation.
\item[\hypertarget{source:15}{\textup{S15}}] Action at the inducing block.
\item[\hypertarget{source:16}{\textup{S16}}] Shorter auxiliary orders for the recovery of shifts.
\item[\hypertarget{source:17}{\textup{S17}}] Local change of field in the two inductions.
\item[\hypertarget{source:18}{\textup{S18}}] Inactive steps, the open range and the initial line.
\item[\hypertarget{source:19}{\textup{S19}}] Two strict low steps and the compositum.
\item[\hypertarget{source:20}{\textup{S20}}] The ordinary least steps in degree 49.
\item[\hypertarget{source:21}{\textup{S21}}] The common scalar comparison in degree 49.
\item[\hypertarget{source:22}{\textup{S22}}] Induction on the initial ball.
\item[\hypertarget{source:23}{\textup{S23}}] The first height in the two inductions.
\item[\hypertarget{source:24}{\textup{S24}}] Adjacent probes inside the first degree-seven disk.
\item[\hypertarget{source:25}{\textup{S25}}] Seventh degree on two adjacent fields.
\item[\hypertarget{source:26}{\textup{S26}}] The correction at the first reference below the ordinary half.
\item[\hypertarget{source:27}{\textup{S27}}] Proper calibration with the first three thresholds.
\item[\hypertarget{source:28}{\textup{S28}}] The degree 7 to degree 49 transition.
\item[\hypertarget{source:29}{\textup{S29}}] Calibration and the two opposite variations.
\item[\hypertarget{source:30}{\textup{S30}}] Cancellation in the incoming norm.
\item[\hypertarget{source:31}{\textup{S31}}] Calibration, changes of disk and the seventh power at low heights.
\item[\hypertarget{source:32}{\textup{S32}}] Higher reference degrees.
\item[\hypertarget{source:33}{\textup{S33}}] The two norms after equality in degree at least 49.
\item[\hypertarget{source:34}{\textup{S34}}] Determinants with an ordinary degree-seven prefix.
\item[\hypertarget{source:35}{\textup{S35}}] Proper blocks, terminal lines and specialization.
\item[\hypertarget{source:36}{\textup{S36}}] Coefficients, determinants and stationary comparisons.
\item[\hypertarget{source:37}{\textup{S37}}] Relative comparison on the last common field.
\item[\hypertarget{source:38}{\textup{S38}}] Change of prescription at half the height.
\item[\hypertarget{source:39}{\textup{S39}}] From the retained low directions to the whole degree-49 ball.
\item[\hypertarget{source:40}{\textup{S40}}] Later entries following a short test in degree 49.
\item[\hypertarget{source:41}{\textup{S41}}] Two retained low directions at the last equality of degree 49.
\item[\hypertarget{source:42}{\textup{S42}}] Terminal comparisons on the preceding degree-49 disk.
\item[\hypertarget{source:43}{\textup{S43}}] Independent low directions at the last degree-49 disk.
\item[\hypertarget{source:44}{\textup{S44}}] Overlap before half the height in degree 49.
\item[\hypertarget{source:45}{\textup{S45}}] The new terminal disk following degree 49.
\item[\hypertarget{source:46}{\textup{S46}}] Restricted calls of the different-order argument.
\item[\hypertarget{source:47}{\textup{S47}}] Interpolation and the return at the indecomposable block.
\item[\hypertarget{source:48}{\textup{S48}}] One high direction after the last equality of degree 49.
\item[\hypertarget{source:49}{\textup{S49}}] High directions in degree 343 after a reference of degree 49.
\item[\hypertarget{source:50}{\textup{S50}}] Bounds at the higher references.
\item[\hypertarget{source:51}{\textup{S51}}] Large final heights and the new terminal disk.
\item[\hypertarget{source:52}{\textup{S52}}] The exterior and the small displacement at seven.
\item[\hypertarget{source:53}{\textup{S53}}] The last equality in degree seven.
\item[\hypertarget{source:54}{\textup{S54}}] The first reference in degrees 343 and higher.
\item[\hypertarget{source:55}{\textup{S55}}] The incoming norm after equality in degree seven.
\item[\hypertarget{source:56}{\textup{S56}}] The scalar path in residue characteristic seven.
\item[\hypertarget{source:57}{\textup{S57}}] Different orders and the two inductions.
\item[\hypertarget{source:58}{\textup{S58}}] Earlier restriction of the inducing block.
\item[\hypertarget{source:59}{\textup{S59}}] The induction on an initial ball.
\end{list}

\end{document}